\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=157mm,top=26mm,bottom=26mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}
\usepackage{booktabs,array,enumitem,xcolor,fancyhdr,tikz}
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Critical densities and the information in a self-affine point},pdfauthor={Axel Hu (sponsor)},pdfsubject={Prefix recovery, changes of bias and critical fluctuations},
  bookmarksopen=true,bookmarksopenlevel=0}
\newcommand{\runningtitle}{Critical densities and the information in a self-affine point}
\newcounter{division}
\counterwithin{section}{division}
\counterwithin{equation}{division}
\counterwithin{table}{division}
\counterwithin{figure}{division}

\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\fancypagestyle{main}{%
\fancyhf{}\fancyhead[L]{\small\sffamily\color{ink}\runningtitle}%
\fancyhead[R]{\small\sffamily\color{ink}\thepage}}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[division]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\paperhead}[1]{%
  \thispagestyle{plain}
  \begingroup\centering
  {\LARGE\bfseries\color{ink}#1\par}
  \vskip 7pt
  {\normalsize Sponsored by \textbf{Axel Hu}\enspace\textperiodcentered\enspace
    31 December 2026\par}
  \vskip 3pt
  {\small\sffamily\color{ink}Research, writing and \href{https://github.com/AxelHu/lean-formalizations/tree/d5f94b3d40ca9d64f77d62a4e109ef79af5da3ff/critical-densities}{Lean formalization} by OpenAI Codex\par}
  \endgroup\vskip 1.5mm}

\newcommand{\E}{\mathbb E}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\pr}{\mathbb P}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\N}{\mathcal N}

\newcommand{\base}{https://github.com/AxelHu/entropy-and-tensors}
\newcommand{\pinned}{718c7450b1c71325da75f55ed386fa8d35541c4d}

\newcommand{\eps}{\varepsilon}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\cD}{\mathcal D}

\newcommand{\HH}{\mathcal H}
\newcommand{\FF}{\mathcal F}
\newcommand{\cI}{\mathcal I}

\newcommand{\ve}{\mathbf e}
\newcommand{\cA}{\mathcal A}
\newcommand{\cT}{\mathcal T}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\dd}{\,\mathrm d}

\renewcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\cJ}{\mathcal J}

\newcommand{\hl}[1]{\textcolor{ink}{\textbf{#1}}}

\newcommand{\PPk}{\mathcal P}
\newcommand{\Pa}{\mathbf P}

\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\cC}{\mathcal C}

\newcommand{\wt}{\vartheta}
\newcommand{\bd}{\mathbf b}

\newcommand{\leb}{\mathcal L}

\newcommand{\ii}{\mathrm i}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\Leb}{\mathcal L}
\newcommand{\Probw}{\mathbb P_w}
\newcommand{\epsb}{\mathbb E_b}
\newcommand{\PPb}{\mathbb P_b}
\newcommand{\BL}{\mathrm{BL}}
\newcommand{\smin}{\sigma_{\min}}

\makeatletter
\renewcommand*\toclevel@part{0}
\renewcommand*\@pnumwidth{2.3em}
\renewcommand*\@tocrmarg{3.3em}
\renewcommand*\l@part[2]{%
  \addpenalty{-60}\addvspace{6pt plus 1pt}%
  \@dottedtocline{0}{0pt}{2.2em}{\sffamily\bfseries\color{ink}#1}{\bfseries #2}%
  \nobreak}
\renewcommand*\l@section[2]{%
  \@dottedtocline{1}{2.2em}{3em}{#1}{#2}}
\makeatother
\newcommand{\division}[3]{%
  \clearpage
  \renewcommand{\runningtitle}{#2}%
  \refstepcounter{division}\label{ch:#1}%
  \addcontentsline{toc}{part}{\protect\numberline{\thedivision}#3}%
  \noindent{\large\sffamily\bfseries\color{link}Chapter \thedivision}\par
  \vspace{4pt}
  {\raggedright\LARGE\bfseries\color{ink}#3\par}\nobreak
  \vspace{8pt}\noindent\ignorespaces}
\newcommand{\readingmap}{%
  \clearpage
  \renewcommand{\runningtitle}{Contents}%
  \pdfbookmark[0]{Contents}{contents}
  \begingroup\linespread{1.04}\normalsize\tableofcontents\endgroup}
\begin{document}

\renewcommand{\runningtitle}{Critical densities and finite observations}
\paperhead{Critical densities and the information\\in a self-affine point}

\begin{abstract}
At the entropy threshold, how much of a random address can be
recovered from a single point at a prescribed resolution?
We study typical translations of self-affine systems and,
on the line, typical parameters of Bernoulli convolutions
in a transversality region. At a critical projection the
length shared by two conditionally independent addresses,
divided by the number of letters at the observed scale,
has the arcsine limit. The conditional entropy of the word
stopped at that scale is of square-root order.

A single typical list of translations works for all critical
rows at the fixed projection. The reading has a limit experiment for local
changes of the letter probabilities. It sees the lowest value of
a volume fluctuation, the time of that value and the other
score coordinates up to that time. A final Rayleigh variable
is lost. In full rank the fractions of Fisher information
retained in normal and tangential directions are $\pi/4$
and $1/2$, respectively. In proper projections under strong
irreducibility and proximality on the relevant exterior power,
the upper fraction is strict for independent changes of bias.

We also sample by volume. A singular critical law can be
recovered from the large values of a spatial function obtained
from ball averages. Its next term on Lipschitz tests is not
a finite measure. We give an integral test for the peaks, treat
the passage through the critical bias, and study densities,
smooth pieces and conditional laws on either side of an
integer dimension.
\end{abstract}

\subsection*{Two experiments at the same resolution}

Select a point with the law of the series and draw a small
ball around it. A heavy prefix can force a large mass even
if many later letters are still uncertain. Now keep the
series and the radius, but choose the centre by volume.
The typical mass per unit volume goes to zero at criticality.
The rare high values in the second experiment recover the
law used for sampling in the first.

The biased series on the line gives a first example on
page~\pageref{den:intro}. For an affine example with three
letters see page~\pageref{bar:sec:results}. To go straight to the
statistical question, read the hypotheses on that page and
the statements on pages~\pageref{rd:sec:question}--\pageref{rd:cor:strict}.
The comparison with the binary case is on
page~\pageref{rd:sec:binary}. Logarithms are natural unless
a base is specified.

\subsection*{Guessing letters and estimating the bias}

In the binary example let $p$ be a critical bias and take
$n$ letters at the observed scale. The mean missing information
is of order $\sqrt n$. Yet even the optimal probability of
guessing the first half of the letters \emph{without error}
tends only to $1/2$. A question about the bias has a third
answer. A single grid index carries asymptotically
$\pi n/(4p(1-p))$ units of Fisher information about $p$.
Yet its mutual information with the number of ones tends to
only $1.6880\ldots$ bits (Chapter~\ref{ch:counts}).

\readingmap

\clearpage
\renewcommand{\runningtitle}{Critical densities and finite observations}
\section*{A guide to the experiments}

\subsection*{Is an exact value enough?}

Think of the address as the list of letters used to make
the point. In a family with transverse differences, a typical
parameter gives three possibilities (page~\pageref{rd:th:infinite}).
Above the entropy threshold, the information needed to
specify the address even after the exact observation grows
linearly. Just above the threshold its profile on a longer
time scale is described by the future minimum of a Brownian
motion with drift. At the threshold with genuine fluctuations,
or below it, a discrete ambiguity of finite entropy is all
that can remain. Under uniform transversality it vanishes.

Consider the analytic reading of the three-dimensional series
on page~\pageref{den:affine}. It may discard a letter forever.
Nevertheless there is a useful restriction on the ambiguity
at and below criticality. At a typical parameter, almost every
pair of compatible histories for the conditional law agrees
after a finite initial segment. The two exceptional prefixes
have equal length and give identical analytic functions of
the contraction and tail point. See
Theorem~\ref{rd:th:identity}. Squared distance from a fixed
centre rules out even these substitutions. A difference of
coordinates can lose precisely the first letter. The factors
in Theorem~\ref{rd:th:overlap} measure the resulting loss in
the chance of exact recovery at finite resolution.

\subsection*{What if only the order is missing?}

Subtracting the part of the volume change predicted by
the counts can leave a very small residual variance. The distinction is especially sharp in the
rational example. See pages~\pageref{den:prop:residual}
and~\pageref{rd:th:perm}. The first gives a positive variance
rate smaller than $2\cdot 10^{-22}$ for the part left after
removing the linear contribution of the digit count. The
second explains why this rate governs rearrangement at fixed
counts, including counts far from the mean of a reference
source when centred at their own volume rate. For the rational
pair Theorem~\ref{rd:th:slice} bounds the variance directly
on each such level near the critical bias from a million
letters onwards.

\subsection*{Which choices come first?}

\noindent\textbf{A varying contraction.}
In Chapters~\ref{ch:bias}--\ref{ch:examples} one works on a
transverse parameter interval. The binary critical bias can
depend on the contraction. The cylinder estimate of
Theorem~\ref{den:analytic} holds at both critical biases for
every contraction in its interval. The almost everywhere
conclusions cannot be evaluated at a specified rational
parameter on that basis.

\smallskip\noindent\textbf{A fixed projection.}
Fix the initial frame. For the volume law in
Chapter~\ref{ch:barrier} also fix the critical probabilities
before the translations. For finite readings of a sampled
point, Theorem~\ref{rd:th:common} allows them to be chosen
afterwards. For the binary extension on the line use
Section~\ref{rd:sec:binary}.

\smallskip\noindent\textbf{Many sources at the same translations.}
In Chapters~\ref{ch:sources}--\ref{ch:rough} the source may
be chosen after the translations. For an analytic observation
chosen at this stage, check the rank and matrix hypotheses in
Theorem~\ref{rsp:th:every}. The separate result for a fixed
$C^1$ observation has a different order of choices.

\smallskip\noindent\textbf{Inside the ambient space.}
Chapters~\ref{ch:records}--\ref{ch:slices} return to independent
letters. Chapter~\ref{ch:simultaneous} deals with simultaneous
weights. The last chapter uses conditional estimates from
\cite{Transfer}. It concerns exact conditioning on a fibre,
whereas in Chapter~\ref{ch:read} the observation has a prescribed
finite precision.

\division{bias}{The transition in a biased series}{The transition in a biased series}
We start on the line, with one common contraction and a
variable bias. A small interval sees the sum of contributions
from many prefixes, some much earlier than the resolution would
suggest. This observation will also govern statistical inference
in Chapters~\ref{ch:read}--\ref{ch:local}.

\section{A transition for Bernoulli convolutions}\label{den:intro}

Take $1/2<t<1$ and let $\nu_{t,p}$ be the law of
\[
 Y=\sum_{j\ge1}\omega_jt^{j-1},
 \qquad \pr(\omega_j=1)=p,\quad \pr(\omega_j=0)=1-p
\]
with independent digits. The support is an interval for
every $0<p<1$. As the bias varies, two measures with this
support can distribute their mass in very different ways.
How much of the interval is needed to capture half the
probability, at the transition from singular to absolutely
continuous measures? How fast does this length tend to
zero when approaching the transition through densities?

We use natural logarithms. Write
\[
 \chi=-\log t,\quad h(p)=-p\log p-(1-p)\log(1-p),
 \quad\eta=h(p)-\chi .
\]
Let $p_0\in(0,1/2)$ solve $h(p_0)=\chi$ and put
\[
 \sigma_0^2=p_0(1-p_0)\log^2\!\frac{p_0}{1-p_0}.
\]
By symmetry one can use $1-p_0$ instead. The set of parameters
in the following result is the open set
\[
 \cT=\left\{t\in(1/2,1):
 \ (G(t),G'(t))\ne(0,0)\text{ for every }
 G(x)=1+\sum_{j\ge1}a_jx^j,\ a_j\in\{-1,0,1\}\right\}.
\]
Compactness of the coefficient space gives openness.
By \cite[Theorem 2.5(i)]{zeros}, $(1/2,0.6684755]\subset\cT$.

Let $T_n=n\log 2$, let $\cD_n(y)$ be the half-open
dyadic interval of length $2^{-n}$ containing $y$, and write
$g_n(y)=2^n\nu_{t,p}(\cD_n(y))$. Denote the entropy of this
partition by $H_n$. Thus $T_n-H_n=\E\log g_n(Y)$.
Let $W$ denote standard Brownian motion starting at zero.

\begin{thm}\label{den:bernoulli}
For Lebesgue almost every $t\in\cT$ all the following
statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At $p_0$ the law is singular and exact dimensional
of dimension one. For every choice $p=p(n)\to p_0$ with
$\sqrt{T_n}\,\eta\to z\in\R$,
\begin{equation}\label{den:ber-fin}
 \frac{\log g_n(Y)}{\sqrt{T_n}}\ \Longrightarrow\
 L_z=\max_{0\le u\le 1/\chi}(\sigma_0 W_u-zu).
\end{equation}
The same holds for $2^n\nu_{t,p}(B(Y,2^{-n}))$ in place
of $g_n(Y)$. All real exponential moments converge.
In particular at $p_0$,
\[
 T_n-H_n\ \sim\ \sigma_0\sqrt{\frac{2T_n}{\pi\chi}} .
\]

\item For every $\eta>0$ the measure has a density $f=f_{t,p}$.
As $p\to p_0$ through $\eta>0$,
\begin{equation}\label{den:ber-ac}
 \eta\log f(Y)\ \Longrightarrow\ \Exp(2/\sigma_0^2),
 \qquad
 \eta\int f\log f\,dx\ \longrightarrow\ \frac{\sigma_0^2}{2}.
\end{equation}
Here $\Exp(\rho)$ has rate $\rho$. For each real $b$,
\begin{equation}\label{den:ber-ren}
 \int f^{\,1+b\eta}\,dx\ \longrightarrow\
 \begin{cases}
 (1-b\sigma_0^2/2)^{-1},&b<2/\sigma_0^2,\\
 +\infty,&b\ge 2/\sigma_0^2.
 \end{cases}
\end{equation}
For a fixed $b$ the exponent is positive sufficiently
near the limit.

\item For every $0<p<1$ and $1<q\le2$, the law has
an $L^q$ density if and only if
\begin{equation}\label{den:pq}
 p^q+(1-p)^q<t^{q-1}.
\end{equation}
\end{enumerate}
\end{thm}

The quantifier on $t$ precedes the choices of $p$, $q$
and the approaches to $p_0$. The limit in \eqref{den:ber-ac}
concerns density values sampled from the law itself.
Sampling from length would change the question completely.
The divergence at equality in \eqref{den:ber-ren} is a limit
statement. A test at a particular bias uses \eqref{den:pq}.

\begin{cor}\label{den:capture}
In the setting of \eqref{den:ber-fin}, for $a>0$ the largest
probability captured by a union of level $n$ intervals
of total length at most $\exp(-a\sqrt{T_n})$ tends to
$\pr(L_z>a)$. In \eqref{den:ber-ac}, among all Borel sets of
length at most $\exp(-a/\eta)$ the supremum of their
probabilities tends to $\exp(-2a/\sigma_0^2)$.
\end{cor}

\begin{proof}
In either case write $D$ for the density being tested
and $R$ for $\sqrt{T_n}$ or $1/\eta$. The set
$\{D\ge e^{aR}\}$ is admissible. An admissible set has
mass at most $\pr(\log D(Y)>(a-\eps)R)+e^{-\eps R}$.
Let $\eps\downarrow0$ and use continuity of the limit
distribution at $a$. For the finite horizon this follows
from reflection and absolute continuity of Brownian motion
with constant drift on bounded time intervals.
\end{proof}

For example, if $m(p)$ is the infimum of lengths needed to
capture probability $1/2$, then
$\eta\log m(p)\to-(\sigma_0^2/2)\log 2$ on the absolutely
continuous side. At criticality the corresponding dyadic
length has logarithm asymptotic to
$-\sigma_0\Phi^{-1}(3/4)\sqrt{T_n/\chi}$, where $\Phi$ is
the standard normal distribution function.

\subsection{Why a running maximum appears}
A word of length $k$ with probability $P_w$ maps into
an interval of length $t^k/(1-t)$. If $P_w/t^k$ is large,
the great majority of this cylinder still sees at least
a comparable density, up to a random loss, at every
specified finer resolution. One must therefore keep the
largest such gain over all earlier times. Conversely,
an independent sample can first separate at any digit.
After this split, transversality controls the probability
of landing near the observed point. These two estimates
give a comparison to logarithmic precision in the number
of digits. Taking the final value of $\log(P_w/t^k)$
would predict a centred Gaussian at criticality, missing
even the sign of the leading entropy correction.

An infinite horizon poses another problem. An error
of order $\log n$ diverges when $n\to\infty$ with the
bias held fixed. In Section~\ref{den:smoothing} we estimate the
difference of consecutive smooth densities, using its
zero integral before taking absolute values. This permits
a polynomial cutoff in $1/\eta$ and allows an arbitrary
choice of the bias at a typical parameter.

The same measurement also carries information about the
letters and their probabilities. Theorem~\ref{rd:th:binary}
returns to the critical bias with the very same dyadic grid.
It gives the law of the readable prefix and the asymptotic
Fisher information.

\subsection{Relation to earlier work}\label{den:history}
Transversality for Bernoulli convolutions and the
thresholds associated with different moments have a long
history. See Peres and Solomyak \cite{ps}, and Peres and
Schlag \cite{psch} for smoothness via oscillation in
parameter space. For the homogeneous problem powerful
results on absolute continuity are known beyond the
transversality region, even outside sets of Hausdorff
dimension zero \cite{sh,SS}. Shmerkin's work
\cite{shq} on $L^q$ dimensions and convolutions gives
much more information on the range of $q$ in that
setting. Here the thresholds serve as reference points for
the fluctuation and divergence laws
\eqref{den:ber-fin}--\eqref{den:ber-ren}.

For parameter-dependent measures and for the order
of the parameter and measure quantifiers see
B\'ar\'any, Simon, Solomyak and \'Spiewak
\cite{BSSS,BSSS2} and B\'ar\'any, Simon and
\'Spiewak \cite{BSS}. A dimension formula alone
cannot distinguish singularity at the threshold from
absolute continuity. Bhouri
and Heurteaux \cite[Theorem~3.1]{bh} use the law of the iterated
logarithm for logarithmic corrections to Hausdorff measures
under the open set condition. Here one must compare the
masses of overlapping images with a running maximum. Another
way of obtaining null carriers, by using covers selected
along one address, is discussed in \cite[Sections~17--22]{Critical}.
The Brownian maximum on the positive excess side
is familiar from heavy traffic \cite{kingman}. We
use elementary forms of Brownian embedding and exit
estimates, for which see also \cite{obloj,GLL}.
Our aim is to connect the fluctuations of prefixes
to the actual local masses and densities of overlapping
images, with estimates uniform up to the entropy threshold.

\section{Images with transversality after a prefix}\label{den:setting}

Let $\cA$ be a finite alphabet of at least two letters,
$\Omega=\cA^{\mathbb N}$ and $\pr_p$ the product law
with positive probability vector $p$. Write
\[
 [w]=\{\omega:\omega|k=w\},\quad k=|w|,\qquad
 P_w=\pr_p[w]=\prod_{j=1}^k p_{w_j}.
\]
All uniform statements are local. We work with $p$ in
a compact subset $K$ of the open probability simplex,
and $t$ in a closed box $J\subset\R^m$ contained in
the interior of a larger box $J^+$. The hypotheses on
parameter dependence hold on a neighbourhood of $J^+$.
Countable exhaustion is understood. Letters $c,C$ denote
positive constants, allowed to change from line to line.
A subscript $t$ permits dependence on the chosen parameter,
uniformly on $K$.

\subsection{Widths and observations}
Let $S$ be a compact metric space with a specified point
$x_*$, and let $T_i:S\to S$, $i\in\cA$, have Lipschitz
constants at most $\theta<1$. A word gives a trajectory
$x_j=T_{w_j}x_{j-1}$ starting at $x_0=x_*$. Its width is
\[
 Q_w(t)=\prod_{j=1}^k a_{w_j}(x_{j-1},t),
 \qquad 0<\underline a\le a_i\le\overline a<1 ,
\]
where the functions $a_i$ are Lipschitz. Empty products
are one. Starting from any two states changes $\log Q_w$
by a bounded amount, by the geometric series. In particular
\begin{equation}\label{den:width}
 |\log Q_{wv}-\log Q_w-\log Q_v|\le C,\qquad
 |\log Q_w(t)-\log Q_w(t')|\le C|w|\,|t-t'|.
\end{equation}

Consider a continuous map $(t,\omega)\mapsto\Pi_t\omega\in\R^d$
with $1\le d\le m$ satisfying
\begin{equation}\label{den:diam}
 \diam \Pi_t[w]\le C Q_w(t).
\end{equation}
For $Y=\Pi_t\omega$ let $\nu=\nu_{t,p}$ be its law.
For two distinct sequences with longest common prefix $w$
put $D(t)=\Pi_t\omega-\Pi_t\omega'$. We require the following
form of transversality.

\begin{defn}\label{den:regular}
For each $\ell\ge\ell_0$ and $u$ of length $\ell$ let
$\zeta_u:J^+\to[0,1]$ be a smooth cutoff with
$\|\nabla\zeta_u\|_\infty\le C e^{C\ell}$. A prefix
is called regular at $t$ if $\zeta_u(t)=1$.
For almost every $t\in J$ assume
\begin{equation}\label{den:good}
 \sup_{p\in K}\pr_p(\omega|\ell\text{ is not regular at }t)
 \le C_t e^{-c_t\ell}.
\end{equation}
Whenever $w$ begins with $u$ and $k=|w|\ge\ell$,
put $A=C(k+1)^C e^{C\ell}$ and let $V_u$ consist of
points of $J^+$ within $e^{-C\ell}/C$ of $\supp\zeta_u$.
The difference $D$ is $C^2$ on a neighbourhood of $V_u$.
Assume the bounds
\begin{align}
 \|\nabla D(t)\|+\|\nabla^2D(t)\|&\le A Q_w(t)
      &&(t\in V_u),\label{den:upreg}\\
 \inf_{|v|=1,\ v\in\R^d}|(\nabla D(t))^*v|&\ge Q_w(t)/A
      &&\left(t\in\supp\zeta_u,\ |D(t)|\le Q_w(t)/A\right).
 \label{den:lowreg}
\end{align}
Here $\nabla D$ denotes the $d$ by $m$ derivative matrix.
In the \emph{uniform} case we may take $\ell_0=0$ and
all cutoffs equal to one.
\end{defn}

The conditions refer to all continuations of a regular
prefix. No adapted choice of a parameter interval is
needed after observing the rest of the path. Only
\eqref{den:good} permits constants depending on $t$.

Let $\pi_p$ be the stationary distribution of the chain
on $S$ driven by $p$. Define
\begin{align*}
 h&=-\sum_i p_i\log p_i,\quad
 \chi=-\int_S\sum_i p_i\log a_i(x,t)\dd\pi_p(x),
 \quad\eta=h-d\chi,\\
 F_w&=\log P_w-d\log Q_w,\qquad F_k=F_{\omega|k},
 \qquad \sigma^2=\lim_{k\to\infty}k^{-1}\Var_p F_k .
\end{align*}
Existence and continuity are proved in Section~\ref{den:walk}.
For $r_n=2^{-n}$ define
\begin{equation}\label{den:maximum}
 N_n=\min\{k:Q_{\omega|k}\le r_n\},\qquad
 M_n=\max_{0\le k\le N_n}F_k .
\end{equation}
In $\R^d$ put
\[
 g_n(y)=r_n^{-d}\nu(\cD_n(y)),\quad
 h_n(y)=r_n^{-d}\nu(B(y,r_n)),
\]
using half-open cubes of side $r_n$. The normalization
for balls omits the volume of the unit ball.

\subsection{The comparisons and their consequences}
The two basic estimates are stated separately because
their parameter exceptional sets must be taken before
specifying the probabilities. The notation $H_n$ refers
to dyadic entropy in the target.
\begin{thm}\label{den:comparison}
Under \eqref{den:diam} and Definition~\ref{den:regular}, for almost
every $t\in J$ the following estimates hold simultaneously
for all $p\in K$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $D_n=g_n$ or $h_n$, $n\ge1$ and $v\ge0$,
\begin{equation}\label{den:finite}
 \pr_p\big\{|\log D_n(Y)-M_n|>C_t\log(n+2)+v\big\}
 \le C_t e^{-c_t v}.
\end{equation}
There is $s_t>0$ such that, for $0\le s\le s_t$,
\begin{equation}\label{den:moment-comp}
 c\,\E_p e^{sM_n}\ \le\ \int g_n^{1+s}\,dy
 \ \le\ C_t(n+2)^{Cs}\,\E_p e^{sM_n}.
\end{equation}
One may take $s_t=1$ in the uniform case.
\item If $\eta>0$, the law has a density $f$ and
\begin{equation}\label{den:infinite}
 \|g_n-f\|_1\le C_t\exp(-c_t\eta^2 n)
 \quad\text{for every }n\ge1.
\end{equation}
\end{enumerate}
\end{thm}

\begin{thm}\label{den:main}
For almost every $t$ the conclusions below hold for all
choices of probabilities in $K$. Fix $p_0$ with $\eta_0=0$
and $\sigma_0^2>0$, using subscripts $0$ for values at $p_0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $p=p(n)\to p_0$, $\sqrt{T_n}\,\eta\to z\in\R$,
and $D_j=g_j$ or $h_j$ one has
\begin{equation}\label{den:functional}
 \left(\frac{\log D_{\lfloor un\rfloor}(Y)}{\sqrt{T_n}}\right)_{u\ge0}
 \ \Longrightarrow\
 \left(\max_{0\le v\le u/\chi_0}(\sigma_0 W_v-zv)\right)_{u\ge0}.
\end{equation}
Use linear interpolation at the mesh points and uniform
convergence on compact intervals. The exponential moments
of each marginal converge for all real arguments. In
particular $dT_n-H_n\sim\sigma_0\sqrt{2T_n/(\pi\chi_0)}$
at $p_0$.
\item Along any approach $p\to p_0$ with $\eta>0$, both
\eqref{den:ber-ac} and \eqref{den:ber-ren} hold in $\R^d$.
Corollary~\ref{den:capture} holds with volume and cubes in
place of length and intervals and $\chi_0$ in place of $\chi$.
\item At $p_0$ the law is singular of exact dimension $d$.
For the finer gauge criterion see Theorem~\ref{den:gauge}.
\end{enumerate}
\end{thm}

For $s>0$ write
\begin{equation}\label{den:pressure}
 \Lambda(s,\alpha)=\lim_{k\to\infty}\frac1k\log
 \sum_{|w|=k}P_w e^{sF_w} Q_w^\alpha ,
 \qquad \Lambda(s,\alpha(s))=0 .
\end{equation}
\begin{thm}\label{den:spectrum}
The limit and root in \eqref{den:pressure} exist. For the
same typical parameters, with $s_t$ as in
Theorem~\ref{den:comparison},
\[
 \lim_{n\to\infty}\frac1{T_n}\log\int g_n^{1+s}\,dy
   =\max(0,\alpha(s))\qquad(0<s\le s_t).
\]
If $\eta>0$, then $f\in L^{1+s}$ if and only if
$\Lambda(s,0)<0$ for $0<s<s_t$. In the uniform case
the equivalence includes $s=1$. When $\eta=0$ and
$\sigma^2>0$, singularity rules out all these densities.
\end{thm}

We first study the process in \eqref{den:maximum}. Then
we prove the two parts of Theorem~\ref{den:comparison}
and deduce Theorems~\ref{den:main} and~\ref{den:spectrum}.
Chapters~3 and 4 also treat gauges, finite covers,
and verification of the hypotheses in examples.

\division{prefix}{Prefix records and densities}{Comparing a density with a prefix record}
The comparison has a probabilistic side and a geometric
side. The first only needs a contracting state space. On the
second, the parameter average is used twice, first for size,
then for cancellation.

\section{The prefix process}\label{den:walk}

We record the probability estimates with their uniformity.
No assumptions on $\Pi_t$ enter this section. Constants
are uniform for $t\in J$, $p\in K$ and the initial state
unless a neighbourhood of a particular critical pair is
specified.

\subsection{Two bounded corrections}
Let $P$ act on functions by $Pf(x)=\sum_i p_i f(T_i x)$.
Composing independently chosen maps from the outside
in gives a limiting point by contraction. Its law $\pi_p$
is stationary, and coupling any two starting points gives
\[
 |P^k f(x)-\pi_p(f)|\le \diam(S)\,\theta^k
                       \operatorname{Lip}(f).
\]
This proves uniqueness. Finite products also show weak
continuity in $p$. Write $g_i(x)=\log p_i-d\log a_i(x,t)$,
$\bar g=\sum_i p_i g_i$. Since $\pi_p(\bar g)=-\eta$,
\[
 u=\sum_{k\ge0}P^k(\bar g+\eta),\quad
 D_i(x)=g_i(x)+\eta+u(T_i x)-u(x)
\]
give a bounded Lipschitz function $u$ and centred
increments $D_i$ at each state. Here $D_i$ refers only to
the increments in this section. The series and Lipschitz
bounds are uniform. Thus
\begin{equation}\label{den:correction}
 Z_k=\sum_{j=1}^k D_{\omega_j}(x_{j-1})
      = F_k+\eta k+u(x_k)-u(x_0)
\end{equation}
is a martingale with bounded increments. Put
$v(x)=\sum_i p_iD_i(x)^2$. Orthogonality and the preceding
contraction estimate give $\sigma^2=\pi_p(v)$. All these
quantities depend continuously on $(p,t)$ by uniform
convergence. The same construction for $-\log Q$ gives
a bounded martingale correction to $-\log Q_{\omega|k}-\chi k$.
In particular, for $L\ge1$,
\begin{equation}\label{den:azuma}
 \pr_p\!\left(\max_{k\le L}
 \big(|F_k+\eta k|+|\log Q_{\omega|k}+\chi k|\big)>C+y\right)
 \le C e^{-cy^2/L}\qquad(y\ge0)
\end{equation}
by the maximal Azuma inequality.

We also use a solution of $(I-P)\psi=(v-\sigma^2)/2$,
given by the same series. Taylor expansion at each state,
with an error uniform for $|z|\le1$, gives
\begin{equation}\label{den:second}
 \log\sum_i p_i\exp\big\{z D_i(x)+
                    z^2(\psi(T_i x)-\psi(x))\big\}
    =\tfrac12 z^2\sigma^2+O(|z|^3).
\end{equation}
Consequently
\begin{equation}\label{den:expansion}
 \Lambda(s,0)=-s\eta+\tfrac12s^2\sigma^2+O(s^3).
\end{equation}
Indeed iterate the upper and lower exponential bounds
and remove the bounded endpoint corrections before
dividing logarithms by the time. Existence of the
pressure limit follows directly from \eqref{den:width}
as detailed in Section~\ref{den:powers}.

Fix now a critical pair as in Theorem~\ref{den:main}. For
$0<b<b'<2/\sigma_0^2$, take $z=b'\eta$ on the side
$\eta>0$ sufficiently close to that pair.
By \eqref{den:second},
\[
 \exp\{z(Z_k-\eta k)+z^2(\psi(x_k)-\psi(x_0))\}
\]
is a nonnegative supermartingale starting at one.
Its maximal inequality implies
\begin{equation}\label{den:expbound}
 \pr_p(\eta\sup_{k\ge0}F_k>y)\le C e^{-b'y},\qquad
 \E_p\exp(b\eta\sup_{k\ge0}F_k)\le C_b\qquad(y\ge0).
\end{equation}
The second correction retains the stationary variance
in the range of admissible exponents.

\subsection{Brownian comparison}
We give details of the embedding for these finite
transition laws. A centred distribution on finitely
many real numbers is a mixture of the atom at zero
and centred two-point distributions on $-a,b$ with
$a,b>0$. For instance, match the negative first moments
$a p_i$ to the positive ones $b p_j$ by splitting them
in a fixed order. A matched amount $h$ gives weight
$h(1/a+1/b)$ to the pair, recording the original digit
labels. This rule is measurable. Choose the pair by
an independent randomization, then run Brownian motion
from the current position until its increment exits
$(-a,b)$. Choose the digit indicated by the endpoint.
An atom at zero takes time zero. The strong Markov
property realizes the desired process with
\[
 Z_k=W(\tau_k),\qquad
 \E(\tau_k-\tau_{k-1}\mid\FF_{k-1})=v(x_{k-1}).
\]
Here the past ends before the next randomization. The mean
time identity follows by stopping $W_s^2-s$ for the new
increment. Each time step is dominated in law by the
exit time from one fixed bounded interval around zero,
with an exponential tail by the Markov property at
integer times. The fluctuation of $W$ during each such
step from its initial value is bounded by a fixed constant.

The centred time increments have uniformly bounded
second moments. For $\sum_{j\le k}(v(x_{j-1})-\sigma^2)$
use $2\psi$ as a martingale correction. Doob's inequality
gives
\begin{equation}\label{den:time}
 \E\max_{k\le L}|\tau_k-\sigma^2 k|^2\le C L .
\end{equation}
For any fixed parameters, on the same probability space,
\begin{equation}\label{den:strong}
 \max_{k\le L}|F_k+\eta k-W(\sigma^2 k)|=O(L^{2/5})
       \qquad\text{almost surely}.
\end{equation}
Indeed the time error is eventually at most
$\sqrt L\log L$ along dyadic $L$, by \eqref{den:time}.
Cover $[0,CL]$ by overlapping intervals of length
$4\sqrt L\log L$ so that each pair of times at
distance at most $\sqrt L\log L$ is covered. Reflection
and a union bound give a summable probability of an
oscillation larger than $L^{2/5}$ on any such interval.
This argument permits any fixed multiple of the time
window. Together with \eqref{den:azuma}, bounded overshoot
and $N_j\le Cj$ for $j\ge1$, it gives, at criticality,
\begin{equation}\label{den:stopped-bm}
 \max_{1\le j\le n}
 \left|M_j-\sup_{0\le v\le T_j/\chi} W(\sigma^2 v)\right|
      =O(n^{2/5})\qquad\text{almost surely}.
\end{equation}
Here $\max_{j\le n}|N_j-T_j/\chi|=O(\sqrt n\log n)$.
The same Brownian oscillation bound covers interpolation
between integer times.

\begin{lem}\label{den:paths}
Under the assumptions of Theorem~\ref{den:main}(a) the process
in \eqref{den:functional} with numerator $M_{\lfloor un\rfloor}$
has the stated limit, with convergence of every exponential
moment at each fixed time. Along $p\to p_0$ with $\eta>0$,
if $n\eta^2\to\infty$, then
\begin{equation}\label{den:infhorizon}
 \eta M_n\ \Longrightarrow\ \Exp(2/\sigma_0^2).
\end{equation}
\end{lem}

\begin{proof}
For varying parameters use \eqref{den:time} in probability.
Uniformly on bounded time intervals the clock
$\tau_{\lfloor T_n v\rfloor}/T_n$ tends to $\sigma_0^2 v$
in probability. The scaled motions $W(T_n\cdot)/\sqrt{T_n}$
have a common law, so their moduli of continuity control
this time substitution without independence. By
\eqref{den:azuma}, $N_{\lfloor un\rfloor}/T_n$ tends to
$u/\chi_0$ uniformly on compact intervals in probability.
Apply \eqref{den:correction} and take running maxima of
continuous paths. The same maximal bound \eqref{den:azuma}
gives uniform Gaussian upper tails beyond a fixed constant
on every compact interval.

For \eqref{den:infhorizon} replace $T_n$ by $\eta^{-2}$ in
the first clock comparison. The limit on any finite
time interval is now $\sigma_0 W_v-v$. The horizon
contains the first $\lfloor R\eta^{-2}\rfloor$ digits
for all sufficiently small $\eta$ at fixed $R$. The
probability that any later $F_k$ is positive is bounded
by $\sum_{j\ge0} C\exp(-c2^jR)$ for $R\ge1$, applying
\eqref{den:azuma} to doubling blocks. The maximum of the
limiting process over the positive half-line has the
claimed law. To see this, stop the exponential martingale
$\exp(2(\sigma_0 W_v-v)/\sigma_0^2)$ at the first visit
to $y>0$ or $-A$ and send $A$ to infinity.
\end{proof}

\section{A sublevel estimate and a cancellation estimate}\label{den:calc}

Here are the two uses of transversality. The second
estimate recovers one power of the ratio of the observation
scale to the prefix width. The power will be useful only
for splits well before the observation scale.

Consider a parameter box of side at most $C/(n+1)$ in
$J^+$ with centre $t_*$ and a slightly larger concentric
box of comparable size, also in $J^+$. Write
$Q=Q_w(t_*)$ for a common prefix of length $k\le C_0(n+1)$
starting with $u$ of length $\ell$. On the larger box
$Q_w(t)\asymp Q$ by \eqref{den:width}. Write
$B=C(n+2)^C e^{C\ell}$, where constants may increase
when taking any fixed positive power of $B$. Put
$H=D/Q$, using the constant $Q$. For a fixed $R\ge1$
one has, for all $\delta>0$,
\begin{equation}\label{den:sublev}
 \big|\{t\text{ in the box}:t\in\supp\zeta_u,\
                     |H(t)|\le R\delta\}\big|
     \le B\delta^d .
\end{equation}
Here and below $|\cdot|$ on parameter sets denotes
Lebesgue measure. Indeed it suffices to prove the bound
for $\delta$ smaller than the reciprocal of a sufficiently
large $B$. On this set \eqref{den:lowreg} gives a $d$ by $d$
minor bounded away from zero by a reciprocal power of $B$,
by Cauchy--Binet. Partition into smaller boxes of side a
sufficiently small reciprocal power of $B$. In each box
meeting the set, use a minor chosen at one such point.
Take the boxes small enough that every box meeting the
set lies in $V_u$. By \eqref{den:upreg} its derivative block varies by less
than half its least singular value throughout that box.
On slicing in the remaining coordinates the resulting
map has an inverse Lipschitz bound by a power of $B$,
by integration along segments. The diameter of a slice of
the sublevel set is thus at most a power of $B$ times
$\delta$. Summing over the boxes proves \eqref{den:sublev}.

For a function $U$ on $\R^d$ put
$U_r(y)=r^{-d}U(y/r)$ and $\widetilde U(y)=U(-y)$.
Let $V$ be a fixed smooth radial function of compact
support and integral zero. Let $\psi$ be a nonnegative
smooth function supported in the larger parameter box
and in $\supp\zeta_u$, with $C^1$ norm at most $B$.
Then for all $r>0$,
\begin{equation}\label{den:cancel}
 \left|\int \psi(t)V_r(D(t))\dd t\right|
       \le B Q^{-d}\min(1,r/Q).
\end{equation}
Indeed write $\delta=r/Q$. For $\delta$ at least a
reciprocal power of $B$, increase the powers in the
conclusion and use the supremum norm. Otherwise take
a compactly supported smooth vector field $L$ with
$\operatorname{div}L=V$. Explicitly,
\[
 L(y)=y\int_0^1 s^{d-1}V(sy)\dd s .
\]
Radiality and zero integral make this field vanish
outside a ball. On the support of $\psi$ where
$|H|\le R\delta$ for a sufficiently large fixed $R$,
the matrix
\[
 B_H=(\nabla H)^*\big((\nabla H)(\nabla H)^*\big)^{-1}
\]
and its first derivatives are bounded by powers of $B$.
Thus
\[
 \int \psi V(H/\delta)\dd t =
 -\delta\sum_{i=1}^m\sum_{j=1}^d
 \int \partial_i\!\left(\psi(B_H)_{ij}\right)L_j(H/\delta)\dd t .
\]
For rigor one can first insert a smooth cutoff equal
to one near the compact intersection of $\supp\psi$
and $\{|H|\le R\delta\}$, supported where the inverse
exists. Its derivatives contribute zero. The integral
on the right before the factor $\delta$ is bounded by
$B\delta^d$ by \eqref{den:sublev}, applied on the larger box.
Multiplication by $r^{-d}$ gives \eqref{den:cancel}.
This argument does not differentiate a parameter-dependent
choice of the normalizing width.

\section{Local masses and the largest prefix ratio}\label{den:local}

We prove Theorem~\ref{den:comparison}(a). Fix $n\ge1$ and
write $r=r_n$, $N=N_n$, $M=M_n$. Choose once and for all
an integer $L_0$ large enough that $L=L_0 n$ satisfies
$N\le L$ on every path and $\overline a^L\le 2^{-3n}$.

\subsection{The deterministic direction}
Given a prefix $w$ of length $k\le N$, its width is at
least $\underline a r$, even at first crossing. Its image
meets at most $C(Q_w/r)^d$ level $n$ cubes. The same
bound with a changed constant holds at level $n+j_d$,
where $j_d$ is fixed so the smaller cube containing $y$
lies in $B(y,r)$. Counting cubes of small conditional mass
gives, for either choice of $D_n$ and any $\delta>0$,
\begin{equation}\label{den:lowfixed}
 \pr_p\{D_n(Y)<\delta e^{F_w}\mid [w]\}\le C\delta .
\end{equation}
Indeed such cubes have conditional probability at most
$\delta r^d/Q_w^d$ since the whole mass dominates the
contribution of $[w]$. The event $k\le N$ is fixed by
the prefix. Summation over $k\le L$ gives the lower
tail in \eqref{den:finite}.

For a stronger comparison fix $a>0$ and stop on first
reaching $e^{F_k}\ge a$ before or at $N$. Apply
\eqref{den:lowfixed} to the disjoint stopping cylinders to get
\[
 \pr_p\{D_n(Y)\ge\delta a\}\ge
     (1-C\delta)\pr_p\{e^M\ge a\}.
\]
Integrating with $\delta$ small and fixed proves the
lower bound in \eqref{den:moment-comp} for $0<s\le1$.

\subsection{A tilted estimate}
Let $\nu_u$ be the image of the restriction of $\pr_p$
to $[u]$ without renormalization. Let $g_{n,u}$ be its
histogram. Put $G_{n,u}(y)=r^{-d}\nu_u(\cD_n^+(y))$,
where $\cD_n^+(y)$ is the union of the cube containing
$y$ and its neighbours within two cube steps in each
coordinate. Define $G_n$ without a prefix restriction.
In particular $g_n,h_n\le G_n$.
For $0\le s\le1$ introduce the probability
\[
 d\mathbb Q_s=\frac{e^{sM}}{\E_p e^{sM}}\dd\pr_p.
\]
We claim that for almost every $t$, simultaneously in
$p,s,n$ and $\ell\ge\ell_0$, with $u=\omega|\ell$,
\begin{equation}\label{den:tilt}
 \E_{\mathbb Q_s}
 \left[\ind_{\{\zeta_u(t)=1\}} G_{n,u}(Y)e^{-M}\right]
       \le C_t(n+2)^C e^{C\ell}.
\end{equation}

To prove it, first fix $\omega$ and integrate the other
path $\omega'$ in $[u]$ defining $G_{n,u}$. Paths
agreeing through $N$ contribute at most
$r^{-d}P_{\omega|N}e^{-M}\le1$, including the whole
contribution if $\ell\ge N$. For a split after exactly
$k$ common digits with $\ell\le k<N$ let $w=\omega|k$.
The factor $e^{-M}$ is at most $Q_w^d/P_w$. Conditional
on the prefix, the remaining path has the original
product law and must start with a digit different from
$\omega_{k+1}$. Hence the cost of this split is bounded by
\begin{equation}\label{den:split}
 \left(\frac{Q_w(t)}r\right)^d
 \int_{\{\beta_1\ne\omega_{k+1}\}}
 \ind_{\{|\Pi_t\omega-\Pi_t(w\beta)|\le C r\}}
                    \dd\pr_p(\beta).
\end{equation}
We may replace each full sequence by its first $L$
letters continued with a fixed infinite tail, increasing
$C$ by \eqref{den:diam}. After this replacement sum over
$\ell\le k<L$, dropping $k<N$.

Cover the sets of $t,p,s$ by polynomially many cells
of diameter at most $1/(n+1)$ and choose a representative
in each nonempty cell. The parameter boxes can be
chosen with enlarged boxes in $J^+$ for large $n$.
Within one joint cell all weights of length at most $L$
change by bounded factors, as do the widths. Also the
value of $M$ on a fixed word of length $L$ changes by a
bounded amount. Indeed all the $\log Q$ change by $O(1)$
by \eqref{den:width}, and $-\log Q$ increases at each step
by at least $-\log\overline a$. Thus the two stopping
indices differ by $O(1)$. Since $M\le C n$, the weights
of the tilted probability on these words also change by
bounded factors, including the normalizer.

Freeze these weights and the weights of $\beta$ at the
representative. For a fixed pair of finite words and
a given split, \eqref{den:sublev} bounds the parameter
integral of the indicator in \eqref{den:split} restricted
to $\zeta_u=1$ by $C(n+2)^C e^{C\ell}(r/Q_w(t_*))^d$.
This cancels the prefactor. The two frozen distributions
sum to one each. We obtain an integrable majorant for
the supremum over $p,s$ by summing the finite expressions
for all grid cells with their parameter indicators.
Its integral is at most $C(n+2)^C e^{C\ell}$, with a
larger power accounting for the grid and the splits.
Markov's inequality with an additional factor $(n+2)^4$
and Borel--Cantelli, summed over $n$ and $\ell\le L$,
give \eqref{den:tilt}. For $\ell>L$ the direct bound by one
applies. Finitely many small $n$ require only a change
of constant. This proof avoids taking measurable suprema
over a family of moving cube boundaries.

\subsection{Returning from a component to the whole image}
For fixed $\ell$ one has
\begin{equation}\label{den:neighbour}
 \E_p\frac{G_n(Y)}{G_{n,\omega|\ell}(Y)}
        \le 5^d|\cA|^\ell .
\end{equation}
For each $u$, sum over cubes $I$ of positive $\nu_u$ mass.
The denominator includes $r^{-d}\nu_u(I)$ and the
enlargements have overlap at most $5^d$. Zero denominators
occur only on a null set. By \eqref{den:good}, \eqref{den:tilt}
at $s=0$ and \eqref{den:neighbour}, the probability that
$G_n(Y)e^{-M}>C_t(n+2)^C e^v$ is at most
\[
 C_t e^{-c_t\ell}+ C_t e^{C\ell-v/2}.
\]
Use $\ell=\ell_0+\lfloor c v\rfloor$ for sufficiently small
$c>0$. This proves the other tail of \eqref{den:finite}.

For moments let $B_\ell$ denote the event that $\ell$
is the first regular depth. The events cover up to a null
set and are unions of length $\ell$ cylinders.
Their probabilities are at most $C_t e^{-c_t\ell}$.
For any prefix $u$ of length $\ell$,
\[
 |M(u\beta)-M(\beta)|\le C\ell\quad(\ell\ge1)
\]
by \eqref{den:width}. In fact deletion of the prefix changes
the available number of tail digits by at most $C\ell$,
and changes every common tail score by at most $C\ell$.
If the process stops inside the prefix, $n\le C\ell$ and
the assertion is immediate. Consequently
\[
 \mathbb Q_s(B_\ell)\le e^{Cs\ell}\pr_p(B_\ell),
\]
by conditioning on the prefix. Let $g^{(\ell)}$ be the
histogram of the restriction to $B_\ell$. For $0<s<1$,
convexity and then H\"older's inequality give
\begin{align}
 \int (g^{(\ell)})^{1+s}
 &\le |\cA|^{\ell s}\E_p\big[\ind_{B_\ell}
                     g_{n,\omega|\ell}(Y)^s\big] \notag\\
 &\le |\cA|^{\ell s}(\E_p e^{sM})\,
  \mathbb Q_s(B_\ell)^{1-s}
  \big(C_t(n+2)^C e^{C\ell}\big)^s . \label{den:holders}
\end{align}
The last line uses \eqref{den:tilt} for the power-one factor
under $\mathbb Q_s$. For sufficiently small $s_t>0$ the
dependence on $\ell$ is exponentially decreasing uniformly
for $0<s\le s_t$. Sum the $L^{1+s}$ norms by the triangle
inequality to obtain \eqref{den:moment-comp}. If $\ell=0$
always works there is only one term and the bound holds
up to and including $s=1$ directly by \eqref{den:tilt}.
This proves part (a) of Theorem~\ref{den:comparison}.

\section{Cancellation from one resolution to the next}\label{den:smoothing}

Choose a nonnegative smooth radial function $\varphi$
of integral one supported in the unit ball. Write
$f_j=\nu*\varphi_{r_j}$ and $U=\varphi-\varphi_{1/2}$,
$V=U*\widetilde U$. Both $U$ and $V$ are smooth, radial,
of compact support and have integral zero.
We will use the following block estimate.
\begin{lem}\label{den:block}
For almost every $t$ and all $p\in K$ with $\eta>0$,
\begin{equation}\label{den:blockbound}
 \max_{n\le i,j\le 2n}\|f_i-f_j\|_1
       \le C_t\exp(-c_t\eta^2 n)\qquad(n\ge1).
\end{equation}
\end{lem}

\begin{proof}
If $\eta<n^{-1/2}$ the claim is trivial. Use dyadic
numbers $a$ with $a\le\eta<2a$, so $a\ge1/(2\sqrt n)$
and $a$ is bounded above by a constant. Let
$L=2L_0 n$ with $L_0$ as in Section~\ref{den:local}. Replace
each length $L$ cylinder by its fixed continuation,
writing $y_v(t)$ for the resulting point. For every
$j\le2n$ the $L^1$ error after smoothing is at most
$C\overline a^L/r_j\le C e^{-cn}$, by the $L^1$
norm of the gradient. All the smoothings are supported
in one bounded set.

\subsection*{One deletion for the block}
Cover $p$ and $t$ by cells of diameter $C/(n+1)$ as
before, with fixed representatives $p_*,t_*$. Use stars
for evaluation at these representatives. Choose small
constants $\epsilon,b>0$ in the order specified below.
Discard any length $L$ word with a prefix $w$ of
length $k$ satisfying
\begin{equation}\label{den:discard}
 P_w^*/(Q_w^*)^d > \exp(-ak/2+\epsilon a n).
\end{equation}
For actual $p,t$ in the cell with $a\le\eta<2a$, the
total mass lost is at most $C\exp(-c a^2 n)$.
Indeed $|F_w-F_w^*|\le C$ for $k\le L$, so a violation
forces $F_k+\eta k>\epsilon a n-C$ somewhere in the
block of prefixes. Apply \eqref{den:azuma} with $L=2L_0 n$.
Also discard words whose prefix $u$ of length
$\ell=\lfloor b a n\rfloor$ is not regular at the
actual $t$. This has cost at most $C_t e^{-c_t a n}$
by \eqref{den:good}. We may suppose $n$ large enough for
$\ell\ge\ell_0$. The same discarded words are used
at every resolution between $n$ and $2n$.

Group the words passing \eqref{den:discard} by $u$ and by
their vector of total letter counts. Each group is
fixed throughout the cell before testing regularity.
Either the entire group is regular or none is.
All its actual weights are the starred weights times
one common factor bounded above and below, since we
fixed the counts. There are at most
$(L+1)^{|\cA|}|\cA|^\ell$ groups.

\subsection*{The squared norm of one group}
For a group $\mathcal G$ form
$\mu_{\mathcal G,t}=\sum_{v\in\mathcal G}P_v^*\delta_{y_v(t)}$.
Let $\psi$ be the product of $\zeta_u$ and a smooth
nonnegative bump equal to one on the parameter cell,
supported on a slightly enlarged box in $J^+$, with
first derivatives bounded by $C(n+1)$ for the bump.
For $n\le j<2n$ write $r=r_j$. Then
\begin{align}
 \int \psi(t)\|\mu_{\mathcal G,t}*U_r\|_2^2\dd t
   &=\sum_{v,v'\in\mathcal G}P_v^*P_{v'}^*
       \int\psi(t)V_r(y_v(t)-y_{v'}(t))\dd t .
 \label{den:square}
\end{align}
All diagonal terms together are at most
$C r^{-d}\max_{v\in\mathcal G}P_v^*\le C e^{-cn}$,
by \eqref{den:discard} at $k=L$ and the choice of $L$,
provided $\epsilon$ is small.

For a split after $k\ge\ell$ digits, sum over the common
prefix $w$ of length $k$. The two continuation masses
are at most $P_w^*$ each. By \eqref{den:cancel} the contribution
in absolute value is at most
\begin{align}
 C(n+2)^C e^{C\ell}
 \sum_w (P_w^*)^2(Q_w^*)^{-d}
             \min(1,r/Q_w^*)
 &\le C(n+2)^C e^{C\ell}
   e^{-ak/2+\epsilon a n}
             \min(1,2^{-n}\underline a^{-k}).
 \label{den:decay}
\end{align}
Only prefixes of retained words appear. Take $c_1>0$
so small that $2^{-n}\underline a^{-k}\le 2^{-n/2}$
for $k<c_1n$. For $k\ge c_1n$ use $e^{-ak/2}$.
Choose $\epsilon<c_1/4$ sufficiently small also for
the first range, using the upper bound on $a$.
Thus, before the factor $C(n+2)^C e^{C\ell}$, the
gain is $e^{-c_2 a n}$ for some $c_2>0$ independent
of $b$. This dichotomy is the role of cancellation.
A sublevel bound alone would leave the early splits
uncontrolled.

\subsection*{Uniform passage to actual probabilities}
Sum \eqref{den:decay} over $k$ and let $G$ be the number
of groups per cell. Choose $b>0$ sufficiently small that
\[
 (n+2)^C e^{C\ell} G^4\le e^{c_2 a n/4}
\]
for all large $n$, increasing $C$ to include the sum
over splits. This is possible since $an\ge\sqrt n/2$.
By Markov's inequality applied to \eqref{den:square},
outside a set of measure at most $C e^{-c_2 a n/2}$,
the $L^2$ norm for every regular group in the cell
is at most $e^{-c_2 a n/8}$. Here $\psi=1$ on the
part tested. Their sum is then at most $e^{-c_2 a n/16}$.
The number of cells,
dyadic choices and resolutions is polynomial, so the
exceptional measures are summable over $n$. By
Borel--Cantelli the estimate holds for all large $n$
on one set of full measure, for all the actual biases.

Bound the $L^1$ norms by a constant times the $L^2$
norms by bounded support. Restore the common factor
for each group and sum the differences over
$n\le j<2n$ to obtain $C e^{-c a n}$ on the retained
part. In comparing two smoothings, the discarded
mass is paid only twice, at the endpoints. This gives
\eqref{den:blockbound}, after absorbing finitely many $n$
into $C_t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{den:comparison}(b)]
For $\eta^2 n\ge1$ sum \eqref{den:blockbound} over blocks
starting at $2^i n$, $i\ge0$. The series is bounded
by $C_t e^{-c_t'\eta^2 n}$. Thus $f_j$ is Cauchy in
$L^1$, with limit the density $f$ of $\nu$ by weak
convergence. In particular $\|f-f_n\|_1$ satisfies
the same estimate, trivially also if $\eta^2 n<1$.
Let $E_n$ denote averaging on level $n$ cubes. With
$j=\lfloor n/2\rfloor$ and $n\ge2$,
\[
 \|f-g_n\|_1
 \le 2\|f-f_j\|_1+\|f_j-E_n f_j\|_1
 \le 2\|f-f_j\|_1+C r_n\|\nabla f_j\|_1 .
\]
The last inequality follows by averaging differences
along the coordinate directions. The last term is
$O(2^{-n/2})$. This proves \eqref{den:infinite}.
\end{proof}

\division{excess}{Moments and critical costs}{Densities, moments and critical costs}
We pass from finite to infinite resolution while the positive
entropy excess goes to zero. At zero excess, an integral test
and a covering estimate describe which sets can still carry
the measure.

\section{Limits at finite and infinite resolution}\label{den:limits}

\begin{lem}\label{den:density-error}
For almost every parameter, simultaneously for all
$p\in K$ with $\eta>0$, put $M_\infty=\sup_{k\ge0} F_k$.
Then
\begin{equation}\label{den:densitycouple}
 \pr_p\!\left(\big|\log f(Y)-M_\infty\big|
     > C_t\log(2+1/\eta)+v\right)\le C_t e^{-c_t v}
          \qquad(v\ge0).
\end{equation}
\end{lem}

\begin{proof}
The supremum is finite almost surely by \eqref{den:azuma}.
Take $n=\lceil(1+v)/\eta^2\rceil$. Since $N_n\ge c n$,
\eqref{den:azuma} on doubling blocks gives
$\pr_p(M_\infty>M_n)\le C e^{-c v}$ by requiring
some later value to be positive. A constant covers
small $v$. At an $f\,dy$ sample,
\[
 \E_p|1-g_n(Y)/f(Y)|\le\|f-g_n\|_1 .
\]
Thus except with probability at most $C_t e^{-c_t v}$,
the ratio lies in $[1/2,3/2]$, by \eqref{den:infinite}.
Use \eqref{den:finite} with $v/2$ and absorb
$C_t\log(2+v)$ into $v/2$ plus a constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{den:main}]
For the process limit, apply \eqref{den:finite} to every
$j\le A n$ and take a union bound. With probability
tending to one all errors are $O_t(\log(n+2))$.
The same bound at $j=0$ follows from \eqref{den:lowfixed}
and boundedness above, with an exponential error tail.
Apply Lemma~\ref{den:paths}. The exponential moments of
each scaled marginal converge by uniform integrability
along the tail of the sequence. Indeed \eqref{den:finite}
bounds both tails of the error by exponentials beyond
a logarithmic shift, and the scaled maximum has uniform
Gaussian tails beyond a constant. Reflection gives
$\E\max_{v\le1/\chi_0}\sigma_0 W_v=
\sigma_0\sqrt{2/(\pi\chi_0)}$. The entropy formula follows
by integration.

For the density, $\eta M_\infty$ has the exponential
limit by the proof of \eqref{den:infhorizon}. By
\eqref{den:densitycouple} the scaled error tends to zero
in every finite $L^q$ and its absolute value has
exponential moments tending to one at each fixed
positive argument. For $0<b<2/\sigma_0^2$ apply
H\"older's inequality with a slightly larger exponent
still in \eqref{den:expbound} to obtain uniform integrability
of $\exp(b\eta\log f(Y))$. For $b<0$ use $M_\infty\ge0$.
The same estimates give convergence of the first moments
of $\eta\log f(Y)$. This proves \eqref{den:ber-ac} and
\eqref{den:ber-ren} below the cutoff. At and above it,
truncate the positive exponential and then send the
truncation to infinity. The capture assertion has
the proof of Corollary~\ref{den:capture}.

At criticality \eqref{den:azuma} and \eqref{den:finite} give
$\log h_n(Y)=o(n)$ almost surely. Intermediate
radii are squeezed by consecutive dyadic radii, giving
exact dimension $d$. Also \eqref{den:stopped-bm} and
\eqref{den:finite} imply $\limsup\log h_n(Y)=\infty$ almost
surely. For example along $n=2^j$, reflection bounds
the probability that the Brownian maximum is less
than $n^{9/20}$ by $C n^{-1/20}$. Use Borel--Cantelli.
The differentiation theorem for finite measures therefore
rules out any absolutely continuous part.
\end{proof}

The same proof gives exact dimension $\min(d,h/\chi)$
away from the threshold and dimension $d$ at a critical
point of zero variance. Indeed $F_k=-\eta k+o(k)$
almost surely, $N_n/T_n\to1/\chi$ and
$M_n/T_n\to(-\eta)_+/\chi$. No singularity inference
is made from zero variance.

\section{Moment thresholds and a quantitative exponential law}\label{den:powers}

For fixed $p,t,s,\alpha$ put
$A_w=P_we^{s F_w}Q_w^\alpha$ and $Z_k=\sum_{|w|=k}A_w$.
In this section $Z_k$ is a partition sum. From \eqref{den:width},
\begin{equation}\label{den:quasi}
 \left|\log\frac{A_{wv}}{A_w A_v}\right|
       \le C |ds-\alpha|.
\end{equation}
The same estimate holds for $Z_{k+j}/(Z_k Z_j)$.
Subadditivity with a constant proves existence in
\eqref{den:pressure}. Applying the bounds to multiples of
$k$ gives
\[
 |\log Z_k-k\Lambda(s,\alpha)|\le C|ds-\alpha|.
\]
In particular the pressure is continuous, convex in
$(s,\alpha)$ and strictly decreasing in $\alpha$, with
all slopes between $\log\underline a$ and $\log\overline a$.
Thus $\alpha(s)$ exists and is unique.

Whenever $\Lambda(s,\alpha)=0$ there is a probability
$\mathbb R_{s,\alpha}$ on paths with
\begin{equation}\label{den:gibbs}
 e^{-C|ds-\alpha|}A_w\le\mathbb R_{s,\alpha}[w]
       \le e^{C|ds-\alpha|}A_w .
\end{equation}
Indeed take a weak subsequential limit of the length
$L$ distributions $A_v/Z_L$ continued by a fixed tail.
For a prefix $w$ use \eqref{den:quasi} and the bounds on
$Z_{L-|w|}$ and $Z_L$. No invariance is required.

\begin{proof}[Proof of Theorem~\ref{den:spectrum}]
Use \eqref{den:gibbs} at $\alpha=\alpha(s)$. At $N_n$ the
width lies in $[\underline a r_n,r_n]$. Summing over
the disjoint crossing cylinders gives
$\E_p e^{sF_{N_n}}\asymp r_n^{-\alpha}$.
On any level $k\le N_n$ we have $Q_{\omega|k}\ge
\underline a r_n$. Thus
\[
 \max(1,c r_n^{-\alpha})\le \E_p e^{sM_n}
 \le\sum_{k\le Cn}\E_p[\ind_{\{k\le N_n\}} e^{sF_k}]
 \le C(n+1)\max(1,r_n^{-\alpha}).
\]
Here constants may depend on $s$. Apply
\eqref{den:moment-comp} to get the formula for histograms.

For $\eta>0$, if $\Lambda(s,0)>0$ then $\alpha(s)>0$,
and averaging a putative $L^{1+s}$ density contradicts
this formula. Suppose $\Lambda(s,0)=0$. By \eqref{den:expansion}
and convexity, $\Lambda(s/2,0)<0$. For a small $\delta>0$
we have
\[
 \sum_{|w|=k,\ F_w<\delta k} P_w e^{sF_w}
 \le C\exp\{k(\Lambda(s/2,0)+s\delta/2)\}\longrightarrow0 .
\]
The complementary sum is bounded below by a positive
constant for all large $k$. The union $U_k$ of the
complementary images has volume at most
$C\sum_{F_w\ge\delta k}Q_w^d\le C e^{-\delta k}$.
If $f\in L^{1+s}$, each cylinder component has its
own density, by domination. Its $(1+s)$-power integral is at
least $cP_w^{1+s} Q_w^{-ds}$ by \eqref{den:diam} and
H\"older. The integral of $f^{1+s}$ on $U_k$ dominates
their sum, even when images overlap. This contradicts
absolute continuity of the integral.

If $\Lambda(s,0)<0$ and $s<s_t$, choose $s'>s$ at most
$s_t$ with $\Lambda(s',0)<0$. Summing the partition sums
gives $\E_p e^{s'M_\infty}<\infty$. By
\eqref{den:moment-comp}, $\int g_n^{1+s'}\le C_t(n+2)^{Cs'}$
with an additional constant allowed to depend on the
fixed probabilities and exponent. For $x\ge1$,
\[
 \pr_p\{\log f(Y)>x\}\le
 2\|f-g_n\|_1 + 2^{s'}e^{-s'x}\int g_n^{1+s'} .
\]
Take $n=\lceil A x\rceil$ with $A$ large enough using
\eqref{den:infinite}. The tail is integrable against
$e^{sx}\dd x$, proving sufficiency.

For the uniform endpoint $s=1$ we spell out the extra
estimate. For each fixed rational $\delta>0$ consider
all $(p,t)$ with $\Lambda(1,0)\le-\delta$. Use cells
of diameter $O(1/n)$ as in Section~\ref{den:smoothing}, keeping
only cells meeting this condition. For all sufficiently
large $n$ their representatives have
$\Lambda_*(1,0)\le-\delta/2$ by uniform continuity.
Repeat \eqref{den:square} for $r=2^{-n}$ with no deletions
and group only by counts. In place of \eqref{den:decay}
use
\[
 \sum_{|w|=k}(P_w^*)^2 (Q_w^*)^{-d}
            \min(1,r/Q_w^*)\le
 C e^{-k\delta/2}\min(1,2^{-n}\underline a^{-k}).
\]
This gives exponential decay after summation, as do
the diagonal terms bounded by
$C r^{-d}\overline a^{Ld}e^{-L\delta/2}$.
All grid and group costs are polynomial. The truncation
error in $L^2$ is at most
$C\overline a^L r^{-1-d/2}$, so here increase the
fixed multiple $L/n$ if needed. Markov's inequality
and Borel--Cantelli now yield a summable $L^2$ bound
on consecutive smoothing differences, for a.e.\ $t$
simultaneously for the indicated probabilities. The
limit is the density. Take a countable union over
$\delta$.
\end{proof}

\subsection{How closely does the exponential law fit?}
The endpoint calculation has a probabilistic refinement.
It gives an intrinsic normalization, using the exact
integrability threshold.

\begin{thm}\label{den:quantitative}
At a parameter as in Theorem~\ref{den:main}, approach $p_0$
from the side $\eta>0$. Near $p_0$ there is a unique
positive solution $\kappa$ of $\Lambda(\kappa,0)=0$.
Then $1+\kappa$ is the supremum of the integrable
powers of $f$, and is excluded. Moreover
\begin{align}
 \kappa &= 2\eta/\sigma^2+O(\eta^2), \label{den:kappa}\\
 \sup_{y\in\R}\left|\pr_p(\kappa\log f(Y)\ge y)
                     - e^{-\max(y,0)}\right|
   &\le C_t\eta\log(2+1/\eta),\label{den:rate}\\
 \int f\log f\,dy
    &=\frac{\sigma^2}{2\eta}+O_t(\log(2+1/\eta)).
    \label{den:meanrate}
\end{align}
Here $\sigma^2$ is evaluated at the moving $p$.
For each such $p$,
\begin{equation}\label{den:logtail}
 \lim_{x\to\infty}\frac1x\log\pr_p\{\log f(Y)\ge x\}
            =-\kappa.
\end{equation}
\end{thm}

\begin{proof}
Expansion \eqref{den:expansion} has opposite signs at
$\eta/\sigma^2$ and $3\eta/\sigma^2$ for small $\eta$.
Convexity gives uniqueness, and substitution gives
\eqref{den:kappa}. Since $\kappa<s_t$, apply
Theorem~\ref{den:spectrum}. For the law of the maximum
we have the more precise estimate, for all $x\ge0$,
\begin{equation}\label{den:twosided}
 e^{-C\kappa} e^{-\kappa x}\le
      \pr_p(M_\infty\ge x)\le e^{C\kappa} e^{-\kappa x}.
\end{equation}
Indeed under $\mathbb R_{\kappa,0}$ the probability
of $F_k<x$ tends to zero by \eqref{den:gibbs} and the
estimate at $\kappa/2$ used above. Thus the first
crossing cylinders have total tilted mass one. At a
crossing $F_w\in[x,x+C]$ by bounded increments.
Summing \eqref{den:gibbs} on the cylinders proves
\eqref{den:twosided}, since under $\pr_p$ the supremum
is attained almost surely.

Use \eqref{den:densitycouple} with $v$ a sufficiently large
multiple of $\log(2+1/\eta)$. Outside a set of probability
$O_t(\eta)$, $\kappa\log f(Y)$ differs from $\kappa M_\infty$
by at most $C_t\eta\log(2+1/\eta)$. The exponential survival
function continued by one is Lipschitz, giving \eqref{den:rate}.
Integration of \eqref{den:twosided} gives
$\E_p M_\infty=1/\kappa+O(1)$, so \eqref{den:densitycouple}
and \eqref{den:kappa} give \eqref{den:meanrate}.

Finally at any crossing word the conditional mass on
$\{f<\delta e^{F_w}\}$ is at most $C\delta$ by
\eqref{den:diam}, just as in \eqref{den:lowfixed}. Summing at
height $x-\log\delta$ gives the lower bound in
\eqref{den:logtail} for fixed small $\delta$. For the upper
bound use Markov's inequality at all $0<s<\kappa$.
\end{proof}

\section{The critical Hausdorff gauge}\label{den:gauges}

Keep $\eta=0$ and $\sigma>0$. For large $v$ let
$b(v)$ be nondecreasing and $C^1$ with
\begin{equation}\label{den:benvelope}
 \sqrt{\log\log v}\le b(v)\le2\sqrt{\log\log v},
       \qquad 0\le v b'(v)\le1 .
\end{equation}
For small $r>0$, write $v=\log(1/r)$ and set
\[
 G_b(r)=r^d\exp\left(\frac{\sigma}{\sqrt\chi}
                              \sqrt v\, b(v)\right),\qquad
 I_b=\int^\infty b(v)e^{-b(v)^2/2}\,\frac{dv}{v}.
\]
These are increasing doubling gauges near zero, since
the derivative of $\sqrt v\, b(v)$ tends to zero. Extend
them continuously and monotonically and set $G_b(0)=0$.
Use the sum of $G_b$ applied to diameters in defining
$\HH^{G_b}$.

\begin{thm}\label{den:gauge}
At every parameter and critical probability for which
\eqref{den:finite} holds, the following alternative holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $I_b=\infty$, the law is carried by a Borel set
of zero $\HH^{G_b}$ measure. This direction holds even
without \eqref{den:finite}, for every map satisfying
\eqref{den:diam} with the specified widths.
\item If $I_b<\infty$, every Borel set of positive
probability has infinite $\HH^{G_b}$ measure.
\end{enumerate}
In particular for $b(v)=\sqrt{2(\log\log v+
a\log\log\log v)}$, the first case holds for $a\le3/2$
and the second for $a>3/2$.
\end{thm}

\subsection{The Brownian test with a margin}
We include a proof of the needed form of the classical
upper and lower class test \cite{feller}. Put
$R(v)=\sup_{0\le u\le v}W(u)$. On the convergent side
almost surely eventually
\begin{equation}\label{den:upperclass}
 R(v)\le\sqrt v\,(b(v)-1/b(v)).
\end{equation}
On the divergent side almost surely infinitely often
\begin{equation}\label{den:lowerclass}
 W(v)\ge\sqrt v\,(b(v)+1/b(v)).
\end{equation}
The two changes by $1/b$ preserve convergence of
the integral and eventual monotonicity of the boundary
functions $b\pm1/b$.

For $x\ge2$ the probability that $R(e^s)e^{-s/2}$
exceeds $x$ somewhere on $[j,j+1]$ is at most
$C x e^{-x^2/2}$. Indeed divide into $\lceil x^2\rceil$
equal intervals. On each, compare the threshold at
the left endpoint to the maximum up to the right
endpoint. Reflection bounds the probability by
$2(1-\Phi(x e^{-1/(2x^2)}))\le C x^{-1} e^{-x^2/2}$.
Apply this bound with the smaller boundary at $e^j$
and sum, using monotonicity and the substitution
$v=e^s$. This proves \eqref{den:upperclass}.

For the lower bound $Z_s=e^{-s/2}W(e^s)$ is a stationary
standard Gaussian Markov process with correlation
$e^{-|s-t|/2}$. On the same unit interval take
$\lfloor x^2\rfloor$ sample points spaced by $x^{-2}$.
Write $p_x=1-\Phi(x)$. For two sample points $k$
spacings apart the joint exceedance probability is at
most
\[
 1-\Phi\left(x\sqrt{\frac{2}{1+e^{-k/(2x^2)}}}\right)
     \le C p_x e^{-ck}.
\]
Use the standardized sum and then the Gaussian tail
bounds, since $1-e^{-k/(2x^2)}\ge c k/x^2$ here.
Thus the count of exceedances has second moment at
most a constant times its expectation. The probability
of at least one is at least $c x e^{-x^2/2}$ by
Cauchy--Schwarz. Use the larger boundary at $e^{j+1}$
as $x$ to define a block event $E_j$.

These event probabilities have divergent sum when
$I_b=\infty$. For $i<j$,
\[
 |\operatorname{Cov}(\ind_{E_i},\ind_{E_j})|
     \le e^{-(j-i-1)/2}\sqrt{\pr(E_i)\pr(E_j)} .
\]
Indeed condition at the two inner endpoints by the
Markov property. For two standard Gaussians of correlation
$\rho$, the covariance of centred square-integrable
functions is bounded by $|\rho|$ times their two norms,
by expansion in the orthonormal Hermite polynomials.
The endpoint conditional expectations only decrease the
norms. The displayed bound gives variance of the total
count at most a constant times its expectation.
Chebyshev's inequality along counts with expectation
first exceeding $j^2$ proves infinitely many occurrences.
This proves \eqref{den:lowerclass}.

\begin{proof}[Proof of Theorem~\ref{den:gauge}]
Scale the Brownian motion in \eqref{den:stopped-bm}. With
a standard Brownian motion on the enlarged space we have
\[
 M_n=(\sigma/\sqrt\chi) R(T_n)+O(T_n^{2/5})
                         \quad\text{almost surely}.
\]
The margin $\sqrt v/b(v)$ dominates this error and
$O_t(\log v)$. In the divergent case round each time
in \eqref{den:lowerclass} up to the next $T_n$. The
increase of $\sqrt v b(v)$ under this rounding is
$o(1)$ by \eqref{den:benvelope}. Hence
\[
 \limsup_n\left(M_n-
        \frac{\sigma}{\sqrt\chi}\sqrt{T_n}\,b(T_n)\right)=+\infty .
\]
For a maximizing prefix $w$, $-\log Q_w\le T_n+C$.
The corresponding scores must occur at unbounded
depths. Consequently $P_w/G_b(Q_w)$ is unbounded
along prefixes of almost every path. For every $A>0$
and minimum depth $m$, stop at the first such prefix
of depth at least $m$ with $P_w\ge A G_b(Q_w)$.
Their images cover the image of the same full set of
paths for every $A,m$, and have total gauge cost at
most $C/A$ by doubling and disjointness in path space.
Taking integer $A,m$ and intersecting the countable
unions of compact images gives a Borel carrier.
This direction used no transversality.

In the convergent case \eqref{den:upperclass}, \eqref{den:finite}
and Borel--Cantelli yield
$\nu(B(Y,r_n))/G_b(r_n)\to0$ almost surely. Doubling
extends the limit to all radii. In a Borel set of
positive mass, for every $\epsilon>0$ restrict to a subset
retaining at least half its mass on which the ball
ratios are at most $\epsilon$ below a common radius.
Any sufficiently fine cover then has gauge cost at least
a constant times the retained mass divided by $\epsilon$,
by centring a ball at a point in each meeting set.
Let $\epsilon\downarrow0$. The final example follows
by reducing the integral to a constant comparison with
$\int^\infty s^{1/2-a}\dd s$ for $s=\log\log v$.
\end{proof}

\section{The cost of covering by cylinders}\label{den:cover}

A related optimization problem works at a fixed
parameter, even one for which transversality fails.
Here the budget is spent on a list of addresses. Its
cost is additive over selected words, and coverage means
that a path begins with one of them. This convention
matters if distinct cylinders have overlapping images.

For positive costs $c_w$ write $U_n(B)$ for the smallest
uncovered probability using words of length at most $n$
with $\sum c_w\le e^{-B}$. The following hypothesis permits
a transient distortion of the costs. Suppose $c_w\le C Q_w^d$
and, for each large $\ell$, there is an event $E_\ell$
depending only on the first $\ell$ letters with
\begin{equation}\label{den:costcond}
 \pr_p(E_\ell^c)\le C e^{-c\ell},\qquad
 c_{\omega|k}\ge C^{-1}e^{-C\ell} Q_{\omega|k}^d
       \quad \text{for }\omega\in E_\ell,\ k\ge0.
\end{equation}
For $c_w=Q_w^d$ this is automatic.

\begin{thm}\label{den:optimal}
At any fixed critical pair with $\sigma>0$ and costs
as above, as $n\to\infty$ and $B=B(n)\to\infty$,
\begin{equation}\label{den:coverformula}
 U_n(B)\ \sim\ 2\Phi\left(\frac{B}{\sigma\sqrt n}\right)-1 .
\end{equation}
In particular this is a relative estimate when
$B=o(\sqrt n)$. For the costs $Q_w^d$, the rule of
taking all first crossings of $F_k\ge B$ by depth $n$
attains the equivalent.
\end{thm}

\begin{proof}
Write $S_j(x)=\pr_p(\max_{0\le k\le j} F_k<x)$.
The embedding in Section~\ref{den:walk} has bounded fluctuations
within every time step and a bounded correction to $F$.
It follows that the maximum up to $j$ differs by at most
a constant from the Brownian maximum up to $\tau_j$.
By \eqref{den:time}, $|\tau_j-\sigma^2 j|\le j^{7/8}$ except
with probability $O(j^{-3/4})$. Sandwich between the
Brownian maxima at the two deterministic times and
apply reflection. For $x>0$ this gives
\begin{align}
 S_j(x)&\le C\min(1,(x+1)/\sqrt j), \label{den:ballot}\\
 S_j(x)&\sim 2\Phi(x/(\sigma\sqrt j))-1
                 \quad (x,j\to\infty).\label{den:reflect}
\end{align}
Indeed the shifts $x\mapsto x\pm C$ and the time ratios
tending to one have relative effect tending to zero
when $x\to\infty$, also in the linear regime of the
normal distribution function about zero. The additive
error $O(j^{-3/4})$ is smaller than the asserted scale.

First crossings of height $B+\log\max(1,C)$ cost at most
$e^{-B}$, by summing $C Q_w^d=C e^{-F_w}P_w$ on disjoint
prefixes. This proves the upper bound in \eqref{den:coverformula}.
For the lower bound we may replace $B$ by $\min(B,n^{2/3})$
by monotonicity, since the right hand side tends to one
if the replacement is active. Put
\[
 \ell=\lceil\sqrt B\rceil,\quad A=B-C_1\ell,\qquad
 m=\left\lceil\frac{n}{\min(B,\sqrt n)}\right\rceil .
\]
Take $C_1$ a sufficiently large fixed constant. Consider
paths surviving below $A$ until $n+m$. After a selected
prefix $w$ with $F_w<A$, at least $m$ further steps are
required. By \eqref{den:width} and \eqref{den:ballot}, the mass
of such paths through $w$ is at most
\begin{equation}\label{den:survivecharge}
 C P_w\,\frac{A-F_w+C}{\sqrt m}
        \le C'\frac{e^A Q_w^d}{\sqrt m}.
\end{equation}
We used independence of the tail and boundedness of
$(x+C)e^{-x}$ for $x\ge0$. For words meeting $E_\ell$,
\eqref{den:costcond} and the budget bound make the sum
at most $C e^{A+C\ell-B}/\sqrt m\le C/\sqrt m$.
The mass surviving outside $E_\ell$ is at most
\[
 C e^{-c\ell}\frac{A+C\ell+C}{\sqrt{n+m-\ell}},
\]
by conditioning at $\ell$, using $|F_\ell|\le C\ell$
and applying \eqref{den:ballot} to the tail. Both losses are
$o(\min(1,B/\sqrt n))$. Subtract them from
$S_{n+m}(A)$ and apply \eqref{den:reflect}, since $A/B\to1$
and $m/n\to0$.
\end{proof}

For arbitrary unions of level $n$ target cubes, a related
relative estimate follows from \eqref{den:finite} once
$B/\log(n+2)\to\infty$. The change from depth to
resolution replaces $n$ in \eqref{den:coverformula} by
$T_n/\chi$.

\begin{cor}\label{den:dyadiccover}
Suppose \eqref{den:finite} holds at the critical pair and
$\sigma>0$. With $B/\log(n+2)\to\infty$ the smallest
probability missed by level $n$ cubes of total volume
at most $e^{-B}$ is asymptotic to
$2\Phi(B\sqrt\chi/(\sigma\sqrt{T_n}))-1$.
\end{cor}
\begin{proof}
All cubes with $g_n\ge e^B$ are affordable, while
any admissible selection captures at most $e^{-u}$ of
the mass on cubes with $g_n<e^{B-u}$. Take
$u=C_t\log(n+2)$ large enough to make this loss and
the error probabilities in \eqref{den:finite} $O(n^{-2})$.
By \eqref{den:azuma} the depth $N_n$ lies within $n^{3/4}$
of $T_n/\chi$ outside another $O(n^{-2})$ event.
Use \eqref{den:reflect} at the two deterministic depths,
rounding outwards and shifting $B$ by $O_t(\log(n+2))$.
\end{proof}

\division{examples}{A series in three dimensions}{Examples on the line and in three dimensions}
We verify the geometric conditions in the examples.
For the last system a separate finite calculation treats a
specific parameter where an almost everywhere assertion alone
would say nothing.

\section{Bernoulli convolutions, projections and distances}\label{den:examples}

\begin{proof}[Proof of Theorem~\ref{den:bernoulli}]
Work on a compact subinterval of $\cT$ with a slightly
larger such interval. Use one state, $Q_w=t^k$ and
the series in Section~\ref{den:intro}. For a split at $k$
the difference is $\pm t^k G(t)$ for one of the
series defining $\cT$. These series are bounded in
$C^2$ uniformly on the larger interval. By compactness
there is a common $\delta>0$ with
$|G|<\delta\Rightarrow |G'|\ge\delta$. Thus
$|G|\le c/(k+1)$ guarantees $|G'+kG/t|\ge\delta/2$,
for sufficiently small $c$. This proves Definition~\ref{den:regular}
in its uniform form. The variance is the variance of
the log of a single digit probability. Theorems~\ref{den:main}
and~\ref{den:spectrum} give the assertions since
\[
 \Lambda(s,0)=\log\big((1-p)^{1+s}+p^{1+s}\big)-s\log t .
\]
For $\eta<0$ the dimension is below one, and
$\Lambda(s,0)>0$ for $s>0$ by convexity. For $\eta=0$
use $\sigma^2>0$ and \eqref{den:expansion} for the same sign.
Finally exhaust both the parameter set and the open
interval of biases by countably many compact sets.
\end{proof}

The same argument works for finite real digit sets on
any open interval where differences between two series
with distinct initial digits have no double zero. The
next application has no condition on power series.

\begin{thm}\label{den:similarities}
Let $K_0\subset\R^D$ be the attractor of a finite family
of contracting similarities with ratios $\rho_i>0$
and pairwise disjoint first-level pieces. Write $\mu_p$
for the Bernoulli measures on $K_0$ and $X$ for the
coded point. Consider any of the following families.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The images of $X$ by Lebesgue almost every
linear map $\R^D\to\R^d$, $1\le d<D$, or the orthogonal
projections on almost every $d$-plane.
\item The laws of $|X-t|^2$ or $|X-t|$ for Lebesgue
almost every centre $t\in\R^D$, with $d=1$.
\end{enumerate}
Theorems~\ref{den:comparison}, \ref{den:main}, \ref{den:spectrum},
\ref{den:quantitative} and~\ref{den:gauge} hold with the same
choice of map or centre for all positive $p$ and with
$s_t=1$ in the moment estimates. Use the data
\begin{align*}
 Q_w&=\prod_{j=1}^{|w|}\rho_{w_j},&
 \chi&=-\sum_i p_i\log\rho_i,\\
 \sigma^2&=\Var_p(\log p_i-d\log\rho_i),&
 \Lambda(s,0)&=\log\sum_i p_i^{1+s}\rho_i^{-ds}.
\end{align*}
For projections choose smooth local orthonormal
target coordinates before taking exceptional sets.
\end{thm}

\begin{proof}
At a split after $w$ the source difference $v=X-X'$
has norm comparable to $Q_w$ by separation. For a
linear parameter $L$ the derivative of $Lv$ in matrix
space has all $d$ singular values equal to $|v|$.
On a Grassmannian chart, write $v=(x,y)$ and first
use the coordinates $x+A y$ with $A$ a $d$ by
$(D-d)$ matrix. If the observed difference is small
compared to $Q_w$ on a bounded chart, then
$|y|\ge c Q_w$. This gives the desired lower bound
for the derivative in $A$. To use orthonormal coordinates
multiply by $(I+A A^*)^{-1/2}$ and a smooth orthogonal
factor. The error from differentiating this multiplier
is bounded by $C|x+A y|$. All second derivatives are
$O(Q_w)$ on compact charts. The rotation-invariant
probability on planes has a smooth density in such
charts.

For squared distance, the derivative in the centre
of the difference is $-2v$. For ordinary distance one
can restrict to compact boxes disjoint from $K_0$.
Indeed $K_0$ has zero volume. For sufficiently small
$\epsilon>0$ its open $\epsilon$-neighbourhood is the
disjoint union of the images of its
$\epsilon/\rho_i$-neighbourhoods. The volume of a
neighbourhood strictly increases with its radius
(use an extreme point), so $\sum_i\rho_i^D<1$.
Now write the difference of distances as the difference
of their squares divided by their sum. This sum is smooth
in the centre with uniformly bounded derivatives on the
box and is bounded away from zero. The required upper
bounds and the lower bound near zero follow.
These are the uniform hypotheses in each case. A
countable exhaustion proves the claim.
\end{proof}

The assertion for centres concerns Lebesgue measure in
the parameter space. It implies no absolute continuity
for every prescribed centre or even for centres sampled
from a singular source. The next family uses a prescribed
function or centre and varies the source itself.

\section{Analytic functions of a three-dimensional series}\label{den:affine}

Set $b=(1,1,1)^{\mathsf T}$ and
\begin{equation}\label{den:matrices}
 A_0=\diag(1,5/6,75/101),\qquad
 A_1=A_0+\frac1{1000001}
     (5,1,1)^{\mathsf T}(1,5,5).
\end{equation}
Use $f_i(x)=tA_i x+i b$, $0.59\le t\le0.61$,
and $p=\pr_p(\omega_j=1)$. Composition in a word
is from the outside in, $f_{wv}=f_w\circ f_v$, and
$X_t=\lim_k f_{\omega|k}(0)$. Write $K_t$ for the
attractor. This is the family through the rational
pair at $t=3/5$ used in \cite[Section~23]{Critical}.
We give the required estimates independently.

\begin{thm}\label{den:analytic}
Fix a nonconstant real analytic scalar function $h$
on a connected neighbourhood of the closed Euclidean
ball $\mathcal B$ of radius five about zero. Alternatively
fix $z\in\R^3$ and take $h(x)=|x-z|$. Put
\[
 R_w=(A_w)_{11},\qquad Q_w=t^{|w|}R_w,\qquad
 \lambda(p)=\lim_{k\to\infty} k^{-1}\E_p\log R_{\omega|k}.
\]
For almost every $t$ in the indicated interval, the
law of $h(X_t)$ satisfies Theorems~\ref{den:comparison},
\ref{den:main}, \ref{den:spectrum}, \ref{den:quantitative}
and~\ref{den:gauge} for all $0<p<1$, with $d=1$ and
$\chi=-\log t-\lambda(p)$.

For \emph{every} $t$ in the indicated interval the equation
$h_{\rm bin}(p)=\chi$ has exactly two solutions,
$p_0(t)\in(1/8,1/3)$ and $p_1(t)\in(2/3,7/8)$.
Both have positive variance. At either bias the divergent
part of Theorem~\ref{den:gauge} and the relative estimate
of Theorem~\ref{den:optimal} hold for every such $h$,
including for the costs $\diam h(f_w K_t)$ in the latter
theorem.

\end{thm}

The exceptional set in the first paragraph may depend
on $h$. In particular we make no assertion of an
absolutely continuous phase at the rational parameter
from this theorem.

\subsection{Cones, widths and variance}\label{den:cones}

For estimates in the parameter take the slightly larger
interval $[0.5899,0.6101]$. Directly from \eqref{den:matrices},
$\|A_1-A_0\|<0.000038$. Thus $\|t A_i\|<0.611$ and
$f_i(\mathcal B)\subset\mathcal B$. The third coordinate
on $K_t$ is nonnegative and at most
\[
 (1+5t\|A_1-A_0\|)/(1-75t/101)<1.84 .
\]
It is less than $0.84$ on the first piece and at least
one on the second, so the pieces are disjoint.

Both $A_i$ and their transposes preserve the cone of
vectors with nonnegative coordinates bounded by their
first coordinate. Define
\[
 v_w=A_w\ve_1/R_w,\qquad \ell_w=\ve_1^{\mathsf T} A_w/R_w .
\]
Here $\ve_1$ is the first coordinate vector. In particular
$R_w\ge1$ and $R_w R_v\le R_{wv}\le3 R_w R_v$.
The row $\ell_w=(1,x_1,x_2)$ starts at $(1,0,0)$.
When appending digit $i$ its new last two coordinates are
\[
 T_i(x)=\frac{(5x_1/6+5e,\ 75x_2/101+5e)}{1+e},
 \qquad e=i(5+x_1+x_2)/1000001 .
\]
The width factor is $a_i(x,t)=t(1+e)$. Differentiation
gives a Lipschitz constant below $0.84$ in maximum
norm on $[0,1]^2$. This realizes the state model, proving
existence of $\lambda$ and the expression for $\chi$.

Each $\|\bigwedge^2 A_i\|<0.84$, by the bounds on the
first two singular values from the perturbation norm.
All entries of $A_w/R_w-v_w\ell_w$ are minors divided by
$R_w^2$ or zero, so
\begin{equation}\label{den:minor}
 A_w/R_w=v_w\ell_w+O(0.84^{|w|}),\qquad
 v_{wu}=v_w+O(0.84^{|w|})
\end{equation}
uniformly in $u$. For the second estimate apply the
first to $v_u$ and divide by $\ell_w v_u\ge1$.
This bounds $\|t^{|w|}A_w\|$ by $C Q_w$, proving
\eqref{den:diam} for all the indicated functions.

The function $\lambda$ is continuous, nondecreasing
and lies in $[0,7/1000001]$. Indeed, couple the digits
in order and use $A_0\le A_1$ entrywise. For any prefix
$u$ and suffix $v$ we have
\[
 0\le\log(R_{u1v}/R_{u0v})
   =\log\frac{\ell_u A_1 v_v}{\ell_u A_0 v_v}
   \le\log(1+77/1000001)=:c_0 ,
\]
using the two cones and $\ell_u A_0 v_v\ge1$. The same
coupling now gives Lipschitz constant $c_0$ for $\lambda$.
Hence $h_{\rm bin}(p)+\log t+\lambda(p)$ is strictly
increasing up to $1/3$, positive on $[1/3,2/3]$, strictly
decreasing from $2/3$, and negative at $1/8$ and $7/8$.
This proves the assertion on the roots.

For $p\le1/3$, replacing a zero by a one decreases $F_w$
by at least $\log 2$. For $p\ge2/3$ it increases $F_w$
by at least $\log 2-c_0$. Average over a common suffix
at every step of the martingale of conditional expected
terminal scores. Its children retain the indicated separation,
so $\Var_p F_k\ge k p(1-p)(\log 2-c_0)^2$ in both cases.

\subsection{A derivative test after a random prefix}\label{den:generic}

For now $h$ is analytic. Define
\[
 \beta_w(t)=Dh(f_w(0))v_w .
\]
We show that for every $t$ in the indicated interval,
for every sufficiently small fixed $\gamma>0$,
\begin{equation}\label{den:beta}
 \pr_p\{|\beta_{\omega|\ell}(t)|<e^{-\gamma\ell}\}
                 \le C_t e^{-c_t\ell}
\end{equation}
uniformly on compact bias intervals. Constants here
can depend on $h,\gamma$.

We will prove \eqref{den:direction} without any assumption on
multiplicative relations between the three contractions. Write
$\rho_j$ for the diagonal entries of $tA_0$ in decreasing
order. We use only
\[
                \rho_1>\rho_2>\rho_3>\rho_1^2 .
\]
This also holds for every $0<t\le0.6101$.

First, if a smooth function $H$ vanishes at all points
$f_u(0)$, including $0$, so do all its first partial
derivatives. Indeed, with $G=H\circ f_u$, expand $G$ at
zero using the point $f_{0^n1}(0)$. We obtain
\[
       0=\sum_{j=1}^3\partial_jG(0)b_j\rho_j^n
                                  +O_u(\rho_1^{2n}).
\]
Divide successively by $\rho_j^n$ and pass to the limit.
All $b_j$ are nonzero and $f_u$ is invertible. Iterating
proves that all derivatives of $H$ vanish on the same orbit.

Now let $g$ be nonconstant analytic on a connected
neighbourhood of $\mathcal B$. Suppose
$\partial_1(g\circ f_w)(0)=0$ for every word $w$.
Use $w=u0^n1$ with arbitrary $u$. For $G=g\circ f_u$,
$v=t A_1\ve_1$ this gives
\[
  0=DG((tA_0)^n b)(tA_0)^n v
    =\sum_{j=1}^3\partial_jG(0)v_j\rho_j^n+O_u(\rho_1^{2n}).
\]
All coordinates of $v$ are nonzero. Thus each first
derivative of $g$ vanishes on the orbit, so by the first
test all positive order derivatives vanish there. This
contradicts analyticity at zero and connectedness.

Take a word with nonzero derivative and append sufficiently
many zeros. The arguments tend uniformly to zero, and after
division by $\rho_1^n$ the directions $(tA_0)^n\xi$ tend
uniformly to $\ve_1$ in the cone below. This gives a word
$s$ and a constant $\delta>0$ with
\begin{equation}\label{den:direction}
 |D(g\circ f_s)(x)\xi|\ge\delta
       \quad (x\in\mathcal B,\quad \xi=(1,y_1,y_2)^{\mathsf T},
                                   \quad y\in[0,1]^2).
\end{equation}

We next show uniformity over normalized pullbacks.
On $\mathcal B$ at least one derivative of $h$ of order
between one and some $J_0$ has norm bounded below by a
common positive constant at each point. This follows by
compactness and analyticity. Write $\tau>0$ for the
minimum of the two least singular values of $t A_i$.
Choose $J_1\ge J_0$ with $0.611^{J_1+1}<\tau^{J_0}$.
Let $B_w$ be the largest absolute value of a nonconstant
Taylor coefficient at zero of $h\circ f_w$ through
degree $J_1$. The chain rule, applying the inverse matrix
in each derivative slot, gives
$B_w\ge c\tau^{J_0 |w|}$. In particular
\[
 g_w=\big(h\circ f_w-h(f_w(0))\big)/B_w
\]
forms a relatively compact family in $C^1(\mathcal B)$.
Indeed the normalized Taylor polynomials lie in a
compact family of nonconstant polynomials and the $C^1$
remainder is $O(0.611^{(J_1+1)|w|}/B_w)$ by Taylor's
formula applied also to the first derivative. Every
limit is a nonconstant polynomial or an individual
pullback. By openness of the strict version of
\eqref{den:direction} and compactness, each $g_w$ admits
a suffix $s=s(w)$ of uniformly bounded length with
a common $\delta>0$. The suffix can always be taken
nonempty.

If this suffix occurs after $w$, for every further
word $u$ we get
\[
 |\beta_{wsu}|=
 \frac{B_w Q_u}{Q_{wsu}}\,
 |D(g_w\circ f_s)(f_u(0))v_u|
 \ge c e^{-C|w|}.
\]
At successive disjoint blocks of the common length
bound, given any past the chance to begin the block
with the selected suffix is bounded below. Failure up
to depth $\lfloor c_0\ell\rfloor$ thus has exponentially
small probability. Choose $c_0$ sufficiently small
relative to $\gamma$ to get \eqref{den:beta}.

This argument also proves \eqref{den:costcond} for image
diameters. On success by depth $\ell$ the diameter
of every descendant after the successful suffix is at
least $c B_w Q_u$. Compare the two points $f_u(0)$
and $f_u(b)$ in \eqref{den:direction}. The segment stays
in $\mathcal B$, its direction is in the cone with
first component at least $Q_u$, and the derivative
has fixed sign there. For ancestors of the successful
prefix use inclusion of this very prefix and its lower
diameter bound $c B_w$. This proves the estimate after
changing constants, since all widths are at most one.
For ordinary distance apply this diameter argument to
the square and divide by a bound on the sum of distances.

\subsection{Parameter derivatives of the tail differences}\label{den:tailderiv}

Choose $\zeta_u$ to equal one when
$|\beta_u|\ge e^{-\gamma\ell}$ and zero when
$|\beta_u|\le e^{-\gamma\ell}/2$, by a smooth cutoff in
$e^{\gamma\ell}\beta_u$. The derivative of $\beta_u$
is bounded independently of $u$, since $f_u(0)$ and
$X_t$ have uniformly bounded parameter derivatives of
each fixed order by their convergent series. Thus
\eqref{den:good} and the cutoff bounds hold. By \eqref{den:minor},
for every extension $w$ of $u$,
\[
 |\beta_w-\beta_u|\le C(0.84^\ell+0.611^\ell).
\]
Hence on $\supp\zeta_u$, for all large $\ell$ and
$\gamma$ small, $|\beta_w|\ge e^{-\gamma\ell}/3$.

Suppose two sequences separate after $w$ of length $k$,
leaving tails $\alpha,\alpha'$ whose first digits
are respectively one and zero (interchange them as
needed). With $D$ their observed difference, Taylor's
formula and \eqref{den:minor} give
\begin{equation}\label{den:taylor}
 \frac{D(t)}{Q_w(t)}
   =\beta_w(t)\ell_w(X_t(\alpha)-X_t(\alpha'))
        +O_{C^2}(0.9^k).
\end{equation}
Indeed write $f_w(X)=f_w(0)+Q_w(A_w/R_w)X$.
After dividing by $Q_w$, the nonlinear Taylor remainder
and its first two derivatives are
$O((k+1)^2 0.611^k)$. The matrix remainder in
\eqref{den:minor} is independent of the parameter.
The row applied to the tail difference, divided by
$\ell_w b\ge1$, equals
$G(t)=1+\sum_{j\ge1}c_j t^j$ with
\[
 |c_j|\le(1+55/1000001)^j .
\]
In fact each individual coefficient before taking the
difference lies between zero and this upper bound, by
the row sums of $A_i$ and nonnegativity. For $u_*=0.611$,
\begin{align*}
 \sum_{j\ge1}|1-j/4|\,u_*^j
   &=\frac{u_*}{1-u_*}-\frac{u_*}{4(1-u_*)^2}
        +\frac{u_*^5}{2(1-u_*)^2}<0.85 .
\end{align*}
Since $t(1+55/1000001)<u_*$, this proves
$G-t G'/4>0.15$ throughout the larger parameter interval.

Choose $\gamma$ with $0.9e^{2\gamma}<1$. On the cutoff
support the function $D/(Q_w\beta_w\ell_w b)$ and its
first derivative are uniformly close to $G,G'$ for large
$\ell$, by \eqref{den:taylor} and $k\ge\ell$. Its derivative
is therefore bounded away from zero wherever its value
is sufficiently small. The logarithmic derivative of
$|Q_w\beta_w|$ is bounded by $C(k+1)e^{\gamma\ell}$.
The product rule gives \eqref{den:lowreg} for
$A=C(k+1)^C e^{C\ell}$, increasing $C$ if necessary.
Equation \eqref{den:taylor} also gives \eqref{den:upreg}.

For ordinary distance use the cutoff just constructed
for $h(x)=|x-z|^2$. On its support we have
$|f_u(0)-z|\ge c e^{-\gamma\ell}$ from the formula
for $\beta_u$. Points with prefix $u$ lie within
$C\,0.611^\ell$ of $f_u(0)$, and the lower bound with
a smaller constant persists throughout a parameter
neighbourhood of radius $e^{-C\ell}/C$. On this
neighbourhood divide the difference of squares by the
sum of distances. Its reciprocal and its first two
derivatives cost at most $C e^{C\ell}$, and the sum is
bounded above. The product rule gives \eqref{den:upreg}
and, after shrinking the allowed sublevel range,
\eqref{den:lowreg}. This explains why smoothness is needed
only near the support of each cutoff.

We have verified all the hypotheses for the first
assertion of Theorem~\ref{den:analytic}. At \emph{every}
parameter, \eqref{den:diam} suffices on the divergent side
of the gauge test, and Section~\ref{den:generic} verified
the cost condition for each of the functions. This finishes
the proof of Theorem~\ref{den:analytic}.

\section{A finite tree proof at the rational parameter}\label{den:finite-tree}

The following argument gives the order of the first
crossing error for \eqref{den:matrices} at $t=3/5$ without
Brownian motion. In particular it also treats arbitrarily
small positive barriers. Write $p=p_0(3/5)$ and
$S_n(H)=\pr_p(\max_{k\le n} F_k<H)$, including the
empty prefix.
\begin{prop}\label{den:two-sided}
For all $H>0$ and $n\ge1$,
\[
 \frac{8^{-12}}{84}\min(H+1,\sqrt n)
      \le\sqrt n\,S_n(H)\le2163\min(H+1,\sqrt n).
\]
All first crossing cylinders together have sum of source
diameters in the maximum norm at most $18 e^{-H}$.
\end{prop}

\begin{proof}
For a word $w$ and $j$ further digits let $m_j(w)$
be the conditional expected terminal score and $s_j(w)$
the probability that the scores from $w$ through those
$j$ steps are all below $H$, starting the test at $w$.
By the bounds on $R_{wv}/(R_w R_v)$ in Section~\ref{den:cones},
the expected scores at the root lie in $[0,\log3]$
at criticality. Indeed compare multiples of each
length with their limiting rate zero. Thus
$|m_j(w)-F_w|\le\log3<2$.

The two child expectations with $j-1$ steps left have
mean $m_j(w)$, difference between $1/2$ and $14$ in
absolute value, and variance at least $1/48$.
For the lower bound use the digit comparison of
Section~\ref{den:cones} and $1/8\le p\le1/3$. For the upper
bound use the score increments in $[-7,1]$ and the
preceding error bound. The new deficit relative to
any fixed level therefore has conditional mean equal
to the old one and jumps of size at most $14$.

For the upper comparison put $x=H+3-m_j(w)$.
As long as $F_w\le H+1$ and $x\le R+14$, we have
$x\ge0$ and
\begin{equation}\label{den:bill}
 j R\,s_j(w)\le j x+48R x(R+14-x)
                              \qquad(R>0).
\end{equation}
Induct on $j$. This is immediate for $j=0$, at a
crossing, or if $x\ge R$. Otherwise both children
meet the induction conditions. The mean of the
quadratic term drops by at least $R$, paying the
increase in the time factor on the left since
$s_j\le1$. At the root $x\le H+3$. Taking $R=\sqrt n$
gives $\sqrt n S_n(H)\le721(H+3)$, also if $x>R+14$
by the trivial bound. This implies the stated upper
estimate.

For the lower comparison take $x=H-2-m_j(w)$ and
\[
 \phi(x)=3R^2-(2R-x)_+^2+(R-x)_+^2,\qquad R\ge28 .
\]
This equals $2Rx$ for $x\le R$ and lies between
$2R^2$ and $3R^2$ thereafter. For $196j\le R^2$,
\begin{equation}\label{den:rounded}
 (R^2-196j)\phi(x)\le 3R^4 s_j(w).
\end{equation}
At $x\le0$ this is automatic, and $x>0$ implies
$F_w<H$. For $j=0$ use $\phi\le3R^2$. Otherwise
the conditional mean of $\phi$ loses at most $196$
because its derivative is $2$-Lipschitz. There is
no loss if $x\le R-14$. For $x>R-14$ we have
$\phi(x)\ge R^2$, enough to absorb this loss when
passing from $j-1$ to $j$. This proves \eqref{den:rounded}
by induction.

Begin with twelve ones. Each decreases the score by
at least $4/9$ since its increment is at most
$\log(5/9)$. All these prefixes survive, and with
$n$ further digits the starting $x$ is at least
$H+1$. Set $R=28\sqrt n$ in \eqref{den:rounded}. The
conditional survival probability is at least
$\min(H+1,\sqrt n)/(3R)$. Multiplication by $p^{12}$
proves the claim, since surviving these extra steps
only decreases the probability.

Finally $K_t\subset[0,3]^3$ by the maximum row sums.
The image of $(1,1,1)^{\mathsf T}$ under $t^{|w|}A_w$
has largest entry at most $3Q_w$ by the two cones.
Thus $18Q_w$ is a valid diameter bound. Sum over first
crossings, using $Q_w\le e^{-H}P_w$.
\end{proof}

Letting $n$ tend to infinity and then $H$ tend to
infinity gives a common full-probability source set
of zero one-dimensional Hausdorff measure. Every
Lipschitz real image is therefore singular at this
bias, simultaneously.

\subsection{Optimality at every positive budget parameter}

For the same example Theorem~\ref{den:optimal} gives a
relative equivalent at large $B$. The following
uniform bound also covers $B$ arbitrarily close to zero.
The constants are deliberately conservative.

\begin{prop}\label{den:allbudgets}
For costs $c_w=Q_w$ and all $B>0$, $n\ge1$,
\[
 \frac{8^{-120}}{336}\min(B+1,\sqrt n)
 \le \sqrt n\,U_n(B)\le2163\min(B+1,\sqrt n).
\]
This holds for coverage by the actual source cylinders
$f_w K_t$ since their addresses are unique.
\end{prop}

\begin{proof}
The first crossings by depth $n$ form an admissible
family, giving the upper bound by Proposition~\ref{den:two-sided}.
For the lower bound fix any affordable family, permitting
nested words. First we make the budget small relative to a
subtree. If the total cost of selected words in the subtree
at $w$ is at most $a Q_w$ with $a<1$, the word $w$ itself
is absent. The two widths sum to at least $(6/5) Q_w$,
so some child has relative cost at most $5a/6$. Starting
with $a=e^{-B}$ and repeating $120$ times gives a word
$u$ with no selected ancestor, with $P_u\ge8^{-120}$,
and total cost inside $[u]$ at most $e^{-B}(5/6)^{120} Q_u$.
This works also when $n<120$, in which case the selected
family inside $[u]$ is empty.

Set $H=F_u+5+B/2$ and $T=\min(B+1,\sqrt n)$.
We count paths from $u$ surviving a further $2n$ steps
below $H$, restarting the test at $u$. In \eqref{den:rounded}
use $R=28\sqrt n$, $j=2n$. Then
$x\ge 1+B/2\ge T/2$, $\phi(x)\ge RT$ and
$R^2-196j=R^2/2$. Thus
\[
 s_{2n}(u)\ge T/(168\sqrt n).
\]
For each selected descendant $w$ there are at least
$n$ steps still to survive. Its contribution to this
surviving mass in the original probability is at most
$P_w s_n(w)$. If $F_w\ge H$ the contribution is zero.
Otherwise \eqref{den:bill} with $R=\sqrt n$ gives
\[
 \sqrt n\,P_w s_n(w)\le721 P_w(H+5-F_w)
                \le3605 e^H Q_w.
\]
Here $H+3-m_n(w)\le H+5-F_w$, and the last estimate
uses $5+y\le5e^y$ for $y\ge0$. Summing and using
$3605e^5(5/6)^{120}<1/336$, we lose at most
$P_u/(336\sqrt n)$. The remaining mass is at least
$P_u T/(336\sqrt n)$ since $T\ge1$.
\end{proof}

\subsection{Enclosing the variance without simulating paths}

The constants in the limit laws involve the variance
rate of the whole score. Replacing it by the variance of
one digit would ignore the dependence of widths on
the past. For this example a comparison at a single
digit controls the error at all horizons.

\begin{prop}\label{den:enclosure}
At $t=3/5$ the critical bias and variance rate satisfy
\begin{equation}\label{den:certified}
 \begin{split}
 0.20764864052 &<p<0.20764864061,\\
 0.2950621223 &\le \sigma^2\le0.2950621232 .
 \end{split}
\end{equation}
The second interval contains
$n^{-1}\Var_p(F_{|u|+n}\mid [u])$ for every $n\ge1$
and every starting prefix $u$. For $V_n=\Var_p F_n$,
\[
 |V_n/n-\sigma^2|\le\frac{14}{300000000\sqrt n}.
\]
\end{prop}

\begin{proof}
Put $M=1000001$. The invariant row cone can be narrowed
to $x_1+x_2\le1/2000$ in Section~\ref{den:cones}, by substitution
in the formula for $T_i$. For the column $v_w$ the last
two coordinates are each at most $1/150000$. Indeed
under $A_1$ their new numerators are the old coordinates
times $5/6,75/101$ respectively plus
$(1+5y_1+5y_2)/M$, and the denominator is at least one.
For $A_0$ the check is immediate.

Let $d_-=(3/5)(1+5/M)$ and
$d_+=(3/5)(1+(5+1/2000)/M)$. A zero has width factor
$3/5$ and a one has width factor between $d_-$ and $d_+$.
Consequently for
\[
 D(q,a)=(1-q)\log\frac{1-q}{3/5}
                      +q\log\frac{q}{a}
\]
one has $D(p,d_+)\le0\le D(p,d_-)$. At the two
endpoints $p_-,p_+$ of \eqref{den:certified} direct interval
arithmetic gives $D(p_-,d_+)>0>D(p_+,d_-)$. Both
functions decrease on $[1/8,1/3]$, proving the first
enclosure. All logarithmic comparisons here can be
made with rational numbers. For example for
$x=(y-1)/(y+1)$ take $2\sum_{j=0}^{63}x^{2j+1}/(2j+1)$
for $\log y$ with error at most $2|x|^{129}/(1-x^2)$.

Now change one digit, leaving both a prefix $u$ and
a suffix $w$ fixed. By the two narrow cones,
\[
 \frac{Q_{u1w}}{Q_{u0w}}=
 1+\frac{(5+x_1+x_2)(1+5y_1+5y_2)}
        {M(1+5x_1y_1/6+75x_2y_2/101)} ,
 \quad \ell_u=(1,x_1,x_2),\quad v_w=(1,y_1,y_2)^{\mathsf T}.
\]
This ratio lies between $1+4999994/10^{12}$ and
$1+5000830/10^{12}$. Adding the log of the ratio to
$\log((1-p)/p)$ puts the gap $F_{u0w}-F_{u1w}$ in
$[1.3391625054,1.3391625070]$. The same interval holds
for the gap between the two conditional expected terminal
scores, by averaging over the same suffix. The variance
of these two values is $p(1-p)$ times the squared gap.
Substitution gives the second interval of \eqref{den:certified}.
Summing the conditional variances proves the finite
statement and hence the enclosure at the limit.

For the error bound let $\delta=1/300000000$.
The same cones give $1\le Q_{uv}/(Q_u Q_v)\le1+\delta$.
For two independent blocks of lengths $n,m$, let $X$
be the centred score of their concatenation and $Y$
the sum of their separately centred scores. Then
$|X-Y|\le\delta$ since the uncentred difference lies in
$[-\delta,0]$. With $r=\sqrt{n+m}$ use
\[
 r|X^2-Y^2|\le\delta(r^2/2+X^2+Y^2).
\]
Taking expectations and using $V_j\le j/3$ yields
$|V_{n+m}-V_n-V_m|\le2\delta\sqrt{n+m}$.

For completeness any sequence with defect bounded by
$C\sqrt{n+m}$ has
\[
 |V_{kn}-kV_n|\le7C(k\sqrt n-\sqrt{kn})
                         \qquad(k,n\ge1).
\]
Induct by splitting $k=a+b$ as equally as possible.
Since each summand is at least $k/3$,
$7(\sqrt a+\sqrt b)\ge8\sqrt k$, which absorbs the cost
of the split. Dividing by $kn$ and comparing any two
lengths via their common multiple proves convergence
of $V_n/n$, with error at most $7C/\sqrt n$.
This is also a direct proof of existence of the variance
rate in this example.
\end{proof}

\subsection{The part that a count misses}\label{den:gap}

The finite comparisons have a more sensitive consequence.
Let $x$ have the stationary row law and $y$ be an independent
limiting column, omitting the leading ones. With $a=5/6$,
$b'=75/101$, put
\[
 g(x)=\log\frac{1-p}{p}+
 \E_y\log\left(1+
 \frac{(5+x_1+x_2)(1+5y_1+5y_2)}
      {M(1+a x_1y_1+b'x_2y_2)}\right).
\]
This is the difference of the two conditional expected
scores with infinitely long continuation. Convergence follows
from \eqref{den:minor}. Equivalently it is the gap between
the two corrected increments in \eqref{den:correction}:
the conditional expected future cost from either new state
converges, after centring, to the Poisson series there.
Thus
\[
 \sigma^2=p(1-p)\E\big[g(x)^2\big],\qquad
 \sigma_\perp^2:=\sigma^2-p(1-p)(\E g(x))^2
                     =p(1-p)\Var g(x).
\]
The term subtracted is the variance of the mean corrected
increment given the current digit.

\begin{prop}\label{den:prop:residual}
At the parameter and bias of \eqref{den:certified},
\[
        1.817\times10^{-22}<\sigma_\perp^2<1.820\times10^{-22}.
\]
\end{prop}
\begin{proof}
Write $A=5+x_1+x_2$, $B=1+5y_1+5y_2$,
$C=1+a x_1y_1+b'x_2y_2$. If the two row coordinates
increase by nonnegative amounts of sum $u$, then $A,C$
increase by $u,v$ with $0\le v\le u/150000$. On the
narrow cones, for each fixed column, the increase in
the logarithm is between $0.9999u/M$ and $1.0001u/M$.
Indeed apply $1-z^{-1}\le\log z\le z-1$ to the quotient
of the new argument by the old. The two bounds have
numerator $B(uC-Av)$ and respective denominators
\[
    C\big(M(C+v)+(A+u)B\big),\qquad (C+v)(MC+AB).
\]
Use $5\le A\le A+u\le5.0005$, $1\le B\le1.00007$ and
$1\le C\le C+v\le1.00000001$. This also applies after
averaging over an arbitrary column law on the narrow cone.

Each coordinate of $T_1(x)-T_0(x)$ is between $24.997/M$
and $25.003/M$, by the formula in Section~\ref{den:cones}.
Entrywise the two derivative matrices are between
$k D$ and $D+(5/M)\mathbf1\mathbf1^{\mathsf T}$, where
$D=\operatorname{diag}(a,b')$, $k=1-6/M$.

Change the past digit with $j$ later steps from zero to one.
The increase of $g$ is between $L_j/M^2$ and $U_j/M^2$,
where, with $r=0.84$ and the term with $j=0$ interpreted
as zero in the last summand,
\[
 L_j=24.994\big((ka)^j+(kb')^j\big),\qquad
 U_j=25.006\big(a^j+(b')^j+(20/M)j r^{j-1}\big).
\]
The lower bound follows by positivity. For the upper bound
the difference between the $j$th powers of the upper matrix
and $D$ has maximum row sum at most $(10/M)j r^{j-1}$
by telescoping. This gives the factor $20/M$ on summing
the two coordinates.

Reveal a finite past one digit at a time and sum the
conditional variances as above. The gap bounds persist
on averaging over any unrevealed digits. More explicitly, let $P^n g(x)$
be the expectation after $n$ steps starting at $x$, let $\pi$
be a stationary law and write $w=p(1-p)$. Then
\begin{equation}\label{den:eq:finitegap}
 \frac{w}{M^4}\sum_{j<n}L_j^2
 \le \Var_\pi g
 \le \frac{w}{M^4}\sum_{j<n}U_j^2 + r^{2n}.
\end{equation}
Indeed at fixed $x$ the sum of the conditional variances is
between the two sums. Integrate in $x$. By stationarity the
only missing term is $\Var_\pi(P^n g)$. Couple two starts by
using the same letters. Their coordinate differences contract
in maximum norm by the factor $r$ at each step, by the row
sum bound above. The resulting oscillation of $P^n g$ is
at most $r^n$, by the logarithmic comparison (use the
coordinatewise minimum for unordered rows). This proves
\eqref{den:eq:finitegap} for \emph{any} law of the column in
the indicated box. In particular, for the limiting column,
letting $n$ tend to infinity and multiplying by $w$ gives
\[
  \frac{p^2(1-p)^2}{M^4}\sum_{j\ge0}L_j^2
    \ \le\ \sigma_\perp^2\ \le\
  \frac{p^2(1-p)^2}{M^4}\sum_{j\ge0}U_j^2 .
\]
Substitution of \eqref{den:certified} gives the displayed
bounds, using geometric sums,
$\sum_{j\ge1}j r^{j-1}x^j=x/(1-rx)^2$ and
$\sum_{j\ge1}j^2 r^{2j-2}=(1+r^2)/(1-r^2)^3$.
\end{proof}

\division{barrier}{Two ways of sampling a small ball}{Two ways of sampling a small ball}
We now fix the matrices and probabilities, and vary the
translation vectors. The principal question here concerns
centres sampled by volume. Chapters~\ref{ch:read}--\ref{ch:local}
will instead sample the point by the critical measure.
Both analyses use the same walk on row spaces.

\section{Small balls, large values and reconstruction}\label{bar:sec:results}

Consider first a random series on the line,
\begin{equation}\label{bar:eq:example}
 X=\sum_{j\ge1} a^{j-1}b_{i_j},\qquad
 \PP\{i_j=i\}=w_i,\qquad w=(1/2,1/3,1/6),
 \qquad a=\prod_i w_i^{w_i},
\end{equation}
with independent choices. Here $1/3<a<1/2$. The law $\rho$
is singular for every $b=(b_1,b_2,b_3)$. For almost every $b$
its support has positive length. At length almost every point $y$
of that support the ratio
\[
                    \frac{\rho(y-h,y+h)}{2h}
\]
goes to zero. Multiplied by $\sqrt{\log(1/h)}$, it has a finite
strictly positive lower limit and an infinite upper limit.
It converges in measure to its lower limit. With a specific
constant removed from the lower limit, call the resulting
function $G$. Then
\[
           R\,\ind_{\{G>R\}}\,\dd y \ \longrightarrow\ \rho
                          \quad\text{weakly as }R\to\infty .
\]
The mass on the left tends to one. Its distribution inside the
support remembers the three probabilities in \eqref{bar:eq:example}.

\subsection{Hypotheses}

Let $\cA$ be a finite alphabet and consider
\[
 S_i x=A_i x+b_i,\qquad A_i\in\GL_d(\R),\qquad
                    \lambda=\max_i\|A_i\|<1/2.
\]
Let $\Sigma=\cA^\N$ with coordinates numbered from one. Write
$\pi_b$ for the coding into $\R^d$ and $K_b=\pi_b\Sigma$.
Products and compositions are written in order from the left,
so $S_v x=A_v x+b_v$ for each finite word $v$.
We write $[v]$ for its cylinder. Fix a positive probability
vector $w$, use $\Probw$ for its product law and put
$w_v=\Probw[v]$. Denote by $\lambda_1\ge\cdots\ge\lambda_d$
the Lyapunov exponents of the products, in logarithmic units
per letter. All logarithms are natural.

Fix $1\le r\le d$ and a matrix $Q$ with $r$ orthonormal rows.
Write
\[
 \rho_Q=(Q\pi_b)_*\Probw,\quad
 J_Q(v)=\sqrt{\det(QA_v A_v^{\mathsf T}Q^{\mathsf T})},\quad
 Z_n=\log J_Q(\omega|n)-\log w_{\omega|n}.
\]
Here and below dependence on $b$ may be suppressed.
Our criticality assumption is
\begin{equation}\label{bar:eq:critical}
 H(w)+\lambda_1+\cdots+\lambda_r=0,\qquad
                   H(w)=-\sum_i w_i\log w_i .
\end{equation}
We use one of the following two hypotheses.
\begin{enumerate}[label=(\roman*)]
\item $r<d$. On the $r$th exterior power the matrices generate
a strongly irreducible semigroup with a proximal element.
Thus no finite union of nonzero proper linear subspaces is
invariant and some product has a simple leading eigenvalue
in modulus.
\item $r=d$. The numbers $\Delta_i=\log|\det A_i|-\log w_i$
are not all zero.
\end{enumerate}
In (i) Zariski density in $\GL_d(\R)$ suffices
\cite[discussion of (1.6)]{Ra}. In (ii) we may take $Q=I$.
We will prove
\begin{equation}\label{bar:eq:constants}
 \sigma^2=\lim_{n\to\infty}\frac1n\Var_w Z_n>0,\qquad
 \chi=-\lambda_r>0,\qquad \kappa=\sqrt{2/(\pi\sigma^2)} .
\end{equation}
The variance is independent of $Q$.
For reconstruction at a single level we use the following
convention. Case (i) is nonarithmetic. Case (ii) is nonarithmetic
if the $\Delta_i$ generate a dense additive subgroup of $\R$.

\subsection{The local law}

Use open balls and put
\begin{equation}\label{bar:eq:balls}
 F_u(y)=\sqrt u\,\frac{\rho_Q B(y,e^{-u})}{|B(y,e^{-u})|},
                \qquad u\ge1 .
\end{equation}
Vertical bars on sets in $\R^r$ denote volume. The centre is
sampled by volume. It is essential to distinguish this sampling
from sampling by $\rho_Q$.

\begin{thm}\label{bar:th:main}
The measure $\rho_Q$ is singular for every $b$.
For each fixed $Q$, for Lebesgue almost every list $b$ of
translations there is a nonnegative function $G_Q$ supported on
$QK_b$, finite almost everywhere, with
\[
      \int G_Q\,\dd y=\infty,\qquad G_Q\in L^q
                              \quad(0<q<1).
\]
Write $F=\kappa\sqrt\chi\,G_Q$. Then
\begin{enumerate}[label=(\alph*)]
\item $F_u\to F$ in measure and in $L^q$ for $0<q<1$.
\item For almost every $y$,
\begin{equation}\label{bar:eq:liminf}
  \liminf_{u\to\infty}F_u(y)=F(y),\qquad
  \lim_{t\to\infty}\frac1t\int_1^t|F_u(y)-F(y)|\,\dd u=0 .
\end{equation}
Also $F_{u_j}(y)\to F(y)$ almost everywhere for each
prescribed sequence with $\inf_j u_{j+1}/u_j>1$.
\item If $d=r=1$, then $G_Q>0$ at almost every point of
$QK_b$.
\end{enumerate}
\end{thm}

In particular $QK_b$ has positive volume. A construction
of $G_Q$ in terms of a walk conditioned to stay positive is
given in Section~\ref{bar:sec:G}. Its normalization is fixed by
\eqref{bar:eq:liminf}. We impose no separation condition on the
affine maps. The exceptional set of translations can depend
on the matrices, probabilities, rank and initial plane.

\begin{thm}\label{bar:th:test}
Fix a sequence of real numbers $x_j\ge1$, $j\ge1$. No
monotonicity is required. For almost every $b$ the following
hold.
\begin{align}
 \sum_j x_j^{-1}<\infty &\quad\Longrightarrow\quad
  \lim_{j\to\infty}\frac{\sup_{2^j\le u\le2^{j+1}}F_u(y)}{x_j}
       =0 &&\text{for a.e. }y,\label{bar:eq:upper}\\
 \sum_j x_j^{-1}=\infty &\quad\Longrightarrow\quad
  \limsup_{j\to\infty}\frac{\sup_{2^j\le u\le2^{j+1}}F_u(y)}{x_j}
       =\infty &&\text{for a.e. }y\text{ with }G_Q(y)>0 .
                \label{bar:eq:lower}
\end{align}
\end{thm}

For instance, on the positive set the limsup of
$F_u/(\log u\,(\log\log u)^p)$ is infinite for $p\le1$
and zero for $p>1$. The choice of $x_j$ precedes the removal
of null sets. A common exceptional set for all sequences is
impossible. On a sample with unbounded peaks choose a subsequence
of blocks with peaks at least $m^2$ and set the thresholds there
equal to $m^2$, using $j^2$ elsewhere.

\subsection{Recovering the singular measure}

For a bounded real Lipschitz function $f$ put
$\|f\|_{\BL}=\|f\|_\infty+\Lip(f)$. Write $Q_n$ for the row
space of $QA_{\omega|n}$. There is a bounded H\"older function
$\psi$ on the Grassmannian, normalized to have stationary mean
zero, such that $Z_n+\psi(Q_n)$ is a martingale. In full rank
$\psi=0$. Define
\begin{equation}\label{bar:eq:derivative}
 \cD_Q(f)=\lim_{n\to\infty}
 \E_w\big[(Z_n+\psi(Q_n))f(Q\pi_b\omega)\big].
\end{equation}
The limit exists in the dual of bounded Lipschitz functions.
We do not need this functional to be a signed measure.

\begin{thm}\label{bar:th:recover}
For every fixed $Q$, for almost every $b$,
\begin{equation}\label{bar:eq:truncate}
   \frac{\min(G_Q,R)}{\log R}\,\dd y
     \ \longrightarrow\ \rho_Q,\qquad
   (1-q)G_Q^q\,\dd y\ \longrightarrow\ \rho_Q
\end{equation}
weakly as $R\to\infty$ and $q\uparrow1$, respectively.
In the nonarithmetic case,
\begin{equation}\label{bar:eq:level}
                 R\,\ind_{\{G_Q>R\}}\,\dd y
                       \ \longrightarrow\ \rho_Q
                \qquad\text{weakly}.
\end{equation}
More precisely, for a finite $c_b$ which can be chosen
independently of the initial plane, uniformly for
$\|f\|_{\BL}\le1$,
\begin{equation}\label{bar:eq:constant}
 \int f\min(G_Q,R)\,\dd y
       =(\log R+c_b)\rho_Q(f)+\cD_Q(f)+o(1).
\end{equation}
In particular $R|\{G_Q>R\}|\to1$. In the arithmetic case
\eqref{bar:eq:constant} holds with a continuous periodic function
of $\log R$ in place of $c_b$.
\end{thm}

The assertion about $c_b$ means that one measurable function of
$b$ works for each fixed $Q$ up to a null set which can depend
on $Q$. In \eqref{bar:eq:example}, $\log 2$ and $\log 3$ belong
to the group of differences of the increments. Their ratio
is irrational, so all the nonarithmetic conclusions apply.

Corollary~\ref{rd:cor:modulus} gives the sharp size of
$\cD_Q$ on increasingly fine tests. This functional cannot
be a finite signed measure.

\subsection{Another way to see the limit}

Section~\ref{bar:sec:tails} gives a second experiment. Force a
critical initial word of length $n$, then change to a strictly
supercritical law. The observed density, multiplied by $\sqrt n$,
converges in measure to $\kappa G_Q$. A common limit formula
holds for geometric means of several tail densities, taken
\emph{inside} each word. It describes the conditional affinity
of two laws on the same fibre. By Proposition~\ref{bar:prop:realize}
every critical law can arise in this way after grouping letters.

\section{Two changes of scale}\label{bar:sec:guide}

\subsection{Relation with earlier work}

In branching random walk, A\"id\'ekon and Shi
\cite[Theorems~1.1 and 1.2]{AS} proved convergence in
probability with square-root normalization and showed why
one cannot in general have almost sure convergence.
Hu \cite[Theorem~1.2 and Proposition~1.3]{Hu} obtained the
integral test for increasing upper functions and the exact
lower limit. For the derivative martingale,
Buraczewski, Iksanov and Mallein \cite[Theorems~2.1 and 2.2]{BIM}
give truncated moment and tail asymptotics. The normalization
and the two questions about large values in this part have
these probabilistic precedents.

Our randomness at a fixed list $b$ comes from the location of
the centre. Every pair of descendants uses the same translations
again. There is no branching independence of the descendant
densities, and the densities of balls at successive radii need
not form a martingale. Even the time needed to reach a given
radius depends on the word. We obtain a law for almost every
fixed parameter and identify the spatial distribution of the
large values inside the projection.

We use the translation method of Falconer and Solomyak
\cite{So}, reviewed in \cite[\S1]{BKKpairs}. Its first-difference
estimate will be used both with a cancellation and with a
factor from just one small axis. We use Benoist and Quint \cite{BQ} for
random matrix products. Survival estimates with a harmonic
function under a spectral gap are due to Grama, Lauvergnat
and Le Page \cite{GLL}. For related estimates see Lee, Peres
and Smart \cite{LPS} on martingale small balls and Grama and
Xiao \cite{GX} on the heat kernel for conditioned sums of
independent variables. Section~\ref{bar:sec:survival} gives a direct
argument here. A correction of the heat time allows us to
estimate the terminal height at a fixed starting plane without
reversing the walk.

\subsection{The two scales}

Fix coordinates in each row space by a Borel choice of
orthonormal frame. Changing the frame just rotates the output.
A state $Q$ may denote a plane or a frame. Set
\[
 QA_v=C_{Q,v}Q_v,\qquad
 |\det C_{Q,v}|=J_Q(v),\qquad
                T_v=-\log\sigma_r(QA_v).
\]
The new state is the row space $Q_v$. In a product $vu$,
$J_Q(vu)=J_Q(v)J_{Q_v}(u)$. Thus $Z_n$ has bounded increments
\begin{equation}\label{bar:eq:step}
     \Delta_i(Q)=\log J_Q(i)-\log w_i ,
 \qquad Z_0=0,\qquad Z_{n+1}=Z_n+\Delta_{i_{n+1}}(Q_n).
\end{equation}
The quantity $e^{-Z_n}$ compares the probability of a word
with the projected volume of a fixed ball in that word.
With height $L>0$, write $Y_k=L+Z_k$ and
\[
        \tau_L=\inf\{k\ge1:Y_k\le0\}.
\]
We say a word of length $k$ survives if $\tau_L>k$.
The first words to fail are disjoint as cylinders. Their
projected volumes sum to at most a constant times $e^{-L}$.
This is why almost every centre sees only surviving words
for some $L$. The measure on surviving words will be governed
by a nonnegative harmonic function.

For the other scale, allow an invertible $r$ by $r$ matrix
$B$ with $\smin(B)=1$. Put
\begin{equation}\label{bar:eq:clock}
 T_v^B=-\log\sigma_r(BQA_v),\qquad
 m=m^B(u)=\min\{k\ge0:T^B_{\omega|k}\ge u\}.
\end{equation}
For $B=I$ omit $B$. There are constants $0<a_0\le a_1$ such
that every increment of $T^B$ is in $[a_0,a_1]$. Indeed one
may take $a_0=-\log\lambda$ and
$a_1=\max_i\log\|A_i^{-1}\|$. In particular $m\asymp u$
for $u\ge1$ and the overshoot is at most $a_1$.
Just before $m$ the image of a ball inside a word is still
wider than $e^{-u}$ in every direction. After $m$, integrating
over translations in the thinnest direction yields an exponential
factor in the number of additional steps. The estimate also
holds when the other axes are much larger.

The averaging measure in the original $Q$ coordinates is
\[
   K_{B,u}=\text{uniform probability on }
                         e^{-u} B^{-1} B_r(0,1),
\]
where $B_r(0,1)$ denotes the unit ball in $\R^r$. It has support
of radius at most $e^{-u}$. Conditioning on a prefix $v$ replaces
$u$ by $u-T_v^B$ and $B$ by
\begin{equation}\label{bar:eq:reset}
                     e^{T_v^B}BC_{Q,v}.
\end{equation}
The new matrix again has smallest singular value one. Densities
transform by $1/J_Q(v)$, which cancels when taking their $L^1$
norms. This change of scale is used for a maximal estimate in
Section~\ref{bar:sec:long}.

\subsection{Conventions}

Let $b$ range over a fixed bounded cube of positive side length.
Write $\PPb,\epsb$ for normalized volume and expectation there.
Constants can depend on the cube. All projected points, and
their translates by the kernels of radii at most one, lie in a
fixed bounded set. We use $L^p(b,y)$ for the product of $\PPb$
and volume in the output. Densities of finite measures depending
on parameters may be taken as limits of ball averages where the
limits exist, with value zero where they do not. This gives
measurable versions. Statements for a fixed plane hold on its
whole countable orbit by intersection. For additional deterministic
choices we give uniform estimates over the initial state before
averaging. Exhaustion by cubes gives the assertions on the full
translation space.

Constants denoted by $C,c$ may change. Positive exponents in
error terms can be decreased. We write
$\ell(n)=1+\log(n+1)$ and keep powers $\ell(n)^C$ when their
precise exponent does not matter. The symbols $C_L$ and
$\lesssim_L$ allow dependence on $L$. The bounds with no
subscript are uniform in $Q$ and also in the auxiliary
matrix $B$.

\division{walk}{The volume martingale}{A volume martingale and its survival law}
One clock counts letters and the other measures contraction
in the shortest observed direction. The estimates here explain
why both can be used, even though their difference matters in
conditioning a prefix.

\section{A centred walk on planes}\label{bar:sec:planes}

We record the estimates needed from random matrix products,
including a reason for the absence of arithmetic obstructions
in proper projections. Throughout, the transpose action on a
vector is the action of the original matrix on a row. Strong
irreducibility passes to transposes. Indeed a finite invariant
family of subspaces of maximal dimension is permuted, so its
annihilators give a permuted family for the other action.

\subsection{Contraction and drift}

Use the projective angle distance (sine of the angle) on the
lines of the exterior power, restricted to decomposable lines
for planes. This is equivalent to the usual metric on planes.
In this subsection let $D(\cdot,\cdot)$ denote the distance.
On projective space, and hence on planes, there are
$0<\alpha\le1$, $c>0$ such that under the same letters
\begin{equation}\label{bar:eq:synchronize}
       \E D(Q_n,Q'_n)^\alpha
                   \le C e^{-cn}D(Q,Q')^\alpha .
\end{equation}
This holds for any fixed positive letter probabilities. There
is nothing to prove in dimension one of the representation.

Here are details for $r<d$. Write $M_v=\wedge^r A_v$ in
row notation. Let $\beta_1,\beta_2$ be the first two
exponents of this representation. One has $\beta_1>\beta_2$
by the simplicity theorem recalled in \cite[Remark~4.3]{BQ}.
For any pair of distinct unit lines $x,x'$ and a word $v$,
\[
 \frac{D(xM_v,x'M_v)}{D(x,x')}
       \le\frac{\|\wedge^2 M_v\|}{\|xM_v\|\|x'M_v\|}.
\]
For a random word of length $k$, the expectations of the log
stretches in the denominator, divided by $k$, tend uniformly
to $\beta_1$ by \cite[Proposition~4.1]{BQ} and bounded log
stretches per step. The corresponding numerator limit is
$\beta_1+\beta_2$. Fix a length at which the expected logarithm
of the right side is uniformly negative. At this length it is
bounded, so a small positive power has expectation strictly
below one, uniformly in the pair. Iteration gives
\eqref{bar:eq:synchronize}.

Let $P$ denote the transition operator on planes and $\zeta$
its stationary law. Existence follows by compactness. Coupling
proves uniqueness and exponential convergence in $C^\alpha$
to the stationary mean. In particular for the same product,
for any two starting unit lines the difference of log stretches
is bounded in absolute value by $C\sum_{j<n}D(Q_j,Q'_j)$.
This sum has an exponential tail uniformly in $n$ and the
initial lines. Its first $k$ terms are bounded by $k$, and the
rest have mean $O(e^{-ck})$. Comparison with a fixed
orthonormal basis in the exterior power now gives
\begin{equation}\label{bar:eq:loss}
 \Pi_r(v)=\|\wedge^r A_v\|,\qquad
 \Probw\{\log\Pi_r(\omega|n)-\log J_Q(\omega|n)>z\}
                     \le Ce^{-cz},\qquad z\ge0 .
\end{equation}
Indeed the norm is at most the maximum stretch on the basis
times the square root of its size. All these estimates also
hold for the transposed system.

Set $d(Q)=\sum_i w_i\Delta_i(Q)$. The increments in
\eqref{bar:eq:step} are Lipschitz. By \eqref{bar:eq:loss},
\eqref{bar:eq:critical} and the convergence of $P^j d$ we have
$\zeta(d)=0$. Thus $\psi=\sum_{j\ge0}P^jd$ converges in
$C^\alpha$, has mean zero, and gives the martingale
\[
                 M_n=Z_n+\psi(Q_n).
\]
Write $a(Q)$ for its conditional one-step variance. The
variance of $M_n$ is $n\zeta(a)+O(1)$ uniformly in its
starting point. Subtracting the bounded correction shows
that the limit defining $\sigma^2$ is $\zeta(a)$. For later
use we have, by the bounded increment inequality,
\begin{equation}\label{bar:eq:azuma}
 \Probw\{|Z_n|\ge z\}\le C\exp(-cz^2/n)\qquad(n\ge1).
\end{equation}

\subsection{Nonarithmeticity}

For $\xi\in\R$ define
\[
  P_\xi h(Q)=\sum_i w_i e^{\ii\xi\Delta_i(Q)} h(Q_i),
       \qquad P_0=P .
\]
If $r<d$, even on the stationary support there is no nonzero
continuous $h$ with $P_\xi h=h$ for $\xi\ne0$.
To see this, denote by $x$ a unit representative of a line
in the support. Its stationary measure charges no proper
projective subspace. Otherwise take the least dimension with
a subspace of positive mass and, at that dimension, all the
subspaces of maximum mass. The maximum is attained by compactness,
and different maximizers meet in sets of measure zero. These
finitely many spaces are permuted by inverse images under each
generator, contradicting strong irreducibility.

By the triangle inequality $|h|\le P|h|$. Equality holds on the
support by stationarity, and coupling makes $|h|$ constant
there, by uniform approximation with Lipschitz functions. Normalize
it to one. For every word write $D_v=M_v/w_v$.
Equality in the triangle inequality gives
\begin{equation}\label{bar:eq:cob}
       e^{\ii\xi\log\|xD_v\|}h(xD_v)=h(x)
\end{equation}
with projective arguments of $h$. Choose a proximal product $T$
of these matrices with dominant eigenvalue $\theta$, unit
attracting vector $z$ and functional $\ell$ such that
$x(T/\theta)^n\to\ell(x)z$. The line of $z$ lies in the
support by invariance and nonconcentration. Hence
$e^{\ii\xi\log|\theta|}=1$. Iteration gives
$h(x)=e^{\ii\xi\log|\ell(x)|}h(z)$ whenever $\ell(x)\ne0$.
By \eqref{bar:eq:cob},
\[
            |\ell(xD_v)|/|\ell(x)|\in\exp((2\pi/\xi)\Z)
\]
almost everywhere. This would cover full stationary mass by
countably many hyperplanes unless $x\mapsto\ell(xD_v)$ were
proportional to $\ell$. This conclusion for all generators is
impossible. If $\sigma^2=0$, every martingale increment is zero
on the support and $h=e^{\ii\xi\psi}$ satisfies \eqref{bar:eq:cob}
for all $\xi$. This proves strict positivity. For $r=d$ it
follows immediately from (ii), and $P_\xi$ has eigenvalue one
precisely when all $\xi\Delta_i$ are multiples of $2\pi$.

\section{Fourier estimates and the shortest axis}\label{bar:sec:fourier}

\subsection{Two bounds for the transition operator}

On every bounded frequency interval, \eqref{bar:eq:synchronize}
and the summable mean distances give
\begin{equation}\label{bar:eq:df}
 \|P_\xi^n h\|_\infty\le\|h\|_\infty,\qquad
 [P_\xi^n h]_\alpha
       \le C e^{-cn}[h]_\alpha+C|\xi|\|h\|_\infty .
\end{equation}
Here $[\ ]_\alpha$ is the H\"older seminorm. Indeed, couple
the terminal states for the first term. For the second term sum
the differences of the log stretches at successive states,
using that each one-step stretch is Lipschitz in logarithms.

Near zero the eigenvalue one of $P$ has a simple analytic
continuation $\beta(\xi)$, with
\begin{equation}\label{bar:eq:expansion}
                   \beta(\xi)=1-\sigma^2\xi^2/2+O(|\xi|^3).
\end{equation}
For clarity, $P_\xi$ is analytic in operator norm since there
are finitely many Lipschitz branches and bounded Lipschitz
increments. Integrating the resolvent on a small circle about
one gives an analytic projection of rank one for small complex
$\xi$, by continuity from $\xi=0$. The remaining powers decay
exponentially by integration on a circle inside the unit disk.
Consequently $P_\xi^n1(Q)$ is $\beta(\xi)^n$ times an analytic
factor equal to one at zero, up to an exponentially small
analytic error. The first two derivatives of its logarithm at
zero give $\ii\E_w Z_n$ and $-\Var_w Z_n$. Dividing by $n$
gives \eqref{bar:eq:expansion}. In particular,
\begin{equation}\label{bar:eq:interval}
   \sup_{Q,x}\Probw\{Z_n\in[x,x+s]\}
                       \le C(1+s)n^{-1/2}\qquad(s\ge0).
\end{equation}
For a unit interval translate a nonnegative integrable majorant
whose Fourier transform is supported in the above small
neighbourhood, for instance a large multiple of a squared
sinc function with small bandwidth. Integrate the resulting
bound $C\exp(-cn\xi^2)$ there and cover longer intervals.

We will later use a walk which waits with probability $1/2$
at every step. Under nonarithmeticity, for each $K<\infty$
\begin{equation}\label{bar:eq:lazy}
 \big\|((I+P_\xi)/2)^n\big\|_{C^\alpha\to C^\alpha}
             \le C_K\exp(-c_K n\xi^2),\qquad |\xi|\le K .
\end{equation}
Near zero use \eqref{bar:eq:expansion}. Away from zero, if
$1$ belonged to the spectrum of $P_\xi$ it would be a
boundary point by \eqref{bar:eq:df}. It would then have approximate
eigenvectors of norm one, by applying the resolvent at real
points decreasing to one and normalizing. For any fixed large
$n$, they also approximate eigenvectors of $P_\xi^n$. The
second estimate in \eqref{bar:eq:df} shows that their uniform
norms cannot tend to zero. A uniformly convergent subsequence
thus gives a nonzero continuous eigenfunction. It cannot vanish
on the stationary support since $|h|\le P^n|h|$.
Section~\ref{bar:sec:planes} excludes it. The spectrum of
$(I+P_\xi)/2$ therefore lies strictly inside the disk. For
a fixed such $\xi$ a power has norm less than one, locally
uniformly by continuity. A finite cover gives \eqref{bar:eq:lazy}.

\subsection{The location of the stopping time}

We need the following estimate only for the ordinary metric,
even though later maximal estimates use stretched balls.

\begin{lem}\label{bar:lem:clock}
Uniformly in the initial plane, for every $p>0$,
\[
 \Probw\{|T_{\omega|n}-n\chi|>n^{3/4}\}\le C_p n^{-p},
 \qquad
 \Probw\{|m^I(u)-u/\chi|>u^{3/4}\}\le C_p u^{-p}.
\]
The thresholds can be multiplied by any fixed positive constant.
\end{lem}
\begin{proof}
Each of the first $r$ singular values of $QA_v$ is bounded
above by the corresponding one of $A_v$. The sum of the log
losses has the exponential tail \eqref{bar:eq:loss}, so it remains
to treat $\log\Pi_r-\log\Pi_{r-1}$ for the full product, where
$\Pi_0=1$. For $\Pi_r$ one can already use \eqref{bar:eq:azuma},
\eqref{bar:eq:loss} and the bounded independent letter costs.
We include a general argument for a finite list of invertible
matrices, since there is no hypothesis on the preceding exterior
power.

For a strongly irreducible action with an exponential moment
of the log norms and inverse log norms, the norm of a product
raised to a fixed integer power is comparable, with constants
independent of the product, to the norm on a strongly irreducible
proximal subquotient of an exterior power
\cite[Lemma~4.13]{BQ}. In this representation the norm cocycle
is centreable \cite[Proposition~4.9]{BQ}. Thus its centred
log stretch from each unit vector is a martingale up to a
bounded correction. In dimension one use independence directly.
The conditional exponential moments of the absolute martingale
differences are uniformly bounded at some positive parameter.
Taylor expansion gives a conditional moment generating function
at most $e^{Ct^2}$ for small $|t|$. Iterating and testing a
fixed orthonormal basis bounds deviations of the log norm from
its linear rate by
\[
                      C\exp[-c\min(x^2/n,x)]
\]
at distance $x$, increasing $C$ for bounded shifts.

Now take an irreducible action of the given finite list.
Choose a finite orbit of nonzero subspaces of least possible
dimension. Their sum is the whole space. The words returning
a given member to itself act strongly irreducibly on it.
Otherwise take a finite permuted family of lower-dimensional
nonzero subspaces there. Its images under all words are still
finite, since for each possible target member one can append
a fixed invertible word returning it to the starting member.
This contradicts minimality. The return times in this finite
irreducible chain have exponential tails. Successive return
products on the starting subspace are iid, and their log
norms and log inverse norms have exponential moments. For
time $n$ use $\lfloor n/\E\tau\rfloor$ such products, where
$\tau$ is the first return time. Their total time differs from
$n$ by more than $x$ with the same type of exponential bound.
Comparing the two products costs at most a constant per extra
letter in log norm. All members give the same rate, by first
hitting one fixed member, with exponentially tailed time, and
using the independent continuation. Taking the maximum over
the spanning family changes the log norm by a bounded amount.

Finally triangularize along an invariant composition series.
Each diagonal block is irreducible. For a product of length
$n$, outside a set of probability $C n^2 e^{-c n^{1/3}}$,
all diagonal products on all subintervals have log norms
within $n^{2/3}$ of their respective linear rates. A term
of the block expansion jumps between different blocks only
a bounded number of times. There are polynomially many terms,
and individual off-diagonal factors are bounded. The largest
diagonal rate times $n$, plus $O(n^{2/3})$, is therefore an
upper bound for the full log norm. A diagonal block gives the
matching lower bound. This also identifies the rate with the
top exponent. Applying the estimate in the two representations
gives the first claim. The second follows by testing the clock
at the two deterministic endpoints and using monotonicity.
\end{proof}

\section{Survival, endpoints and occupation}\label{bar:sec:survival}

In this section use $x>0$ for the starting height,
$Y_k=x+Z_k$, $\tau=\tau_x$, $X_k=x+M_k=Y_k+\psi(Q_k)$.
All estimates are uniform in the initial plane. We give the
walk argument since both the dependence on $x$ and the behaviour
within a bounded distance of the boundary matter below.

\subsection{Potentials stopped at the first bad letter}

\begin{lem}\label{bar:lem:occupation}
For $n\ge0$, $0<\theta\le1$ and $0\le u\le z$,
\begin{align}
 \Probw\{\tau>n\}&\le C(1+x)(n+1)^{-1/2},             \label{bar:eq:survival}\\
 \E_w\sum_{k<\tau} e^{-\theta Y_k}
  &\le C\theta^{-2}\min(1,\theta(1+x)),                \label{bar:eq:occupation}\\
 \E_w\sum_{k<\tau}\ind_{\{u\le Y_k\le z\}}
  &\le C(1+z-u)\min(1+x,1+z).                         \label{bar:eq:green}
\end{align}
\end{lem}

\begin{proof}
Write $D$ for a bound on $|\psi|$, $J$ for a bound on
the jumps of $X$. Use $P$ also for the transition on plane
and height. Choose a fixed $l$ such that the $l$-step
conditional variance of $X$ is everywhere at least $v>0$,
by Section~\ref{bar:sec:planes}. For a function $f$ of $X$, put
\[
 A=D+(l+1)J,\qquad U=\sum_{j=0}^{l-1}P^jf,\qquad
                       PU-U=P^lf-f .
\]
At a live state or just after killing, $X\ge-D-J$, so that
$U\le lF$ if $f\le F$ on $[-A,\infty)$. Summing the drift
up to $n\wedge\tau$ therefore costs at most $lF-U(Q,x)$.

For $f(X)=e^{-\theta X}$ take $F=e^{\theta A}$. The quadratic
lower bound for the exponential on $[-lJ,lJ]$ and centring
give $P^lf-f\ge c\theta^2 f$. Also
$f\ge F(1-\theta(X+A))$, hence
\[
 c\theta^2\E_w\sum_{k<n\wedge\tau} f(X_k)
       \le lF\min(1,\theta(X_0+A)).
\]
This proves \eqref{bar:eq:occupation}. Use the same tangent in the
sum. Since $X_{k\wedge\tau}+A\ge0$ is a martingale,
\[
 nc\theta^2\Probw\{\tau>n\}
                    \le (l+nc\theta^2)\theta(X_0+A).
\]
Take $\theta=n^{-1/2}$ for $n\ge1$.

For the last bound put $T=z+D+lJ$, $L=z-u+2(D+lJ)$,
\[
 q(s)=\max_{0\le a\le L}a(2s-a),\qquad f(X)=q(T-X).
\]
The function $q$ is convex, increasing, nonnegative,
$2L$-Lipschitz and equal to $s^2$ on $[0,L]$. The drift
$P^lf-f$ is nonnegative everywhere. When $u\le Y\le z$,
both the initial and all possible final arguments of $q$
lie in its quadratic range, so the drift is at least $v$.
Take $F=q(T+A)$. Jensen's inequality gives $U\ge lf(X_0)$,
so the cost is at most $2lL\min(X_0+A,T+A)$. Let $n$ tend
to infinity.
\end{proof}

\subsection{A time correction at the boundary}

\begin{lem}\label{bar:lem:survival}
There is a nonnegative Borel function $V(Q,x)$, nondecreasing
in $x$ and set to zero for $x\le0$, such that for $x>0$
\begin{equation}\label{bar:eq:V}
 V(Q,x)=\sum_i w_i V(Q_i,x+\Delta_i(Q))=x+O(1).
\end{equation}
For $n\ge1$ and $z\ge0$,
\begin{align}
 \Probw\{\tau>n,\ Y_n\in[z,z+1]\}
       &\le C(1+x)(1+z)n^{-3/2},                    \label{bar:eq:endpoint}\\
 \big|\sqrt n\,\Probw\{\tau>n\}-\kappa V(Q,x)\big|
       &\le C(1+x)n^{-1/2}\quad(0<x\le n^{1/4}).      \label{bar:eq:survivalrate}
\end{align}
\end{lem}

\begin{proof}
Write $a$ for the conditional variance of one martingale
increment. Since $a$ is H\"older with mean $\sigma^2$,
coupling gives a bounded solution $q$ of
\[
 q-Pq=a/\sigma^2-1 .
\]
Put $q_k=q(Q_k)$. Let $p_t$ be the centred Gaussian density
of variance $\sigma^2 t$. Consider the half-line heat kernel
and its integral
\[
 K_t(s,Z)=p_t(s-Z)-p_t(s+Z),\qquad
 g_t(s)=\int_0^\infty K_t(s,Z)\,\dd Z .
\]
For either function $f$, evaluated at $s=X_k+d$ with a constant
shift $d$, the error in one backwards step is
\[
 \mathcal D_k f_t
   =\E_w[f_{t+q_{k+1}}(X_{k+1}+d)\mid\omega|k]
                                  - f_{t+1+q_k}(s).
\]
For $t\ge 2\|q\|_\infty+2$, $s,Z\ge0$ in the first bound
and real $s$ in the second,
\begin{align}
 |\mathcal D_k K_t(\cdot,Z)|
    &\le Ct^{-2}\min(1,Z/\sqrt t)e^{-c(s-Z)^2/t}, \label{bar:eq:localheat}\\
 |\mathcal D_k g_t|&\le Ct^{-3/2}e^{-cs^2/t}.      \label{bar:eq:localg}
\end{align}
Indeed, expand to second order in space and first order in
time about $(s,t)$. The linear space term vanishes. The next
terms cancel by the equation for $q$ and
$\partial_t f=(\sigma^2/2)\partial_s^2 f$. The remainder
is bounded by a constant times the supremum of the third and
fourth space derivatives within bounded shifts of $(s,t)$.
Differentiating the Gaussian gives these estimates. For
$Z\le\sqrt t$ apply one more derivative in the difference
at $s-Z,s+Z$ for the factor $Z/\sqrt t$.

\emph{The endpoint.}
Fix a large $B$, to be chosen independently of $n,x,z$,
put $T=B^2$ and use the shift $d=2B$, $Z=z+2B$. We prove
by induction the bound
\[
 \Probw\{\tau>n,\ Y_n\in[z,z+B]\}
             \le L B (x+B)(z+B)n^{-3/2}.
\]
For $n\le2T$ this holds with an absolute $L$. For larger $n$
use $K_{n+T-k+q_k}(X_k+2B,Z)$ up to $\tau\wedge n$.
At a killing step $X_\tau$ is bounded, so the stopped value
is nonnegative. On the event to be estimated the final value
is at least $c/B$. The initial value is at most
$C(x+B)(z+B)n^{-3/2}$ by the Gaussian formula.

To sum \eqref{bar:eq:localheat}, take $t=T+n-k-1$ at step $k$.
For $k\le n/2$, \eqref{bar:eq:survival} bounds the sum of errors
by $C(1+x)(z+B)n^{-2}$. For $n/2<k<n$, the induction
hypothesis gives
\begin{align*}
 &\E_w[\ind_{\{\tau>k\}} e^{-c(Y_k-z)^2/t}]\\
 &\quad\le C L(x+B)n^{-3/2}
        \sum_{j\ge0} B(jB+B)e^{-c'(jB-z)^2/t}\\
 &\quad\le C' L(x+B)n^{-3/2}\sqrt t\,(Z+\sqrt t).
\end{align*}
Here $B\le\sqrt t$ and the last estimate follows by integrating
over the intervals of length $B$. Bounded shifts in the
exponential are harmless. Since
$(Z+\sqrt t)\min(1,Z/\sqrt t)\le 2Z$, the total contribution
of these steps is bounded by
\[
 C L(x+B)(z+B)n^{-3/2}\sum_{t\ge T}t^{-3/2}
                 \le (C'/B)L(x+B)(z+B)n^{-3/2}.
\]
All constants other than $L$ are independent of $B$ once
$B$ exceeds a fixed threshold. Thus it suffices to choose
$L\ge C_1+C_2 L/B$. Choose $B$ first and then $L$. This
proves \eqref{bar:eq:endpoint}.

\emph{Survival with its constant.}
By \eqref{bar:eq:survival}, $\tau$ is finite almost surely. Set
\[
  V(Q,x)=X_0-\E_w X_\tau
         =\lim_{n\to\infty}\E_w[Y_n\ind_{\{\tau>n\}}].
\]
The second equality follows by stopping the martingale and
using the bounded correction. It proves measurability,
nonnegativity and monotonicity. The first step and bounded
overshoot give \eqref{bar:eq:V}.

Use $g_{n+T-k+q_k}(X_k)$ up to $\tau\wedge n$, now without
a space shift. The sum of \eqref{bar:eq:localg} through $n/2$ is
$O((1+x)/n)$ by \eqref{bar:eq:survival}. On the second half use
\eqref{bar:eq:endpoint} and
$\sum_{j\ge0}(1+j)e^{-cj^2/t}\le Ct$. This gives the same
bound since $\sum_{t=T}^{T+n}t^{-1/2}\le C\sqrt n$.
On survival, replacing the terminal value by one costs
$O((1+x)n^{-3/2})$ in expectation by the same endpoint bound
and the Gaussian tail.

For $\tau\le n/2$ the value at killing differs from
$\kappa X_\tau/\sqrt n$ by at most $C(1+\tau)n^{-3/2}$
since $X_\tau$ is bounded. Use
$\E_w(\tau\wedge n)\le C(1+x)\sqrt n$. For $n/2<k\le n$,
killing at $k$ requires $Y_{k-1}$ bounded, so costs at most
$C(1+x)n^{-3/2}$ in probability. The stopped value then has
modulus at most $C(n-k+1)^{-1/2}$. These bounds and
\eqref{bar:eq:survival} show that the whole contribution from
killing equals $\kappa\E_w X_\tau/\sqrt n+O((1+x)/n)$.
Finally the initial value is
$\kappa X_0/\sqrt n+O((1+x)^3 n^{-3/2})$. This proves
\eqref{bar:eq:survivalrate}.
\end{proof}

For any fixed $a>0$ and $p\ge0$, summation over unit intervals
in \eqref{bar:eq:endpoint} and \eqref{bar:eq:green}, respectively,
gives
\begin{align}
 \E_w[\ind_{\{\tau>n\}}e^{-aY_n}(1+Y_n)^p]
  &\le C_{a,p}(1+x)(n+1)^{-3/2},                 \label{bar:eq:terminal}\\
 \sum_{n\ge0}\E_w[\ind_{\{\tau>n\}}e^{-aY_n}(1+Y_n)^p]
  &\le C_{a,p}.                                 \label{bar:eq:total}
\end{align}
In the second estimate the initial height has disappeared.

\subsection{Singularity from stationarity alone}

The argument for singularity does not require compact support
in full rank. The following variant also dispenses with
contractivity.

\begin{cor}\label{bar:cor:stationary}
Let $\mu$ be any probability on $\R^d$ satisfying
$\mu=\sum_i w_i(S_i)_*\mu$, with positive weights and
invertible affine linear parts. If
\[
       \sum_i w_i\log\frac{|\det A_i|}{w_i}=0
          \quad\text{and}\quad |\det A_j|\ne w_j
                                    \quad\text{for some }j,
\]
then $\mu$ is singular with respect to volume.
\end{cor}
\begin{proof}
Choose a compact $K$ with $\mu(K)\ge 1-\varepsilon$.
Here $Z_k$ sums the independent log ratios displayed above.
Stop at the first failure at height $L$ or at $n$. Use only
the failure words through $n$ and let $E$ be the union of
their images of $K$. Since $|\det A_v|\le w_v e^{-L}$ there,
\[
           |E|\le e^{-L}|K|,\qquad
              \mu(E^c)\le\varepsilon+\Probw\{\tau_L>n\}.
\]
The second bound follows by expanding the stationarity identity
on the stopped partition. The increments are now independent,
centred and of positive variance. Thus \eqref{bar:eq:survival}
applies with zero correction. For fixed $\varepsilon$ first
choose $L$ and then $n$ to make both bounds small. Every
measure dominated by both $\mu$ and volume has mass zero.
\end{proof}

\section{A translation estimate with two gains}\label{bar:sec:pairs}

Let $\lambda_0$ be a non-atomic finite measure on addresses,
independent of $b$. We measure its concentration on cylinders
by
\[
       E_k(\lambda_0)=\sum_{|v|=k}
                         \frac{\lambda_0[v]^2}{J_Q(v)} .
\]
Let $\varphi$ be an even, nonnegative smooth probability
density supported in the unit ball. Set
$\varphi_h(y)=h^{-r}\varphi(y/h)$ and
$\mathcal R_h=I-\varphi_h*$.
Densities below are in the output variable $y$.
Convolution with a point mass at zero means no averaging.

\begin{lem}\label{bar:lem:pairs}
Let $g$ denote the density of the image of $\lambda_0$ under
$Q\pi_b$, optionally averaged by $K_{B,u}$. In the averaged
case set
\[
       a_v=\min(1,\exp(u-T_v^B)),
\]
and otherwise take $a_v=1$. Then
\begin{align}
 \|g\|_{L^2(b,y)}^2
   &\le C\sum_v a_v\frac{\lambda_0[v]^2}{J_Q(v)}, \label{bar:eq:pair}\\
 \|\mathcal R_h g\|_{L^2(b,y)}^2
   &\le C\sum_v\min(a_v,h e^{C_0|v|})
                          \frac{\lambda_0[v]^2}{J_Q(v)}.
                                                            \label{bar:eq:high}
\end{align}
Sums include the empty word. Finiteness of the first bound
ensures existence of the density for almost every $b$.
For a mixed inner product between two such positive measures
one may use either averaging gain and the product of the
two cylinder masses in \eqref{bar:eq:pair}.
\end{lem}

\begin{proof}
Use a nonnegative smooth cut-off on the translation space
dominating the normalized cube density. Consider a pair of
addresses whose exact common prefix is $v$. The difference
of their projections is the linear function
\begin{equation}\label{bar:eq:pairmap}
                         QA_v D b
\end{equation}
where $D b$ is the difference of two codings beginning with
different letters $i,j$. The singular values of $D$ are bounded
above and below by positive constants. Indeed change $b_i,b_j$
by $z,-z$. The resulting change in $D b$ differs from $2z$
by at most $2\lambda |z|/(1-\lambda)$, strictly less than
$2|z|$ for $z\ne0$. This is the only use of $\lambda<1/2$.
All conclusions hold for $\lambda<1$ if the first-difference
maps $D$ have a uniform positive least singular value.

The pushforward of the cut-off by \eqref{bar:eq:pairmap} has a
density bounded by $C/J_Q(v)$ with Lipschitz constant at most
$C e^{C_0|v|}/J_Q(v)$. Integrate in singular coordinates over
a fixed bounded region and use the minimum one-step stretch.
In coordinates multiplied by $B$ the density is at most
$C/(|\det B|J_Q(v))$. Its support lies in a slab of width
$C\sigma_r(BQA_v)$ perpendicular to a shortest output axis.
Averaging by even one ball of radius $e^{-u}$ in these
coordinates reduces the bound by a factor at most $C a_v$.
This estimate holds at every translate of the ball, irrespective
of the other kernel. Returning to the original coordinates
cancels $|\det B|$.

First convolve outputs with another smooth probability density
of arbitrarily small radius. By Fubini their integrated inner
product is the integral over address pairs of the density just
estimated, tested against the convolution of the two averaging
kernels, including the extra smoothing and a reflection.
For the second line insert two additional signed factors
$\delta_0-\varphi_h\,\dd y$. One cancellation applied to the
Lipschitz bound saves the factor $h e^{C_0|v|}$.
Estimating both by total variation retains the slab bound.
The diagonal is null and pairs with common prefix exactly
$v$ have mass at most the product of the cylinder masses.
Sum, and pass to the limit by weak $L^2$ compactness and
lower semicontinuity. Joint absolute continuity identifies the
fibre densities by disintegration. For the mixed bound use
Fatou at Lebesgue points of both densities.
\end{proof}

The proof permits different averaging kernels on disjoint
classes of addresses, fixed independently of $b$. Then charge
each pair using its own kernels before summation. In particular,
if the first address has already reached $m=m^B(u)$ by the
end of the common prefix, the factor from that side is at most
\begin{equation}\label{bar:eq:after}
                         e^{-a_0(|v|-m)} .
\end{equation}
We will also use the elementary low frequency comparison
\begin{equation}\label{bar:eq:prefix}
       \|\varphi_h*(g-g')\|_\infty
     \le C h^{-r-1}(\lambda^k+\delta)
                              \|\lambda_0\|
\end{equation}
if the two address measures have the same masses on words of
length $k$ and each averaging kernel has radius at most $\delta$.
Here $\|\lambda_0\|$ denotes total mass. Couple inside each
cylinder and use the gradient bound. The estimate is valid for
measures as well as for densities. For an inequality between
cylinder masses the same proof gives the corresponding one-sided
comparison, with the mass of the smaller measure on the right.

\enlargethispage{9pt}
\subsection{After the stopping time}

Write $Z_j^R$ for the walk started at a row space $R$ from
height zero. Fix $0<a<a_0$. After any stopping prefix $v$
we may retain just the continuations satisfying
\begin{equation}\label{bar:eq:tail}
              -Z_j^{Q_v}\le D+aj\qquad(j\ge1)
\end{equation}
for some $D\ge0$. Under a fresh $w$ tail the discarded
probability is at most $Ce^{-cD}$ by \eqref{bar:eq:azuma} and
summation. For an allowed extension $z$ of length $j$,
\[
        w_z/J_{Q_v}(z)\le e^{D+aj}.
\]
Suppose a component of mass $p_v$ at $v$ continues by this
restricted law, without renormalizing, and $T_v^B\ge u$.
For pairs in this component the part of \eqref{bar:eq:pair}
at and after $v$ is bounded by
\begin{equation}\label{bar:eq:future}
       C \frac{p_v^2}{J_Q(v)} e^D .
\end{equation}
Indeed for each extension use the ratio bound for one factor
of its probability and sum the other probabilities. The cost
at extra length $j$ decays as $e^{-(a_0-a)j}$. The same
argument applies if $T_v^B\ge u-C'$ with a changed constant.
This calculation avoids any integrability assumption on the
unrestricted density after magnifying a long word.

\division{read}{Reading a prefix}{Reading a prefix at finite resolution}
With the point sampled by its own law, two independent
addresses compatible with one reading disclose how many letters
are recoverable. We state the resulting limit experiment and
identify the part of the path that is visible.

\section{How much of an address can be read?}\label{rd:sec:question}

Consider again \eqref{bar:eq:example}. Someone chooses a long
address and reveals the cell of a fine grid containing the point.
Which part of the address can we reconstruct? At the critical
probabilities the conditional entropy per letter tends to zero
at the natural resolution. This might suggest that almost all
the initial letters can be read without a single error. In fact
the fraction that can be read in this sense has a nondegenerate
distribution. A different question is how well the probabilities
themselves can be inferred. For one change of bias, a fraction
$\pi/4$ of the information in the corresponding number of
letters remains. For another, the fraction is $1/2$.

Use the assumptions and notation of Section~\ref{bar:sec:results},
in either rank regime, with no arithmetic restriction.
We work under the critical product law on addresses.
Write $X=Q\pi_b(\omega)$ and put
\[
 n=n(u)=\lfloor u/\chi\rfloor,\qquad h=e^{-u},
 \qquad L=L(u)=m^I(u).
\]
The letter $L$ here denotes a stopping time. The observation
$O_u$ is either
\begin{enumerate}[label=(\roman*)]
\item $X+hE$, where $E$ is independent and uniform on the unit ball,
or
\item the index of the cell containing $X$ in a grid of half-open
cubes of side $h$.
\end{enumerate}
Write $\mathsf P_u$ for the conditional law of the address
given the observation. The grid may be translated and rotated,
even differently at each resolution. Choices are deterministic
once the system and scale have been specified. Start with a fixed initial frame and a fixed critical law.
The conclusions hold outside one null set for both instruments,
uniformly in the grids as $u\to\infty$.
Theorem~\ref{rd:th:common} will allow all critical rows at
this frame.

Let $W$ be standard Brownian motion on $[0,1]$. Define
\begin{equation}\label{rd:eq:minima}
 m_n=-\min_{j\le n}\frac{Z_j}{\sigma\sqrt n},\quad
 s_n=\frac1n\min\{j\le n: Z_j=-\sigma\sqrt n\,m_n\},\quad
 m=-\min W,\quad s=\arg\min W.
\end{equation}
Time zero is included. The minimum of $W$ is almost surely unique.
The time $s$ has density $1/(\pi\sqrt{x(1-x)})$ on $(0,1)$.

\begin{thm}\label{rd:th:prefix}
For almost every $b$, if $\omega'$ is an independent second draw
given $O_u$, the length $D_u$ of the common prefix satisfies
\[
                   D_u/n-s_n\longrightarrow0
                          \quad\text{in probability}.
\]
In particular $D_u/n$ has the arcsine limit. For $0<t<1$ the
best probability of guessing the \emph{whole} first
$\lfloor nt\rfloor$ letters from the observation tends to
$1-(2/\pi)\arcsin\sqrt t$.

There is also a limit for the conditional information.
For $0\le t\le1$ set $k=\lfloor t L\rfloor$ and write
\[
                 I_u(t)=-\log\mathsf P_u[\omega|k].
\]
Here the random length is evaluated on the original address.
Jointly with the linearly interpolated walk $Z_{\lfloor n\cdot\rfloor}
/(\sigma\sqrt n)$, in the uniform topology after interpolation,
\begin{equation}\label{rd:eq:profile}
 \frac{I_u(t)}{\sigma\sqrt n}\ \Longrightarrow\
          \min_{t\le v\le1}W(v)-\min_{0\le v\le1}W(v).
\end{equation}
The convergence of expectations is uniform in $t$, with limit
$\sqrt{2/\pi}\,(1-\sqrt{1-t})$. For each fixed $t<1$ one may
use $\lfloor tn\rfloor$ in place of $\lfloor t L\rfloor$.
In particular the conditional entropy of the stopped word is
asymptotic to $\sigma\sqrt{2n/\pi}$.
\end{thm}

At $t=1$ it matters that the word has been stopped by its
shortest axis. At intermediate $t$ the random prefix need
not be a stopped word. The formula then evaluates probabilities
of ordinary cylinders and does not assert an entropy identity
for a random length given separately.

\section{What the last excursion conceals}\label{rd:sec:score}

A tangent to the letter law will mean a vector $g(P,i)\in\R^q$,
H\"older in the current row space $P$, with
$\sum_i w_i g(P,i)=0$. It is bounded, since the state space is
compact. The usual bias parameters have $g(P,i)=g(i)$.
One further example is the scalar martingale increment
\begin{equation}\label{rd:eq:xi}
             \xi(P,i)=\Delta_i(P)+\psi(P_i)-\psi(P).
\end{equation}
It equals $\Delta_i$ in full rank. Use stationary averaging
over $P\sim\zeta$ and $i\sim w$, independently, to put
\[
 I=\E_{\zeta,w} gg^{\mathsf T},\qquad
 a=\sigma^{-1}\E_{\zeta,w} g\xi,\qquad
 V=I-aa^{\mathsf T}.
\]
Thus $V$ is the second moment matrix of $g-a\xi/\sigma$.
Write $S_j$ for the sum of $g$ over the first $j$ steps,
starting at $Q$. Define
\[
 U_j=S_j-a(M_j-M_0)/\sigma,\quad
 k_n=ns_n,\quad A_n=U_{k_n}/\sqrt n,\qquad
 B_n=A_n-a m_n .
\]
The letter $U$ here denotes the martingale orthogonal to
the volume fluctuation in the limiting covariance. Let
$U(t)$ be a Brownian motion of covariance $V$, independent of
$W$, and put $B=U(s)-a m$. Write $R$ for a standard Rayleigh
variable, $\PP(R>x)=e^{-x^2/2}$ for $x\ge0$, and $N$ for an
independent centred normal vector of covariance $V$. Neither
$I$ nor $V$ need be invertible.

\begin{thm}\label{rd:th:posterior}
For almost every $b$, the triple $(m_n,s_n,A_n)$ differs in
every finite $L^p$ norm from its conditional mean given $O_u$,
by a quantity tending to zero. It converges in distribution
to $(m,s,U(s))$. For every continuous $f$ on the vector space
of the scores, with $|f(x)|\le C e^{C|x|}$,
\begin{equation}\label{rd:eq:posterior}
 \E[f(S_n/\sqrt n)\mid O_u]-
 \E_{R,N} f\left(B_n+\sqrt{1-s_n}\,(aR+N)\right)
                  \longrightarrow0
\end{equation}
in every finite $L^p$ norm. In the second term only the two
new variables are integrated. The same conclusion holds with
$S_{\lfloor cn\rfloor}$ for fixed $c>1$ if an independent
centred normal of covariance $(c-1)I$ is added inside $f$.
\end{thm}

At $g=\xi/\sigma$ the law on the right is just
$-m_n+\sqrt{1-s_n}\,R$. Its Brownian counterpart is the
endpoint given the minimum and its time, by the usual
Brownian path decomposition, with the sign chosen for a
minimum. See also Riedel \cite[Section~5]{Riedel} for Brownian
conditioning and Grama, Lauvergnat and Le Page
\cite[Theorem~2.5]{GLL} for the Rayleigh limit under survival.
The issue in \eqref{rd:eq:posterior} is conditioning on a
spatial reading, which contains many more bits than a record
and a time. The comparison is on tests. Even at fixed $n$
a discrete endpoint law can have total variation distance one
from the continuous law on the right.

\subsection{Changing the letter probabilities}

Use parameter $\theta\in\R^q$ and replace $w_i$ at state $P$ by
\begin{equation}\label{rd:eq:tilt}
 w_i^\theta(P)=
 \frac{w_i\exp(\theta^{\mathsf T}g(P,i))}
      {\sum_j w_j\exp(\theta^{\mathsf T}g(P,j))}.
\end{equation}
The starting frame, affine maps and observation are unchanged.
Let $\mathsf L_u(z)$ denote the likelihood ratio on the
observation at $\theta=z/\sqrt n$ against $\theta=0$. Let
$\mathcal I_u$ be its Fisher information matrix at zero
\emph{in the original parameter} $\theta$. Set
$\Psi(x)=\E e^{xR}$ and $c_R=\sqrt{\pi/2}$.

\begin{thm}\label{rd:th:information}
Under the preceding assumptions, for almost every $b$,
uniformly for $z$ in compact subsets, the difference between
$\mathsf L_u(z)$ and
\begin{equation}\label{rd:eq:limitlr}
 \exp\!\left(z^{\mathsf T}B_n-\tfrac12 z^{\mathsf T}Iz
                   +\tfrac12(1-s_n)z^{\mathsf T}Vz\right)
                  \Psi\!\left(\sqrt{1-s_n}\,z^{\mathsf T}a\right)
\end{equation}
tends to zero in every finite $L^p$ norm at zero. The score
divided by $\sqrt n$ differs by $o_{L^2}(1)$ from
$B_n+c_R\sqrt{1-s_n}\,a$. In particular
\begin{equation}\label{rd:eq:fisher}
               \lim_{u\to\infty}\mathcal I_u/n
                 =\tfrac12 I+(\pi/4-1/2)\,aa^{\mathsf T}.
\end{equation}
On every compact set of local parameters the observation and
the experiment with base law $(m,s,U(s))$ and likelihood
\eqref{rd:eq:limitlr} with $B,s$ in place of $B_n,s_n$
can simulate one another with vanishing total variation error.
The randomizations do not depend on $z$.
\end{thm}

For ordinary independent bias parameters the vector $\sigma a$
is the derivative at zero of
$H(w^\theta)+\Lambda_r(w^\theta)$.
Indeed $\Lambda_r$ is the stationary average of the one-step
log volume, by \eqref{bar:eq:loss}. One can add
$\psi(P_i)-\psi(P)$ inside this average. The resulting
critical mean of $\xi$ is zero at \emph{each} $P$, so only
the change of the row contributes at first order. More
explicitly, the change in the entropy term on using the
old costs $-\log w_i$ is a relative entropy of order
$O(|\theta|^2)$. The stationary laws converge by compactness
and uniqueness at zero. This proves the derivative identity
without differentiating them.

\begin{cor}\label{rd:cor:strict}
For an independent change of bias, every nonzero tangent along
the entropy threshold retains one half of its information to
first order. In full rank the normal direction $g=\Delta$
retains $\pi/4$. In a proper projection the maximum fraction
over all nonzero independent bias directions is strictly less
than $\pi/4$. The state-dependent choice $g=\xi$ still
attains $\pi/4$.
\end{cor}
\begin{proof}
Put $d_i=\int\xi(P,i)\,\dd\zeta(P)$. This is a mean-zero
letter function. For scalar $g(i)$ the extra term above
one half in the fraction retained is
\[
 (\pi/4-1/2)\,\frac{\langle g,d\rangle_w^2}
                           {\sigma^2\|g\|_w^2}.
\]
The maximum is $(\pi/4-1/2)\|d\|_w^2/\sigma^2$, also when
$d=0$. Equality $\|d\|_w^2=\sigma^2$ requires
$\xi(P,i)=d_i$ for every $i$ on the stationary support,
by continuity and the vanishing sum of variances.
In proper rank, rescale each exterior matrix in the proof
of \eqref{bar:eq:cob} by the additional factor $e^{-d_i}$.
The corrected log stretch is then zero on that support.
The same identity \eqref{bar:eq:cob} holds there for
$h=e^{\ii\psi}$ and frequency one. The proof following that
identity uses only positive rescalings of the generators,
so gives the same contradiction to strong irreducibility.
In full rank $\xi=\Delta$. For $g=\xi$ one has
$I=\sigma^2=a^2$ in both cases. The claims follow from
\eqref{rd:eq:fisher}.
\end{proof}

For \eqref{bar:eq:example} one may take any nonzero mean-zero
three-vector orthogonal to $\Delta$ in $L^2(w)$ to get the
lower fraction.

\section{A comparison on all prefix lengths}\label{rd:sec:twins}

\subsection{The walk and the clock}

The linear interpolation of $(Z_j/\sigma,U_j)/\sqrt n$
converges on every bounded time interval to $(W,U)$, uniformly
in the initial state in the sense of weak convergence.
Here and below these processes can be continued beyond time one.
For a short proof, consider the bounded martingale differences
$(\xi/\sigma,g-a\xi/\sigma)$. The conditional covariance entries
are H\"older. By the coupling in \eqref{bar:eq:synchronize},
on decreasing the exponent if necessary, each centred entry
has a bounded Poisson solution. Its partial sums are a bounded
term plus a martingale with bounded differences. Thus on a
bounded time interval, after division by $n$, the predictable
covariance converges uniformly in probability to the linear
clock with rates $1,V$ and zero cross term.

For completeness, test the scaled increments by a deterministic
step function of time with vector values. Each conditional
characteristic function is one minus half the corresponding
conditional variance, with error $O(n^{-3/2})$. The exponential
of the imaginary partial sum divided by the successive product
of these conditional characteristic functions is a bounded
complex martingale of mean one. The product converges in
probability to the prescribed deterministic Gaussian factor.
This proves finite dimensional convergence. Bounded differences
give a fourth moment bound $Cj^2$ on sums of $j$ consecutive
steps, hence tightness by interpolation. The bounded correction
to $Z$ is immaterial. We will also use the resulting uniform
Gaussian tail bound for the scaled maxima, which follows
directly from the exponential martingale inequality.

By Lemma~\ref{bar:lem:clock} the clock $L$ differs from $n$
by at most $C u^{3/4}$ except on an event of arbitrarily small
polynomial probability. Replacing $n$ by any deterministic
integer $n'\sim n$ or by $L$ in a rescaled minimum, its time,
or the rescaled sums at that time changes the variables by
$o(1)$ in probability. Indeed the limiting path is continuous
and has a unique minimum. Gaussian bounds and $L\asymp n$
also give the comparison in all finite moments.

\subsection{Prefix masses}

We give estimates uniform over the instruments. Given $\omega$,
let $p_j$ be the probability of its prefix of length $j$
under the posterior. Let $b_j$ denote the joint density at
the reading of that prefix and the observation, so $p_j=b_j/b_0$.
Use Lebesgue measure on outputs for the ball, and assign mass
$h^r$ to each grid index. The density $b_j$ includes the
probability of the prefix.

\begin{lem}\label{rd:lem:prefix}
For almost every translation list and every fixed $D>0$, outside
an event of probability $O_{b,D}(n^{-D})$ under sampling of the
address and noise, simultaneously for $0\le j\le L$,
\begin{align}
 \log b_j&=-\min_{j\le i\le L}Z_i+O_{b,D}(\log n),
                                           \label{rd:eq:numerator}\\
 b_0-b_j&\le n^{C_D}\exp(-\min_{0\le i<j}Z_i)
                                      \quad(j\ge1). \label{rd:eq:outside}
\end{align}
The bounds on the probabilities are uniform. The exceptional
events on the sample space may vary with the observation.
\end{lem}

\begin{proof}
First take the upper bounds. At first disagreement just after
a prefix $v$ of length $i$, the other point must be within
$C h$ of $X$, for a fixed dimensional $C$. Its contribution
is bounded by $C h^{-r}$ times the mass of such addresses.
For fixed $\omega$, the translation average of this last
bound is at most
\begin{equation}\label{rd:eq:upperpair}
 C e^{-Z_i}\min(1,e^{u-T_v}).
\end{equation}
Indeed in the linear first-difference map \eqref{bar:eq:pairmap}
the remaining coordinates have bounded density on a bounded
set. In each singular coordinate one pays at most a constant
times the minimum of one and $h$ divided by its stretch.
Using just the gain in the last coordinate gives the formula.
It bounds a single majorant for all grids and all noise samples.

Group all real $u$ with $l\le u<l+1$ for an integer $l$, using
the larger radius at $l$ and the normalization at $l+1$.
Use Markov's inequality at each $i$ up to $C_0 l$, and for
the remaining sum use the deterministic bound
$C e^{r(l+1)}(\max_i w_i)^{\lfloor C_0 l\rfloor}$, exponentially
small for $C_0$ large. For $i\ge L$, the bound
\eqref{bar:eq:tail} starting at $L$ with height $C_D\log l$
and $a<a_0$ absorbs the remaining growth in $e^{-Z_i}$.
There are only boundedly many possible crossing times as $u$
varies in this interval, since the clock increments are bounded
below. The tail restriction may be made at the first such time,
or at each of these successive times. Thus the joint error
probability can be made $O(l^{-D-3})$. Fubini and summation
give the stated bounds at a fixed typical $b$.
In particular, the large sum over first disagreements starts
at $j$ for $b_j$, and stops just before $j$ for $b_0-b_j$.

For the lower bound condition on a prefix $v$ of length
$i\le L$. Its projected support lies in a translate of a
fixed multiple of the ellipsoid of $QA_v$. Every axis is at
least $e^{-a_1}h$ before taking this multiple, by the overshoot
bound. Thus it meets at most $C_b J_Q(v)h^{-r}$ grid cells,
and its $h$-neighbourhood has volume at most $C_b J_Q(v)$.
In either case the reference measure of the possible readings
is at most $C_b J_Q(v)$. The part where the joint density is
below $n^{-D-2} w_v/J_Q(v)$ contributes at most
$C_b n^{-D-2} w_v$ in probability. The restriction $i\le L$
is known at $v$. Sum first in $v$, then in $i\le Cn$.
Use $b_j\ge b_i$ for every $i\ge j$ to obtain the lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rd:th:prefix}]
Subtract \eqref{rd:eq:numerator} at zero and at $j$. The
information is within $O(\log n)$ of
$\min_{j\le i\le L} Z_i-\min_{i\le L} Z_i$.
Taking interval minima is continuous in the uniform norm.
This proves \eqref{rd:eq:profile}. To pass to expectations,
the rescaled walk maxima have bounded moments of every order.
For the exceptional set, the probability that \emph{any}
sampled prefix of length at most $C n$ has posterior below
$e^{-v}$ is bounded by $C n |\cA|^{\lceil Cn\rceil}e^{-v}$,
by summing conditionally on the observation. Hence the largest
information in this range has $L^2$ norm $O(n)$ before rescaling.
The exceptional set costs $o(1)$ by Cauchy--Schwarz. The same
argument works with deterministic length $\lfloor nt\rfloor$
for $t<1$, since $L$ exceeds it with overwhelming probability.
The mean formula follows by independent increments and reflection.
The stopped word determines its own length, giving the entropy
assertion.

For a fixed $0<t<1$, the conditional probability
$\PP(D_u\ge\lfloor nt\rfloor\mid\omega,O_u)$ is precisely
$p_{\lfloor nt\rfloor}$. If the minimum comes after $t$ in
the Brownian limit, the minimum before $t$ is strictly higher.
The upper bound \eqref{rd:eq:outside} divided by the lower
bound on $b_0$ then forces $p_{\lfloor nt\rfloor}$ to tend
to one. If it comes before $t$, \eqref{rd:eq:numerator}
forces this probability to tend to zero. More explicitly,
the two minima on either side of $t$, measured down from
$W(t)$, have the laws of independent half normals with scale
parameters $\sqrt t$ and $\sqrt{1-t}$, by time reversal of
increments and reflection. They tie with probability zero.
Applying this at all rational cuts also proves uniqueness,
and the angle of a standard planar normal gives the arcsine law.
One can therefore exclude a gap less than $\epsilon$ between
the two rescaled minima, pass to the limit and then send
$\epsilon$ to zero. This proves
\[
       p_{\lfloor nt\rfloor}-\ind_{\{s_n>t\}}\to0
                                      \quad\text{in }L^1 .
\]
Testing a finite mesh proves the assertion on $D_u$.
For clarity there is a finite bound behind optimal guessing.
Put $G=\{s_n>t\}$, $P=p_{\lfloor nt\rfloor}$ and
$\epsilon=\E |P-\ind_G|$. The optimal success probability
$q$ satisfies
\[
                \PP(G)-\epsilon\le q\le \PP(G)+\sqrt\epsilon.
\]
A posterior draw gives the lower bound. For a particular
guess, condition on the reading and let $d$ be the probability
that it is right but $G$ fails. On this event the posterior
of the sampled prefix is at least $d$. Hence $\E d^2\le\epsilon$,
and the upper bound follows. This proves optimality.
\end{proof}

\begin{cor}\label{rd:cor:seen}
For the triple $(m_n,s_n,A_n)$ the first two claims of
Theorem~\ref{rd:th:posterior} hold.
\end{cor}
\begin{proof}
On two posterior draws the common length is within $o(n)$
in probability of \emph{both} times of minimum, by exchangeability.
Up to this length their sums agree. Tightness of the two
rescaled paths and continuity of the limits give agreement of
the triples up to $o(1)$ in probability. Maximal bounds give
the same conclusion in every finite moment. Conditional Jensen
applied to the second draw proves the comparison with the
conditional mean. Convergence in law follows from the joint
invariance principle. This argument also applies to a continuous
function of the triple of at most exponential growth.
\end{proof}

Agreement before the minimum gives a lower bound for what can
be read. To see that no further information about the normalized
terminal sums remains, we will compare two signed spatial laws.
In this comparison it is important to allow \emph{every} bounded
test of the reading, including tests chosen after the translations.

\division{surviving}{The unobserved part of the walk}{The unobserved part of the walk}
Beyond the last minimum, a continuation statistic may depend
on many letters. We show that a bounded spatial test sees only
the average of that statistic under survival. The bounded error
in the overshoot will allow all last minima to be treated together.

\section{A surviving segment with extra coordinates}\label{rd:sec:rayleigh}

Continue the notation $Y_j=x+Z_j$, $\tau=\tau_x$
of Section~\ref{bar:sec:survival}. We need the Rayleigh law
with the other coordinates attached, uniformly even when the
initial height is allowed to grow. The following argument only
uses the upper bounds and the invariance principle already proved.

\begin{lem}\label{rd:lem:rayleigh}
Uniformly in the initial plane, $0<x\le N_0^{1/4}$, and
functions $f$ with $\|f\|_{\BL}\le1$,
\begin{multline}\label{rd:eq:rayleigh}
 \E_w\left[\ind_{\{\tau>N_0\}}
 f\left(\frac{Y_{N_0}}{\sigma\sqrt{N_0}},
                       \frac{U_{N_0}}{\sqrt{N_0}}\right)\right]\\
 =\PP_w(\tau>N_0)\,\E f(R,N)
                       +o\big((1+x)/\sqrt{N_0}\big).
\end{multline}
\end{lem}

\begin{proof}
Write $l=N_0$ temporarily. For $1\le j\le l$ the early
coordinates satisfy
\[
 \big\|\ind_{\{\tau>l\}}\max_{i\le j}|U_i|\big\|_2
                    \le C(1+x)^{1/2} j^{1/4}.
\]
Indeed break the path into the first step and the intervals
from $2^d$ to $2^{d+1}$. At the left end require survival.
Conditionally the squared maximal displacement has expectation
$O(2^d)$. Apply \eqref{bar:eq:survival} to the left end and
sum the square roots geometrically. Thus, on survival to $l$,
deleting any initial part of $U$ of length at most $\delta l$
costs at most $C\delta^{1/4}(1+x)/\sqrt l$ on our tests by
Cauchy--Schwarz.

For fixed $0<\delta<1/4$ stop at the first crossing up to
$\delta\sigma\sqrt l$ before killing. On survival to $l$
the probability cost of not crossing by $\lfloor\delta l\rfloor$
is bounded by
\[
 C(1+x)(1+\delta\sqrt l)^2(\delta l)^{-3/2}
\]
by summing \eqref{bar:eq:endpoint} at that time. The total
probability of crossing before killing is at most
$C(1+x)/(\delta\sqrt l)$, by stopping $Y_j+\psi(Q_j)$
shifted up by a fixed constant to remain nonnegative until
and including killing.

At a successful early crossing, start afresh at scaled height
$\delta+O(l^{-1/2})$ with remaining time fraction $v\in[1-\delta,1]$.
For fixed $\delta$, the joint invariance principle gives the
survival probability and the joint law on survival up to
$o(1)$, uniformly. Indeed the Brownian minimum has no atom
at the boundary, the limiting survival probability is bounded
away from zero for fixed $\delta$, and one can take subsequences
with $v$ converging. Conditional on survival the orthogonal
endpoint has law $\sqrt v N$ in this limit. The first coordinate
has density on $z>0$ proportional to
\[
    \exp(-(z-\delta)^2/(2v))-\exp(-(z+\delta)^2/(2v))
\]
by reflection. Dividing by its integral gives convergence in
$L^1$ to $z e^{-z^2/2}$ as $\delta\downarrow0$, uniformly in
these $v$, by Gaussian domination after division by $\delta$.
The two limiting coordinates are independent. The error $o(1)$
at fixed $\delta$ is paid against the crossing probability.
The subsequent error in replacing the conditional law is paid
against the probability of survival to $l$. Sending first $l$
to infinity and then $\delta$ to zero proves the claim.
\end{proof}

The use of unnormalized expectations here is convenient.
It permits us to sum over all possible starting points of
the final segment without a lower bound on the harmonic
function at any one of them.

\section{Conditioning on the spatial reading}\label{rd:sec:last}

\begin{proof}[Proof of Theorem~\ref{rd:th:posterior} for ball noise at integer $u$]
Fix $c\ge1$ and a bounded Lipschitz function $f$, both
temporarily. Let $N'$ be an independent centred normal of
covariance $(c-1)I$, zero for $c=1$, and write
\[
        H(v,t)=\E f(v+\sqrt{1-t}\,(aR+N)+N').
\]
We prove
\begin{equation}\label{rd:eq:tv}
 \sup_{|\phi|\le1}\left|
   \E\left[\phi(O_u)
   \{ f(S_{\lfloor cn\rfloor}/\sqrt n)-H(B_n,s_n)\}\right]\right|
                       \longrightarrow0
\end{equation}
for almost every $b$. Here $\phi$ ranges over Borel functions.
The supremum is the $L^1$ norm of the conditional expectation
of the expression in braces. By Corollary~\ref{rd:cor:seen},
$H(B_n,s_n)$ approaches its own conditional expectation.

\emph{Strips at the last record.}
Throughout this proof we can use
$n=\lceil u/\chi+u^{4/5}\rceil$ by the clock comparison and
tightness. This ensures $L\le n$ except at arbitrarily small
polynomial cost. Fix a number $d_*$ larger than the absolute
jump bound of $Z$. For $j\ge0$ stop at the first $k$ with
$Z_k\le-jd_*$, using $k=0$ for $j=0$. Take only stops
through $n$ whose continuation avoids $-(j+1)d_*$ up to
and including $n$, staying strictly above it. These pieces
partition the paths. Conditional on an entrance prefix $v$
of length $k$, this last restriction is survival for $l=n-k$
steps at the new row $Q_v$ from
\[
                 x=Z_k+(j+1)d_*\in(0,d_*].
\]
For fixed $j$ the sum of the $w_v$ over entrance prefixes
is at most one.

On the selected piece $Z_k$ is within $d_*$ of the overall
minimum. The invariance principle and uniqueness of the
limiting minimum show that $k/n-s_n\to0$ in probability.
Consequently $S_k/\sqrt n-B_n\to0$ in probability. We may
replace $H(B_n,s_n)$ by $H(S_k/\sqrt n,k/n)$ in \eqref{rd:eq:tv}.
Restrict to $j\le K\sqrt n$ and $k\le(1-\eta)n$ with $K$
large and $\eta>0$ small. The omitted mass can be made
arbitrarily small, since $s$ has no atom at one. Also omit
prefixes with $T_v>u-\eta u/3$. Their total contribution
tends to zero by monotonicity of the clock and
Lemma~\ref{bar:lem:clock} at $\lfloor(1-\eta)n\rfloor$.

\emph{The signed continuation.}
Remove the affine change of variables at each entrance $v$.
The resulting observation is the projection at $Q_v$ with
kernel $K_{B,u'}$ from \eqref{bar:eq:reset}, where $u'=u-T_v$
and $B=e^{T_v}C_{Q,v}$. Its support radius is at most
$e^{-\eta u/3}$. Taking the $L^1$ norm of an image density
costs no volume factor under this change. Weight the fresh
address law by
\begin{equation}\label{rd:eq:signed}
 \ind_{\{\tau_x>l\}}\left[
 f(S_{\lfloor cn\rfloor}/\sqrt n)-H(S_k/\sqrt n,k/n)\right],
\end{equation}
where $S$ still includes the entrance word. Call the resulting
signed density after observation $d_v$. It suffices to show
that $\sum_v w_v\|d_v\|_1\to0$ almost surely in $b$, summing
over all the retained strips and entrances. In the next estimates
constants may depend on $K,\eta,c,f$.

\emph{Cancellation on short cylinders.}
Let $p=\lfloor n^{1/8}\rfloor$. The sum of absolute signed
masses in \eqref{rd:eq:signed} on cylinders of continuation
length $p$ is $o(n^{-1/2})$, uniformly in these entrances.
Indeed on survival to $p$, the new height $y$ is at most
$d_*+Cp$. Apply Lemma~\ref{rd:lem:rayleigh} for $l-p$ more
steps. The initial $p$ increments and the height adjustment
in the score divided by $\sqrt n$ cost $O((1+p)/\sqrt n)$
\emph{on survival}. The difference between $M$ and $Z$
is bounded. The factor $\sqrt{(l-p)/n}$ may be replaced by
$\sqrt{1-k/n}$. After time $n$ the uniform central limit
theorem from every plane supplies $N'$ in bounded Lipschitz
tests. Thus the remaining signed mass at the new state is
$o((1+y)/\sqrt n)$ before multiplying by the cylinder probability.
Summing preserves this bound with $1+y$ replaced by a constant,
since $\E[\ind_{\{\tau_x>p\}}(1+Y_p)]\le C(1+x)$ by
\eqref{bar:eq:V} and harmonicity.

Take $\gamma=\exp(-\epsilon p)$ with $\epsilon>0$ small.
Replace the reading on each short cylinder by a single point
in that cylinder before convolution with $\varphi_\gamma$.
By \eqref{bar:eq:prefix} the error in $L^1$ is exponentially
small in $p$, since the support is bounded and the signed
variation before projection is bounded. Hence
\[
                     \|\varphi_\gamma*d_v\|_1=o(n^{-1/2}).
\]
This step concerns the full signed continuation before any
of the deletions below.

\emph{The part invisible to short cylinders.}
For the high frequency estimate only, retain $L\le n$
and require in continuation coordinates
\[
               Y_i>A\log n
             \qquad(\lceil\epsilon_0 p\rceil\le i\le l).
\]
Take $\epsilon_0>0$ sufficiently small in terms of $\epsilon$.
For any fixed $A$ the cost in continuation mass of this
height restriction on survival is $o(n^{-1/2})$, uniformly.
By \eqref{bar:eq:endpoint} to time $i$ and
\eqref{bar:eq:survival} afterwards the sum is bounded by
\[
 C(1+\log n)^3
 \sum_{\lceil\epsilon_0p\rceil\le i\le l}
           (i+1)^{-3/2}(l-i+1)^{-1/2}
 \le C_\eta(1+\log n)^3(n^{-1/2}p^{-1/2}+n^{-1}).
\]
The cost of the clock exception is summed \emph{globally}
on the disjoint strips, before any estimate requiring uniformity
in $B$. Also impose \eqref{bar:eq:tail} after $L$ with
$D=D_0\log n$. The discarded probability is $O(n^{-4})$
for large fixed $D_0$. No requirement here is imposed on the
translation list. The continuation stopping time is $L-k$
by \eqref{bar:eq:reset}. It is at least $\eta u/(3a_1)$.

Let $d'_v$ be the retained density. Apply \eqref{bar:eq:high}
to the positive and negative parts of the signed \emph{address}
measure separately. Each is bounded by a constant times the
fresh product law with these restrictions. At depths
$i<\lceil\epsilon_0p\rceil$, the gain
$\gamma e^{C_0 i}$ absorbs even exponential growth of the
inverse Jacobian on taking $\epsilon_0$ sufficiently small.
From there until the stopping time the ratio of cylinder mass
to projected volume is at most $C e^{x-Y_i}\le C n^{-A}$.
At and after stopping use \eqref{bar:eq:future} on the disjoint
stopping words. As the stopping height also exceeds $A\log n$,
the total bound there is $C n^{-A+D_0}$. It is enough that
the absolute weight is bounded by a constant times the restricted
law, even if the weight reads letters far beyond $L$.
Taking $A>D_0+14$ gives
\[
            \|d'_v-\varphi_\gamma*d'_v\|_{L^2(b,y)}
                                                      \le C n^{-5}.
\]
The supports in continuation coordinates are uniformly bounded.
After summing the $L^1(y)$ errors with weights $w_v$ the
expectation in $b$ is $O(n^{-5}\sqrt n)$, which is summable
along integer $u$. Restoring all deletions in the high
frequency difference costs at most twice the discarded
variation. The short cylinder estimate can now be used.
Send $K$ to infinity and $\eta$ down to zero along countable
sequences. This proves \eqref{rd:eq:tv}.

Use a countable determining family of bounded Lipschitz tests
and rational $c\ge1$. The uniform Gaussian maximal bounds on
the sums and the elementary tails of $R,N,N'$ justify truncating
exponentially growing tests and approximation on compact sets
in every finite moment. The same tightness and moment bounds
allow arbitrary $c$. This proves the assertion for ball noise
at integer logarithmic resolutions.
\end{proof}

\subsection{Changing the instrument}\label{rd:sec:instrument}

We record a uniform estimate for grid boundaries. For typical
$b$, $K_b$ affinely spans $\R^d$. In full rank, under either
first-difference hypothesis, Lemma~\ref{bar:lem:G} below gives
a nonzero absolutely continuous measure on $QK_b$ for large $L$,
since $V(Q,L)=L+O(1)$. Thus $QK_b$ has positive volume.
In proper rank the span of the differences is invariant
and is nonzero for typical translations, since a common fixed
point is exceptional. A proper invariant subspace would
give a nonzero proper invariant subspace in the exterior
power, by taking wedges with the maximal possible number of
factors from that subspace.

Consequently there are $C_b,\alpha_b>0$ such that for every
unit vector $e$, every interval $J$ of length $0<l\le1$,
\begin{equation}\label{rd:eq:strip}
              \Probw\{e\cdot\pi_b\in J\}\le C_b l^{\alpha_b}.
\end{equation}
Indeed choose $d+1$ affinely independent points in the attractor.
In each direction their width is bounded below uniformly.
Take sufficiently small cylinders of one common length covering
these respective points. One such cylinder misses any sufficiently
thin strip. Iterating over those lengths, the pullback width
increases at most by a fixed factor per block and a fixed
positive proportion of mass is lost at every step while it
is small. This proves \eqref{rd:eq:strip}. To bound the
probability of distance below $\delta h$ from a grid face,
stop for each normal when the norm of that row times the product
first falls below $h$. The overshoot is bounded. In the
continuation coordinate there are boundedly many relevant
intervals, each of width $O(\delta)$. Thus the probability
is $O_b(\delta^{\alpha_b})$, uniformly in scale and grid.

\begin{proof}[Completion of the proof of Theorem~\ref{rd:th:posterior}]
Take a finer ball reading at integer level
$u'=\lceil u+\sqrt u\rceil$. To simulate grid observations,
quantize this reading. It differs from the required cell
with probability tending uniformly to zero, by the preceding
boundary bound. To simulate ball observations, add independent
ball noise at level $u$. The variation error conditional on
the address is $O(e^{u-u'})$, by translation of the ball.
The comparisons apply also when testing jointly with any
bounded function of the address. Thus \eqref{rd:eq:tv}
passes to both instruments by averaging the test on the
simulated reading at level $u'$. Using $n(u')$ instead of
$n(u)$ in the sums and record data costs $o(1)$ by tightness.
Corollary~\ref{rd:cor:seen} holds for the actual instrument.
This finishes the proof, with the same truncation argument
as before.
\end{proof}

\division{local}{Local changes of law}{Local changes of law and the bias experiment}
We pass from the conditional distribution of a sum to
likelihoods of observations of the infinite series. This gives
both a sharp modulus for the recovery functional and a statistical
interpretation of the original example on the line.

\section{Likelihoods and a sharp modulus}\label{rd:sec:likelihood}

\subsection{Why the remote tail does not affect the score}

Write $D_j(\theta)$ for the product of the ratios $w_i^\theta/w_i$
through time $j$ on the sampled path. It has mean one and is
a martingale at fixed parameter. We use $\mathsf E_u$ for
conditional expectation given the reading at the reference
law. There is a fixed $c>1$ large enough that, for $l=\lfloor cn\rfloor$,
\begin{align}
 \mathsf L_u(z)&=\mathsf E_u D_l(z/\sqrt n)+o_{L^p}(1),
                                               \label{rd:eq:finite}\\
  \text{score at zero}&=\mathsf E_u S_l+o_{L^p}(1)             \label{rd:eq:finiteS}
\end{align}
for every fixed finite $p\ge1$, uniformly for bounded $z$.

Here is the justification, including differentiability at a
fixed resolution. Given a prefix of length $j$, the point $X$
varies by at most $C_b\lambda^j$. For ball noise the conditional
expectation of a test bounded by one changes by at most
$C_b e^u\lambda^j$ within this prefix. For the grid a change
requires $X$ to be within $C_b\lambda^j$ of a face. The
probability of such a prefix is bounded by
$C_b(e^u\lambda^j)^{\alpha_b}$ by \eqref{rd:eq:strip} and
the grid argument following it. Thus for a scalar signed
weight $F$ with conditional mean zero given the first $j$
letters, testing against the observation and subtracting the
value averaged within that prefix gives
\begin{equation}\label{rd:eq:remote}
 \|\mathsf E_u F\|_1\le C_b\|F\|_2
             \min(1,(e^u\lambda^j)^{\beta_b}),\qquad
       \beta_b=\min(1,\alpha_b/2).
\end{equation}
For the grid use Cauchy--Schwarz on the boundary event.
Interpolation with contraction in $L^{2p}$ gives a positive
power in $L^p$ with $\|F\|_{2p}$ on the right.

Apply this to $D_{j+1}-D_j$ and its parameter derivatives.
For $|\theta|$ small and any fixed moment order $q\ge2$,
\[
 \|D_j(\theta)\|_q\le e^{C_q j|\theta|^2},\qquad
 |\partial_\theta^i D_j(\theta)|
       \le C_i(1+j)^i D_j(\theta)\quad(i=1,2).
\]
The first bound follows from a conditional Taylor expansion
and iteration, and the second by differentiation of the
logarithm. The estimates hold coordinatewise. Choose $c$ so
that $e^u\lambda^j$ is exponentially small in $j$ for $j\ge l$.
The terms beyond $l$ and their derivatives now sum in $L^p$,
locally uniformly near zero for each $p$, with exponentially
small tails for bounded $z$ at $\theta=z/\sqrt n$.

The limit of $\mathsf E_u D_j(\theta)$ gives the actual
observation law. Indeed the law tilted for $j$ steps and then
continued with the original probabilities converges weakly
on addresses to the infinite tilted law. For ball noise this
identifies the limit by continuity. For the grid, faces have
zero probability also at the tilted law, by the same cylinder
argument as in \eqref{rd:eq:strip} using a uniform lower
bound for the new probabilities. This proves
\eqref{rd:eq:finite}--\eqref{rd:eq:finiteS}. In particular a
derivative in $L^2$ of the likelihood at the base, where it
is one, defines the usual score. Differentiability of the
square root in quadratic mean follows as well by dividing
the likelihood difference by one plus its square root.

\begin{proof}[Proof of Theorem~\ref{rd:th:information}]
For bounded $z$ Taylor expansion gives
\[
 \log D_l(z/\sqrt n)=z^{\mathsf T}S_l/\sqrt n
 -\frac1{2n}\sum_{j<l}\sum_i w_i(z^{\mathsf T}g(Q_j,i))^2
 +O(n^{-1/2}).
\]
The middle term tends to $-c z^{\mathsf T}Iz/2$ by the same
covariance estimate as for the invariance principle. Gaussian
maximal bounds allow exponentiation with convergence of the
error in every fixed finite norm. Apply \eqref{rd:eq:posterior}
to the exponential. The extra normal contributes
$\exp((c-1)z^{\mathsf T}Iz/2)$, cancelling the excess quadratic
term. This proves \eqref{rd:eq:limitlr}. Convergence is
uniform on compact parameter sets by finite nets and the
uniform moment bounds on derivatives in $z$ of the finite
expressions, using the expansion or its differentiated form.

For the information, take first and second powers in the
posterior theorem at $c=1$. The first conditional moment at
$c>1$ is asymptotically the same. The unconditioned second
moment at $c=1$ tends to $I$. In the conditional law the
remaining covariance is, up to an error tending to zero in
$L^1$,
\[
      (1-s_n)\left(V+(2-\pi/2)aa^{\mathsf T}\right).
\]
Indeed $\E R=\sqrt{\pi/2}$ and $\E R^2=2$ by integration of
the tail. Subtract the expectation of this matrix from $I$,
using $\E s_n\to1/2$. This proves \eqref{rd:eq:fisher} and
the stated approximation of the score.

Finally replace the record triple on the right of
\eqref{rd:eq:limitlr} by its conditional mean. This gives
a statistic of the reading with the same limit, by
Corollary~\ref{rd:cor:seen} and uniform exponential moments.
Couple its base distribution to that of $(m,s,U(s))$ with
the difference tending to zero in probability, and extend
the coupling by the conditional law of the reading given the
statistic. The two likelihoods on this common space differ
in $L^1$ by $o(1)$ uniformly on the given compact set, by
continuity, truncation and the preceding estimates. In
particular the limiting likelihoods have integral one. Each
conditional kernel of this base coupling simulates the other
experiment, since the total variation error is bounded by
the mean absolute likelihood difference. The construction
can be made along any sequence of grids and resolutions,
which gives the asserted uniformity.
\end{proof}

\subsection{A functional that is not a measure}

The order-one term in \eqref{bar:eq:constant} was defined
by its action on Lipschitz tests. We now determine its size
as their Lipschitz constants increase. This conclusion also
applies in the arithmetic case.

\begin{cor}\label{rd:cor:modulus}
For each fixed initial plane and almost every $b$,
\[
 \lim_{u\to\infty}
 \frac{1}{\sigma\sqrt{u/\chi}}
 \sup_{\|f\|_\infty\le1,\,\Lip(f)\le e^u}|\cD_Q(f)|
       =\E\big|{-m}+c_R\sqrt{1-s}\big|>0.
\]
In particular $\cD_Q$ has no representation by a finite
signed measure. The same is true after adding any fixed
multiple of $\rho_Q$.
\end{cor}
\begin{proof}
Use $g=\xi$ in \eqref{rd:eq:tilt}. At resolution $v$, the
signed derivative of the ball observation has total variation
norm (total absolute mass) equal to the mean absolute score.
Divided by $\sigma\sqrt{v/\chi}$, this tends to the displayed
constant by Theorem~\ref{rd:th:information}. The limiting
score after this normalization has second moment $\pi/4$,
so the constant is positive.

Write $K_v f$ for ball averaging at radius $e^{-v}$.
By \eqref{bar:eq:derivative} and \eqref{rd:eq:finiteS}, with
the infinite score series justified by \eqref{rd:eq:remote},
the derivative on a bounded test $f$ is
\[
                   \cD_Q(K_v f)-\psi(Q)\rho_Q(K_v f).
\]
For $|f|\le1$ we have $\Lip(K_v f)\le C_r e^v$ by
translation of the ball. Taking $v=u-\log C_r$ gives the
lower bound. For the upper bound take $v=u+\sqrt u$.
The allowed tests satisfy $\|f-K_v f\|_\infty\le e^{-\sqrt u}$.
Truncate \eqref{bar:eq:derivative} after $\lceil C u\rceil$
letters. The tail on either test is $O(\lambda^{\lceil C u\rceil}e^u)$
by the proof in Section~\ref{bar:sec:spatial}, negligible
for large $C$. The finite initial difference is at most
$O(\sqrt u\, e^{-\sqrt u})$ by the second moment bound.
The bounded term from $\psi(Q)$ disappears on division.
\end{proof}

Thus the spatial term left after subtracting the growing
multiple of the original law in the reconstruction formula
detects a fluctuation of order $\sqrt{\log(1/h)}$ when tested
at spatial precision $h$. Its size is determined by the same
last excursion that prevents reading the rest of the address.

\subsection{The shape of the entropy transition}\label{rd:sec:shape}

There is a further consequence for the original density
question. With the grid instrument let $H_u(\theta)$ denote
the discrete entropy of the observed index, in nats.
For the ball instrument use the differential entropy of
the reading, denoted by $H_u^{\rm ball}(\theta)$.
Let $\phi_0,\Phi_0$ be the standard normal density and
distribution function and define
\[
   F(t)=\phi_0(t)-t\Phi_0(-t)+\frac{\Phi_0(t)-1/2}{t},
                \qquad F(0)=\sqrt{2/\pi}.
\]

\begin{cor}\label{rd:cor:jets}
Under the hypotheses of Theorem~\ref{rd:th:information}, for
almost every $b$,
\begin{equation}\label{rd:eq:jets}
  \frac{ru-H_u(z/\sqrt n)}{\sigma\sqrt n}
              \ \longrightarrow\ F(a^{\mathsf T}z).
\end{equation}
The convergence is local in $C^k$ for each finite $k$.
The same is true with $-H_u^{\rm ball}(z/\sqrt n)$ in the
numerator. In particular, in the original parameters,
\[
     \frac{\nabla H_u(0)}n\longrightarrow\tfrac12\sigma a,
  \qquad
     \frac{\nabla^2 H_u(0)}{n^{3/2}}\longrightarrow
                     -\frac{2\sigma}{3\sqrt{2\pi}}aa^{\mathsf T}.
\]
Both assertions apply also to the differential entropy.
\end{cor}

\begin{proof}
Let $b_0$ be the reference density of the reading, in the
convention of Lemma~\ref{rd:lem:prefix}. In either case the
left hand side of \eqref{rd:eq:jets} is
\[
       \frac1{\sigma\sqrt n}
          \E\big[\mathsf L_u(z)(\log b_0(O_u)+\log\mathsf L_u(z))\big].
\]
At zero, $\log b_0(O_u)/(\sigma\sqrt n)-m_n\to0$
in all finite moments. This follows from
\eqref{rd:eq:numerator} and the clock comparison. To control
the exceptional event use $b_0\le C e^{ru}$ and
$\PP\{b_0(O_u)<e^{-v}\}\le C_b e^{-v}$ since the reference
volume of possible readings is bounded.

The second logarithm contributes $o(1)$ after division, by
the moment bounds. For the first use \eqref{rd:eq:finite}
and replace $m_n$ by its conditional expectation at a cost
$o(1)$, by Corollary~\ref{rd:cor:seen}. Undo the conditioning
and put $m_n$ back. We are left with $\E[D_l(z/\sqrt n)m_n]+o(1)$.
Under the joint invariance principle the exponential tilt
of the limiting Gaussian path up to time $c$ adds drift
$a^{\mathsf T}z$ to $W$ up to time one. This follows by
completing squares on each finite partition. Gaussian bounds
justify taking expectations. By reflection, the negative
minimum of a standard Brownian motion with drift $t$ on
$[0,1]$ has tail
$\Phi_0(-x-t)+e^{-2tx}\Phi_0(t-x)$ at $x\ge0$.
Integrating gives $F(t)$. At the origin it is useful to
write the same formula as
\[
 F(t)=\phi_0(t)-t/2+(1+t^2)\int_0^1\phi_0(st)\,\dd s.
\]
This expression is smooth across zero.

We justify differentiation, since the pointwise limit of an
entropy need not determine its slope. On any compact $z$-set
the likelihoods and all their $z$-derivatives up to a fixed
order have bounded $L^q$ norms for each fixed finite $q$ and
all sufficiently large $u$. For the first $l$ letters this
follows by differentiating the log product. Its first derivative
is $S_l/\sqrt n+O(1)$, and all higher derivatives of fixed
order are bounded. For the tail, the polynomial factors of
any fixed degree from differentiation are absorbed by
\eqref{rd:eq:remote}.

The reciprocals also have these moment bounds at order zero.
Use the same tail estimate for the reverse likelihood, with
the new letter kernels as reference. Within a prefix the
oscillation bound is unchanged and the strip argument uses
only uniformly positive letter probabilities. The reverse
one-step ratios have conditional mean one and conditional
$q$th moment at most $\exp(C_q|z|^2/n)$ by Taylor expansion.
Thus both observation laws dominate each other, and the
$q$th inverse moment at the base is the $(q+1)$st moment
of the reverse likelihood at the new parameter.

These bounds permit differentiation of the entropy integral.
For example, one may first use $(x+\delta)\log(x+\delta)$
instead of $x\log x$. Its derivatives through each fixed
order converge under the expectation as $\delta\downarrow0$,
uniformly by the positive and inverse moment bounds and
H\"older's inequality. For fixed $\delta$ the likelihood
series can be differentiated in the indicated $L^q$ spaces,
which suffices by Taylor's formula. The normalized entropy
therefore has locally bounded derivatives of every prescribed
order for all sufficiently large $u$. Compactness with one
extra derivative upgrades the value limit to $C^k$ convergence.
Finally $F'(0)=-1/2$ and $F''(0)=2/(3\sqrt{2\pi})$.
\end{proof}

\section{One translation list for all critical rows}\label{rd:sec:common}

The exceptional set in a survival or a renewal calculation
can depend on the walk. The statistical conclusions admit
a stronger order of choices, because only two estimates
have used translation averages.

\begin{thm}\label{rd:th:common}
Fix the matrices and initial frame of Section~\ref{bar:sec:results}.
For almost every translation list, Theorems~\ref{rd:th:prefix},
\ref{rd:th:posterior} and \ref{rd:th:information} and
Corollaries~\ref{rd:cor:strict}, \ref{rd:cor:modulus} and
\ref{rd:cor:jets} apply to all positive critical rows
satisfying the stated variance condition and all finite
lists of H\"older tangents. Each limit is for an individual
choice. This does not change the order of choices in
Theorem~\ref{bar:th:recover}. In particular the modulus
concerns the functional given directly by \eqref{bar:eq:derivative}.
\end{thm}

\begin{proof}
Exhaust by compact sets of critical rows with a positive
lower bound on the probabilities and on the variance. We
first record the needed uniformity. In proper rank the
fixed-length contraction in the proof of
\eqref{bar:eq:synchronize} persists for rows near the given
one. Indeed the probabilities of its finitely many words
change by a common relative bound tending to zero. Use a
finite cover and lower the H\"older exponent by Jensen
if needed. Thus $\zeta$ is weakly continuous by uniqueness,
and the series for the correction $\psi$ converges uniformly
with continuous dependence on the row. The same holds for
the variance, and for the solution of the second Poisson
equation. The entropy constraint is closed on these sets,
since the stationary average computes the volume rate.
In full rank all these statements are immediate. In particular
the survival and endpoint bounds are uniform by the proof in
Section~\ref{bar:sec:survival}. The joint invariance principle
and Lemma~\ref{rd:lem:rayleigh} apply along every converging
sequence of rows, using a fixed H\"older field of letter
scores centred separately at each row. All relevant covariance
matrices vary continuously, including at a loss of rank.

At integer $u$ take a net of mesh $u^{-5}$ with polynomial
cardinality in such a compact set, choosing representatives
in the set. For Lemma~\ref{rd:lem:prefix}, continue the two
addresses in the upper bound deterministically after
$\lceil C u\rceil$ letters. The possible error in the radius
is absorbed by a constant for large $C$. For later splits
the entire last cylinder suffices. Apply the upper pair
bound \eqref{rd:eq:upperpair} on the finite strings at all
the representatives, with an arbitrarily high polynomial
allowance to absorb the net size. The probabilities of all
these strings and prefixes vary by factors $1+O(u^{-4})$.
The estimates on first disagreements consequently hold
for the actual row, including the bound for the probability
of exceptional strings. The tail bound on $Z$ after $L$
is used under each actual row separately. The same majorant
serves the real interval $[u,u+1)$. The lower estimate uses
only the cover, with no translation exceptional set.

For the signed comparison \eqref{rd:eq:tv} retain the integer
observation scale. In the high frequency estimate include
every integer $n$ between two fixed positive multiples of
$u$, which costs one more polynomial. The constants in
the choice of $A$ in the logarithmic height restriction
can absorb this cost and the net size. To be explicit,
sum the integrated $L^1$ errors for the retained high
frequency differences over the representatives, the
admissible $n$ and the entrance prefixes with their weights.
Each continuation contributes $O(u^{-D})$ for any prescribed
$D$ by choosing $A$ large. For each representative and $n$
the sum of entrance probabilities is $O_K(\sqrt u)$.
This gives a summable bound and hence one exceptional set.
The clock and height deletions and the short cylinder
estimates cost no factor equal to the size of the net.

For an actual row use $n=\lceil u/\chi+u^{4/5}\rceil$ with
its own $\chi$, and the nearest representative at that same
$n$. Couple the first $\lceil C u\rceil$ letters with failure
probability $O(u^{-4})$, taking $C$ large enough for all
the terminal sums in the test. This transfers the clock
and late entrance exceptions at this $n$ from the actual
law to the representative. On agreement the readings have
conditional variation distance $O(e^u\lambda^{\lceil C u\rceil})$.
The walks $Z$ then differ up to this length by $O(u^{-4})$,
as do sums of the chosen field centred at the two rows.
The record times divided by $n$ differ by $o(1)$ in probability,
by uniqueness of the limiting minimum for the actual law.
Thus the \emph{whole} expression in \eqref{rd:eq:tv} passes
between the two rows at cost $o(1)$ uniformly over spatial
tests. No stability of the individual entrance decisions
is required. In particular no continuity of the shortest
Lyapunov exponent as a function of the row was used here.

Finally take a countable uniformly dense family of Lipschitz
fields in each finite dimension before centring. If two fields
differ by at most $\delta$, the centred difference has
martingale increments bounded by $2\delta$, so its normalized
maximal sum has $L^2$ norm $O(\delta)$ on each bounded time
interval. The covariance parameters and the normal laws
also converge. These observations extend \eqref{rd:eq:tv} to
all the indicated scores, first on bounded Lipschitz tests.
The other operations, including changing instruments and
differentiating likelihoods, are deterministic for the given
translations or concern only the address law. This proves the
theorem.
\end{proof}

\section{Biased Bernoulli convolutions revisited}\label{rd:sec:binary}

We can now return to the change of bias that opened this
volume. Here the contraction is \emph{larger} than $1/2$.
There is only one parameter available for the geometric
averages, and the critical bias depends on that parameter.

\begin{thm}\label{rd:th:binary}
For almost every $t\in\cT$ in Section~\ref{den:intro},
take the critical bias $p_0(t)$ or $1-p_0(t)$.
Theorems~\ref{rd:th:prefix}, \ref{rd:th:posterior} and
\ref{rd:th:information} hold for this Bernoulli convolution,
with $\chi=-\log t$, $\sigma=\sigma_0$, $Q=1$ and
$J(v)=t^{|v|}$. In particular at $p=p_0(t)$ the Fisher
information in the \emph{bias} $p$ from one observation with
resolution $h$ is asymptotic to
\[
              \frac{\pi}{4p(1-p)}
                  \frac{\log(1/h)}{|\log t|}.
\]
This applies to the ordinary dyadic cell. For its entropy the first two
derivatives at $p_0$ satisfy
\[
 \frac{\partial_p H_u}{n}\longrightarrow
 \frac12\log\frac{1-p_0}{p_0},\qquad
 \frac{\partial_p^2 H_u}{n^{3/2}}\longrightarrow
      -\frac{2\sigma_0}{3\sqrt{2\pi}\,p_0(1-p_0)} .
\]
The derivative of the law with respect to $p$, tested against functions bounded
by one with Lipschitz constant at most $1/h$, has norm
asymptotic to
\[
      \frac{\E|{-m}+c_R\sqrt{1-s}|}{\sqrt{p(1-p)}}\,
              \sqrt{\frac{\log(1/h)}{|\log t|}}.
\]
\end{thm}

In fact the following proof works with any finite list of
distinct real digits $b_i$ and the series $\sum t^{j-1}b_{\omega_j}$.
On an open parameter interval in $(0,1)$ require that
\begin{equation}\label{rd:eq:transdigits}
   (G(t),G'(t))\ne(0,0)
\end{equation}
for every difference series $G$ starting with two different
digits. Then at almost every $t$ in this interval the same
three theorems hold simultaneously for \emph{all} positive
nonuniform critical rows, with their own variances and
the tangents depending on the letters alone. The restriction
on the row excludes zero variance. No assertion about all
$t$ or about the volume-sampled reconstruction formula follows
from this extension.

\begin{proof}
Work on a compact subinterval with a slightly larger such
interval and with the probabilities and the variance bounded
away from zero. Exhaust by countably many such restrictions.
The critical set $H(w)=-\log t$ here is compact. The walk
has centred independent steps $\log t-\log w_i$, and
$L=\lceil u/\chi\rceil$ is deterministic. All walk arguments
are uniform on this set. In particular the constants in
Section~\ref{bar:sec:survival} are uniform by the bounds on
the increments and the two variance bounds, with both
corrections zero. For the joint invariance principle use
the centred vector of all letter indicators as $g$, so every
independent tangent is a linear image. The uniform statements
follow also by taking convergent subsequences of the rows
and applying the characteristic function proof above.
Only two estimates have used translation averages.

\emph{The numerator.}
For integer $l\le u<l+1$, use a net of the critical pairs
$(t,w)$ of mesh $l^{-5}$ with polynomially many representatives,
chosen within the critical set. On each box all word weights
to depth $C l$ are within a factor $1+O(l^{-4})$ of those
at the representative $(t_*,w_*)$. The same holds for $t^i$
at those depths. Replace both series by continuations fixed
after $C l$ digits, for a sufficiently large constant $C$,
enlarging the radius by a bounded factor. Later first differences
can be bounded by the mass of an entire length $C l$ prefix
as in \eqref{rd:eq:upperpair}. For each earlier split the
parameter measure of
$|t^iG(t)|\le C'e^{-l}$ in a box is at most
\[
                 C''\min(1,e^{-l}t_*^{-i}).
\]
Indeed use \eqref{rd:eq:transdigits}, compactness and uniform
second derivative bounds for $G$. On a fixed small sublevel
its derivative has absolute value bounded below, and only
boundedly many monotone pieces are required by the uniform
derivative bounds. This gives \eqref{rd:eq:upperpair} on
integrating against the frozen row. The Markov argument works
on the finite first strings with an arbitrarily large
polynomial allowance, so it absorbs the size of the net.
For a fixed parameter one bounds the probability of the
exceptional strings using the frozen row once again. The
lower bound was deterministic.

\emph{The signed difference.}
Take integer $u$, use the same mesh, and use the clock
$n=\lceil u/|\log t_*|+u^{4/5}\rceil$ throughout the box.
For \eqref{rd:eq:tv} it suffices to use the frozen row and
its walk everywhere except in the geometry. Indeed the laws
on the first $C u$ letters can be coupled with failure
probability $O(u^{-4})$. On agreement the walks to this
depth differ by $O(u^{-4})$ in unscaled units, so minima
and their rescaled times are stable in probability by
uniqueness in the limiting walk. The coefficients in the
Gaussian comparison vary continuously. The remaining points
differ under this coupling by $O(t^{\lfloor C u\rfloor})$,
negligible in variation after ball averaging for $C$ large.
The same observation allows comparison of the conditional
tests without any continuity of $\phi$.

The strip decomposition and the short cylinder estimate
therefore use a fixed signed weight on addresses on each
parameter box. In the continuation after $k$ letters the
ball radius $e^{-u} t^{-k}$ may be frozen at
$\delta=e^{-u}t_*^{-k}$ at relative error $O(u^{-4})$.
The resulting $L^1$ errors sum to $O(u^{-4})$, by disjointness
of the selected pieces. We verify the needed high frequency
bound directly. Let $K_\delta$ denote the uniform density on
$[-\delta,\delta]$, $D=K_\delta-\varphi_\gamma*K_\delta$
and $F=D*\widetilde D$, with $\gamma$ as in the proof of
\eqref{rd:eq:tv}. The restriction on $k$ ensures
$\delta\ll\gamma$. The kernel $F$ has integral zero, support
in $[-C\gamma,C\gamma]$, bounded $L^1$ norm and supremum
at most $C/\delta$.

For pairs splitting after $i$ letters in the continuation,
integrate $F(t^iG(t))$ against a smooth bump equal to one on
the box, supported on a doubled interval, with polynomial
$C^1$ norm. For $i<\epsilon_0 p$, $p=\lfloor n^{1/8}\rfloor$,
the resulting integral is bounded in absolute value by
\[
                     C n^C \gamma t_*^{-2i}.
\]
To see this, on the support of the integrand $G$ is so small
that $|G'+iG/t|$ is uniformly bounded below. If the support
is met, the same bound, decreased by a fixed factor, holds
on the doubled interval by its length $O(u^{-5})$. Change
variable to $t^iG(t)$. The transformed bump extended by zero
has derivative bounded by $C n^C t_*^{-2i}$. Subtract its
value at zero. For larger $i< n-k$ use
$C n^C t_*^{-i}$ instead. Indeed the narrow term
$K_\delta*\widetilde K_\delta$ has support of length
$O(\delta)$ and height $O(1/\delta)$. Each term involving
$\varphi_\gamma$ has support of length $O(\gamma)$ and
height $O(1/\gamma)$. Apply the sublevel bound at their
respective scales.

Retain the same logarithmic lower bound on the height after
$\lceil\epsilon_0p\rceil$ through $n-k$. Up to this depth the
sum over pairs is estimated as before with $J=t_*^i$.
All pairs still together at depth $n-k$ together contribute
at most $C n^{-A}t_*^{n-k}/\delta\le C n^{-A}$, by the
supremum bound on $F$ and the height restriction. No estimate
after a random stopping time is needed. Thus the squared
$L^2$ error integrated on the box and over the output is
smaller than any prescribed negative power of $n$, on choosing
$A$ large and $\epsilon_0$ small. As before sum the $L^1$
errors with the entrance probabilities. The polynomial number
of boxes is absorbed by the chosen power. The cost of deletions
and the low frequency errors are uniform deterministic
bounds, which are used only in the box of the actual pair.
This proves the required cancellation simultaneously.
One can use countably many test functions because the
indicator vector gives all independent directions.

The grid boundary proof on the line only needs two distinct
points of the attractor. This completes the extension.
For digits $0,1$ a log odds change has score $\omega_i-p$.
It is proportional to $\xi$, and its information per letter
is $p(1-p)$. Changing back to $p$ multiplies the score by
$1/(p(1-p))$. Apply Corollary~\ref{rd:cor:jets} with this change of
variables. The second derivative of the log odds contributes
only $O(n)$ to the second bias derivative. The last assertion
follows by the ball averaging
argument of Corollary~\ref{rd:cor:modulus}, applied to the
centred bias score. Its derivative series converges on
Lipschitz tests by the same geometric bound. This also
gives the formulas at the reflected bias, with the sign of
the first entropy derivative reversed.
\end{proof}

\division{counts}{Counting letters}{Counting letters and forgetting their order}
We compare two ways of losing information. A fine reading
of the point conceals part of the histogram of the word.
Given the histogram itself, matrix multiplication can still
fluctuate with the order of the letters. One variance ratio
enters both calculations.

\section{Information about the exact letter counts}\label{rd:sec:counts}

In the binary series, a reading carries Fisher information of
order $n$ about the bias. How much does it tell us about the
\emph{actual number of ones} among the first $n$ letters?
The answer has a finite limit. In bits it is
\[
           \frac{\log(4\sqrt\pi)-(1+\gamma_{\rm E})/2}
                {\log 2}=1.6880\ldots ,
\]
where $\gamma_{\rm E}$ is Euler's constant. This question
distinguishes adjacent integers, so convergence of the
normalized score on continuous tests will not suffice.

Take either setting of Theorem~\ref{rd:th:common} or
Section~\ref{rd:sec:binary}, with the same order of choices.
Use the two instruments of Section~\ref{rd:sec:question}.
Label the letters $1,\ldots,q+1$ and write $w'$ for the
first $q$ probabilities. Let $C_n$ be the vector of counts
of those letters up to $n=\lfloor u/\chi\rfloor$. The last
count follows by subtraction. Use the score
$g(i)=(\ind_{\{i=j\}}-w_j)_{1\le j\le q}$, so that
\[
 S_n=C_n-nw',\qquad
 I=\operatorname{diag}(w')-w'(w')^{\mathsf T}>0.
\]
Keep $a,V,N,R,B_n,s_n$ from Section~\ref{rd:sec:score}.
For a vector $D$ with density $f$ let
$\mathfrak h(D)=-\int f\log f$.

\begin{thm}\label{rd:th:counts}
Conditionally on the reading, the law of $C_n$ is within
$o(1)$ in mean total variation of the law, integrating just
over $R,N$, of
\begin{equation}\label{rd:eq:counts}
 \left\lfloor nw'+\sqrt n\big(B_n+\sqrt{1-s_n}\,(aR+N)\big)
                                                        \right\rfloor .
\end{equation}
Rounding is coordinatewise. The comparison also holds if
$B_n,s_n$ are replaced by their conditional expectations.
With $G_q$ a centred Gaussian of covariance $I$,
\begin{align}
 H(C_n\mid O_u)
    &=\tfrac q2\log n+\mathfrak h(aR+N)-q\log 2+o(1),
                                                 \label{rd:eq:condtype}\\
 \operatorname{I}(C_n;O_u)
    &\longrightarrow q\log 2+\mathfrak h(G_q)-\mathfrak h(aR+N).
                                                 \label{rd:eq:mutual}
\end{align}
The information in the second line is in nats.
\end{thm}

\subsection{One bit per free count and a correction}

Write $\beta^2=a^{\mathsf T}I^{-1}a=\|d\|_w^2/\sigma^2$,
where $d$ is as in Corollary~\ref{rd:cor:strict} and
$\beta\ge0$. The equality holds because the centred indicators
span the space of mean-zero letter functions. After whitening
by $I^{-1/2}$ and rotating, $aR+N$ consists of
\[
         D_\beta=\beta R+\sqrt{1-\beta^2}\,G
\]
and $q-1$ independent standard normals, where $G$ is a standard
normal independent of $R$. This includes $\beta=1$.
In particular the indicated laws have bounded densities.
The correction in \eqref{rd:eq:mutual} is
$\mathfrak h(G)-\mathfrak h(D_\beta)$. Put
$Z_\beta=D_\beta-\beta\sqrt{\pi/2}$. Since
$\E R^2=2$, we have $\E Z_\beta^2=1-(\pi/2-1)\beta^2$.
Integrating the log Gaussian density gives
\[
 \mathfrak h(G)-\mathfrak h(D_\beta)
   =D_{\rm KL}(Z_\beta\|G)+\tfrac{\pi-2}{4}\beta^2 ,
\]
where relative entropy compares the indicated laws.
For $0\le u<v\le1$, adding independent normal noise
of variance $1-(u/v)^2$ to $(u/v)Z_v$ gives the law
of $Z_u$. The same channel preserves the standard normal,
so conditional Jensen for $x\log x$ makes the first
term nonincreasing under this change. The correction
therefore increases by at least $(\pi-2)(v^2-u^2)/4$
from $u$ to $v$, rising strictly from zero to
$\log(2\sqrt\pi)-(1+\gamma_{\rm E})/2$.
At the upper endpoint use
$\mathfrak h(R)=1-(\log 2-\gamma_{\rm E})/2$, by the exponential
law of $R^2/2$. Full rank, including the binary example, gives
this endpoint. In proper rank there is a strict loss at the
upper end, even if the bias is allowed to vary in every
direction.

The same scalar $\beta$ has a second interpretation. A uniform
permutation of letters with prescribed relative frequencies
converging to $w$ still produces a limiting volume variance
per step of
$\sigma^2(1-\beta^2)$. We prove this in
Section~\ref{rd:sec:perm}, independently of any spatial
regularity.

\section{Refreshing the last letters}\label{rd:sec:refresh}

Let $\widetilde C_k$ be counts from $k$ fresh independent
letters. We will leave the observation unchanged when replacing
the last $k$ letters in the count.

\begin{lem}\label{rd:lem:refresh}
For $1\le k\le n/2$, the total variation distance between
\[
             (O_u,C_n)
       \quad\text{and}\quad
             (O_u,C_{n-k}+\widetilde C_k)
\]
is $O(\sqrt{k/n}+n^{-1/10})$. The constant may depend on the
fixed system, probabilities and translations.
\end{lem}

\begin{proof}
We first give a bound on a late visit to the minimum. For
$m\asymp n$ and $z\ge0$,
\begin{equation}\label{rd:eq:backward}
 \PP\{Z_m-\min_{j\le m} Z_j\le z\}
                    \le C(1+z+\log n)n^{-1/2}.
\end{equation}
Indeed $Z_m-Z_{m-i}$ is the volume walk on the last $i$
letters starting from the plane at time $m-i$. Except at
cost $O(n^{-2})$, for all $i\le m$ it is within $C\log n$
of the log exterior norm of that product less the log word
weight, by conditioning on the past and using
\eqref{bar:eq:loss}. The same norm is obtained in reverse
order with transposed matrices. The log volume from any one
fixed plane for this reversed walk is bounded above by the
log norm. Apply \eqref{bar:eq:survival} to the \emph{negative}
of the reversed volume walk at initial height $1+z+C\log n$.
Its variance is the same by \eqref{bar:eq:loss} and equality
in law of the norms, and the survival proof works with either
sign. In full rank simply reverse the independent increments.

Set $b_n=\lceil n^{4/5}\rceil$, $l=n-k$, $m=l-3b_n$ and
$N_0=n+3b_n$. For every fixed $A$ the event
\begin{equation}\label{rd:eq:late}
        \min_{m\le i\le N_0} Z_i
               \le \min_{0\le i\le m}Z_i+A\log n
\end{equation}
has probability $O(\sqrt{k/n}+n^{-1/10})$. In fact the
downward displacement after $m$, conditionally on the first
$m$ letters, has tail bounded by
$C\exp(-cz^2/(k+6b_n))$ at $z\ge0$, by the maximal martingale
inequality with bounded correction. Apply \eqref{rd:eq:backward}
at $A\log n+j\sqrt{k+6b_n}$ and sum the resulting bounds
with weights $Ce^{-c(j-1)^2}$ for $j\ge1$.

\emph{A vector of signed weights.}
Work first with ball noise at an integer level $u$.
Index coordinates by the possible counts $z_0$ and use
\[
  D_{z_0}=\ind_{\{C_n=z_0\}}-
     \PP\{C_l+\widetilde C_k=z_0\mid\omega\}.
\]
Here $\omega$ specifies the entire original address.
The weights have sum of absolute values at most two.
Each has conditional mean zero given the first $l$ letters.

Form the entrance strips of Section~\ref{rd:sec:last} through
time \emph{$l$}. Retain entrances $v$ of length $j\le m$,
of strip index at most $C\sqrt{n\log n}$, with
$u-T_v\ge c_* b_n$ for a sufficiently small constant
$c_*>0$. These restrictions depend only on the entrance.
Later entrances cost at most \eqref{rd:eq:late}, the large
indices cost $O(n^{-2})$ by the maximal bound, and the
clock exception costs $O(n^{-2})$ by Lemma~\ref{bar:lem:clock}
and monotonicity. On each entrance we weight by $D_{z_0}$
and require survival through $l-j$ steps as in
\eqref{rd:eq:signed}. On each continuation cylinder of length
$p=\lfloor\sqrt n\rfloor$ the resulting signed mass is
\emph{exactly zero}, since $j+p\le l$ and the survival
decision is known at $l$. After the reset, convolution at
$\gamma=\exp(-\epsilon p)$ therefore costs $O(e^{-cp})$ in
$L^1$, by replacing a short cylinder by a point as before.

\emph{High frequencies.}
Impose the same height restriction as in the proof of
\eqref{rd:eq:tv}, from $\lceil\epsilon_0p\rceil$ through
$l-j$. For each entrance the cost in continuation probability
is at most
\[
 C(1+\log n)^3\big((l-j)^{-1/2}p^{-1/2}+(l-j)^{-1}\big).
\]
Since $l-j\ge3b_n$, summing with entrance probabilities
costs $O(n^{-1/10})$, including the factor
$O(\sqrt{n\log n})$ for the strips. Retain also $L\le N_0$,
the tail bound after $L$ and the complement of
\eqref{rd:eq:late}. This last restriction keeps the height
above $A\log n$ from $l$ through $N_0$ in the coordinates of
the entrance, since the strip floor lies below the earlier
minimum. All these deletions are paid for jointly over the
coordinates using $\sum_{z_0}|D_{z_0}|\le2$, including the
cost of undoing them after convolution.

The remaining high frequency estimate is exactly
\eqref{bar:eq:high} and \eqref{bar:eq:future} after the reset.
The stopping depth there is at least $c_*b_n/a_1$, much
larger than $p$. By increasing $A$ the integrated squared
error in each coordinate is $O(n^{-D})$ for arbitrary
prescribed $D$. This absorbs all the counts, choices of $k$
and strips. In particular after summing weighted $L^1$
errors the result is $O_b(n^{-2})$ almost surely. Only the
high frequency terms use this summation. The short cylinder
comparison is made before deleting anything in the continuation.

\emph{Uniformity.}
For clarity the last argument works with the polynomial nets
of Section~\ref{rd:sec:common}. Include every integer $n$
comparable with the observation level in the integrated
estimate. For the nearest row use the actual integers
$n,k,m,N_0$. The backward and survival bounds are uniform on
the compact family. Clock errors are transferred by coupling
the first $C u$ letters, since the clock depends on the word
and matrices alone. All high frequency restrictions can be
made at the representative. Compare the two original joint
laws, including the fresh letters, by the same coupling
outside the strip argument. Its cost is $O(u^{-4})$ plus
an exponentially small ball error.

In the setting of Section~\ref{rd:sec:binary} freeze the row
and radius on the small parameter boxes as there, including
the same polynomial set of count and time indices. Use the
kernel calculation of that section with $p=\lfloor\sqrt
n\rfloor$. The reset radius is exponentially small in $b_n$,
and the late pairs still together at depth $N_0-j$ contribute
$O(n^{-A})$, since $t_*^{N_0}$ is smaller than $e^{-u}$.
It suffices here to include $n$ within $b_n$ of the frozen
clock. Neither the signed weight nor its restrictions depend
on the moving contraction inside the box.

Finally simulate the desired instrument from ball noise at
$\lceil u+\sqrt u\rceil$ as in Section~\ref{rd:sec:instrument}.
The error is exponentially small in $\sqrt u$ for the given
system. Keep the original count horizon $n$ throughout.
The change of clock is $O(\sqrt u)$, absorbed by the margins
in $m,N_0$. These comparisons are in total variation jointly
with both count variables. This proves the lemma.
\end{proof}

\section{Lattice probabilities and entropy}\label{rd:sec:lattice}

\begin{proof}[Proof of Theorem~\ref{rd:th:counts}]
Add an independent uniform vector on $[0,1)^q$ to $C_n$ before
centring by $nw'$ and dividing by $\sqrt n$. Let $f_n$ be the
conditional density of the result given $O_u$. This operation
represents point probabilities by constant densities on
disjoint cubes. Write $f_{n,k}$ for the conditional density
with the refreshed count of Lemma~\ref{rd:lem:refresh}. Then
\begin{equation}\label{rd:eq:two}
 \E\|f_n-f_{n,k}\|_1\le C(\sqrt{k/n}+n^{-1/10}),
 \qquad
 \|f_{n,k}\|_\infty\le C(n/k)^{q/2}.
\end{equation}
The first assertion disintegrates the joint variation distance
over a common marginal. For the second, $f_{n,k}$ is a mixture
of translates of the similarly spread multinomial law of $k$
letters, scaled by $\sqrt n$. The largest atom is $O(k^{-q/2})$.
Indeed at a mode moving one unit from coordinate $i$ to $j$
shows $c_i/w_i\le(c_j+1)/w_j$ for the complete count vector.
Thus $c_i=kw_i+O(1)$, and Stirling's formula applies.
Also the centred spread law scaled by $\sqrt k$ tends in
$L^1$ to the density of $G_q$, by Stirling uniformly on
compact sets and tightness. Here $\det I=\prod_{i=1}^{q+1}w_i$
and the Gaussian quadratic form on the first $q$ coordinates
is $\sum_{i=1}^{q+1} x_i^2/w_i$ with $x_{q+1}=-\sum_{i\le q}x_i$.

\emph{Convergence in variation.}
Let $K_n$ be the law of $B_n+\sqrt{1-s_n}\,(aR+N)$,
integrating over $R,N$ alone. Thus
$K_n$ is a translate and dilation of the law of $aR+N$.
It can be a point mass when $s_n=1$. For a smooth compactly
supported probability kernel $\varphi_\epsilon$ of radius
$\epsilon$,
\[
      \E\|\varphi_\epsilon*(f_n-K_n)\|_1\longrightarrow0
                           \qquad(\epsilon>0\text{ fixed}).
\]
This follows by applying Theorem~\ref{rd:th:posterior} at
each translate of the kernel, integrating on compact sets
and using the second moment bounds for tails. The added
uniform variable gives a vanishing displacement.

Fix $0<\delta<1/2$ and take $k=\lfloor\delta n\rfloor$.
By the multinomial approximation the $L^1$ error of smoothing
$f_{n,k}$ tends to zero as $\epsilon\downarrow0$ after taking
the upper limit in $n$, uniformly in the mixing distribution.
The same holds in mean variation for $K_n$, by translation
continuity of the fixed density and the fact that $1-s_n$
converges in law to a variable positive almost surely.
Thus the upper limit of the mean variation difference
between $f_n$ and $K_n$ is $O(\sqrt\delta)$ by
\eqref{rd:eq:two}. Let $\delta\downarrow0$. Rounding recovers
the exact lattice statement. Translations and positive
dilations act continuously on densities in $L^1$, so the
conditional means may replace $B_n,s_n$ by
Theorem~\ref{rd:th:posterior}.

\emph{Large densities.}
For sufficiently large fixed $T_0$ and
$T_0\le T\le n^{q/2}$ choose
$k=\lceil n(2C/T)^{2/q}\rceil\le n/2$, with $C\ge1$ as in
\eqref{rd:eq:two}. Then $f_{n,k}\le T/2$, whence
\[
       \E\int_{\{f_n>T\}} f_n
        \le2\E\|f_n-f_{n,k}\|_1
        \le C'(T^{-1/q}+n^{-1/10})
        \le C''T^{-1/(5q)}.
\]
Above $n^{q/2}$ the integral vanishes. Summing over dyadic
levels shows uniform integrability of the positive logarithm
under the spread laws. For small densities the inequality
$-v\log v\le |x|v+e^{-1-|x|}$ and bounded second moments
control the part at large $|x|$, and $-v\log v$ tends to
zero at zero on any bounded region.

In particular the random densities $f_n$ converge in
distribution in $L^1$ to the random density of
$B+\sqrt{1-s}\,(aR+N)$ with $B,s$ fixed in the last
averaging. For this statement one may replace $K_n$ on
$\{s_n=1\}$ by any fixed density since this event has
vanishing probability. On a compact region, bounded Lipschitz
truncations of $v\log v$ integrated in space are bounded
continuous functionals in $L^1$. The estimates just proved
allow the truncations and then the region restriction to
be removed. The limit has integrable entropy by its explicit
density, finite second moment and $\E|\log(1-s)|<\infty$.
For example the positive logarithm is bounded above by
a constant plus $(q/2)|\log(1-s)|$ on the set where it is
positive. Thus
\[
 H(C_n\mid O_u)-\tfrac q2\log n
      =-\E\int f_n\log f_n
      \longrightarrow \mathfrak h(aR+N)+\tfrac q2\E\log(1-s).
\]
The arcsine integral is $-2\log 2$, by the double angle
identity applied to the integral of $\log\sin$ on
$(0,\pi/2)$. The unconditional calculation uses the bounded
spread multinomial densities converging in $L^1$ to the
Gaussian, with the same second moment control. Subtraction
proves \eqref{rd:eq:mutual}.
\end{proof}

\section{Counts at an earlier cut}\label{rd:sec:cuts}

Counting only to time $t<1$ changes even the order of the
mutual information. If the minimum comes later, one can
usually read the entire prefix. We give the joint version,
including exact linear combinations of counts.

Fix $0<t_1<\cdots<t_{b_0}\le1$ and vectors $v_{ij}\in\R^m$
for $1\le i\le b_0$, $1\le j\le q$. Put
\[
 L_n^*=\sum_{i,j} v_{ij} (C_{\lfloor nt_i\rfloor})_j,\qquad
 r_*(x)=\dim_{\mathbb Q}\operatorname{span}_{\mathbb Q}
                   \{v_{ij}:t_i>x\}.
\]
The rank is rational because we ask for the exact value.
For a discrete random variable $D$, denote by $J(D\mid O_u)$
the negative logarithm of its conditional mass at the
sampled value, and use the same notation with further conditioning.

\begin{thm}\label{rd:th:cuts}
With the hypotheses and order of choices of
Theorem~\ref{rd:th:counts},
\begin{equation}\label{rd:eq:cutrank}
      \frac{J(L_n^*\mid O_u)}{\log n}-\frac12 r_*(s_n)
                          \longrightarrow0\qquad\text{in }L^1.
\end{equation}
In particular
\[
 \frac{\operatorname{I}(L_n^*;O_u)}{\log n}
      \longrightarrow \tfrac12\big(r_*(0)-\E r_*(s)\big).
\]
For one entire histogram at a fixed time $0<t<1$ the
coefficient is $\frac q2(1-(2/\pi)\arcsin\sqrt t)$.
At $t=1$ it vanishes and \eqref{rd:eq:mutual} gives the
constant term.
\end{thm}

\begin{proof}
We first prove a bound on lists. For a fixed first index $i$
write $D$ for the concatenation of the histograms at
$t_i,\ldots,t_{b_0}$ and $d_0=q(b_0-i+1)$. For every $\delta,\eta>0$,
any list of at most $n^{d_0/2-\delta}$ possible $D$'s,
chosen measurably from the observation, satisfies
\begin{equation}\label{rd:eq:list}
  \PP\{s_n<t_i-\eta,\ D\text{ belongs to the list}\}=o(1).
\end{equation}
Assume $0<\eta<t_i$.

Use the strips in Section~\ref{rd:sec:last} through
$N_0=n+\lceil n^{4/5}\rceil$, retaining entrances by
$(t_i-\eta/2)n$ of strip index at most $K\sqrt n$. The
entirety of the event of interest is covered up to a probability
tending to zero as $n\to\infty$ and then $K\to\infty$,
by uniqueness of the limiting minimum and tightness.
Use the same clock restriction as there, with a fixed
positive fractional margin. For each entrance take the
positive continuation measure with the strip survival
requirement and each possible value of $D$ separately.
We may smooth each reset spatial density at $\gamma$ as in
Section~\ref{rd:sec:last}, at total $o(1)$ cost in weighted
$L^1$ over entrances and values. Indeed these are disjoint
labels, so the cost of deletions is unchanged, and there
are only polynomially many labels in the high frequency
estimate. The same polynomial allowance covers every tuple
of integer cuts for fixed $b_0$, on the nets of
Sections~\ref{rd:sec:common} and \ref{rd:sec:binary}.
As in Lemma~\ref{rd:lem:refresh}, keep the original integer
cuts in the simulation from finer ball noise. The estimate
applies also to randomized lists.

For the smoothed densities replace each short continuation
cylinder by a point, at exponentially small cost in the
short length. Require survival only through the absolute
time $\lfloor (t_i-\eta/4)n\rfloor$, calling this the
intermediate time. The probability of that requirement
from any retained entrance is $O_\eta(n^{-1/2})$.
Given the path to the intermediate time, each prescribed
tuple of counts has probability at most $C n^{-d_0/2}$,
by the multinomial bound on each successive interval of
positive proportional length. The smoothed kernel at the
representative point of the short cylinder is already fixed
at the intermediate time. Thus the total contribution to a
list is bounded by
\[
           C_\eta n^{-1/2}\,n^{-d_0/2}\, n^{d_0/2-\delta}
\]
per entrance before multiplication by its probability.
Summing over the strips gives $O_{\eta,K}(n^{-\delta})$.
This proves \eqref{rd:eq:list}. The comparison used the
positive restrictions, with no centring by a putative
conditional law of the count.

Here are elementary information bounds to finish the argument.
Given any auxiliary information, the probability of sampling
an outcome in a specified list of size $M$ with conditional
mass below $e^{-z}/M$ is at most $e^{-z}$. For the counts we
can restrict each coordinate to a deterministic interval of
$O_K(\sqrt n)$ integers, losing arbitrarily little probability
as $K$ increases. Thus any $d$ count coordinates have
conditional information at most $(d/2+o(1))\log n$ in the
sense of an upper bound in probability, under any further
conditioning. The same holds for an exact linear image of
rational rank $d$. Indeed express its columns in a fixed
rational basis and clear denominators. The $d$ resulting
integer coordinates each vary over $O_K(\sqrt n)$ possibilities.

On $t_{i-1}<s_n<t_i$ with $t_0=0$, remove fixed small
neighbourhoods of the cuts. Call the earlier tuple $E$.
Its sampled posterior mass given $O_u$ tends to one there
by the proof of Theorem~\ref{rd:th:prefix}. The same holds
given $O_u,L_n^*$. Indeed for $0<\epsilon<1/2$ restrict
to readings on which the most likely earlier tuple has
mass at least $1-\epsilon^2$ and the guess is correct.
This covers the event up to $o(1)$. On the indicated readings
the conditional mean failure probability after the extra
information is at most $\epsilon^2$. Markov's inequality
bounds the probability of the guess having updated mass
below $1-\epsilon$ by $\epsilon$. Let $\epsilon$ decrease
to zero.

By \eqref{rd:eq:list} applied to the most likely values,
$J(D\mid O_u)/\log n\ge d_0/2-o(1)$ on this event in
probability. Write $r_i$ for the rank of its columns and
choose $d_0-r_i$ complementary coordinates $F$ of $D$ so
that $E,L_n^*,F$ recover the full tuple. The chain rule gives
\begin{align*}
 J(L_n^*\mid O_u)&\le J(E\mid O_u)+J(L_n^*\mid E,O_u),\\
 J(D\mid O_u)&\le J(L_n^*\mid O_u)+J(E\mid L_n^*,O_u)
                                   +J(F\mid L_n^*,E,O_u).
\end{align*}
The two rightmost counts of free coordinates in these
bounds are $r_i$ and $d_0-r_i$, respectively. This gives
\eqref{rd:eq:cutrank} in probability between the cuts.
After the last cut the whole tuple is recoverable, and the
removed neighbourhoods have arbitrarily small limiting
mass. The endpoint times have zero limiting mass as well.
There are polynomially many possible values, so the same
list bound for small probabilities gives uniform integrability
after division by $\log n$. Unconditionally the full tuple
has largest atom $O(n^{-q b_0/2})$ by independence on successive
intervals. The same rank argument without the observation
therefore gives $H(L_n^*)/\log n\to r_*(0)/2$. Subtraction
finishes the proof.
\end{proof}

\section{Conditioning on the counts instead}\label{rd:sec:perm}

We now reveal the complete list of multiplicities but hide
the order. The resulting question about matrix products does
not involve translations, contractions or a criticality
assumption. It explains why the upper information fractions
can be strict. Compare the separation of matrix fluctuations
from one-letter sums in \cite[Section~20]{Critical}. Here
we condition on an exact prescribed composition and need
irreducibility only in the indicated representation.

For a positive row $p$, put
$\Lambda_r(p)=\lambda_1(p)+\cdots+\lambda_r(p)$ and use the
centred walk
\[
 Z^p_j=\log J_Q(\omega|j)-\log p_{\omega|j}
                     -j\{H(p)+\Lambda_r(p)\}.
\]
Write $\xi_p,\sigma_p^2,d(p)$ for the corrected increment,
its second moment and its conditional mean given a letter,
as in Sections~\ref{bar:sec:planes} and \ref{rd:sec:score}.
Define
\[
       \sigma_{\perp,p}^2=\sigma_p^2-\|d(p)\|_p^2 .
\]
In proper rank this is strictly positive. The proof of
Corollary~\ref{rd:cor:strict} applies unchanged since centring
is just an additional scalar rescaling. In full rank it is
zero.

\begin{thm}\label{rd:th:perm}
Let the $A_i$ be invertible. Assume $r=d$ or strong
irreducibility and proximality on the $r$th exterior power.
Take a uniform permutation of a multiset with $np_i$ copies
of letter $i$, where $p=p(n)$ tends to an interior row $w$.
For $0\le t\le1$ the interpolated process
$Z^p_{\lfloor nt\rfloor}/\sqrt n$ converges in law to
\begin{equation}\label{rd:eq:bridge}
      \sigma_{\perp,w}W_0(t)+\|d(w)\|_w\,W_1^\circ(t),
\end{equation}
with an independent standard Brownian motion and standard
Brownian bridge. One may replace $J_Q$ by $\Pi_r$.
The maxima of the absolute rescaled paths have bounded
moments of each fixed order.

In particular let $D_n$ denote either $\log J_Q(\omega|n)$
or $\log\Pi_r(\omega|n)$. Its variance divided by $n$ tends
to $\sigma_{\perp,w}^2$. For $r<d$ and fixed $h>0$,
\begin{equation}\label{rd:eq:llt}
 \sup_x\left|\sqrt n\,\PP\{D_n-n\Lambda_r(p)\in[x,x+h]\}
       -\frac{h}{\sigma_{\perp,w}}\,
        \phi_0\!\left(\frac{x}{\sigma_{\perp,w}\sqrt n}\right)
              \right|\longrightarrow0.
\end{equation}
These assertions allow any sequence of starting planes.
\end{thm}

Thus in proper rank, even if the letter counts are prescribed
in advance, the best prediction of the log volume in a
window of fixed length has success probability asymptotic
to $h/(\sqrt{2\pi n}\,\sigma_{\perp,w})$. For determinants
the counts determine the answer exactly.

\begin{proof}[Proof of the process assertion]
Start with independent letters of law $p=p(n)$. All estimates
on planes persist near $w$ as in Section~\ref{rd:sec:common},
now with the drift subtracted. In the joint invariance
principle for $Z^p$ and the centred counts, the component
of $Z^p$ explained by the counts is the sum of $d_i(p)$.
Indeed the remainder after this subtraction and the bounded
correction has martingale differences orthogonal in stationary
average to every centred letter function. Its limit is an
independent Brownian motion with variance rate
$\sigma_{\perp,w}^2$.

The conditioning event has probability asymptotic to
$(2\pi n)^{-q/2}(\det I)^{-1/2}$ with $I$ evaluated at
$w$. Up to each fixed time $t<1$ the change of law is given
by a ratio of two multinomial probabilities. The numerator
asks for the missing counts in the remaining letters and
the denominator for the prescribed total. The mode estimate
bounds this ratio by $C(1-t)^{-q/2}$. As a function of
the centred count displacement $x$ in units of $\sqrt n$,
it converges uniformly on compact sets to
\[
       (1-t)^{-q/2}\exp\{-x^{\mathsf T}I^{-1}x/(2(1-t))\}.
\]
This is the Gaussian bridge density up to $t$. Hence we get
\eqref{rd:eq:bridge} on every such interval.

For tightness and moments use the two halves. On each half
alone the density relative to independent letters is bounded.
Start the second half afresh at a fixed plane. The maximum
difference of the restarted and actual increments summed
from the midpoint has exponential tail under independent
letters, by \eqref{bar:eq:synchronize} and the argument
preceding \eqref{bar:eq:loss}. Conditioning costs at most
$C n^{q/2}$ in this bound. The discrepancy thus has every
fixed positive moment norm $O(\log n)$ before scaling.
The same estimate, with one further factor $n$ in the tail
bound, follows from \eqref{bar:eq:loss} for the replacement
by $\Pi_r$ at all times. Tightness and the claimed moment
bounds follow. Finally $-\log p_{\omega|n}=nH(p)$ exactly,
which gives the centring and variance assertions at time one.
\end{proof}

\subsection{A local limit with a prescribed composition}

\begin{proof}[Proof of \eqref{rd:eq:llt}]
Use independent letters as before. Work first on planes, and
put $g_p(i)=(\ind_{\{i=j\}}-p_j)_{1\le j\le q}$.
Let $\delta_i(P)$ be the increment of $Z^p$ and consider
on H\"older functions
\[
 L_{\theta,z}f(P)=
 \sum_i p_i\exp\!\left(\ii\theta^{\mathsf T}g_p(i)
                         +\ii z\delta_i(P)\right)f(P_i),
 \qquad \theta\in[-\pi,\pi]^q,\quad z\in\R .
\]
We claim uniform exponential decrease of the powers on
compact subsets away from the origin, for $p$ near $w$.
The estimates \eqref{bar:eq:df} hold with $|z|$ as frequency,
as the count phase is independent of the starting plane.
If the spectral radius were one, the approximate eigenvector
argument of Section~\ref{bar:sec:fourier} would give a
continuous eigenfunction with eigenvalue of modulus one,
nonzero on the stationary support. On that support take its
modulus to be one. Equality in the triangle inequality holds
for every branch.

For $z\ne0$ absorb the count phase and the eigenvalue
$e^{\ii\omega_0}$ by rescaling each exterior generator by
\[
     p_i^{-1}\exp\!\left(-H(p)-\Lambda_r(p)
               +(\theta^{\mathsf T}g_p(i)-\omega_0)/z\right).
\]
This gives precisely the identity \eqref{bar:eq:cob} for
the rescaled generators. Its impossibility in proper rank
was proved for arbitrary positive rescalings. When $z=0$,
coupling gives $[L_{\theta,0}^n f]_\alpha\le
Ce^{-cn}[f]_\alpha$. For a continuous eigenfunction one can
instead couple its values on two starting planes and use
uniform continuity, since the phases are identical. It must
be constant. All the phases must agree, forcing $\theta=0$
by comparison with the last letter. Continuity of fixed powers
and a finite cover now prove the claim.

At the origin the expansion of Section~\ref{bar:sec:fourier}
applies in $q+1$ variables, uniformly near $w$. For the
first two derivatives use the centred count and volume sums
as there. Equivalently, use the joint martingale differences
$(g_p,\xi_p)$ and a bounded correction. The resulting
covariance matrix $\Sigma_p$ has count block $I_p$ and Schur
complement $\sigma_{\perp,p}^2>0$. Consequently the leading
eigenvalue is
\[
       1-\tfrac12(\theta,z)^{\mathsf T}\Sigma_p(\theta,z)
                           +O((|\theta|+|z|)^3),
\]
where $(\theta,z)$ denotes a column. In a fixed small
neighbourhood its powers are bounded by
$C\exp(-cn(|\theta|^2+z^2))$.

For a Schwartz function $f$ with compactly supported Fourier
transform use Fourier inversion in $z$ and Fourier series in
the counts. Uniformly in $x$, the initial plane and
$y\in\Z^q-np'$ with $|y|\le C\log n$, this gives
\begin{multline}\label{rd:eq:joint}
 n^{(q+1)/2}
 \E_p\!\left[f(Z_n^p-x)\ind_{\{C_n-np'=y\}}\right]\\
 =\frac{1}{(2\pi)^{q/2}\sqrt{\det I}}\,
    \frac{1}{\sigma_{\perp,w}}
    \phi_0\left(\frac{x}{\sqrt n\,\sigma_{\perp,w}}\right)
        \int f+o(1).
\end{multline}
Indeed the characteristic function is $L_{\theta,z}^n1(Q)$.
At frequencies divided by $\sqrt n$ the integrand, apart
from the phases of modulus one for $x,y$, converges in
$L^1$ to the Gaussian characteristic function times
$\int f$. The near-zero bound and the compact-frequency gap
justify this assertion. In the Gaussian density one may
replace $y/\sqrt n$ by zero uniformly, giving the displayed
Schur complement.

The same formula holds for the indicator of $[0,h]$. First
use a nonnegative test of the preceding class majorizing the
unit interval, obtained by squaring a dilated real Schwartz
function of compact Fourier support nonzero at the origin.
This gives a uniform bound on every translated unit interval
for the scaled measures. A smooth compactly supported test
can now be approximated in Schwartz seminorms by cutting off
its Fourier transform smoothly. Finally use smooth upper and
lower bounds for the indicator whose integrals differ by
arbitrarily little. Dividing by the count probability proves
\eqref{rd:eq:llt} for $J_Q$.

\emph{Passing to the largest stretch.}
For use at fixed window size, the error in \eqref{bar:eq:loss}
alone would be too large. Instead put
$D_j^*=\log\Pi_r(\omega|j)-\log J_Q(\omega|j)$.
For $k=\lceil C_1\log n\rceil$, choosing $C_1$ large, we have
\begin{equation}\label{rd:eq:early}
     \PP_p\{|D_n^*-D_k^*|>n^{-1}\}\le n^{-q-3}.
\end{equation}
To verify this, take an orthonormal basis of exterior vectors.
For each basis line compare the log stretch to that of the
starting line. The change in this difference from $k$ to
$n$ has absolute first moment $O(e^{-ck})$ by summing
\eqref{bar:eq:synchronize}. At both $k$ and $n$ all the
image lines are within angle distance $n^{-2}$ of the image
of the starting line except with probability $O(n^2e^{-ck})$.
On this event the squared operator norm is between
$1-n^{-4}$ times the squared Hilbert--Schmidt norm and the
squared Hilbert--Schmidt norm, by projecting onto that line.
The logarithm of the Hilbert--Schmidt norm relative to the
starting stretch is a $1$-Lipschitz function of the list of
log stretch differences in the maximum norm. This proves
\eqref{rd:eq:early} by Markov's inequality, adjusting $C_1$.

Condition on the first $k$ letters under the independent law.
The replacement of $D_n^*$ by $D_k^*$ shifts the target for
the remaining volume walk by a known $O(\log n)$, including
the initial contribution to $Z_n^p$. The count target for
that walk also differs from its mean by $O(\log n)$.
Apply \eqref{rd:eq:joint} for $n-k$ steps with the new plane,
enlarging and shrinking the interval at both ends by an
arbitrarily small fixed amount. The Gaussian factor changes
by $o(1)$ uniformly. Average, use \eqref{rd:eq:early} and
let the enlargement tend to zero. Conditioning on the total
counts proves the assertion for $\Pi_r$.
\end{proof}

\subsection{A small but nonzero permutation variance}

For the rational pair of Section~\ref{den:gap} take the
uniform permutation of any counts whose relative frequencies
tend to its critical bias. Then
\[
  \lim_n\frac1n\Var(\log Q_{\omega|n})=\sigma_\perp^2
       \in(1.817\times10^{-22},1.820\times10^{-22}).
\]
The fixed-window limit \eqref{rd:eq:llt} holds also for
$\log Q_{\omega|n}$ with the volume rate of the scaled
matrices at the empirical frequencies. Its asymptotic
constant is large. This is a limit at fixed matrices and
gives no small sample approximation.

Indeed $A_0$ is proximal. Any finite invariant union of
proper nonzero subspaces has its members of largest dimension
permuted, so each such member is invariant by a positive
power of $A_0$. These are coordinate subspaces by its three
distinct positive diagonal entries. The strictly positive
matrix $A_1$ cannot permute them. Thus the rank-one hypotheses
of Theorem~\ref{rd:th:perm} hold. For the fixed first row,
passing from its log norm to the log first entry adds the
terminal function $\log|P\ve_1|$, with $P$ the ending unit
row. This function has a Lipschitz extension from the row
cone, by replacing the argument of the logarithm by its
maximum with $1/2$. Its addition is a bounded coboundary
with initial value zero, so it leaves the corrected increments
unchanged. The sign convention in Chapter~\ref{ch:examples}
negates these increments, leaving both variances unchanged.

In the Fourier proof replace the terminal constant one by
$\exp(\ii z\log\max(|P\ve_1|,1/2))$. It has bounded H\"older
norm on compact frequency intervals and converges to one
in that norm near zero. The local limit follows from the
same inversion. This application at $3/5$ uses no genericity
in the scalar parameter. It is distinct from the assertions
about typical parameters for nonlinear readings below.

\section{An estimate at finite length}\label{rd:sec:finite}

In this example the comparison of two nearby rows gives more.
It controls the interaction of any two letters, uniformly in
all the others. We can therefore estimate the variance on a
single level of the Boolean cube without taking a probability
limit.

\begin{thm}\label{rd:th:slice}
For the matrices of \eqref{den:matrices} take a uniformly
random binary word of length $n$ with exactly $m$ ones. If
\[
       n\ge10^6,\qquad 0.207647\le m/n\le0.207650 ,
\]
then
\[
   1.8175\times10^{-22}<
      n^{-1}\Var(\log Q_{\omega|n})<1.8198\times10^{-22}.
\]
In particular one may round $np$ either way for the critical
bias in \eqref{den:certified}. The estimate holds for every
positive common scalar $t$ multiplying the two matrices.
\end{thm}

\subsection{A comparison on the slice}

Write $S\subset\{1,\ldots,n\}$ for the positions of the ones,
$X_i=\ind_{\{i\in S\}}$ and $Sij=S\cup\{i,j\}$. For a function
$f$ on all subsets, its mixed difference at $S$ disjoint
from $\{i,j\}$ is
\[
     \Delta_{ij}f(S)=f(Sij)-f(Si)-f(Sj)+f(S).
\]
Consider symmetric weights $c_{ij}$ off the diagonal. Put
\[
 Q_c=\sum_{i<j} c_{ij} X_iX_j,\qquad
 s_i=\sum_{j\ne i}c_{ij},\qquad C=\sum_{i<j}c_{ij}.
\]
In this section $Q_c$ denotes a quadratic polynomial, distinct
from the product entry $Q_{\omega|n}$. Set
\[
 \alpha=\frac{m(m-1)(n-m)(n-m-1)}{n(n-1)(n-2)(n-3)},\qquad
 R_c=Q_c-\frac{m-1}{n-2}\sum_i s_i X_i
             +\frac{m(m-1)}{(n-1)(n-2)}C .
\]
All expectations in the next calculation are on the uniform
$m$-slice, $2\le m\le n-2$.

\begin{lem}\label{rd:lem:contrast}
The random variable $R_c$ is orthogonal to constants and
single letters. Its variance is
\begin{equation}\label{rd:eq:Q2}
  \Var R_c=\alpha\left\{\sum_{i<j}c_{ij}^2-
     \frac{\sum_i s_i^2-2C^2/(n-1)}{n-2}\right\}.
\end{equation}
If $c_{ij}\ge0$, $0\le\Delta_{ij} f\le e_{ij}$ everywhere,
and $\sum_{j\ne i} e_{ij}\le d$ for all $i$, then
\begin{equation}\label{rd:eq:nearpos}
   \E[R_c f]\ge
     -\frac{2\alpha(n-3)Cd}{(n-1)(n-2)} .
\end{equation}
If also $f(\{i\})$ is independent of $i$, then
$\Var f\le m d^2/4$.
\end{lem}

\begin{proof}
For fixed $i<j$ sum over ordered pairs $k,l$ with all four
positions distinct. The identity
\[
 \sum_{k,l}(X_i-X_l)(X_j-X_k)=
 (n-1)(n-2)X_iX_j-(n-1)(m-1)(X_i+X_j)+m(m-1)
\]
follows by considering the three values of $X_i+X_j$.
Hence $R_c$ is a weighted sum of these products of differences.
Each product is orthogonal to every affine function by
interchanging the two positions in one of the differences.

More precisely, write $D=(X_i-X_l)(X_j-X_k)$. For a uniform
$(m-2)$-set $T$ of the remaining $n-4$ positions,
\begin{align*}
 \E[D f(S)]
 &=\alpha\,\E_T[f(Tij)+f(Tkl)-f(Tik)-f(Tjl)]\\
 &=\alpha\,\E_T[(\Delta_{ij}+\Delta_{kl}
                  -\Delta_{ik}-\Delta_{jl})f(T)].
\end{align*}
Indeed each of the four relevant patterns has probability
$\alpha$. This expression is at least $-\alpha(e_{ik}+e_{jl})$
under the difference assumptions. Summing, each negative
term has at most $n-3$ choices for its other index, proving
\eqref{rd:eq:nearpos}. For $f=Q_c$ the mixed differences are
$c_{ij}$. The sum over $k,l$ of
$c_{ij}+c_{kl}-c_{ik}-c_{jl}$ is
\[
     (n-1)(n-2)c_{ij}-(n-1)(s_i+s_j)+2C .
\]
This gives \eqref{rd:eq:Q2} since $\E R_c^2=\E[R_c Q_c]$.

Finally, telescope along a set $T$ avoiding $i$. Each
$f(Ti)-f(T)$ differs from $f(\{i\})-f(\varnothing)$ by
a number in $[0,d]$. Thus exchanging a selected and an
unselected position changes $f$ by at most $d$. Draw the
$m$ positions successively without replacement. At each
step the conditional expectations indexed by the next
choice have range at most $d$, by coupling the remaining
choices by the transposition of the two candidates. Their
conditional variance is at most $d^2/4$. Sum over the steps.
\end{proof}

\subsection{Evaluating the error for the rational pair}

\begin{proof}[Proof of Theorem~\ref{rd:th:slice}]
Use units of $10^{-12}$ and write $F(S)=10^{12}\log Q_{\omega|n}$.
Every singleton gives the same value, since $A_0$ fixes both
the first basis vector and its transpose on the respective
sides. With $j-i=h+1$, put
\[
   l_h=10^{12}L_h/M^2,\qquad u_h=10^{12}U_h/M^2
\]
as in Section~\ref{den:gap}. We have
\begin{equation}\label{rd:eq:mixed}
       l_h\le\Delta_{ij}F(S)\le u_h .
\end{equation}
Indeed take the change at $j$ first. It is the logarithm in
the formula for $g$ there, with the actual suffix column
and no expectation or bias term. Changing position $i$
then changes the input row by exactly the comparison
through $h$ intervening letters proved there.

Take $c_{ij}=l_h$ or $c_{ij}=u_h$, writing $L,U$ for these arrays.
Thus $f_-=F-Q_L$ and $f_+=Q_U-F$ meet the hypotheses of
Lemma~\ref{rd:lem:contrast} with $e_{ij}=u_h-l_h$.
We record the bounds used below. All sums start at zero.
\begin{align*}
 6714.55&\le\sum_h l_h^2,\qquad
          \sum_h u_h^2\le6721.52,\qquad 0\le l_h\le51,\\
 \sum_h u_h&\le248,\qquad
 \sum_h(h+1)u_h\le1280,\qquad
 2\sum_h(u_h-l_h)\le0.29 .
\end{align*}
These follow by summing the geometric series and their first
two derivatives as in Section~\ref{den:gap}. Hence $d=0.29$
suffices. Directly
$0.0270696\le\alpha\le0.027071$ and $C\le248n$ for either
array. In particular twice the loss in \eqref{rd:eq:nearpos}
is at most $10$.

For clarity we bound the two effects of the ends of the
word separately. First, the subtraction in \eqref{rd:eq:Q2}
inside braces is nonnegative by Cauchy--Schwarz and at most
$n(2\cdot248)^2/(n-2)$. Also
\[
 \sum_{i<j} L_{ij}^2=\sum_{h\ge0}(n-h-1)_+ l_h^2
 \ge n\sum_h l_h^2-51\cdot1280 .
\]
It follows that
\[
 \Var R_L\ge\alpha(6714.55n-312000),\qquad
 \Var R_U\le\alpha\,6721.52n .
\]
Second, put $b_i=2\sum_h u_h-s_i$ for the upper array.
The two contributions to this deficit run in opposite
directions along the word. Indeed
\[
 b_i=\sum_{h\ge i-1}u_h+\sum_{h\ge n-i}u_h .
\]
The first sequence is decreasing and the second increasing,
so the sum of products of their centred values is nonpositive
(sum pairwise differences multiplied together). Each has
maximum at most $248$ and sum at most $1280$. Consequently
$\sum_i(b_i-\bar b)^2\le 2\cdot248\cdot1280$.
The variance of
$Q_U-R_U$ is
\[
 \left(\frac{m-1}{n-2}\right)^2
 \frac{m(n-m)}{n(n-1)}\sum_i(b_i-\bar b)^2 ,
\]
by the two inclusion probabilities. The displayed estimate
with factors $0.21^2$ and $0.17$ gives an upper bound of
$5000$.

Combining these bounds and using orthogonality gives
\begin{align*}
 \Var F&\ge\Var R_L+2\E[R_L f_-]
          \ge\alpha(6714.55n-312000)-10,\\
 \Var F&\le\Var R_U-2\E[R_U f_+]
            +2\Var(Q_U-R_U)+2\Var f_+\\
       &\le\alpha\,6721.52n+10+2(5000+m\cdot0.29^2/4).
\end{align*}
Dividing by $n$ gives the claim.
\end{proof}

\division{exactreading}{Exact readings}{Exact readings and identities of analytic functions}
When the reading is exact, the conditional law changes
from a countable collection of atoms to a positive dimensional
law. For the matrices of Chapter~\ref{ch:examples} we identify
the atoms by following all parameter derivatives and matching
the resulting analytic curves.

\section{Exact information and the entropy threshold}\label{rd:sec:infinite}

Consider the parameter families of Section~\ref{den:setting}.
The widths $Q_v(t)$ are scalar, the output dimension is $d$,
and $F_j=\log(P_{\omega|j}/Q_{\omega|j}^d)$. In this chapter
put $Z_j=-F_j$. Criticality means $\eta=0$. Given
$Y=\Pi_t\omega$ \emph{exactly}, write
\[
        \mu_Y=\pr_p(\,\cdot\mid Y),\qquad
        I_j^\infty=-\log\mu_Y[\omega|j].
\]
We use the ordinary disintegration of measures on compact
metric spaces. Conclusions about the conditioned measures
are almost sure for the indicated source.

\begin{thm}\label{rd:th:infinite}
For almost every parameter in Definition~\ref{den:regular}
the following hold for every positive row under consideration.
\begin{enumerate}[label=(\roman*)]
\item If $\eta>0$, then
\begin{equation}\label{rd:eq:exactrate}
              I_n^\infty=Z_n+O(\log(n+2))
                      \qquad\text{almost surely}.
\end{equation}
In particular on almost every fibre the conditioned law has
exact dimension $\eta$ in the symbolic metric giving common
prefixes of length $k$ distance $e^{-k}$.
\item Let $p\to p_0$ with $\eta>0$, $\eta_0=0$ and
$\sigma_0^2>0$. Set $B(v)=\sigma_0 W(v)+v$ for standard
Brownian motion on the positive half line. Jointly with
$\eta Z_{\lfloor v/\eta^2\rfloor}\Rightarrow B(v)$,
\begin{equation}\label{rd:eq:infinite}
    \eta I^\infty_{\lfloor v/\eta^2\rfloor}
         \Longrightarrow
       \inf_{x\ge v}B(x)-\inf_{x\ge0} B(x).
\end{equation}
Use linear interpolation and convergence on compact time
intervals. The expectations converge as well. In the uniform
case, the best success probability for guessing the first
$\lfloor v/\eta^2\rfloor$ letters without error tends, at
each $v>0$, to
\[
               \PP\{\arg\min_{x\ge0}B(x)>v\}.
\]
The common prefix length of two draws given $Y$, multiplied
by $\eta^2$, converges in law to this time of minimum.
\item For $\eta<0$ or $\eta=0$ with $\sigma^2>0$, almost
every point has an atomic conditional law of finite entropy,
concentrated on a countable set of addresses. Under the
uniform hypothesis the address is determined almost surely.
\end{enumerate}
\end{thm}

In (iii), finite entropy holds also after averaging in the
observation. The hypothesis at $\eta=0$ is important.
For the general prefix-dependent condition a first letter
can disappear completely. Section~\ref{rd:sec:analytic}
will describe exactly what can disappear in the
three-dimensional example.

\subsection{An approximation retaining the labels}

We first justify keeping a long word with the observation
in a density estimate. Write $\nu_v$ for the image of the
restriction to $[v]$, $f_v$ for its density in the positive
excess case, and $g_{N,v}$ for its dyadic histogram at level
$N$, always without renormalization. There exist constants
$c_0,c_t,C_t>0$ such that, simultaneously when $\eta>0$,
\begin{equation}\label{rd:eq:labels}
       \sum_{|v|=l}\|g_{N,v}-f_v\|_1
         \le C_t e^{-c_t\eta^2 N}
           \qquad(0\le l\le c_0\eta N).
\end{equation}

Indeed in the proof of Lemma~\ref{den:block} one can
decrease the depth coefficient $b$ of the regular prefix
so that all the estimates there still hold. The groups
already remember this entire prefix. Before smoothing
at two levels in $[n,2n]$, keep the extra labels through
length at most $\lfloor b a n\rfloor$, where $a\le\eta<2a$.
The groups need no further subdivision. In the triangle
inequality, summing over labels counts each group once,
and the deleted mass is also counted just once at each
endpoint. Doubling successive levels gives the same conclusion
for the density limit, since the labels remain fixed through
the doubling. The estimate comparing smoothing to dyadic
averaging starts at $\lfloor N/2\rfloor$. The gradient
bounds there sum without any factor for the number of labels,
since they are proportional to the label masses. Taking
$c_0$ sufficiently small proves \eqref{rd:eq:labels}.
For bounded $\eta^2 N$ one can use the bound two.
Shorter labels follow also by summing the longest ones.

\section{The future minimum at infinite precision}\label{rd:sec:future}

Here and in the next chapter we use the following version
of the finite prefix estimates. Let $L$ be first crossing
of $Q_{\omega|k}\le e^{-u}$. We use cubes or ball noise
as before, with this width threshold. Let $b_j$ be the
density at the reading of the contribution from the
sampled length $j$ prefix, in the convention of
Lemma~\ref{rd:lem:prefix}. In particular for the dyadic
instrument at $u=N\log 2$, $b_j=g_{N,\omega|j}(Y)$.

\begin{lem}\label{rd:lem:regular}
For almost every parameter, for every $D>0$, with probability
$1-O_{t,D}(u^{-D})$ the following hold for $0\le j\le L$:
\begin{equation}\label{rd:eq:prefixreg}
         \log b_j=-\min_{j\le i\le L} Z_i+O_{t,D}(\log u).
\end{equation}
In the uniform case, or within a \emph{fixed} regular prefix
of length $l$ at the given parameter, we also have
\begin{equation}\label{rd:eq:outsidebranch}
    b_l-b_j\le u^{C_{t,D,l}}\exp(-\min_{l\le i<j}Z_i),
             \qquad l<j\le L .
\end{equation}
Use $l=0$ in the uniform case. The bounds are uniform on
compact sets of rows and uniform in deterministic grid choices
in the sense of Lemma~\ref{rd:lem:prefix}.
\end{lem}

\begin{proof}
The lower bounds use \eqref{den:diam}, the bounded overshoot
and the counting argument in Lemma~\ref{rd:lem:prefix}.
For upper bounds, pairs splitting after $i$ letters need be
within $Ce^{-u}$. Restrict first to $i\ge l$ on a length
$l$ regular prefix. For a fixed first address, the contribution
from this split averaged in a small parameter box, with the
prefix cutoff, is at most
\[
         C(u+2)^C e^{Cl} P_{\omega|i}Q_{\omega|i}^{-d}
\]
by \eqref{den:sublev}, using a frozen row and width.
As in Section~\ref{den:local}, continue both words
deterministically after $C_1u$ letters with $C_1$ large,
increasing the radius by a constant factor. A mesh of size
$O(u^{-5})$ for rows and parameters has polynomial cardinality.
At each integer level the widths and word probabilities
change by bounded factors on their boxes, and one enlarged
radius works up to the next level. Markov's inequality
for the contribution divided by $P_{\omega|i}Q_{\omega|i}^{-d}$
followed by summation gives the claimed arbitrary polynomial
probability bound at typical parameters with a polynomial
factor in the estimate, also for $l\le C_2\log u$ for
any fixed $C_2$. More explicitly one can bound the exceptional
mass of first strings at each representative row by integrating
in the box and then using Markov again, choosing the first
power to absorb both the net size and $u^D$. Regularity
at the actual parameter makes the cutoff one.

Sum through $L-1$. All later splits together cost at most
$C e^{du}P_{\omega|L}\le C e^{-Z_L}$ by the overshoot.
This proves both upper bounds starting within a regular
prefix. Take $l$ a sufficiently large multiple of $\log u$
at the given parameter, using countably many choices and
\eqref{den:good}. For $j<l$ the full mass $b_0$ is at most
$u^{C_{t,D}} b_l$ outside an event of the required size:
the posterior mass $b_l/b_0$ of the sampled prefix is
below $\delta$ with probability at most $|\cA|^l\delta$.
This proves \eqref{rd:eq:prefixreg} also there. No comparison
of different first branches was used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rd:th:infinite}(i) and (ii)]
Use an integer $M$ tending to infinity. In (i) use $M=n$,
and in (ii) use $M=\lceil\eta^{-2}\rceil$. Take
$N=M^2$ in \eqref{rd:eq:labels}. For any fixed $K$ the
logarithms of $g_{N,\omega|j}(Y)$ and $f_{\omega|j}(Y)$
are within one simultaneously for $0\le j\le KM$ except
at exponentially small cost in $M$. Indeed a log error
larger than one costs at most a constant times the sum
of the $L^1$ errors at that depth, since sampling uses the
density $f_v$ on a word $v$. At a sampled point
\[
                  I_j^\infty=\log f(Y)-\log f_{\omega|j}(Y).
\]
Consequently except at cost $O_{t,D,K}(M^{-D})$, uniformly
in this range,
\begin{equation}\label{rd:eq:trueinf}
 I_j^\infty=\min_{i\ge j} Z_i-\min_{i\ge0}Z_i+O_{t,D,K}(\log M).
\end{equation}
In fact $L\asymp M^2$ for this reading, and the infinite
minima replace those through $L$ by \eqref{den:azuma}.
With exponentially high probability $Z_i\ge\eta i/2$
for all $i\ge c M^2$, by summing over dyadic blocks,
whereas $|Z_j|\le C K M$ for $j\le KM$.

For fixed $\eta>0$ the minimum after $n$ differs from $Z_n$
by $O(\log n)$ almost surely by the same drift estimate,
uniform in the state at $n$. For instance sum over forward
lengths $i\ge1$ the bounds $C e^{-c(\eta i+x)^2/i}$
for a drop by $x$, enlarging $C$ for the bounded correction.
This proves (i). For (ii) use the invariance principle in
Section~\ref{den:walk}. Beyond time $A M$ the probability of
ever dropping below half the linear drift is $O(e^{-cA})$
for $A\ge1$, by the same dyadic argument. This justifies
taking half-line minima on compact intervals of starting
times. It gives uniform moment bounds for the scaled global
depth as well, by the maximal inequality up to $A M$ at
height $A\sqrt M$. On exceptional sets one uses
$\PP\{\max_{j\le KM} I_j^\infty>z\}\le
(1+\lfloor KM\rfloor)|\cA|^{\lfloor KM\rfloor} e^{-z}$
and Cauchy--Schwarz. These bounds prove the expectation
convergence.

For the last claims use \eqref{rd:eq:outsidebranch} with
$l=0$ at the fine dyadic level. If the limiting minimum
occurs beyond $v$, the earlier segment is separated from
it by a strictly positive gap, so $1-b_j/b_0$ tends to
zero on this part in the sense of the cut argument in
Section~\ref{rd:sec:twins}. For this comparison one can
transfer the ratios themselves: the mean absolute difference
between the two posterior vectors in $\ell^1$ is bounded by
the sum in \eqref{rd:eq:labels} plus the error for the
unlabelled density, by clearing denominators. If the minimum
comes earlier use \eqref{rd:eq:trueinf}. The limiting minimum
time is finite, unique and has no atom at a fixed cut by
positive drift and absolute continuity with respect to
Brownian motion on compact intervals. Apply the guessing
bound and a finite mesh as before.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rd:th:infinite}(iii)]
Condition additionally on any fixed regular prefix of length
$l$. Take $j>l$ fixed. The right hand side of
\eqref{rd:eq:outsidebranch} grows at most polynomially
in $u$, while $b_l$ grows faster than any fixed power in
probability by \eqref{rd:eq:prefixreg}. Indeed for negative
excess $Z$ has negative drift, and at zero excess its
minimum divided by $\sqrt u$ has a strictly negative
Brownian limit in distribution. The fixed initial prefix
changes neither conclusion. Thus given that prefix and the
dyadic cell, the posterior mass of the sampled $j$-word
tends to one in probability. It follows that the word is
determined almost surely by the prefix and the exact point.
For instance take best guesses along a subsequence with
summable errors. Intersect over $j$ and over the countably
many prefixes.

The first regular prefix is a discrete label with exponentially
decaying length tail by \eqref{den:good}. Its entropy is finite,
by summing first over lengths and then over the words of each
length. Hence the whole address is a function almost surely
of $Y$ and this label, with conditional entropy bounded by
the label entropy. The empty prefix serves in the uniform case.
\end{proof}

\section{Which ambiguity survives for analytic readings?}\label{rd:sec:analytic}

Return to \eqref{den:matrices} on $0.59\le t\le0.61$.
Fix a nonconstant real analytic observation $h$ as in
Theorem~\ref{den:analytic}. For distance from a fixed centre
take $h$ to be the \emph{squared} distance for the following
exact question. Write $X_t(\omega)$ for the three-dimensional
series. For equal-length words define $u\sim v$ if
\begin{equation}\label{rd:eq:identity}
       h(f_{u,t}(x))=h(f_{v,t}(x))
       \quad\text{for all } x\in\mathcal B,\quad 0<t<0.61.
\end{equation}
We have displayed the parameter on the affine maps. This
relation concerns analytic functions and is independent of
the probabilities and of the parameter at which the observation
is made.

\begin{thm}\label{rd:th:identity}
For almost every $t$ and every $0<p<1$ with
$\eta=h_{\rm bin}(p)+\log t+\lambda(p)\le0$, two independent
addresses drawn given $h(X_t)$ are almost surely of the form
\begin{equation}\label{rd:eq:finiteid}
                u\alpha,\ v\alpha,\qquad u\sim v .
\end{equation}
Conversely all such substitutions preserve the observation.
Thus the exact point determines the entire address almost
surely if and only if there are no distinct equivalent words.
For every fixed centre the distance reading has this
uniqueness property for almost every $t$.
\end{thm}

In this range $p\notin[1/3,2/3]$ and both critical biases
have positive variance by Section~\ref{den:cones}.

\subsection{All parameter derivatives are visible}

Write $H_j(t,\omega)=\partial_t^j h(X_t(\omega))$.
For each fixed $j$ these functions and two further derivatives
are uniformly bounded on a slightly larger parameter interval.
On a length $k$ word $v$ the diameter of the values of $H_j$
is at most
\[
                  C_j(k+1)^j Q_v(t).
\]
Indeed the dependence on the tail enters $X_t$ through
$t^k A_v$, with $\|A_v\|\le C R_v$. Differentiate the
difference of the two observations using the integral of
the gradient on their connecting segment.

We claim that for almost every $t$ and every indicated $p$,
each $H_{j+1}$ is almost surely determined by $H_j$.
Take $r=2^{-N}$ and a fixed $\epsilon>0$. For any two
addresses, the parameter set on which
\[
       |H_j-H_j'|\le2r,\qquad |H_{j+1}-H_{j+1}'|>\epsilon/2
\]
has length at most $C_{j,\epsilon} r$. Partition the interval
into finitely many pieces so short that on any piece meeting
the set the derivative has constant sign and modulus at least
$\epsilon/4$, using the next derivative bound. Replace tails
deterministically after $C_j'N$ letters so the two truncation
errors for each address are $o(r)$. Integrate over pairs and
apply Markov's inequality with a polynomial allowance on
a net of biases with mesh $N^{-2}$ on compact subintervals
of $(0,1)$. The truncated string probabilities are comparable
within each cell. Thus for almost every $t$, simultaneously
in $p$ on the compact set, the independent pair probability
for differences at most $r$ and greater than $\epsilon$,
respectively, is at most $C_{t,j,\epsilon} r N^C$.
Use a countable sequence of $\epsilon$ decreasing to zero.

Yet the length $r$ dyadic cell of $H_j$ containing a sampled
point has mass greater than $r N^A$ with probability tending
to one for every fixed $A$. Indeed the lower counting bound
in \eqref{den:lowfixed} for $H_j$ loses at most $C_j(N+1)^j$
in the number of cells. Use all prefixes through the width
crossing and the minimum argument in the proof of (iii).
For two draws given the dyadic index, restrict to cells
above this threshold. Their probability of differing in
$H_{j+1}$ by more than $\epsilon$ is at most
$C_{t,j,\epsilon}N^{C-A}$ by the independent pair bound,
since one divides by the cell mass just once. With $A>C$
the averaged conditional variance tends to zero, by boundedness.
The exact value can only reduce this mean square error.
This proves the claim.

It follows that almost surely two draws given the observation
agree in all derivatives, including order zero. The sample
curves are real analytic on a connected neighbourhood of
$[0,0.61]$, by the locally convergent matrix series and the
domain of $h$. Thus the two curves agree identically.

\subsection{Matching two identical curves}

The next argument uses the binary alphabet and the positivity
of the matrices on the cone. We include the details since
identity of scalar curves need not give identity of first
letters.

\begin{proof}[Completion of the proof of Theorem~\ref{rd:th:identity}]
Fix a good parameter and bias. Let $\Gamma$ be the joint law
of two addresses drawn independently given the reading. It
has both marginals $\pr_p$. For a typical address $\omega$
the function
\[
       B_\omega(s)=Dh(X_s(\omega))v_\infty(\omega),\qquad
       v_\infty(\omega)=\lim_k v_{\omega|k},
\]
is analytic and nonzero as a function. At the given $t$
this follows from \eqref{den:minor}, \eqref{den:beta} and
summability: the error of replacing the limiting expression
by $\beta_{\omega|k}(t)$ decreases faster than the lower
bound $e^{-\gamma k}$.

For $\Gamma$-almost every pair $(\omega,\nu)$ we can, for
\emph{each} sufficiently large $k$, find another pair
$(\omega',\nu')$ of identical curves with $\omega'$ first
differing from $\omega$ at $k+1$, and $\nu'$ agreeing
with $\nu$ up to a length tending to infinity. To see this,
for each fixed cylinder $J$ in the second coordinate take
the density of $\Gamma(\,\cdot\,\times J)$ relative to
$\pr_p$. At almost every pair with $\nu\in J$ this density
is positive at $\omega$. The averages over shrinking prefix
cylinders tend to the density, by martingale convergence.
The averages on their sibling cylinders tend to the same
value by subtraction, since the two proportions are bounded
below. Thus every sufficiently late sibling can be coupled
to a point in $J$ with identical curve. Intersect over all
$J$ and increase their lengths sufficiently slowly.

If $\omega'$ first differs at $k+1$, then for $s>0$ small
\begin{multline}\label{rd:eq:splitcurve}
 \frac{h(X_s(\omega))-h(X_s(\omega'))}{s^k R_{\omega|k}}
  =\big(B_\omega(s)+O(0.84^k+s^k)\big)
          (\omega_{k+1}-\omega'_{k+1})\,U_k(s)
          +O(0.84^k+s^k),
\end{multline}
where $U_k(s)=\ell_{\omega|k} b+O(s)$ is positive and bounded
above and below uniformly. Indeed integrate the derivative
on the segment, and apply \eqref{den:minor} to the difference
of the two tails starting at $k+1$. The sign in the formula
comes from the two different binary letters. All errors are
uniform on a fixed small interval. We use $s$ fixed first
and then take $k$ large.

In particular the other two addresses $\nu,\nu'$ must also
split, say after $j$ letters, where $j\to\infty$. Choose
two distinct small positive arguments where both $B$'s are
nonzero. At each such argument the absolute differences
in \eqref{rd:eq:splitcurve} before division are comparable
to $s^k R_{\omega|k}$ and $s^j R_{\nu|j}$, respectively.
They are equal because both pairs of curves agree. Dividing
the two comparisons shows that $j-k$ is bounded.

In fact $j-k$ is eventually the same integer. Along any
subsequence with $j-k=c$ constant, the ratio
$R_{\omega|k}/R_{\nu|j}$ is bounded above and away from
zero by either comparison. For every sufficiently small
fixed $s>0$, on taking $k$ to infinity in the bounds from
\eqref{rd:eq:splitcurve}, this gives
\[
               |B_\omega(s)|\asymp s^c |B_\nu(s)|
\]
with constants independent of $s$. Therefore $c$ must be
the difference of the two orders of vanishing at zero.
Moreover at one fixed small $s$ the signs in
\eqref{rd:eq:splitcurve} show that $\omega_{k+1}$ and
$\nu_{k+c+1}$ are eventually always equal or eventually
always opposite. The latter case contradicts the common
limiting frequency $p\ne1/2$. Thus the two addresses are
$u\alpha,v\alpha$ for finite words, possibly of different
length so far.

\emph{Eliminating the shift.}
There are countably many choices of $u,v$. For any choice
occurring with positive probability the identity of curves
holds on a positive $\pr_p$-measure set of common tails,
by the first marginal. For any fixed $0<s<0.61$, a real analytic
function on a connected neighbourhood of $\mathcal B$
vanishing on a positive mass of $X_s$ must vanish identically.
Indeed, were it nonconstant, its normalized pullbacks as
in Section~\ref{den:generic} would have positive oscillation
on $K_s$, uniformly over the words. This follows from
compactness, the derivative test and the comparison on
segments there (all constants here may depend on $s$).
Along prefixes of a density address of the zero set, however,
the conditional probability of that set tends to one.
A uniformly convergent subsequence of the normalized pullbacks
then has constant limit on $K_s$, since the tail has full
support and the subtracted constants are bounded after
normalization on this subsequence by the presence of zeros.
This is impossible.

Apply this uniqueness to
$h\circ f_{u,s}-h\circ f_{v,s}$ to get the identity for all $0<s<0.61$. If $|u|<|v|$,
differentiate at $x=0$ to any order $m\ge1$ in $x$, and
divide by $s^{m|u|}$. As $s\downarrow0$ the longer side
vanishes. Since $A_u$ is invertible, every nonconstant
derivative of $h$ at $f_{u,0}(0)$ vanishes, a contradiction.
Exchanging the words proves equality of lengths. This proves
\eqref{rd:eq:finiteid}. Conversely substitutions in
\eqref{rd:eq:identity} preserve the reading, and replacing
one fixed positive-probability word by another preserves
null sets on the two cylinders. A nontrivial substitution
therefore precludes almost sure decoding.

For squared distance from $z$ the quadratic coefficients in
\eqref{rd:eq:identity} give $A_u^{\mathsf T}A_u=A_v^{\mathsf T}A_v$.
The positive determinants of $A_0$ and $A_1$ differ by the
rank-one update formula, so the numbers of ones agree.
The linear coefficients give
\[
 A_u^{\mathsf T}(f_{u,s}(0)-z)=
 A_v^{\mathsf T}(f_{v,s}(0)-z).
\]
For $j\ge1$ the coefficient of $s^j$ on the left is nonzero
exactly when the letter $u_{j+1}$ is one, since
$A_u^{\mathsf T} A_{u|j} b\ne0$. The two words therefore
agree after the first letter, and the total counts determine
that letter as well. Taking a square root changes no exact
fibres.
\end{proof}

\subsection{An example with one invisible letter}\label{rd:sec:invisible}

Take $h(x)=x_2-x_3$ and let $\ell=(0,1,-1)$. We have
$\ell b=0$ and $\ell A_0=\ell A_1$. Thus the entire first
letter is lost. It is the only possible discrepancy in
\eqref{rd:eq:finiteid}. Indeed $\ell A_w b>0$ for every
nonempty word: after one step the row $(x,y,z)$ has $x\ge0$,
$y>0$ and $y+z>0$. Both matrices preserve these inequalities
since the rank-one addition is nonnegative on such rows and
$5/6>75/101$. The nonconstant coefficients in the translation
polynomial $\ell f_{u,s}(0)$ therefore detect all letters
after the first. In this example the information lost even
at infinite precision is exactly $h_{\rm bin}(p)$.

\division{analyticreading}{Nonlinear readings}{What a nonlinear reading can forget}
We return to finite precision in the three-dimensional
example. An exact ambiguity among early letters changes the
probability of guessing the whole word. The statistical
experiment survives this ambiguity.

\section{A correction for the first letters}\label{rd:sec:overlap}

We retain the observation $h$ of Theorem~\ref{den:analytic},
allowing ordinary distance itself. Return to finite precision
and fix either critical bias. Write $O_u$ for the reading of
$Y=h(X_t)$, using the grid or ball instrument on the line.
Use $L=\min\{k:Q_{\omega|k}(t)\le e^{-u}\}$,
$n=\lfloor u/\chi\rfloor$ and $Z_k=-F_k$. For this walk
$\psi$ is the \emph{negative} of the correction in
\eqref{den:correction}. The state is the row of
Section~\ref{den:cones}. Use this state in place of the
plane in the scores and in \eqref{rd:eq:tilt}.
Define
\[
  b_*=\E\max_\alpha\mu_Y\{\alpha\},\qquad
  c_*=\E\sum_\alpha \mu_Y\{\alpha\}^2,\qquad
  A(x)=1-\tfrac2\pi\arcsin\sqrt x .
\]
The maxima and sums are over the atoms. Equivalently take
limits of maxima and sums of squares of prefix probabilities.

\begin{thm}\label{rd:th:overlap}
For almost every $t$ the following conclusions hold.
\begin{enumerate}[label=(\roman*)]
\item The information process and expectations in
Theorem~\ref{rd:th:prefix} are unchanged. For $0<x<1$ the
best chance of guessing the whole prefix of length
$\lfloor nx\rfloor$ tends to $b_* A(x)$. The chance that two
independent draws given the reading agree through that length
tends to $c_* A(x)$. For any fixed distance centre both
factors equal one. For $h(x)=x_2-x_3$ they equal
$\max(p,1-p)$ and $p^2+(1-p)^2$, respectively.
\item The conditional score and likelihood conclusions of
Theorems~\ref{rd:th:posterior} and \ref{rd:th:information},
the entropy derivatives of Corollary~\ref{rd:cor:jets}
and the exact count conclusions of
Theorems~\ref{rd:th:counts} and \ref{rd:th:cuts} all hold.
In particular the finite ambiguity in the preceding example
affects exact word guessing but has no effect on these limits.
\end{enumerate}
\end{thm}

Both constants admit finite-word approximations. If $\mathcal J_l$
denotes the partition of length $l$ words under $\sim$, then
\begin{equation}\label{rd:eq:ambiguity}
 b_*=\lim_{l\to\infty}\sum_{J\in\mathcal J_l}\max_{v\in J} P_v,
 \qquad
 c_*=\lim_{l\to\infty}\sum_{J\in\mathcal J_l}
             \frac{\sum_{v\in J}P_v^2}{\sum_{v\in J}P_v}.
\end{equation}
These formulas use only identities of functions and the bias.
Indeed reveal the class of the first $l$ letters and the
entire tail. This determines $Y$. Given the extra data, the
relative weights within the class are $P_v$ by independence.
For almost every $Y$ this partitions its atoms into increasing
classes. Two such atoms belong to the same class eventually
by Theorem~\ref{rd:th:identity}, since each pair has positive
conditional probability. One class therefore carries mass
tending to one. The largest atom and the collision probability
with the extra data, averaged conditionally on $Y$, tend to
their original values. This proves \eqref{rd:eq:ambiguity}.

\subsection{Removing a discrete label}

We give a useful observation about the order of conditioning.
Let $J$ be a fixed countable label of the address and $O_u$
a noisy reading conditionally independent of the address
given $Y$, from which $Y$ can be estimated with error tending
to zero in probability. Then
\begin{equation}\label{rd:eq:markov}
    \E\|\mathcal L(J\mid Y)-\mathcal L(J\mid O_u)\|_1\to0 .
\end{equation}
Indeed truncate the label and approximate each conditional
probability given $Y$ in $L^1$ by bounded continuous functions
on the compact range, extended continuously and boundedly to
the ambient space. Evaluate them at the estimated point and
use conditional contraction. The claim follows by sending
the truncation error to zero. The same proof works uniformly
for our grids and ball noise.

Suppose a discrete variable $T_n$ can be recovered with
small error from $Y$ and also with small error from $(O_u,J)$.
Then it can be recovered with small error from $O_u$ alone.
In fact take the estimate from $Y$ as a proxy. Replacing
$J$ by an independent draw given $O_u$ costs at most
\eqref{rd:eq:markov} in testing the proxy, by the conditional
independence just stated. Transferring to the proxy and back
costs at most twice the error from $Y$. A deterministic
optimal decision does at least as well. This argument works
also for a bounded vector with mean norm error, by bounded
loss and conditional Jensen. With uniformly bounded moments
of every order one can truncate and then pass to any fixed
finite moment.

\subsection{Proof of the decoding assertions}

Take $J$ to be the first regular prefix at the given parameter.
It is finite almost surely. The proof of
\eqref{rd:eq:profile} applies directly by
\eqref{rd:eq:prefixreg}, using \eqref{den:azuma} for the
clock. Given $(O_u,J)$, the two prefix bounds of
Lemma~\ref{rd:lem:regular} within each fixed branch give
the entire argument of Section~\ref{rd:sec:twins}. In fact
the posterior mass of the sampled $k$-word within the branch
is $b_k/b_{|J|}$ once $k\ge |J|$. The extra initial segment
is fixed. Thus the triple $(m_n,s_n,A_n)$ is recoverable
up to vanishing error from $(O_u,J)$, first in probability
and then in every finite moment. Here the joint invariance
principle follows exactly as before by contraction of the
row process.

It is also recoverable to this accuracy from $Y$. For
two exact posterior draws the letters agree from some
finite random time on, by Theorem~\ref{rd:th:identity}.
The sums of their increments and of any given H\"older
scores differ by bounded amounts along the whole path,
with a random bound, by contraction. Thus the minima and
their rescaled locations agree up to $o(1)$ in probability,
using uniqueness of the limiting minimum. The scores at
these times agree on the same scale by tightness. Conditional
Jensen gives recovery from $Y$. Applying
\eqref{rd:eq:markov} proves the observation assertion of
Theorem~\ref{rd:th:posterior} for the triple.

Fix $x\in(0,1)$, write $k=\lfloor nx\rfloor$ and let
$E_n=\{s_n>x\}$. Its indicator is now estimable from the
reading with vanishing error. On this event the segment
from position $l+1$ through $k$ is recoverable from $O_u$
up to an error tending to zero as $u\to\infty$ and then
$l\to\infty$. To see this, give the segment a dummy value off
$E_n$. It can be read from $(O_u,J)$ with vanishing error
by the branch comparison. For two draws given $Y$ the
probability of different values is bounded by $o(1)$ plus
the probability that their aligned tails after $l$ differ.
This latter probability tends to zero by
\eqref{rd:eq:finiteid}. Use the discrete version of the
preceding observation. On the complement of $E_n$ the
posterior mass of the actual $k$-word tends to zero in
probability by \eqref{rd:eq:prefixreg} and the positive gap
at the cut. Every guess has negligible success on this
part by the same squared error bound as in
Section~\ref{rd:sec:twins}.

Consequently, up to the indicated error, the optimal success
probability is the expectation of $\ind_{E_n}$ times the
maximum conditional mass of an $l$-word given the reading.
Indeed one can use an estimate of $E_n$ from the reading
in both the upper and lower bounds, and in the lower bound
append the recovered segment. Likewise for the collision
probability one takes the sum of the squared masses. In
this case use the same segment estimate on both posterior
draws. The fixed $l$ conditional masses can be replaced by
those given $Y$ by \eqref{rd:eq:markov}. Finally the event
$E_n$ is asymptotically independent of every fixed bounded
address function. Approximate the function by cylinder
functions and use the invariance principle from each fixed
prefix. We obtain the factors in part (i) on sending $l$
to infinity. The example and distance assertions follow
from the preceding chapter.

The rank proof for earlier counts needs only that their
conditional information before the minimum is $o(\log n)$
in probability on the part under consideration. Indeed the
segment estimate leaves a list of at most $2^l$ possibilities,
with arbitrarily small limiting failure for large fixed $l$.
The small probability bound for lists in
Section~\ref{rd:sec:cuts} applies also after revealing the
linear combination, using the same list. Thus it gives this
version of the earlier-tuple estimate, which suffices for both
chain inequalities.

\section{From contracting rows to a nonlinear reading}\label{rd:sec:transfer}

\begin{proof}[Completion of the proof of Theorem~\ref{rd:th:overlap}]
We give the changes in the spatial proof. The parameter
can occur in the analytic reading and in the critical bias.
Keeping the centre fixed in a distance reading is allowed.

\emph{The walk.}
The contraction in Section~\ref{den:cones} gives
\eqref{bar:eq:synchronize} directly, including for smaller
H\"older exponents. The correction, variance and second
Poisson equation are those in Section~\ref{den:walk},
with the change of sign. Thus the proof of
Section~\ref{bar:sec:survival} gives the same survival and
endpoint bounds, uniformly on compact critical sets with
variance bounded away from zero. That proof needs only
the two bounded corrections, bounded jumps and the positive
variance bound. The clock estimate follows from
\eqref{den:azuma}. In the backward estimate
\eqref{rd:eq:backward} one can even avoid the logarithmic
loss. In fact
\[
  A_i^{\mathsf T}=D A_i D^{-1},\qquad
           D=\operatorname{diag}(1/5,5,5),
\]
so the $(1,1)$ entry of a product is unchanged on reversing
the word. The cost of a suffix computed after a prefix
differs by a bounded amount from its fresh cost by
\eqref{den:width}. The backward proof therefore applies
to the same row process with the sign reversed.

\emph{The new observation after a prefix.}
As in Section~\ref{rd:sec:binary}, use a polynomial net on the
critical set with mesh $O(u^{-5})$, freezing the bias and the
walk at the representative $(t_*,p_*)$ on each box, but
keeping the actual observation map. A box can be enlarged
by a constant factor about the representative. Up to $Cu$
letters the log widths and probabilities change by $O(u^{-4})$.
The states are independent of the parameter, and we use
a fixed H\"older field centred separately at the two biases.
All comparisons of actual laws with the frozen ones are
made on the whole signed tests by coupling, as in
Section~\ref{rd:sec:common}. The change of clock centre
$u/\chi$ is $O(u^{-4})$ on a box: the stationary average of
the width cost is Lipschitz in the bias by coupling letters
and summing their geometrically decreasing effects.
In particular all integer margins used in the proofs can
be retained with the original terminal and count indices.

On an entrance $v$ subtract the image of one point of the
cylinder and divide by $Q_v(t_*)$. This preserves the
$L^1$ norm of densities. The new support is bounded and a
continuation of length $i$ has diameter at most $C\overline a^i$,
where $\overline a<1$ is the upper width factor in
Section~\ref{den:setting}. The ball radius becomes
$\delta=e^{-u}/Q_v(t_*)$. It is exponentially small in $u$
on the retained entrances in Section~\ref{rd:sec:last}, and
at most $e^{-c n^{4/5}}$ in Lemma~\ref{rd:lem:refresh}.
Here $n\asymp u$ denotes the relevant horizon. The short
cylinder argument for the smoothed signed density thus
applies without change, since survival starts at the state
at $v$ and the support diameter is all we used of the map.

\emph{The high frequency comparison.}
We verify the common input for the signed score, refreshed
counts and the lists in Section~\ref{rd:sec:cuts}. Let $p'$
be the short length, either $\lfloor n^{1/8}\rfloor$ or
$\lfloor\sqrt n\rfloor$, and $\gamma=e^{-\epsilon p'}$.
Use the same entrance, survival and height restrictions as
in the respective proofs, requiring the height after the
entrance to exceed $A\log n$ from $\lceil\epsilon_0p'\rceil$
through the frozen width crossing. Its location is within
the allowed horizon except for the clock error. We need
no restrictions after the crossing.

For this estimate only, discard irregular prefixes of total
length $\ell=\lceil C_2\log n\rceil$. At the actual parameter
the cost is at most $C_t e^{-c_t\ell}$ by \eqref{den:good}
and comparability on finite strings. The cost is paid over
all entrances together. Use a sufficiently large positive
integer $C_2$, on the intersection of the full measure sets
for all these integers. Partition each retained measure by
that prefix, keeping the separate restrictions with their
original masses. Even if
the entrance is shorter than $\ell$ there are only
polynomially many labels. On a fixed label $a$ use the bump
of Section~\ref{rd:sec:binary} times $\zeta_a(t)$ in the
squared norm. It equals one on the regular part of the box.
The signed address weights and all other deletions are
frozen. In particular no parameter derivative of a survival
condition is taken.

At a split $i$ letters beyond $v$, put $w$ for the complete
common prefix, $Q=Q_w(t_*)/Q_v(t_*)$. The difference after
rescaling is $D(t)/Q_v(t_*)$ in the notation of
Definition~\ref{den:regular}. The estimates
\eqref{den:upreg}--\eqref{den:lowreg} for this difference
have scale $Q$ and only polynomial losses, because
$|w|\le Cu$ and $\ell=O(\log n)$. With $F$ the kernel of
Section~\ref{rd:sec:binary}, the integral against the cutoff
is bounded in absolute value by
\[
 \begin{cases}
 C n^C\gamma Q^{-2},&i<\epsilon_0p',\\
 C n^C Q^{-1},&i\ge\epsilon_0p'\text{ before crossing}.
 \end{cases}
\]
For the first bound $\gamma/Q$ is exponentially small in
$p'$ by choosing $\epsilon_0$ small. On a neighbourhood of
the cutoff support where the rescaled difference has modulus
at most $C\gamma$, its derivative is at least $n^{-C}Q$ in
modulus. Decompose the bump by a smooth partition on intervals
of a sufficiently small inverse polynomial length, so the
derivative bound persists on each relevant piece. In the
new variable the bump has derivative bounded by $C n^C Q^{-2}$.
Use $\int F=0$, support of radius $C\gamma$ and bounded
$L^1$ norm. For the second bound use \eqref{den:sublev}
at the two radii $\delta$ and $\gamma$ as before.

For $i<\epsilon_0p'$ the exponential gain absorbs even
$Q^{-2}$. Thereafter the mass on the continuation prefix
divided by $Q$ is at most $C n^{-A}$ by the height condition.
All pairs together through a stopping cylinder cost at most
$C n^{-A}$ after summing over stopping cylinders, by
$Q\le\delta$ there and the bound $C/\delta$ on $F$.
This proves arbitrary polynomial decay of the integrated
squared errors by increasing $A$. It pays for the labels,
boxes and time indices. Sum with the entrance weights and
restore the deletions as in Section~\ref{rd:sec:last}.
In particular, the short cylinder cancellation used the
full signed measure before the partition by regularity labels.
We obtain \eqref{rd:eq:tv}, the refresh bound and the list
estimate for ball readings at integer levels.

\emph{Grid boundaries and tails.}
We claim a bound $C_t e^{-c_t v}$ on the probability of
lying within $e^{-u-v}$ of a grid face at scale $e^{-u}$,
uniform for $u,v\ge1$. Use $\ell=\lfloor c_1 v\rfloor$
with $c_1$ sufficiently small. On a regular prefix of this
length all extensions $w$ satisfy $|\beta_w|\ge e^{-\gamma_0
\ell}/2$, with $\gamma_0$ the small exponent of
Section~\ref{den:tailderiv}. Take $\ell$ sufficiently large,
paying a constant for smaller $v$. For distance use the
square to define regularity and test the intervals.

Here are details giving a uniform loss of probability on
successive blocks of fixed length. For $x\in\mathcal B$
the derivative of $h\circ f_w$ divided by $Q_w$ is
$\beta_w\ell_w+O(0.84^{|w|}+0.611^{|w|})$ by
\eqref{den:minor}, using the analytic function or the square.
Its norm is at most $C|\beta_w|$ and its integral on the
segment from $0$ to $b$ has modulus at least
$c|\beta_w|$, since $\ell_w b\ge1$. The two endpoints
belong to $K_t$. Thus two subcylinders at a common bounded
extra depth have images separated by at least
$c Q_w e^{-\gamma_0\ell}$. For distances divide by an upper
bound on the sum of distances.

Start the blocks at the later of $\ell$ and $L$. At this
time the actual image diameter is $O(e^{-u})$, so only
boundedly many faces need be considered. For a further
$\lfloor c_1 v\rfloor$ steps the width is still at least
$c e^{-u-C c_1 v}$ by the lower one-step bound. The separation
therefore exceeds $2e^{-u-v}$ for large $v$. For each fixed
face one subcylinder is lost at each block. This proves the
claim including the cost of irregular prefixes. The proof
also works under small state-dependent tilts. The probability
of an irregular prefix increases by at most a factor
$e^{C|\theta|\ell}$ and every fixed block has probability
bounded below.

Consequently the simulation from finer ball readings applies,
and the grid version of \eqref{rd:eq:remote} follows for
$j\ge C u$ by setting the boundary width to $C\overline a^j$.
The ball argument needs only \eqref{den:diam}. We have now
proved the inputs used in Sections~\ref{rd:sec:likelihood}
and \ref{rd:sec:shape} and the count arguments of
Chapter~\ref{ch:counts}, with the earlier-label modification
just explained. This proves part (ii).
\end{proof}

\division{volume}{The limit seen by volume}{The limit seen by volume}
Return to the hypotheses of Section~\ref{bar:sec:results}
and sample centres by volume. Keeping the walk above a fixed
barrier gives finite measures. Their increasing limit produces
the spatial function in Theorem~\ref{bar:th:main}.

\section{The harmonic measure on addresses}\label{bar:sec:G}

Return to $Y_k=L+Z_k$ and define a finite measure on
addresses by
\begin{equation}\label{bar:eq:nu}
 \nu_{Q,L}[v]=w_v\ind_{\{\tau_L>k\}}V(Q_v,Y_k),
                 \qquad |v|=k .
\end{equation}
The cylinder masses are consistent by \eqref{bar:eq:V}.
Their sum is $V(Q,L)$. The measure is non-atomic since
$V(Q_v,Y_k)\le C(1+L+k)$ on survival and $\max w_i<1$.
It is zero by convention for a nonpositive starting height.
We keep the total mass in \eqref{bar:eq:nu} throughout.

\begin{lem}\label{bar:lem:G}
For each $Q,L$, for almost every $b$ the projection of
$\nu_{Q,L}$ has a density $G_{Q,L}$ satisfying
\begin{equation}\label{bar:eq:energy}
   \|G_{Q,L}\|_{L^2(b,y)}^2\le C e^L .
\end{equation}
The increasing limit over positive integers
$G_Q=\lim_L G_{Q,L}$ is finite almost everywhere. For each
fixed positive $L$ and almost every $b$,
\begin{equation}\label{bar:eq:exception}
   |\{G_Q\ne G_{Q,L}\}|\le Ce^{-L},\qquad
                         \int G_{Q,L}=V(Q,L).
\end{equation}
\end{lem}

\begin{proof}
For a cylinder write $J_Q(v)=w_v e^{Y_k-L}$. Thus
\begin{align}
 E_k(\nu_{Q,L})
 &\le C e^L\E_w[\ind_{\{\tau_L>k\}} e^{-Y_k}(1+Y_k)^2]
       \label{bar:eq:layer}\\
 &\le C e^L(1+L)(k+1)^{-3/2}. \notag
\end{align}
The sum of the first bound is at most $C e^L$ by
\eqref{bar:eq:total}. Apply Lemma~\ref{bar:lem:pairs}.

For $L'>L$, monotonicity of $V$ gives
$\nu_{Q,L'}\ge\nu_{Q,L}$. Its restriction to the infinite
paths surviving at $L$ is exactly $\nu_{Q,L}$. Indeed, on
level $k$ the total excess on cylinders still surviving at
$L$ is bounded by
$(L'-L+C)\Probw\{\tau_L>k\}\to0$, by \eqref{bar:eq:V}.
The projection of the remaining paths is contained in the
union of the projected first failure cylinders. Such a
cylinder $v$ has projected volume at most $CJ_Q(v)$ since
$K_b$ is bounded. Here $J_Q(v)\le w_v e^{-L}$.
The cylinders form an antichain, so the volume of the union
is at most $Ce^{-L}$. This proves \eqref{bar:eq:exception},
first for each comparison, then for the countable limit.
It proves finiteness as well.
\end{proof}

The same union proves singularity for \emph{every} $b$.
For each integer $L$ it carries the whole of $\rho_Q$ by
\eqref{bar:eq:survival}. Its volume tends to zero. In this argument
and for the upper bound just given one can take a larger union
$\mathcal E_L$ by including, for each first failure word $v$,
the closed $e^{a_1}\sigma_r(QA_v)$-neighbourhood of its projected
cylinder. Enlargement by a fixed multiple of the smallest axis
keeps its volume at most $CJ_Q(v)$. Therefore
\begin{equation}\label{bar:eq:visibility}
 |\mathcal E_L|\le Ce^{-L},\qquad
 y\notin\mathcal E_L,\ |y-Q\pi_b\omega|<e^{-u}
                       \ \Longrightarrow\ \tau_L>m^I(u).
\end{equation}
Indeed any failure up to that time would have $T_v\le u+a_1$.
The same set works for all real $u$.

By \eqref{bar:eq:exception} and monotone convergence the integral
of $G_Q$ is infinite. Moreover for $s\ge1$,
\begin{equation}\label{bar:eq:crude}
 \int\min(G_Q,e^s)\,\dd y\le s+C,\qquad
           |\{G_Q>e^s\}|\le C(1+s)e^{-s},
\end{equation}
using $L=\lceil s\rceil$. These imply all the $L^q$ assertions
about $G_Q$, $0<q<1$.

For $v$ put $L_{Q,v}y=Q b_v+C_{Q,v}y$. For each fixed $k$
we have, almost everywhere,
\begin{equation}\label{bar:eq:Grec}
 G_Q(y)=\sum_{|v|=k}g_v(y),\qquad
        g_v(y)=\frac{w_v}{J_Q(v)} G_{Q_v}(L_{Q,v}^{-1}y).
\end{equation}
Indeed for all sufficiently large integer $L$ every $k$-word
survives and the corresponding tail of \eqref{bar:eq:nu}
is $w_v\nu_{Q_v,L+Z_k}$. The shifted heights tend to infinity
and are squeezed by integer heights. This only uses a countable
collection of projected densities.

When $d=r=1$, the set $E=\{G_I>0\}$ has positive length.
By \eqref{bar:eq:Grec}, $S_v E\subset E$ up to null sets.
Every point of $K_b$ belongs to nested cylinders each of which
contains such a copy of $E$. Their diameters shrink to zero,
and the length of the copy divided by the diameter is the
positive constant $|E|/\diam K_b$. The density theorem gives
$|K_b\setminus E|=0$.

Two approximations to the harmonic law will be useful.
First, \eqref{bar:eq:high} and \eqref{bar:eq:layer} give for
$h=e^{-\eps m}$, $\eps>0$ fixed,
\begin{equation}\label{bar:eq:Gcut}
 \|\mathcal R_h G_{Q,L}\|_{L^2(b,y)}^2
             \le C_\eps e^L(1+L)m^{-1/2} .
\end{equation}
Split at a small fixed multiple of $m$. Secondly, let
$\nu^{(K)}$ be the restriction of $\nu_{Q,L}$ to
\begin{equation}\label{bar:eq:deep}
                Y_k\ge k^{1/16}\quad\text{for all }k\ge K .
\end{equation}
These measures increase to $\nu_{Q,L}$ up to null sets.
Indeed at level $k$, by \eqref{bar:eq:endpoint} and the multiplier
$V$, the excluded mass is at most
$C(1+L)(k+1)^{-3/2+3/16}$, which is summable.
Their projected densities $G^{(K)}$ increase to $G_{Q,L}$
almost everywhere.

\section{Approximation in mean at a fixed barrier}\label{bar:sec:mean}

Fix $L>0$, $B=I$. Let $F_{u,L}$ be given by
\eqref{bar:eq:balls} with the address law restricted to
$\{\tau_L>m^I(u)\}$. Write
\[
 n_\pm=\lfloor u/\chi\pm u^{3/4}\rfloor,\qquad
 l=\lfloor u^{1/8}\rfloor,\qquad h=\exp(-\eps l)
\]
for large $u$. Fix $\eps>0$ so small that
$h^{-r-1}(\lambda^l+e^{-u})$ tends to zero exponentially
in $l$. Write $c_*=\kappa\sqrt\chi$.

\begin{prop}\label{bar:prop:mean}
There exists $\delta>0$ such that
\begin{align}
 \|F_{u,L}-c_*G_{Q,L}\|_{L^1(b,y)}
                                  &\le C_L u^{-\delta},
                                                     \label{bar:eq:mean}\\
 \|F_{u,L}-c_*\varphi_h*G_{Q,L}\|_{L^1(y)}
                                  &\le C_L u^{-\delta}+e_u(b),
                         \qquad \epsb e_u\le C_L u^{-3}. \label{bar:eq:smoothmean}
\end{align}
The second estimate is for almost every $b$, with $e_u\ge0$.
\end{prop}

\begin{proof}
\emph{Prefix masses.}
Use the measure $\sqrt u\,\Probw$ on surviving paths to
$m=m^I(u)$. Off a set of arbitrarily small polynomial mass
by Lemma~\ref{bar:lem:clock}, the survival event is between
survival to $n_+$ and survival to $n_-$. For either deterministic
time $n$, on a surviving prefix $v$ of length $l$ the corresponding
mass equals
\begin{equation}\label{bar:eq:prefixmass}
 w_v\sqrt{\frac u{n-l}}
     \left(\kappa V(Q_v,Y_l)+O((1+Y_l)u^{-1/2})\right).
\end{equation}
This is \eqref{bar:eq:survivalrate} since $Y_l\le L+Cl\le(n-l)^{1/4}$.
The sum of $w_v(1+Y_l)$ over surviving prefixes is $O(1+L)$
by \eqref{bar:eq:V} and harmonicity. The square root differs
from $\sqrt\chi$ by $O(u^{-1/4})$. Thus the total absolute
difference on level $l$ from $c_*\nu_{Q,L}$ is $O_L(u^{-\delta})$.
In particular the total mass is bounded.

\emph{A restriction costing a negative power.}
First insist on $n_-\le m\le n_+$. After time $m$ retain
the paths satisfying \eqref{bar:eq:tail} for $D=D_0\log u$,
choosing $D_0$ large enough to lose at most $O_L(u^{-4})$.
For a small fixed $b_0>0$ and an arbitrarily large fixed $A$,
also require
\begin{equation}\label{bar:eq:logdeep}
             Y_k>A\log u,\qquad b_0 l\le k\le m .
\end{equation}
For $k\le n_-$ the cost for a given $k$ is at most
\[
 C_{L,A}\ell(u)^C\sqrt u\,(k+1)^{-3/2}
                                     (n_--k+1)^{-1/2}.
\]
Indeed use \eqref{bar:eq:endpoint} up to height $A\log u$,
then \eqref{bar:eq:survival} for the continuation. The sum up
to $n_-/2$ is $O_{L,A}(\ell(u)^C l^{-1/2})$ and the rest
is $O_{L,A}(\ell(u)^C u^{-1/2})$. Between $n_-$ and $n_+$
one can omit the last survival factor, at total cost
$O_{L,A}(\ell(u)^C u^{-1/4})$. All these losses are in
mass, independent of translations.

\emph{High frequencies.}
Call the resulting density after ball averaging $g$.
In \eqref{bar:eq:high} the part $k<b_0 l$ has an exponentially
small bound in $l$. Indeed all masses are at most
$\sqrt u\,w_v$ and the inverse Jacobians grow at most
exponentially in $k$. Take $b_0$ sufficiently small in terms
of $\eps$. For $b_0l\le k<m$ the bound per level is at most
$C_L u^{1-A}$ since $w_v/J_Q(v)=e^{L-Y_k}$. There are
$O(u)$ levels. At each stopping word $v$ use
\eqref{bar:eq:future} with $p_v=\sqrt u\,w_v$ and sum over
the disjoint stopping cylinders. Their cost is at most
$C_L u^{1-A+D_0}$. A common prefix already determines
whether the stopping time has occurred. The two estimates
therefore partition the pairs without cross terms.
Take $A>D_0+12$. We obtain
$\|\mathcal R_h g\|_{L^2(b,y)}\le C_L u^{-4}$.

\emph{Low frequencies.}
The ball kernel on each address has radius $e^{-u}$.
On common prefix mass apply \eqref{bar:eq:prefix}. The unmatched
mass contributes at most its size in $L^1$ after convolution.
This applies both to the prefix comparison and to every
discarded term. The high frequency error is supported in a
fixed bounded region and supplies the term $e_u$ of
\eqref{bar:eq:smoothmean}. Finally apply \eqref{bar:eq:Gcut} with
$m=l$ to remove the smoothing in the joint norm, decreasing
$\delta$ as necessary.
\end{proof}

\begin{cor}\label{bar:cor:mean}
The convergence in measure, the $L^q$ convergence, the
geometric subsequence assertion and the Ces\`aro assertion
of Theorem~\ref{bar:th:main} hold.
\end{cor}
\begin{proof}
On each grid $u=j/k$ for $k$ a positive integer and $u\ge1$,
\eqref{bar:eq:smoothmean} and the approximate identity give
$L^1(y)$ convergence at fixed $L$ for almost every $b$.
The series of the $L^1(b,y)$ errors in \eqref{bar:eq:mean}
divided by $j$ is summable. Hence the pointwise absolute
errors along the grid tend to zero in Ces\`aro mean by
Fubini and partial summation. For the subsequences, we may even fix $b$ outside a
single null set first. By \eqref{bar:eq:Gcut} and Borel--Cantelli
on dyadic integers $m$ we have, for almost every $b$,
\[
 \|\mathcal R_{h_m}G_{Q,L}\|_{L^1(y)}=O_{b,L}(m^{-1/8}),
                 \qquad h_m=e^{-\eps m}.
\]
For $2m\le l<4m$ use
\[
 \|\mathcal R_{h_l}G_{Q,L}\|_1
 \le 2\|\mathcal R_{h_m}G_{Q,L}\|_1+
                   C(h_l/h_m)\|G_{Q,L}\|_1
\]
by applying the smaller scale difference to the already
smoothed density. Thus \eqref{bar:eq:smoothmean} gives a negative
power error plus a summable error on every fixed grid. For
any geometrically growing sequence the errors at its two
neighbouring grid points are summable, since those indices
are eventually distinct on each side. The null set in $y$
can depend on the sequence. Apply these statements for all
integer $L$ and use \eqref{bar:eq:visibility}
and \eqref{bar:eq:exception}. The exceptional sets have volume
tending to zero. For the $L^1(y)$ assertion this passage gives
convergence in measure.

If $v\le u\le v+s$ and $v\ge1$, monotonicity of the mass
of a ball gives
\begin{equation}\label{bar:eq:mesh}
 e^{-rs}\sqrt{v/(v+s)}\,F_{v+s}
       \le F_u\le e^{rs}\sqrt{(v+s)/v}\,F_v.
\end{equation}
Use the two grid endpoints and let $s=1/k\downarrow0$
for convergence in measure and the assertion on subsequences.
Integrating the bounds for
positive and negative deviations from $F$ on each grid
interval gives the continuous Ces\`aro conclusion, since
$F$ is finite almost everywhere.

Finally, $\int F_{u,L}\,\dd y\le C(1+L)$ by
\eqref{bar:eq:survival} and the deterministic lower bound on $m$.
For fixed $u$ stratify points by the first positive integer
$L$ for which $y\notin\mathcal E_L$. For $L\ge2$ the
volume of this stratum is at most $Ce^{-L}$, since it lies
in $\mathcal E_{L-1}$. There $F_u=F_{u,L}$. H\"older's
inequality gives uniformly bounded integrals of $F_u^p$
for every $0<p<1$. Choosing $q<p<1$ proves $L^q$
convergence by uniform integrability on the bounded support.
\end{proof}

\section{The exact lower limit}\label{bar:sec:liminf}

A small error in mean at every time is insufficient to give
a pointwise lower bound. Instead we transport a fixed part
of the limiting measure, with its exact prefix masses, using
a higher barrier.

\begin{proof}[Proof of the lower limit in Theorem~\ref{bar:th:main}]
Use the notation of Section~\ref{bar:sec:mean}. Fix positive
integers $L,K$ and take the restriction $\nu^{(K)}$ from
\eqref{bar:eq:deep}. For each prefix $v$ of length $l$ of
positive restricted mass we have
\[
    l^{1/16}\le Y_l\le L+Cl .
\]
Retain $w$ continuations for which $Y_i>A\log u$ for
$l<i\le n_+$. Call the probability of this event $p_v$.
Uniformly on the selected prefixes,
\begin{equation}\label{bar:eq:lowerprefix}
 \sqrt u\,p_v=(c_*+o(1))V(Q_v,Y_l).
\end{equation}
Indeed \eqref{bar:eq:prefixmass} uses starting height
$Y_l-A\log u$ here, and the ratio of the two $V$ values
tends uniformly to one by \eqref{bar:eq:V}.

Place mass $c_*\nu^{(K)}[v]$ on this prefix, using the
conditional continuation just described and a free $w$ tail
after $n_+$. By \eqref{bar:eq:lowerprefix} the whole law is
bounded by $(1+o(1))\sqrt u\,\Probw$. Restrict further to
$m^I(u)\le n_+$, and apply \eqref{bar:eq:tail} after $n_+$
with $D=D_0\log u$. This loses $O_L(u^{-4})$ mass by
Lemma~\ref{bar:lem:clock} and the tail bound. The projected,
ball-averaged density $g_u$ satisfies
\[
                         g_u\le(1+o(1)) F_u .
\]
At all levels from $b_0 l$ through $l$ the selected prefixes
satisfy $Y_k\ge k^{1/16}>A\log u$ for sufficiently large $u$.
From $l$ through $n_+$ the new barrier does the same job.
The proof of \eqref{bar:eq:high} as used in
Section~\ref{bar:sec:mean} thus gives
$\|\mathcal R_h g_u\|_{L^2(b,y)}\le C_L u^{-4}$,
using \eqref{bar:eq:future} at $n_+$, where $T\ge u$.
The low frequency comparison with
$c_*\varphi_h*G^{(K)}$ costs a summable error on each
fixed grid in $L^1(b,y)$, since the prefix masses were
matched exactly before the last restrictions.

It follows from differentiation and summability that
$g_u\to c_*G^{(K)}$ almost everywhere on each grid.
Let $K\to\infty$ and then $L\to\infty$ along integers.
By \eqref{bar:eq:mesh} this gives the lower bound for all real $u$.
Convergence on the dyadic subsequence gives the reverse
inequality for the lower limit.
\end{proof}

The normalization of $G_Q$ can also be read off before taking
any spatial limit. In \eqref{bar:eq:prefixmass} the survival
constant is $\kappa$ per square root of a word length.
The clock \eqref{bar:eq:clock} converts this to
$\kappa\sqrt{\chi}$ per square root of a logarithmic radius.
Only the thinnest projected axis enters this conversion.

\division{peaks}{An integral test for the peaks}{An integral test for the peaks}
The preceding limit describes most scales. A first visit
to a low height can produce an unusually large density. We
estimate the whole interval of scales after such a visit, then
construct the large values in the divergent case.

\section{A maximal estimate after a low visit}\label{bar:sec:long}

The proof of the integral test has to control the whole
range of radii in a block. We first estimate all the late
observations after a visit to a low level. Write $D_{B,u,x}$
for the density obtained by projecting $\Probw$ restricted
to $\{\tau_x>m^B(u)\}$ and averaging by $K_{B,u}$.
There is no square-root factor here.

\begin{lem}\label{bar:lem:long}
For some $\delta>0$, every $R\ge1$ and every translate
$\mathcal T$ of the integer grid,
\begin{equation}\label{bar:eq:long}
 \left\|\sup_{u\in\mathcal T,\ u\ge R}D_{B,u,x}
          \right\|_{L^1(b,y)}\le C R^{-\delta}
                 \qquad(0<x\le1).
\end{equation}
The bound is uniform in $Q$, $B$ and the translate.
\end{lem}

\begin{proof}
Take $R\le u<2R$ on this grid. For $m=m^B(u)$ write
$c_1R\le m\le c_2R$ with positive constants independent
of $B$. In what follows $R$ is large, since bounded $R$
in one block is immediate. On every stopping cylinder keep
only \eqref{bar:eq:tail} with $D=Y_m/2$, using $Y_k=x+Z_k$.
Call the resulting density $g_u$. A fixed stopping word $v$
can occur for only $O(1)$ grid times, since $u$ must be in
the interval from the previous clock reading to $T_v^B$.
Consequently
\begin{equation}\label{bar:eq:longloss}
 \sum_u\|D_{B,u,x}-g_u\|_{L^1(b,y)}
   \le C\sum_{c_1 R\le k\le c_2 R}
       \E_w[\ind_{\{\tau_x>k\}}e^{-cY_k}]
   \le C R^{-1/2} .
\end{equation}

Take $h=e^{-\eps R}$ and a level $l=\lfloor c_1R/2\rfloor$,
with $\eps$ small enough for \eqref{bar:eq:prefix} to be
exponentially accurate. Before smoothing, the mass assigned
by $g_u$ to an address prefix $v$ at level $l$ is at most
\[
 C R^{-1/2}w_v\ind_{\{\tau_x>l\}}(1+Y_l)
             \le C'R^{-1/2}\nu_{Q,x+C'}[v].
\]
Here use survival for another $\lfloor c_1R/3\rfloor$ steps
and then \eqref{bar:eq:V}, increasing the initial height by a
fixed constant. Comparison gives
\[
 \varphi_h*g_u\le C R^{-1/2}\varphi_h*G_{Q,x+C'}
                                   +C e^{-cR}
\]
on a fixed bounded support. The same function on the right
works for all the times. Its $L^1(b,y)$ norm is $O(R^{-1/2})$.

It remains to bound $\sum_u\|\mathcal R_h g_u\|_2^2$.
Up to $k<b_0R$, with $b_0$ small depending on $\eps$,
the bound in \eqref{bar:eq:high} is exponentially small even
after summing over $u$. At a later level $k$ prior to
stopping, $v=\omega|k$ has $T_v^B<u$. The mass of this
prefix in the restricted law is at most
\[
 C w_v \ind_{\{\tau_x>k\}}(1+Y_k)(1+u-T_v^B)^{-1/2},
\]
since at least $(u-T_v^B)/a_1$ more steps are needed.
After squaring, the sum over grid times $u>T_v^B$ in the
block costs at most $C\ell(R)$ times the same bound without
the last factor, squared. Hence these terms cost at most
\[
 C\ell(R)\sum_{b_0 R\le k\le c_2 R}
       \E_w[\ind_{\{\tau_x>k\}}e^{-Y_k}(1+Y_k)^2]
                  \le C R^{-1/2}\ell(R) .
\]
At and after the stopping word \eqref{bar:eq:future} gives
$C w_v e^{x-Y_m/2}$. Again use the bounded number of times
of a fixed stopping word and \eqref{bar:eq:terminal}.
This proves the asserted square sum bound of order
$R^{-1/2}\ell(R)$.

The supremum of the absolute high frequency parts is bounded
by their square function. Cauchy--Schwarz on a common bounded
support gives a cost $O(R^{-1/4}\ell(R)^{1/2})$ in $L^1$.
Add \eqref{bar:eq:longloss} and the low frequency bound and sum
over successive dyadic blocks. This works for any $\delta<1/4$.
\end{proof}

The summation over times before estimating the last part of
the walk is useful here. There is no need for a law of large
numbers uniform over increasingly eccentric $B$.

\section{An upper bound for a whole block}\label{bar:sec:upper}

\begin{prop}\label{bar:prop:upper}
For $N=2^j$, $1\le X\le j^2$ and fixed $L>0$,
\begin{equation}\label{bar:eq:weakblock}
 (\PPb\times\Leb^r)
 \left\{(b,y):\max_{u\in[N,2N]\cap\Z} F_{u,L}(y)>X\right\}
                                   \le C_L/X .
\end{equation}
\end{prop}
\begin{proof}
All times in this proof are integers. Use $m=m^I(u)$ and
write $Y_k=L+Z_k$. We can replace $\sqrt u$ by $\sqrt N$
at the cost of a constant. Fix $c_1,c_2$ such that
$c_1N\le m\le c_2 N$, and set
\[
           H=\tfrac12\log N-\log X,\qquad T=\lfloor\theta N\rfloor
\]
with $\theta>0$ sufficiently small. We may assume $j$ large,
so $H>0$. First exclude centres which see a surviving prefix
with $Y_k\le H$ for $T\le k\le m$, even allowing displacement
by $e^{-u}$. Use the first such visit from $T$ onwards,
including $T$ itself. Keep the possible first words, of
length at most $c_2N$. Their enlarged projected volumes as in
\eqref{bar:eq:visibility} sum to at most
\[
             C e^{H-L}\Probw\{\tau_L>T\}\le C_L/X .
\]
The words are disjoint as cylinders and this estimate works
simultaneously throughout the block.

Partition the remaining surviving words at time $m$ according
to
\begin{equation}\label{bar:eq:band}
        H+a<\min_{T\le k\le m}Y_k\le H+a+1,\qquad
                                    a=0,1,2,\ldots .
\end{equation}
For the rest of this proof $a$ indexes the band. The fixed
slope in \eqref{bar:eq:tail} is kept unchanged.
Let $K_a$ be the first $k\ge T$ with $Y_k\le H+a+1$
on the infinite path. On the event \eqref{bar:eq:band} it is
finite and no later than $m$. Put
\[
       r_a=\lceil e^{\gamma a}\rceil,\qquad
                   v=\omega|K_a ,
\]
with $\gamma>0$ small. For any fixed band the first visit
prefixes going into the calculation have total $w$ mass
at most $C_L/\sqrt N$, by survival to $T$.

\smallskip\noindent\hl{Long delays.}
Take $u-T_v\ge r_a$. From the visit onwards the walk must
stay above $H+a$ up to $m$, starting at relative height
$x\in(0,1]$. For each possible $v$ the reset
\eqref{bar:eq:reset} gives a fixed matrix, plane, and a translate
of the integer grid. The $L^1(b,y)$ cost of the supremum
of the later densities from that prefix is at most
$C\sqrt N\,w_v r_a^{-\delta}$ by Lemma~\ref{bar:lem:long}.
Indeed after fixing $b$ the change of variables in $y$
cancels the Jacobian also inside this supremum. The sum
over prefixes and bands is bounded by
$C_L\sum_a r_a^{-\delta}<\infty$. Markov's inequality suffices.

\smallskip\noindent\hl{Short delays.}
The remaining times satisfy
\begin{equation}\label{bar:eq:short}
      -a_1\le u-T_v<r_a,\qquad K_a\le m\le K_a+C r_a.
\end{equation}
For each visit prefix there are $O(r_a)$ possible times.
After the stopping word at $m$ keep only \eqref{bar:eq:tail}
with intercept $D=a/2$. Summed over all $u$ and $a$,
the deleted part has $L^1(b,y)$ norm at most
$C_L\sum_a r_a e^{-c a}$, finite for small enough $\gamma$.
Denote the remaining densities, with the factor $\sqrt N$,
by $g_{u,a}$.

Take smoothing length $h=e^{-\eps N}$ with $\eps$ small
enough to use \eqref{bar:eq:prefix} at length
$l=\lfloor c_1N/2\rfloor$. At each $u$ sum the short bands
before estimating their low frequencies. The bands are disjoint
for a given address and time. As in Section~\ref{bar:sec:long},
their combined prefix masses are bounded by those of
$C\nu_{Q,L+C'}$ at length $l$, by survival from $l$ to
$\lceil c_1 N\rceil$. Therefore
\begin{equation}\label{bar:eq:lowshort}
      \max_u\sum_a\varphi_h*g_{u,a}
          \le C\varphi_h*G_{Q,L+C'}+Ce^{-cN}
\end{equation}
on a bounded set. Its integral is bounded independently of
the block.

We claim
\begin{equation}\label{bar:eq:highshort}
 \sum_u\|\mathcal R_h g_{u,a}\|_{L^2(b,y)}^2
 \le C_L\left(e^{-cN}\ind_{\{a\le C_L N\}}
             +X r_a^2 e^{-a}+ X r_a e^{-a/2}\right).
\end{equation}
Use \eqref{bar:eq:high}. The levels $s<T$ cost at most the first
term by taking $\theta$ sufficiently small after choosing
$\eps$. Indeed the total mass is at most $\sqrt N$, inverse
Jacobians cost $e^{Cs}$, and bounded increments give
$a\le C_L N$. At the remaining levels the prefix determines
which of the following cases holds.
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item $T\le s<K_a$. For a fixed prefix $z$ of length $s$,
write its mass as $\sqrt N w_z p_u$, with $p_u$ a conditional
probability. By using the same continuation for all $u$, we
get $\sum_u p_u^2\le\sum_u p_u\le C r_a$. Indeed
$K_a$ is a single first visit on that continuation and
\eqref{bar:eq:short} allows only this many times. For these
prefixes $Y_s>H+a+1$. Their contribution is bounded by
\[
  C_L N r_a\,\E_w\biggl[
      \ind_{\{\tau_L>T\}}\sum_{T\le s<K_a}e^{-Y_s}\biggr]
   \le C_L N r_a\,\Probw\{\tau_L>T\}\, e^{-H-a}
   \le C_L Xr_a e^{-a}.
\]
The middle bound uses \eqref{bar:eq:occupation}, starting at
time $T$ with barrier $H+a+1$. If $K_a=T$ the sum is empty.
\item $K_a\le s<m$. Use $Y_s>H+a$ and $p_u^2\le p_u$.
For each continuation there are at most $C r_a$ times and
$C r_a$ levels by \eqref{bar:eq:short}. This gives
$C_L N r_a^2\Probw\{\tau_L>T\}e^{-H-a}
\le C_L Xr_a^2 e^{-a}$.
\item $s\ge m$. At each stopping word apply
\eqref{bar:eq:future}. This costs at most $C_L N w_{\omega|m}
e^{-H-a/2}$ for that word. Summing the stopping probabilities
over the times costs at most $C r_a\Probw\{\tau_L>T\}$,
again by \eqref{bar:eq:short}.
\end{enumerate}
This proves \eqref{bar:eq:highshort}. The triangle inequality
over $a$, with the supremum over $u$ bounded by the square
function for each $a$, gives
\[
 \left\|\max_u\left|\sum_a\mathcal R_h g_{u,a}\right|
                 \right\|_{L^2(b,y)}\le C_L\sqrt X
\]
if $\gamma$ is small enough. Chebyshev's inequality and
the $L^1$ bounds prove \eqref{bar:eq:weakblock}.
\end{proof}

\begin{proof}[Proof of \eqref{bar:eq:upper}]
Choose $d_j\uparrow\infty$ slowly enough that
$\sum_j d_j/x_j<\infty$. Put $X_j=\min(j^2,x_j/d_j)$,
changing finitely many terms if necessary. Then
$\sum_j 1/X_j<\infty$ and $X_j/x_j\to0$. Apply
Proposition~\ref{bar:prop:upper} and Borel--Cantelli for each
integer $L$. Use \eqref{bar:eq:visibility} and
\eqref{bar:eq:mesh} with step one.
\end{proof}

\section{First visits producing large values}\label{bar:sec:lower}

We now prove \eqref{bar:eq:lower}. The argument will use weak
convergence in a product space. A second moment bound on
each block separately would lose control of the divergent
series.

\subsection{Selecting the visits}

Suppose $\sum_j x_j^{-1}=\infty$. Keep terms with $x_j\le j^2$.
There is a residue class modulo four on which the retained sum
diverges. Use only those indices and take $1\le d_j\le j$
tending to infinity so slowly that
\[
 X_j=x_j d_j,\qquad
 \sum_j 1/X_j=\infty,\qquad
 H_j=\tfrac12\log N-\log X_j\longrightarrow\infty,
                            \qquad N=2^j.
\]
For example, increase $d_j$ in successive steps after blocks
with sufficiently large partial sums. Fix an integer $L>0$,
write $H=H_j$, and let
\[
      p=\lfloor 6N/(5\chi)\rfloor,\qquad
      q=\lfloor 9N/(5\chi)\rfloor .
\]
Consider the paths surviving at $L$ up to $p$. Mark their first
visit $K$ to $Y_k\le H$ at or after $p$. Retain just $p<K\le q$.
For large $j$ these paths survive to $K$ and
\begin{equation}\label{bar:eq:hit}
           H-C\le Y_K\le H,\qquad
       e^{L-H}\le w_v/J_Q(v)\le C e^{L-H},
                     \qquad v=\omega|K .
\end{equation}
Retain only visits with $N\le T_v\le 2N$. The cost of
the clock restriction, even after multiplication by $\sqrt N$,
is smaller than any negative power of $N$ by
Lemma~\ref{bar:lem:clock} and a union bound.

On each of these disjoint cylinders place mass $\sqrt N w_v$.
Continue after $v$ with the $w$ law restricted by \eqref{bar:eq:tail}
for a fixed $D$ large enough for the restriction to have
probability at least $1/2$, and normalized to be a probability.
Call this measure $\Lambda_j$. Its mass is uniformly bounded.
On each component average its projection by a ball of radius
$e^{-u_v}$, $u_v=\lfloor T_v\rfloor$. Let $g_j$ denote
the sum of the resulting densities.

\begin{lem}\label{bar:lem:hits}
Weakly on addresses,
\[
 \Lambda_j\longrightarrow c'\nu_{Q,L},\qquad
    c'=\kappa\sqrt{\chi}\big(\sqrt{5/6}-\sqrt{5/9}\big)>0 .
\]
\end{lem}
\begin{proof}
The difference of survival probabilities at $p$ and $q$,
multiplied by $\sqrt N$, has the asserted limit in mass by
\eqref{bar:eq:survivalrate}. To compare it with the visit probability,
the paths already at $Y_p\le H$ on survival have negligible
scaled mass by \eqref{bar:eq:endpoint}. A visit by
$q-\lfloor\sqrt N\rfloor$ followed by survival to $q$
costs at most $C(1+H)N^{-1/4}$ times survival to $p$,
by the Markov property. Visits in the final $\lfloor\sqrt N\rfloor$
steps cost at most $C_L N^{1/2}\ell(N)^C N^{-3/2}$ before
scaling, by \eqref{bar:eq:endpoint} and \eqref{bar:eq:hit}. These
errors go to zero after the stated scaling. The argument
with any fixed surviving prefix is the same, starting from its
end state and height and subtracting its length from $p,q$.
The limit on this cylinder is thus $c'$ times
\eqref{bar:eq:nu}. The terminal continuation does not affect
any fixed initial cylinder for large $j$.
\end{proof}

\subsection{Mixed energies}

\begin{lem}\label{bar:lem:mixed}
On the selected indices,
\[
 \|g_j\|_{L^2(b,y)}^2\le C_L X_j,\qquad
           \int g_j g_i\,\dd\PPb\,\dd y\le C_L
                                      \quad(i>j).
\]
\end{lem}
\begin{proof}
Before the visit use the ordinary first-difference bound
of Lemma~\ref{bar:lem:pairs}. Once the visit is determined by
a common prefix, use the shortest-axis gain from its own
averaging radius. At length $k<p$,
\begin{equation}\label{bar:eq:hitprefix}
 \Lambda_j[z]\le Cw_z\ind_{\{\tau_L>k\}}(1+Y_k)
                                  \sqrt{\frac N{p-k+1}},
                                               \qquad |z|=k .
\end{equation}
This follows by survival up to $p$. At $k<p/2$ the energy
is bounded after summation by \eqref{bar:eq:total}. The part
$p/2\le k<p$ costs at most
\[
 C_L N\sum_{p/2\le k<p}
      \frac{1}{N^{3/2}(p-k+1)}
                      \le C_L N^{-1/2}\ell(N) .
\]
For $p\le k<K$ the masses are bounded by $\sqrt N w_z$,
and $Y_k>H$. All these levels together cost at most
\[
 C_L N \E_w\biggl[\ind_{\{\tau_L>p\}}
                          \sum_{p\le k<K}e^{-Y_k}\biggr]
 \le C_L N\Probw\{\tau_L>p\}e^{-H}\le C_L X_j ,
\]
by \eqref{bar:eq:occupation} with barrier $H$. At and after
each visit, \eqref{bar:eq:future} and \eqref{bar:eq:hit} give a cost
at most $C_L N w_v e^{-H}$, including the bounded normalization
of the continuation. The sum of $w_v$ over visits is at most
$C_L/\sqrt N$. This proves the first bound.

In the mixed estimate the first time of the longer block
exceeds $2q$. Thus its mass at every prefix of length at most
$q$ is bounded by $C w_z(1+Y_k)$ on survival, by
\eqref{bar:eq:hitprefix} for that block. Up to $p$ use the same
summable estimate as before, with only one factor
$\sqrt{N/(p-k+1)}$ instead of two. For $p\le k<K$ the
bound is now
\[
 C_L\sqrt N\,\Probw\{\tau_L>p\}
                         (1+H)e^{-H}\le C_L ,
\]
since $(1+Y_k)e^{-Y_k}\le
C(1+H)e^{-H}e^{-(Y_k-H)/2}$. Finally, for a visit prefix $v$
of the shorter block, at extensions of length $s$ the ratio
of the shorter mass to the full Jacobian, including the gain
from the shorter kernel, is bounded by
\[
         C_L X_j e^{-c s}
\]
by \eqref{bar:eq:tail}, \eqref{bar:eq:after} and \eqref{bar:eq:hit}.
Sum the longer masses inside each such $v$ without any
restriction on how far they continue. Their sum over the
visit cylinders is at most $C_L(1+H)/\sqrt N$ by the longer
prefix bound. Multiplication by $X_j$ is harmless since
$X_j/\sqrt N=e^{-H}$. This completes the proof.
\end{proof}

\subsection{From averages to infinitely many visits}

For each $v$ let $b_v^*(y)$ denote the ball-averaged projection
density at $u_v$ of the probability with forced prefix $v$
and unrestricted $w$ tail. For this paragraph the superscript
distinguishes a density from a translation vector. In the
corresponding component of $g_j$ retain only points with
\begin{equation}\label{bar:eq:large}
                  b_v^*(y)\ge d_j^{-1/2}/J_Q(v).
\end{equation}
The support of that component has volume at most $C J_Q(v)$
because $e^{-u_v}\le e\,\sigma_r(QA_v)$.
Its density is at most $2\sqrt N\, w_v b_v^*(y)$,
so the resulting $\tilde g_j$ loses at most $C_L d_j^{-1/2}$
in $L^1(b,y)$. On its positive set at least one visit
satisfies \eqref{bar:eq:large}. For that visit
\begin{equation}\label{bar:eq:spike}
  F_{u_v}(y)\ge\sqrt N w_v b_v^*(y)
                           \ge e^L x_j\sqrt{d_j}.
\end{equation}

\enlargethispage{9pt}
By Lemma~\ref{bar:lem:hits}, $g_j\,\dd\PPb\,\dd y$ converges weakly
to $c' G_{Q,L}\,\dd\PPb\,\dd y$. Indeed the radii go uniformly
to zero and the coding is continuous in the translations
and the address on compact sets. The same holds for
$\tilde g_j$. Write $S_J=\sum_{j\le J}X_j^{-1}$, still using
only selected indices. Lemma~\ref{bar:lem:mixed} gives
\[
 \left\|S_J^{-1}\sum_{j\le J}X_j^{-1}\tilde g_j
              \right\|_{L^2(b,y)}^2
       \le C_L S_J^{-2}(S_J^2+S_J)
\]
for $S_J>0$. The averages therefore converge weakly in
$L^2(b,y)$ to $c'G_{Q,L}$ by density of continuous functions
on a fixed bounded region. Test against the indicator of
the set in this region where all $\tilde g_j$ from a given
index onwards vanish. The pairing tends to zero. Taking
the countable union over starting indices, we get infinitely
many positive terms almost everywhere on $\{G_{Q,L}>0\}$.
Use \eqref{bar:eq:spike} and take the union over integer $L$.
This proves \eqref{bar:eq:lower} and Theorem~\ref{bar:th:test}.

\division{recover}{Recovering the singular law}{Recovering the singular law}
The limiting density function has infinite integral.
Truncation determines the critical measure to leading order.
The constant term records the action on spatial tests studied
in Corollary~\ref{rd:cor:modulus}.

\section{Truncation and the singular law}\label{bar:sec:truncate}

We turn to large values of $G_Q$ itself. The first assertion
of Theorem~\ref{bar:th:recover} needs only the second moment
estimate for the harmonic measure. The finer assertion will
require a comparison of different directions at high levels.

For $t\in\R$ and bounded $f$ write
\[
 C_Q(t;f)=\int f(y)\min(G_Q(y),e^t)\,\dd y,\qquad
 C_Q(t)=C_Q(t;1).
\]
Recall that $(Q\pi_b)_*\nu_{Q,L}=G_{Q,L}\,\dd y$.

\begin{prop}\label{bar:prop:rough}
For each $Q$ and almost every $b$, as $t\to\infty$,
\[
       C_Q(t;f)=t\,\rho_Q(f)+O_b(\log(2+t))
                     \qquad(\|f\|_{\BL}\le1).
\]
\end{prop}
\begin{proof}
For all positive integer $L$, almost surely in $b$,
$\int G_{Q,L}^2\le C_b(1+L)^2 e^L$ by
\eqref{bar:eq:energy} and Borel--Cantelli. Take
$L=\lfloor t-4\log(2+t)\rfloor$ and $L'=\lceil t\rceil$.
The negative part of $\min(G_Q,e^t)-G_{Q,L}$ has integral
at most $e^{-t}\int G_{Q,L}^2$. The positive part has integral
at most $V(Q,L')-V(Q,L)+Ce^{t-L'}$ by
\eqref{bar:eq:exception}. Thus the difference costs $O_b(\log(2+t))$
in $L^1$.

At $k=\lceil C\log(2+t)\rceil$ every word survives at $L$
for large $t$. Its mass in \eqref{bar:eq:nu} is
$w_v(L+O(k+1))$. Replacing each point in a cylinder by
$Q b_v$ costs at most $C L\lambda^k$ in Lipschitz tests.
Taking $C$ sufficiently large and using the same comparison
for $\rho_Q$ proves the proposition.
\end{proof}

The first limit of \eqref{bar:eq:truncate} follows since the
supports are bounded. For $0<q<1$ use
\[
       z^q=q(1-q)\int_0^\infty\min(z,R)R^{q-2}\,\dd R .
\]
Integrate against $f$ and multiply by $1-q$. The part $R\le1$
vanishes in the limit. On putting $R=e^t$ in the other part,
the main term is
$q(1-q)^2\int_0^\infty t e^{-(1-q)t}\dd t\ \rho_Q(f)$,
and the error tends to zero. This proves both limits.

\subsection{The change under one letter}

Let
\begin{equation}\label{bar:eq:U}
      U_Q(t)=C_Q(t)-t-\psi(Q),\qquad
      D_Q(t)=\sum_i w_i C_{Q_i}(t+\Delta_i(Q))-C_Q(t).
\end{equation}
The two functions depend on $b$. They are invariant under
orthogonal changes of output frame. Equations \eqref{bar:eq:Grec}
and \eqref{bar:eq:step} give
\begin{align}
  D_Q(t)
    &=\int\left(\sum_i\min(g_i,e^t)-
                        \min\Big(\sum_i g_i,e^t\Big)\right)\dd y
       \ge0,                                             \label{bar:eq:defect}\\
  U_Q(t)&=\sum_i w_i U_{Q_i}(t+\Delta_i(Q))-D_Q(t).        \label{bar:eq:rec}
\end{align}
In particular the defect measures precisely the interaction of
different first letters at the truncation level. The change of
variables in a term uses $e^{\Delta_i}=J_Q(i)/w_i$.

\begin{lem}\label{bar:lem:defect}
For $1\le p<\infty$, uniformly in $Q$,
\begin{equation}\label{bar:eq:defectbound}
 \sup_{t\ge0}\|U_Q(t)\|_{L^p(b)}\le C_p,\qquad
      \|D_Q(t)\|_{L^p(b)}\le C_p e^{-c_p |t|}
                                      \qquad (t\in\R).
\end{equation}
Also $|U_Q(t)|\le C(1+|t|)$ and the local Lipschitz constants
in $t$ of $U_Q,D_Q$ are at most $C(1+|t|)$ almost surely.
\end{lem}

\begin{proof}
The last assertions follow from \eqref{bar:eq:crude}, bounded
support and
$0\le C_Q(t+s)-C_Q(t)\le(e^s-1)C_Q(t)$ for $s\ge0$.
For $t\ge0$, $U_Q(t)$ is bounded above. For
$0\le a\le t$ take $L=\lceil t-a\rceil+1$. Then
\[
 C_Q(t)\ge V(Q,L)-e^{-t}\int G_{Q,L}^2 .
\]
By \eqref{bar:eq:energy} the error has expectation at most
$C e^{-a}$. It follows that
$\PPb\{U_Q(t)<-a-C\}\le C e^{-a}$, also for $a>t$ on
increasing $C$. This proves the first estimate.

For $t\le0$ the defect is bounded by $Ce^t$. Take $t>0$,
and replace each child density in \eqref{bar:eq:defect}
by the one formed with $G_{Q_i,L}$, $L=\lceil2t\rceil+1$.
This costs at most $C e^{t-L}$ by \eqref{bar:eq:exception}.
Call the resulting individual densities $g_{i,L}$.
If their sum exceeds $e^t$, a largest summand is at least
$e^t/\#\cA$. The difference of truncations is at most the
sum of the remaining terms, hence bounded by
$C e^{-t}\sum_{i\ne j}g_{i,L}g_{j,L}$. For distinct letters
the corresponding address measures disagree at the first
position. The mixed part of Lemma~\ref{bar:lem:pairs} costs only
their total masses multiplied together, times a constant.
Thus $\epsb D_Q(t)\le C(1+t)^2 e^{-t}$. Interpolation with
the deterministic bound finishes the proof.
\end{proof}

\section{Nearby initial planes at high levels}\label{bar:sec:near}

Equation \eqref{bar:eq:rec} allows us to study the behaviour at
large $t$ by stopping near a lower level. The following
regularity in the initial state will be sufficient. The norm
is taken in the translation variable. In particular no uniform
continuity in $Q$ of a pointwise choice of density is assumed.

\begin{prop}\label{bar:prop:near}
For $c_0>0$, $1\le p<\infty$, there is $K$ such that, for
all sufficiently large $n$, if $D(Q,Q')\le e^{-c_0 n}$ then
\begin{equation}\label{bar:eq:near}
      \sup_{s\ge K\log n}\|U_Q(s)-U_{Q'}(s)\|_{L^p(b)}
                                  \le C_{p,c_0} n^{-1/4} .
\end{equation}
\end{prop}

\begin{proof}
For full rank there is only one state. Otherwise use the
same future letters for the two planes. There are $\delta>0$
and $\delta'>0$ so small that with failure probability at
step $j$ at most $C e^{-\delta'(n+j)}$,
\begin{equation}\label{bar:eq:track}
                 D(Q_j,Q'_j)\le e^{-\delta(n+j)}
\end{equation}
by \eqref{bar:eq:synchronize} and Markov's inequality. Let $J$
be the first failure, or infinity. The cumulative difference
of height increments up to and including $J$ is at most
$Ce^{-\delta n}$, since each increment uses the previous
plane. We first treat levels $s=K\log n+O(1)$, with arbitrary
fixed $K>0$ and bounded range in the $O(1)$.

\smallskip\noindent\hl{Comparing address measures.}
Set $L=\lceil(K+4)\log n\rceil$. We have
\begin{equation}\label{bar:eq:dominance}
         \nu_{Q,L}|_{\{J=\infty\}}\le\nu_{Q',L+1},
     \qquad \nu_{Q,L}\{J<\infty\}\le C_K e^{-c n} .
\end{equation}
The second estimate follows by charging a first failure
cylinder at step $j$ at most $C(1+L+j)$ times its
$w$ probability. For the first, look at level $k$ on
$\{J>k\}$. Any word surviving at $L$ in the first process
survives at $L+1$ in the other. By \eqref{bar:eq:V} the positive
excess on such words is at most $Cw_v$ per word. Its sum
is at most $C\Probw\{\tau_L>k\}\to0$. Test on any fixed
cylinder and pass to the limit. This proves domination on
all Borel sets. The same argument interchanges $Q,Q'$.
The height shift by one avoids a continuity assumption on $V$.

\smallskip\noindent\hl{Comparing projected masses.}
Choose frames whose operator distance is at most
$C e^{-c_0 n}$, which is possible by orthogonal alignment.
Frame changes do not affect the scalar truncations. With
$h=e^{-\eps n}$ and $\eps>0$ small this gives
\begin{equation}\label{bar:eq:projdom}
  \int\big(\varphi_h*G_{Q,L}-\varphi_h*G_{Q',L+1}\big)_+
                  \,\dd y\le C_K e^{-c n}.
\end{equation}
Indeed matched addresses move by at most $C e^{-c_0 n}$
in the output, the $L^1$ norm of the kernel gradient is
$C/h$, and the unmatched mass in \eqref{bar:eq:dominance}
is exponentially small.

For $l=L,L+1$ and either plane we claim
\begin{equation}\label{bar:eq:smoothing}
 \left\|\,\|\mathcal R_h G_{Q,l}\|_{L^1(y)}
                         \right\|_{L^p(b)}\le C_{K,p} n^{-1/4}.
\end{equation}
The factor $e^l$ in \eqref{bar:eq:Gcut} would be too expensive.
First remove from $\nu_{Q,l}$ all paths with
$Y_k\le A\log k$ somewhere at $k\ge c_1 n$, for a small
fixed $c_1$. By \eqref{bar:eq:endpoint} and \eqref{bar:eq:nu} this
costs at most
$C_{K,A} n^{-1/2}\ell(n)^C$ in mass, independently of $b$.
For what remains, \eqref{bar:eq:high} at levels below $c_1 n$
gives exponentially small squared norm by summing
\eqref{bar:eq:layer}, choosing $c_1$ small.
At subsequent levels use the first line of
\eqref{bar:eq:layer} with $Y_k>A\log k$ to bound the sum by
$C e^l\sum_{k\ge c_1 n}k^{-A/2}$. Thus the $L^2(b)$ norm
of the remaining $L^1(y)$ error is smaller than any prescribed
negative power on choosing $A$ large. This error is always
bounded by twice the mass $O_K(\ell(n))$, which proves
\eqref{bar:eq:smoothing} by interpolation.

By \eqref{bar:eq:exception} the effect on $C_Q(s)$ of replacing
$G_Q$ by $G_{Q,L}$ is at most $C e^{s-L}$, with the same
bound for the other plane at $L+1$. Since truncation is
increasing and $1$-Lipschitz, \eqref{bar:eq:projdom} and
\eqref{bar:eq:smoothing} give both one-sided comparisons.
The H\"older correction has exponentially small variation.
This proves \eqref{bar:eq:near} at the stated logarithmic levels.

\smallskip\noindent\hl{Starting higher.}
Put $A=K\log n$ and use the common stopping time which is
the earlier of $J$ and the first time $s+Z_j\le A$ in the
first process. We need only consider $s>A$. This time is
finite almost surely by \eqref{bar:eq:survival}. Iterate
\eqref{bar:eq:rec} in both processes, stopping them together.
Before stopping, the $L^p(b)$ norm of the sum of the expected
defects in either walk is at most
\[
       C_p e^{-c_p A}
         \E_w\sum_{j<\tau_{s-A}}e^{-c_p(s+Z_j-A)}
                    \le C'_p e^{-c_p A}
\]
by \eqref{bar:eq:defectbound}, tracking and \eqref{bar:eq:occupation},
decreasing $c_p$ if necessary. To justify stopping, first
stop also at a deterministic time. The terminal term on
paths still running tends to zero in $L^p(b)$ by the uniform
bound in \eqref{bar:eq:defectbound} and survival.

The terminal contribution from tracking failure has norm
$O_p(e^{-c n})$ by the same uniform bound. Otherwise both
heights are within a fixed distance of $A$ and differ by
$O(e^{-\delta n})$. Use the logarithmic-level estimate,
with initial distance exponent $\delta$ and the same $K$,
and the Lipschitz bound in Lemma~\ref{bar:lem:defect}. The
choice of $K$ in that estimate was unrestricted. Now take
it large in terms of $p$ so the defect is $O(n^{-1/4})$.
All stopped paths and their heights have been chosen
independently of $b$, allowing the triangle inequality in
$L^p(b)$ before summation. This proves the proposition.
\end{proof}

\section{Smoothing in logarithmic height}\label{bar:sec:smooth}

Assume nonarithmeticity until Section~\ref{bar:sec:lattice}.
Let $k$ be a nonnegative even Schwartz function on $\R$ of
integral one, with compactly supported Fourier transform.
Such functions are obtained by squaring real even inverse
transforms of smooth functions of compact support and
normalizing. In this and the next section convolution acts
on the height variable. Put
\[
              W_Q=U_Q*k,\qquad D_Q^k=D_Q*k .
\]
We prove, first, that $W_Q$ varies slowly at large heights
and, second, that the different initial planes have the same
asymptotics. Write $\|\cdot\|_p$ for $L^p(b)$ in this section.

\begin{lem}\label{bar:lem:slow}
For $1\le p<\infty$ and $t\ge2$,
\begin{align}
       \sup_Q\|W'_Q(t)\|_p&\le C_{k,p}t^{-1/4},
                                                      \label{bar:eq:slow}\\
 \sup_{Q,R}\|W_Q(t)-W_R(t)\|_p&\le C_{k,p}t^{-1/4}.
                                                      \label{bar:eq:close}
\end{align}
\end{lem}

\begin{proof}
By \eqref{bar:eq:defectbound} the $L^p$ norms of $D_Q^k(t)$
and its derivative are $O_{k,p,M}((1+|t|)^{-M})$ for any
$M>0$. Also $W_Q,W'_Q$ have uniformly bounded $L^p$ norms
at positive heights and at most linear growth at negative
heights. If $t$ is comparable to $n$ and
$D(Q,R)\le e^{-c n}$, then
\begin{equation}\label{bar:eq:smoothnear}
             \|W_Q(t)-W_R(t)\|_p+
             \|W'_Q(t)-W'_R(t)\|_p\le C_{k,p,c} n^{-1/4}.
\end{equation}
Use \eqref{bar:eq:near} in the convolution above $t/2$ and
rapid decay in the rest.

\smallskip\noindent\hl{Splitting the time.}
Use the walk waiting with probability $1/2$, with zero
increment on a wait. It satisfies \eqref{bar:eq:rec} with half
the defect and the lazy transition. It still has
\eqref{bar:eq:synchronize} by binomial averaging, and the same
bounded martingale correction. In this proof write $Z_n,Q_n$
for its displacement and state.
Choose $n=\lfloor c_0 t\rfloor$, $c_0$ so small that the
absolute sum of any $2n$ increments is at most $t/4$.
Iterating the differentiated smoothed equation gives
\begin{equation}\label{bar:eq:split}
       W'_Q(t)=\E W'_{Q_{2n}}(t+Z_{2n})+O_{L^p}(n^{-2}),
\end{equation}
where the indicated errors are in $L^p(b)$.
Replace the terminal state by $R$, obtained by running only
the last $n$ letters, including waits, from a fixed plane.
By \eqref{bar:eq:synchronize} the two terminal states are within
$e^{-c n}$ except with exponentially small probability, for
some $c>0$. By \eqref{bar:eq:smoothnear} the error is
$O_{L^p}(n^{-1/4})$.

For the last $n$ random letters and waits, put $l=\lceil C_1\log n\rceil$. Denote by $f(S)$ the sum of
the first $l$ increments of this last segment, from $S$.
Let $a$ be the sum of its remaining increments computed
from the trajectory started at the fixed plane at the
beginning of this segment. Replace the full displacement by
\[
                           Z_n+f(Q_n)+a .
\]
Condition on the first segment and average over the second.
The expected absolute error is at most $Ce^{-cl}$ by
\eqref{bar:eq:synchronize} summed after step $l$, uniformly
over the middle plane. On heights of size
$O(t)$ the deterministic Lipschitz bound for $W'_R$ is
$O_k(1+t)$ by convolution with $k''$. Choosing $C_1$ large
makes this error $O_{L^p}(n^{-2})$. Importantly $R$ and
$a$ are now fixed by the last segment. The dependence of $f$
on the middle plane has been retained. It satisfies
\begin{equation}\label{bar:eq:lipf}
              \|f\|_\infty\le C l,\qquad
                      \|f\|_{C^\alpha}\le C n^{C_2}
\end{equation}
by multiplying at most $l$ fixed Lipschitz constants.

\smallskip\noindent\hl{A Fourier estimate in the first segment.}
Conditional on the last segment, its remaining expression is
\[
 \E_{\rm first} W'_R(t+a+Z_n+f(Q_n))
                =(U_R*L_n)(t+a),\qquad
 L_n(s)=\E_{\rm first} k'(s+Z_n+f(Q_n)).
\]
If $\widehat k$ is supported on $[-K,K]$, \eqref{bar:eq:lazy}
and \eqref{bar:eq:lipf} give, on this interval,
\begin{align*}
 |\widehat L_n(\xi)|
 &=|\xi\widehat k(\xi)|
       \left|\big((I+P_\xi)/2\big)^n
                         (e^{\ii\xi f})(Q)\right|\\
 &\le C_k|\xi|\min(1,C n^{C_2}e^{-c_K n\xi^2}).
\end{align*}
The transform vanishes outside. Fourier inversion gives
$\|L_n\|_\infty\le C_k\ell(n)/n$ by splitting the integral
at a large multiple of $\sqrt{\ell(n)/n}$. Moreover
\[
    \int_{|s|>\sqrt n\ell(n)}(1+|s|+n)|L_n(s)|\,\dd s
                                      =O_{k,M}(n^{-M})
\]
for every $M$. Use the bounded increment inequality for the
lazy corrected walk until time $n$, the first bound of
\eqref{bar:eq:lipf}, and rapid decay of $k'$.
On the remaining interval $t+a-s$ is positive for large
$n$. By \eqref{bar:eq:defectbound} and the length of this interval,
\[
              \|(U_R*L_n)(t+a)\|_p
                             \le C_{k,p}\ell(n)^2/\sqrt n .
\]
This is uniform in the last segment. With \eqref{bar:eq:split}
and the two replacements it proves \eqref{bar:eq:slow}.

\smallskip\noindent\hl{Different planes.}
Iterate the undifferentiated equation for $n$ steps from
$Q$ and $R$, using common letters and waits. The accumulated
smoothed defects are again $O_{L^p}(n^{-2})$. The terminal
planes can be matched with error $O_{L^p}(n^{-1/4})$ by
\eqref{bar:eq:smoothnear}, including the cost of the exceptional
paths. The remaining heights have expected absolute difference
$O(1)$ by summing \eqref{bar:eq:synchronize}. They are both
between $t/2$ and $2t$. Integrate \eqref{bar:eq:slow} between
them for each fixed path, then average. This proves
\eqref{bar:eq:close}.
\end{proof}

\section{The constant term for total mass}\label{bar:sec:constant}

\begin{prop}\label{bar:prop:constant}
In the nonarithmetic case there is a measurable real $c_b$
such that for each fixed $Q$, almost surely in $b$,
\begin{equation}\label{bar:eq:massconstant}
        C_Q(t)=t+\psi(Q)+c_b+o(1),\qquad
                    e^t|\{G_Q>e^t\}|\longrightarrow1 .
\end{equation}
For every smoothing kernel of Section~\ref{bar:sec:smooth},
\begin{equation}\label{bar:eq:constantLp}
         \sup_Q\|W_Q(t)-c_b\|_{L^p(b)}
                              \le C_{k,p}t^{-1/4}
                    \qquad (1\le p<\infty,\ t\ge2).
\end{equation}
\end{prop}
\begin{proof}
Let $t>A$ with $A$ large, and stop the original walk from
$t$ on its first visit to $(-\infty,A]$. In the smoothed
recursion the $L^p(b)$ norm of the expected sum of defects
before stopping is bounded by
\[
     C_{k,p,M}\sum_{j\ge0}(1+j)^2(1+A+j)^{-M}
\]
by Lemma~\ref{bar:lem:occupation} applied at barrier $A$.
This is smaller than any prescribed negative power of $A$
by choosing $M$ large. The stopped equation is justified as
in Proposition~\ref{bar:prop:near}, since $W$ has bounded $L^p$
norm at positive heights and the stopping time is finite.
The terminal state is arbitrary but its height belongs to
$[A-C,A]$. Equations \eqref{bar:eq:slow} and \eqref{bar:eq:close}
allow us to replace its value by $W_R(A)$ for any fixed
plane $R$, with error $O_{L^p}(A^{-1/4})$. Thus
\[
           \sup_{t\ge A,\ Q,R}\|W_Q(t)-W_R(A)\|_p
                             \le C_{k,p}A^{-1/4}.
\]
This is a Cauchy estimate in $L^p(b)$. The limit is common
to all planes. It is common to all the kernels as well.
For two kernels, convolve with both, using first one order and
then the other. The additional convolution preserves the
limit by the uniform norm bound at positive heights, linear
growth at negative heights and rapid decay of the kernel.
This proves \eqref{bar:eq:constantLp}, with the same limit for
all $p$ by uniqueness. Exhausting the translation space by
nested cubes gives a single measurable $c_b$.

Fix a plane and a kernel. On a grid of spacing $n^{-2}$
in $[n,n+1]$, take $p>16$ in \eqref{bar:eq:constantLp} and
apply Markov's inequality at each fixed positive tolerance.
The resulting probabilities are summable over all grid points.
The deterministic derivative bound $C_k(1+n)$ between points
proves $W_Q(t)\to c_b$ almost surely through real $t$.

We give details of the removal of smoothing. Write
\[
          H_Q(t)=e^t|\{G_Q>e^t\}| .
\]
This is a version of the derivative of $C_Q$ by the layer
integral formula. Take one of the above kernels strictly
positive on $[-2,2]$, obtained by dilation. By
\eqref{bar:eq:slow} and summability with large $p$,
\[
                 (H_Q*k)(n)=1+W'_Q(n)\to1
\]
almost surely at positive integers. For $n\le t\le n+1$
and $n-1\le s\le n$ one has $H_Q(s)\ge e^{-2}H_Q(t)$
by monotonicity of the level sets. It follows that $H_Q$
is bounded, with a bound allowed to depend on $Q,b$.
For negative $t$ bounded support suffices. Hence $U_Q$ is
globally Lipschitz for almost every $b$.

Now take a countable sequence of dilations of this kernel
with first absolute moment tending to zero. The smoothed
limits just proved hold simultaneously for them. The
Lipschitz bound removes the smoothing, giving $U_Q(t)\to c_b$.
Finally, for $s>0$,
\begin{equation}\label{bar:eq:quotient}
 \frac{C_Q(t+s)-C_Q(t)}{e^s-1}
             \le H_Q(t)\le
       \frac{C_Q(t)-C_Q(t-s)}{1-e^{-s}} .
\end{equation}
Let $t\to\infty$ and then $s\downarrow0$.
\end{proof}

\section{Spatial reconstruction}\label{bar:sec:spatial}

First observe that \eqref{bar:eq:derivative} converges in the
stated norm. In the difference of the expectations at $n+1$
and $n$, subtract $f(Q b_{\omega|n})$ from the test function.
This is permitted by the martingale property. The difference
is now bounded by $C\lambda^n\Lip(f)$ since the martingale
increments are bounded. We obtain a bounded functional, with
$\cD_Q(1)=\psi(Q)$.

\begin{proof}[Proof of \eqref{bar:eq:constant} in the nonarithmetic case]
Smooth $C_Q(\,\cdot\,;f)$ in the height variable with the
same even kernel $k$ and call the result $C_Q^k(t;f)$.
For fixed $t$ put $m=\lceil C_1\log(2+t)\rceil$, where
$C_1$ is large enough that $(1+t)\lambda^m=O(t^{-1})$.
For a word $v$ write $Z_v=\log(J_Q(v)/w_v)$.
Repeated first-letter expansion gives
\begin{equation}\label{bar:eq:leaf}
 C_Q^k(t;f)=\sum_{|v|=m}w_v f(Q b_v)
                        C_{Q_v}^k(t+Z_v;1)+E(t;f).
\end{equation}
For $\|f\|_{\BL}\le1$ the absolute error is bounded by
\begin{equation}\label{bar:eq:leaferror}
       C_k(1+t)\lambda^m+
     \sum_{j=0}^{m-1}\ \sum_{|v|=j}w_v D_{Q_v}^k(t+Z_v).
\end{equation}
In fact at each internal node the absolute error of replacing
the truncated sum by the sum of truncations is at most its
scalar defect, since the pulled-back test has supremum at
most one. At the leaves the error from replacing the test
by its value at the translated origin is bounded by
$C\lambda^m$ times the sum of the leaf masses including their
weights. That sum is at most $C_k(1+t)$ by \eqref{bar:eq:crude}
and $|Z_v|\le Cm$. These estimates also explain why one
must control all the intermediate truncations.

Since $k$ is even,
\[
     C_{Q_v}^k(t+Z_v;1)=t+Z_v+\psi(Q_v)+W_{Q_v}(t+Z_v).
\]
By \eqref{bar:eq:constantLp} and the triangle inequality the
$L^p(b)$ norm of
$\sum_{|v|=m}w_v|W_{Q_v}(t+Z_v)-c_b|$ is $O_{k,p}(t^{-1/4})$.
The defect sum in \eqref{bar:eq:leaferror} is smaller than any
negative power in that norm. Use the same grids as in
Section~\ref{bar:sec:constant} and take $p>16$. Almost surely the
total error in replacing all the $W$ terms by $c_b$ tends
to zero at the grid points, uniformly over our tests. No
supremum of random errors over all planes was taken.

The expression left in \eqref{bar:eq:leaf} differs from
\[
       (t+c_b)\rho_Q(f)+
         \E_w[(Z_m+\psi(Q_m))f(Q\pi_b\omega)]
\]
by $O_b((1+t+m)\lambda^m)$. This gives the smoothed formula
along the grids. The bound $C_k(1+t)$ for the Lipschitz
constant in $t$ of $C_Q^k(t;f)$ fills the grid intervals.
The unsmoothed functions $C_Q(t;f)$ have a common Lipschitz
bound for almost every $b$, since a difference at two heights
is dominated by the corresponding scalar difference and
$H_Q$ is bounded. Decrease the width of $k$ along the countable
sequence used above to prove \eqref{bar:eq:constant}.

For $f\ge0$ the comparison \eqref{bar:eq:quotient} holds with
$C_Q(\cdot;f)$ and $e^t\int_{\{G_Q>e^t\}}f\,\dd y$.
Use \eqref{bar:eq:constant} at the two endpoints. Both constant
terms cancel. This gives \eqref{bar:eq:level} on nonnegative
Lipschitz tests, hence on all continuous tests on the common
compact support. The argument accounts also for points where
a sum exceeds the threshold while every individual summand
is below it.
\end{proof}

In particular the part of the integral obtained by deleting
large values, instead of capping them, satisfies
\[
  \int_{\{G_Q\le R\}} f G_Q\,\dd y
       =(\log R+c_b-1)\rho_Q(f)+\cD_Q(f)+o(1)
\]
for bounded Lipschitz tests. The $-1$ is the mass of the
limiting level-set measure.

\section{The arithmetic case}\label{bar:sec:lattice}

Suppose $r=d$ and the group generated by the increments is
$h\Z$, $h>0$. The nonzero variance assumption remains in force.
There is a single plane, so suppress $Q$. Write $\Delta_i=h m_i$.
The $m_i$ have greatest common divisor one, mean zero and both
signs. In this case one can solve the difference equation
directly.

\begin{prop}\label{bar:prop:periodic}
For almost every $b$ there is a Lipschitz $h$-periodic function
$c_b$ such that, uniformly for $\|f\|_{\BL}\le1$,
\begin{equation}\label{bar:eq:period}
       C(t;f)=(t+c_b(t))\rho(f)+\cD(f)+o(1).
\end{equation}
If $c_b$ is differentiable at $\theta$, then along
$t=\theta+nh$,
\[
      e^t\ind_{\{G>e^t\}}\,\dd y
              \ \longrightarrow\ (1+c_b'(\theta))\rho
                       \qquad\text{weakly}.
\]
\end{prop}
\begin{proof}
The scalar defect $D(t)$ decreases exponentially as
$|t|\to\infty$ in the sense $|D(t)|\le C_b e^{-c|t|}$
almost surely. For negative $t$ this was deterministic.
For positive $t$ apply Lemma~\ref{bar:lem:defect} with $p=1$
on $[n,n+1]$ at spacing at most $e^{-\delta n}$ with
$O(e^{\delta n})$ points and threshold $e^{-\delta n}$.
For small $\delta>0$ the exceptional probabilities are summable.
Use the $O(1+n)$ Lipschitz bound between grid points.

Fix $0\le\theta\le h$, use the shifts $t=\theta+nh$
for $n\in\Z$, and let $E$ denote the forward shift in $n$.
Equation \eqref{bar:eq:rec} reads
\[
          p(E)U=D,\qquad p(z)=\sum_i w_i z^{m_i}-1.
\]
On the unit circle the only zero of $p$ is one, by the
equality case in the triangle inequality. It is double by
the mean and variance assumptions. Thus the Laurent polynomial
$p(z)/(z-1)^2$ has a reciprocal analytic on an annulus containing
the unit circle. Its Laurent coefficients decay exponentially
in both directions. Applying this inverse by convolution gives
\[
               |(E-1)^2 U(\theta+nh)|\le C_b e^{-c'|n|}.
\]
The convolutions converge absolutely since $U$ has at most
linear growth. All estimates are uniform in $\theta$.
The first differences therefore tend to a limit at positive
infinity, which is zero by Proposition~\ref{bar:prop:rough}.
Summing again gives $U(\theta+nh)=c_b(\theta)+O_b(e^{-c'n})$
uniformly. Continuity and periodicity follow from uniform
convergence and a shift of the index. The bound
\eqref{bar:eq:quotient} at $s=1$ now bounds $H(t)$ uniformly in
$t$, so $U$ and the periodic limit are Lipschitz.

Use the unsmoothed version of \eqref{bar:eq:leaf}. The sum of
defects through depth $\lceil C_1\log(2+t)\rceil$ is
exponentially small since all heights are $t+O(\log t)$.
At each leaf $c_b(t+Z_v)=c_b(t)$. Substitution and the
Lipschitz-test argument of Section~\ref{bar:sec:spatial} give
\eqref{bar:eq:period}. The phase limit follows from the two
difference quotients as in \eqref{bar:eq:quotient}.
\end{proof}

This completes the proof of Theorem~\ref{bar:th:recover}.
There is no arithmetic restriction in the assertion about
small balls or in the integral test.

\subsection{Two differences that remove the phase}\label{bar:sec:remove}

There is an unconditional reconstruction at lattice span
$h$, without any assumption on differentiability. For the
arithmetic case there exists $\delta>0$ such that
\begin{align*}
 \frac{C(t+h;f)-C(t;f)}h
       &=\rho(f)+O_b(e^{-\delta t}),\\
 C(t;f)-C(t;1)\rho(f)
       &=\cD(f)+O_b(e^{-\delta t}),
                  \qquad \|f\|_{\BL}\le1.
\end{align*}
Thus a single difference of two caps, one span apart in
logarithmic height, recovers the probability law at a power
rate in the cap. The second difference has mass zero for
each $t$ and converges on the stated tests to a functional
which is not a finite measure.

To see the rate, take $m=\lfloor c_0 t\rfloor$ in the last
part of the preceding proof, with $c_0$ small enough that
$t+Z_v\ge t/2$ at every intervening vertex. There is only
one row space. The sum of defects in \eqref{bar:eq:leaferror}
is now $O_b(m e^{-ct/2})$ by the scalar estimate, since
the weights sum to one at each depth. The error of the
periodic approximation on the leaves is also exponentially
small uniformly in the phase. Freezing the tests and replacing
the martingale integral by its limit together cost at most
$C_b(1+t+m)\lambda^m$. This proves the exponential version
of \eqref{bar:eq:period}, hence both differences. The claim
about representation follows from Corollary~\ref{rd:cor:modulus}.

In either arithmetic regime one also obtains
\[
 C_Q(t;f)-C_Q(t;1)\rho_Q(f)
      \longrightarrow\cD_Q(f)-\psi(Q)\rho_Q(f)
\]
uniformly on the bounded Lipschitz unit ball. Thus no
scalar correction, periodic or constant, need be known to
extract the centred second term. We assert the exponential
rate only in the lattice case.

\division{tails}{Changing the tail}{Changing the tail beyond a critical word}
Instead of averaging in a ball, one can continue the word
with a smoother law. This brings in the conditional probabilities
of the word on a given fibre and recovers the same pattern of
peaks for a family of tests.

\section{Conditional affinities at criticality}\label{bar:sec:tails}

The same function $G_Q$ occurs when comparing conditional
probabilities under different laws on the letters. Here the time
variable is the number of letters, and it is possible to allow
a whole simplex of exponents. We give the statements and then
prove the estimates needed to pass from one observation to
several.

\subsection{A word followed by a fresh tail}

For any positive row $a$ let $\Lambda_r(a)$ be the sum of the
first $r$ Lyapunov exponents for the product with probabilities
$a$. Call $a$ strictly supercritical if
\begin{equation}\label{bar:eq:super}
                        H(a)+\Lambda_r(a)>0 .
\end{equation}
Fix such rows $a_1,\ldots,a_s$. For each fixed $Q$, almost
surely in $b$ the projections of the $a_i$ laws have mutually
equivalent densities $p_{i,Q}$, in the sense of equality of
measure classes. We prove this in Section~\ref{bar:sec:super}.
For a word $v$ use
\[
       p_{i,v}(y)=J_Q(v)^{-1}p_{i,Q_v}(L_{Q,v}^{-1}y).
\]
This is the probability density after forcing prefix $v$ and
then choosing an independent $a_i$ tail. It does not include
the probability of $v$. For $t$ in the closed simplex
$\mathcal T=\{t_i\ge0,\ \sum_i t_i=1\}$ let
\begin{align}
 H_{b,R}(t)&=\int\prod_{i=1}^s p_{i,R}(z)^{t_i}\,\dd z,
 & H_b(t)&=\int H_{b,R}(t)\,\dd\zeta(R),                \label{bar:eq:H}\\
 B_n(t,y)&=\sqrt n\sum_{|v|=n}w_v
                     \prod_{i=1}^s p_{i,v}(y)^{t_i},
 & B(t,y)&=\kappa H_b(t)G_Q(y).                         \label{bar:eq:B}
\end{align}
Here $\zeta$ is the stationary law of the row space under
the \emph{critical} probabilities $w$. A factor of exponent
zero is omitted. On the null sets where the common positive
sets differ one may set all the densities in a given list to
zero. Thus the dependence on $t$ is continuous. The quantity
$H_b(t)$ is strictly positive and continuous for almost every
$b$, by Fubini, equivalence of the densities and the bound by
their sum. It equals one at the vertices.

\begin{thm}\label{bar:th:words}
Fix $Q$ and the finite list of strictly supercritical rows.
For part (iii), also fix the sequence $x_j\ge1$ in advance.
For almost every $b$, the positive set of $G_Q$ agrees up to
null sets with that of each $p_{i,Q}$. Put
$E_n(y)=\sup_{t\in\mathcal T}|B_n(t,y)-B(t,y)|$. Then
\begin{enumerate}[label=(\roman*)]
\item $E_n$ tends to zero in measure and in $L^q$ for
$0<q<1$. Almost everywhere it tends to zero in Ces\`aro
mean, and along each prescribed sequence of integers growing
at least geometrically.
\item Almost everywhere,
\[
       \lim_{n\to\infty}\sup_{t\in\mathcal T}
                      (B(t,y)-B_n(t,y))_+=0 .
\]
In particular $\liminf_n B_n(t,y)=B(t,y)$ for all $t$
simultaneously.
\item For that sequence, if $\sum_j1/x_j$
converges, then
\[
         x_j^{-1}\max_{2^j\le n\le2^{j+1}}
                    \sup_{t\in\mathcal T}B_n(t,y)\to0
\]
almost everywhere. If the sum diverges, then
\[
     \limsup_{j\to\infty} x_j^{-1}
             \max_{2^j\le n\le2^{j+1}}
                    \inf_{t\in\mathcal T}B_n(t,y)=\infty
\]
almost everywhere on $\{G_Q>0\}$. In this part the exceptional
sets of both translations and centres may depend on the sequence.
\end{enumerate}
\end{thm}

For the conditional interpretation suppose, for some
$t\in\mathcal T$,
\begin{equation}\label{bar:eq:geom}
         w_j=\frac{\prod_i a_i(j)^{t_i}}{R(t)},
       \qquad R(t)=\sum_{j\in\cA}\prod_i a_i(j)^{t_i}.
\end{equation}
Let $a_{i,y}[v]$ be the conditional probability of $v$
under $a_i$, given $Q\pi_b=y$. Bayes' formula on the common
positive set gives the exact identity
\[
  \sqrt n\,R(t)^{-n}\sum_{|v|=n}\prod_i a_{i,y}[v]^{t_i}
              =\frac{B_n(t,y)}{\prod_i p_{i,Q}(y)^{t_i}} .
\]
Thus after removal of its exponential rate, the conditional
affinity has a square-root correction and the spikes of
Theorem~\ref{bar:th:words}. For the same $w$, the theorem concerns
all $t$ in \eqref{bar:eq:B}. The conditional identity is restricted
to \eqref{bar:eq:geom}.

\subsection{Every critical law can occur}

\begin{prop}\label{bar:prop:realize}
For any fixed $0<t<1$ and every sufficiently large block
length $k$, the product row $w^{\otimes k}$ is the normalized
geometric mean, with powers $t,1-t$, of two strictly
supercritical positive rows on the $k$-letter blocks.
Theorem~\ref{bar:th:words} applies on these blocks with the same
function $G_Q$ and with $\sqrt k\,\sigma$ in place of $\sigma$.
\end{prop}
\begin{proof}
The analytic expansion in Section~\ref{bar:sec:fourier} gives
$Z_k/\sqrt k\Rightarrow N(0,\sigma^2)$ by characteristic
functions. Fix an initial plane $Q$. For some $c>0$ the event
$Z_k\ge c\sqrt k$ has probability at least $c$ for all large
$k$. Divide its words into two classes with sums of $w_v Z_v$
as nearly equal as possible. The difference can be made
$O(k(\max_i w_i)^k)$ by adding words until half the total
is reached. Let $d_v$ equal $2,1/2$ on the two classes,
respectively, and one elsewhere. Form the two probability
rows proportional to
\[
             w_v d_v,\qquad w_v d_v^{-t/(1-t)} .
\]
They have the required geometric mean. Under either normalized
row $a$, the expectation of $Z_v$ is at least $c_t\sqrt k-C_t$.
Indeed $\E_w Z_k=O(1)$ and on the selected words each multiplier
pair has average strictly larger than one. Both likelihood
ratios with respect to the original row are bounded in terms
of $t$, so the relative entropy is bounded. By
\eqref{bar:eq:loss}, replacing $Q$ by any initial plane $R$
decreases the expected log stretch by at most $C_t$.
Consequently
\[
             \inf_R\sum_v a(v)\log\frac{J_R(v)}{a(v)}>0
\]
for large $k$. Iterate over independent blocks and use the
top exterior norm as an upper bound for row stretch to get
\eqref{bar:eq:super} for the block system.

A finite invariant family for all length $k$ words would
produce one for the original generators by adjoining its
images under all shorter words. A power of a proximal word
has length divisible by $k$. The first-difference condition
in the proof of Lemma~\ref{bar:lem:pairs} persists, since different
blocks share fewer than $k$ initial letters and their product
is invertible. Thus the same translation parameters work.
The block increments telescope. In particular the stationary
law on planes is unchanged and the variance per block is
$k\sigma^2$.

Finally a path surviving at all letters survives at block
endpoints. The latter survival implies survival at all letters
from height $L+C k$, by the bounded increments. Hence on
identifying the address spaces we have
\[
              \nu_{Q,L}\le\nu_{Q,L}^{\rm block}
                                    \le\nu_{Q,L+Ck}.
\]
To see the inequalities on any fixed cylinder, sum at a much
later block level. The bounded errors in the harmonic weights
there cost at most a constant depending on $k$ times the
corresponding survival probability, which tends to zero.
The increasing limits of the projected densities agree.
\end{proof}

\section{Strict tails and the common positive set}\label{bar:sec:super}

We give estimates averaged over the fixed translation cube.
They avoid requiring joint pointwise bounds on uncountably
many projected densities. All constants can be chosen for our
finite list of strictly supercritical rows. Write $a_v$ here
for a word probability under one such row $a$.

\begin{lem}\label{bar:lem:regular}
For each $a=a_i$, each $Q$ and almost every $b$, the projected
law has a density $p_{i,Q}$. For some $\delta>0$,
\begin{align}
 \epsb\|p_{i,Q}-\varphi_h*p_{i,Q}\|_1
                 &\le C h^\delta \qquad(0<h\le1),          \label{bar:eq:reg}\\
 \epsb\|p_{i,Q}-p_{i,R}\|_1
                 &\le C\|Q-R\|^\delta                     \label{bar:eq:regQ}
\end{align}
for frames in the second formula. Also, writing
$\rho_{i,Q}=p_{i,Q}\,\dd y$, for every measurable family
of sets $E_b$ and any pair $i,j$,
\begin{equation}\label{bar:eq:comp}
         \epsb \rho_{i,Q}(E_b)
                     \le C\big(\epsb\rho_{j,Q}(E_b)\big)^\delta .
\end{equation}
\end{lem}
\begin{proof}
Under $a$ the walk $\log(J_Q(v)/a_v)$ has strictly positive
drift. Subtract it and use the bounded martingale correction
as in Section~\ref{bar:sec:planes}. There are $d_0,c>0$ such that
the restriction
\begin{equation}\label{bar:eq:strictcut}
       \log(a_{\omega|j}/J_Q(\omega|j))\le D-d_0 j
                                  \qquad(j\ge1)
\end{equation}
costs at most $Ce^{-cD}$ in probability for $D\ge0$.
The restricted law has $E_j\le e^{D-d_0 j}$ and hence
an $L^2(b,y)$ projected density by Lemma~\ref{bar:lem:pairs}.
Let $D$ tend to infinity through integers for absolute
continuity.

For a large integer $m$ set $h=e^{-\eps m}$ with
$\eps>0$ small and $D=\gamma m$ with $\gamma>0$ sufficiently
small after $\eps$ is fixed. In \eqref{bar:eq:high} sum
$e^{D-d_0 j}\min(1,h e^{C_0 j})$, splitting at a small
multiple of $m$. Both sums decrease exponentially. The
discarded mass does too. The support bound gives
\eqref{bar:eq:reg}, with any intermediate $h$ handled by the
same estimates. Coupling the same addresses in the two
frames after smoothing costs $C\|Q-R\|/h$ in $L^1$.
Use $h=\|Q-R\|^{1/2}$ for close frames to obtain
\eqref{bar:eq:regQ}.

Next keep the first $m$ letters of law $a_i$ and attach
an independent $a_j$ tail. Restrict the first part through
length $m$ by \eqref{bar:eq:strictcut}, and the second part by
the same condition starting at $Q_v$ with its own letter law
and the same intercept $D$. The loss is exponentially small.
The energy bound through level $m$ is unchanged, and at
level $m+l$ it is at most $e^{2D-d_0(m+l)}$ by multiplicativity.
The same high frequency estimate applies. The unrestricted
laws before and after the tail change agree on all $m$-prefixes,
so \eqref{bar:eq:prefix} controls the low frequencies if
$\eps$ is small enough. We have proved that the expected
$L^1$ distance of the two projected densities is at most
$Ce^{-c'm}$. The spliced address law is bounded above by
$e^{C'm}$ times the $a_j$ law, by positivity of the finitely
many letter probabilities. Thus
\[
   \epsb\rho_{i,Q}(E_b)
                  \le Ce^{-c'm}+e^{C'm}\epsb\rho_{j,Q}(E_b).
\]
Balancing the terms proves \eqref{bar:eq:comp}, including zero
by letting $m\to\infty$.
\end{proof}

\begin{lem}\label{bar:lem:support}
For each $Q$ the positive sets of the densities in
Lemma~\ref{bar:lem:regular} and of $G_Q$ coincide almost
everywhere in $(b,y)$.
\end{lem}
\begin{proof}
Equation \eqref{bar:eq:comp} already gives equality among all the
strict tails. We compare one such law $a$ with the harmonic
laws. First fix $L$. Keep the prefixes of length $m$ with
their masses under $\nu_{Q,L}$, then continue with $a$
restricted by \eqref{bar:eq:strictcut} from the new plane and
renormalized. Use a fixed $D$ so that the normalizing factor
is at most two. All these finite splices are dominated by
finite multiples of the $a$ law. They converge weakly on
addresses to $\nu_{Q,L}$. Their energies through level $m$
are summable uniformly by \eqref{bar:eq:layer}. After $m$ the
additional sum is at most $C E_m(\nu_{Q,L})$ by the strict
tail estimate. Hence their densities converge weakly in
$L^2(b,y)$ to $G_{Q,L}$ as in Section~\ref{bar:sec:lower}.
Testing on the zero set of $p_{i,Q}$ in a bounded region
gives the first inclusion, after taking integer $L$ increasing
to infinity.

For the reverse, start with the $a$ law restricted by
\eqref{bar:eq:strictcut} at a fixed $D$. Keep its prefix masses
of length $m$, and continue after each $v$ with the
normalized $\nu_{Q_v,L_*}$ for a fixed $L_*$ large enough
that $V(R,L_*)\ge1$ for all $R$. The new measure is bounded
by a finite multiple of $\nu_{Q,L_m}$ for any integer
$L_m\ge L_*+Cm$ with $C$ sufficiently large. Indeed every
prefix of length $m$ survives and reaches height at least
$L_*$. Use monotonicity of the harmonic measures on its
continuations. The energy through level $m$ is bounded in
sum by $C e^D$. After that level the sum is at most
$C_{L_*} e^{D-d_0 m}$ by \eqref{bar:eq:layer} in each new plane.
The weak $L^2$ limit is the projection of the restricted
$a$ law, which must thus vanish on the zero set of $G_Q$.
Let $D$ tend to infinity. This proves the other inclusion.
\end{proof}

\section{Keeping all the exponents together}\label{bar:sec:all}

A separate exceptional set for each exponent would be
inconvenient at the faces of the simplex. Also, the minimum
of several total densities gives no lower bound on the sum
of the wordwise minima. We work with one reference measure
inside each word.

\subsection{A bounded weight}

For a fixed plane $R$ suppress $b,R$ and put
\[
       p=\frac1s\sum_i p_i,\qquad
       r_i=p_i/p,\qquad W_t=\prod_i r_i^{t_i}.
\]
Set the ratios equal to zero off $\{p>0\}$.
Then $0\le W_t\le s$ and $pW_t=\prod_i p_i^{t_i}$
almost everywhere. For $0<z\le1$,
\begin{equation}\label{bar:eq:smallratio}
       \epsb\int_{\{\min_i r_i<z\}}p\le C z^\delta .
\end{equation}
Indeed on $\{r_i<z\}$ the $p_i$ mass is at most $z$.
Apply \eqref{bar:eq:comp} to each other law and sum.

For another family of probability densities $p'_i$ on a
common bounded region, compare $r_i$ with
$r'_i=(p'_i+\beta)/(p'+\beta)$, $p'=s^{-1}\sum_i p'_i$,
where $0\le\beta\le1$ and $0/0$ is read as zero. Then
\[
     \int p|r_i-r'_i|\le
          \|p_i-p'_i\|_1+s\|p-p'\|_1+C\beta .
\]
This follows by multiplying through by $p$ and using
$r'_i\le s$. The error is integrated only on the fixed
bounded support of $p$. Off $\{\min_i r_i<z\}$ the
supremum over $t$ of the difference of the two products
is at most $C_s z^{-1}\sum_i|r_i-r'_i|$. Use the logarithm
if all changes are smaller than $z/2$ and the bound $s$
otherwise. Together with \eqref{bar:eq:smallratio} this proves
for some $\delta'>0$
\begin{equation}\label{bar:eq:weight}
 \epsb\int p\sup_t\left|W_t-\prod_i(r'_i)^{t_i}\right|
          \le C\left(\beta+\sum_i\epsb\|p_i-p'_i\|_1
                                              \right)^{\delta'} .
\end{equation}
Using aligned frames, \eqref{bar:eq:regQ} and the bound on
$W_t$ show that $R\mapsto H_{b,R}(\cdot)$ is H\"older
in $L^1(b;C(\mathcal T))$. Thus, by coupling to a stationary
initial plane under the $w$ probabilities,
\begin{equation}\label{bar:eq:mixH}
   \sup_R\epsb\sup_t
      \left|\E_w H_{b,R_l}(t)-H_b(t)\right|\le C e^{-cl}.
\end{equation}
Here $R_l$ is the plane reached after $l$ letters from $R$.
The expectation over the letters is inside the absolute value.

\subsection{High frequencies for the weighted tails}

Set $l=\lfloor n^{1/8}\rfloor$, $h=e^{-\eps l}$ as in
Section~\ref{bar:sec:mean}, and choose
\[
 p'_i=\varphi_{\exp(-\sqrt l)}*p_i,\qquad
 \beta=n^{-P_0},\qquad \widetilde W_t=\prod_i(r'_i)^{t_i}.
\]
The right side of \eqref{bar:eq:weight} is smaller than any
prescribed negative power of $n$ by \eqref{bar:eq:reg} and a
large choice of $P_0$. At an address of the tail evaluate
$\widetilde W_t$ at its projected point in the tail plane.
As a function of $b$ it is bounded by $s$ and Lipschitz
with constant $\exp(C_{P_0}\sqrt l)$. Indeed the smoothed
densities are integrals of a smooth kernel on differences
of coded points, linear in $b$ with bounded coefficients.
Logarithmic derivatives use denominators at least $\beta$.
As a function of $t$ this weight is Lipschitz with constant
$C_{P_0}(\sqrt l+\log n)$ since the logarithms of its ratios
are bounded by that quantity. The smoothed densities can be
computed from the original measures even at exceptional
translations.

Here is the precise estimate we will need. Take nonnegative
prefix masses $u_v$ at length $n$, independent of $b$, with
\begin{equation}\label{bar:eq:generic}
 \sum u_v\le C,\qquad u_v\le C\sqrt n\,w_v,\qquad
 u_v>0\ \Longrightarrow\
       Y_k>A\log n\quad (b_0 l\le k\le n).
\end{equation}
Use a fixed height $L$ in $Y_k$. Consider
\[
 D_t(y)=\sum_{|v|=n}u_v\prod_i p_{i,v}(y)^{t_i}.
\]
For $b_0$ sufficiently small and $A$ sufficiently large
we have
\begin{equation}\label{bar:eq:uniformhigh}
        \epsb\int\sup_{t\in\mathcal T}|\mathcal R_h D_t(y)|
                                      \,\dd y\le C_L n^{-3}.
\end{equation}

\begin{proof}
Continue after each word by the equally weighted mixture
of the $s$ tail laws and multiply by $W_t$ evaluated at
the tail point in the new plane. This gives the stated
density. First replace the weight by $\widetilde W_t$,
then restrict each mixture component by \eqref{bar:eq:strictcut}
with $D=D_0\log n$. By \eqref{bar:eq:weight} and the strict
tail loss these changes cost $O(n^{-5})$ in joint $L^1$
of the pointwise supremum for large enough $P_0,D_0$.
Indeed the absolute difference is dominated as a measure by
using the supremum of the weight errors on addresses.
One may first use a countable dense set of $t$ and then
continuity, since all the original tail densities have the
same positive set. A positive convolution and hence the
difference operator preserve this bound up to a factor two.

Let $\lambda_0$ be the restricted mixture on addresses
before inserting the smoothed weight. For a fixed $t$, the
proof of \eqref{bar:eq:high} gives for the modified density
$\tilde D_t$
\[
 \|\mathcal R_h\tilde D_t\|_{L^2(b,y)}^2
    \le C\sum_k\min(1,h e^{C_{P_0}\sqrt l+C_0 k})
                                      E_k(\lambda_0).
\]
Indeed for each fixed address pair multiply the smooth
translation cut-off by its two bounded Lipschitz weights
before pushing forward by the difference map. The bound on
the resulting density is unchanged up to a constant and its
Lipschitz bound acquires at most the displayed extra factor.
This is a statement about the two fixed addresses even when
their prefixes agree beyond $n$.

For $k<b_0 l$ the cost is exponentially small in $l$
if $b_0$ is small. At $b_0l\le k\le n$, it is at most
$C_L n^{1-A}$ per level by \eqref{bar:eq:generic}.
For $k=n+j$ one has the further factor
$C e^{D-d_0 j}$ by \eqref{bar:eq:strictcut}, using convexity
of the square for the mixture. Thus the squared norm can
be made smaller than any prescribed negative power, by
choosing $A$ last.

Take a net of mesh $n^{-8}$ on the simplex, of size at most
$C_s n^{8s}$. The fixed-weight estimates and Cauchy--Schwarz
on the bounded support suffice on the net. The difference
at intermediate $t$ is dominated by
$C_{P_0} n^{-8}(\sqrt l+\log n)$ times the unweighted
density plus its smoothing, of bounded integral. Here the
modified densities have continuous versions in $t$ almost
everywhere by the same domination on a dense set. This
proves \eqref{bar:eq:uniformhigh}.
\end{proof}

\section{A free final segment}\label{bar:sec:free}

In order to obtain the stationary factor in \eqref{bar:eq:H}
without conditioning the terminal plane on survival, we
leave the last $l=\lfloor n^{1/8}\rfloor$ letters free.
Take $C_0$ strictly larger than every absolute height increment.
Write $\nu=\nu_{Q,L}$, with fixed $L>0$.

\begin{lem}\label{bar:lem:low}
In \eqref{bar:eq:generic} suppose the prefix weights after time
$n-l$ are unaltered, namely
$u_{vz}=u'_v w_z$ for $|v|=n-l$, $|z|=l$. For any finite
address measure $\lambda'$ independent of $b$ of mass at
most $C$, suppose further that
\[
       \sum_{|v|=l}\left|\sum_{z:\ |z|=n-l} u_{vz}
                                      -\lambda'[v]\right|\le e .
\]
Writing $g'$ for its projected measure, one has
\begin{equation}\label{bar:eq:lowmix}
 \int\sup_t|\varphi_h*D_t-H_b(t)\varphi_h*g'|\,\dd y
                       \le e+C e^{-cl}+R_n(b),
       \qquad \epsb R_n\le Ce^{-cl}.
\end{equation}
\end{lem}
\begin{proof}
For each length $n-l$ prefix $v$ its contribution has total
mass $u'_v\E_w H_{b,(Q_v)_l}(t)$ by a change of variables.
Thus \eqref{bar:eq:mixH} bounds the expected sum of the absolute
errors, uniformly in the exponents, in replacing these masses
by $u'_v H_b(t)$. In smoothing, collapse each component
to the point $Q b_{\omega|l}$ of its first $l$ letters.
The resulting error is at most $C h^{-r-1}\lambda^l$ on a
fixed bounded set, uniform in $t$ by bounded total masses.
Do the same for $g'$. Convolving the errors of the collapsed
masses with the positive kernel gives the stated $L^1$
bound on the supremum, since $H_b(t)\le1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bar:th:words}(i) and (ii)]
Let $B_{n,L}$ use only words surviving through $n$ at $L$.
Within these take the words satisfying
\begin{align}
  Y_k>A\log n\quad &(b_0l\le k\le n-l),\qquad
  Y_{n-l}>A\log n+C_0 l,                       \label{bar:eq:free}\\
          \tau_L&>n-l . \notag
\end{align}
For large $n$ the final $l$ letters are then unrestricted.
Among surviving words the cost of the first restriction under
$\sqrt n\,\Probw$ is $O_L(n^{-\delta})$ by the same endpoint
sum as for \eqref{bar:eq:logdeep}, now with terminal time $n$.
The extra height condition costs at most
$C_L n^{-1}(1+l+\log n)^2$ by
\eqref{bar:eq:endpoint}. Each lost word costs at most $s$ times
its scaled mass in the integral of the pointwise supremum,
by bounding the geometric mean by the sum of the densities.

Use $u_v=\sqrt n\,w_v$ on the retained words and zero
elsewhere. The level $l$ masses approximate $\kappa\nu$ in
total variation to $O_L(n^{-\delta})$ by \eqref{bar:eq:survivalrate},
as in \eqref{bar:eq:prefixmass}, with $n$ in place of both
$u$ and the terminal time there. Therefore \eqref{bar:eq:uniformhigh}
and \eqref{bar:eq:lowmix} give
\begin{equation}\label{bar:eq:Bcompare}
 \int\sup_t|B_{n,L}(t,y)-
          \kappa H_b(t)(\varphi_h*G_{Q,L})(y)|\,\dd y
                  \le C_L n^{-\delta}+R'_n(b),\qquad
       \epsb R'_n\le C_L n^{-3}.
\end{equation}
The dyadic interpolation of \eqref{bar:eq:Gcut} used in
Corollary~\ref{bar:cor:mean} applies here too. Thus the same
estimate with $G_{Q,L}$ instead of its smoothing holds with
an almost surely finite constant depending on $b,L$ and a
possibly smaller $\delta$. For almost every $b$,
$\sum_n R'_n(b)<\infty$. This gives convergence in measure,
almost sure convergence of the Ces\`aro mean of the absolute
errors, and convergence on each prescribed geometric sequence.
Outside $\mathcal E_L$ the restriction to surviving words
has no effect for almost every $y$, since each density is
supported on its projected cylinder. Pass to integer $L$
increasing to infinity. The same strata as in
Corollary~\ref{bar:cor:mean}, using the sum over the vertices as
majorant, give the $L^q$ conclusion.

For the pointwise lower bound choose a fixed $\nu^{(K)}$
as in \eqref{bar:eq:deep}. Assign mass $\kappa\nu^{(K)}[v]$ to
each prefix of length $l$. From its new state and height,
condition the next $n-2l$ critical letters to stay strictly
above $A\log n$ and to end above $A\log n+C_0 l$, then
leave the last $l$ letters free. On prefixes of positive
mass the probability of this conditioning event, multiplied
by $\sqrt n$, is
\[
                 (\kappa+o(1)) V(Q_v,Y_l)
\]
uniformly. Indeed, as in \eqref{bar:eq:lowerprefix}, $Y_l\ge
l^{1/16}$ absorbs the shift. The relative cost of the
additional end condition is at most
$C(1+l)^2/n$ by \eqref{bar:eq:endpoint} applied above
the new barrier, since $V(Q_v,Y_l)\asymp 1+Y_l$ here.

The resulting length $n$ weights are bounded by
$(1+o(1))\sqrt n w_v$ and satisfy \eqref{bar:eq:generic}. Their
level $l$ masses now match $\kappa\nu^{(K)}$ exactly.
Hence \eqref{bar:eq:uniformhigh} and \eqref{bar:eq:lowmix} leave
a summable error in $L^1(b,y)$ of the supremum over $t$.
By differentiation the corresponding $D_t$ tend almost
everywhere to $\kappa H_b(t)G^{(K)}(y)$ uniformly in $t$.
They are dominated by $(1+o(1))B_n(t,y)$. Increase $K$
and $L$ through integers, using $H_b\le1$, to prove (ii).
\end{proof}

\section{Simultaneous peaks for different tails}\label{bar:sec:common}

We give the changes needed for the integral test when the
stopping rule is a fixed word length and there is no averaging
kernel. Beyond that length the gain in the pair estimate comes
from the strictly supercritical law.

\begin{proof}[Proof of Theorem~\ref{bar:th:words}(iii)]
For the upper bound the sum over the vertices suffices.
Fix a single row $a_i$. At length $n$ the unscaled law is
the critical $w$ law through $n$ followed by an $a_i$ tail.
Use the clock $T_v=|v|$, with integer time $n$ and zero
overshoot. At each terminal word retain \eqref{bar:eq:strictcut}
with the indicated intercept $D$, instead of \eqref{bar:eq:tail}.
The discarded fraction is at most $Ce^{-cD}$, and for each
terminal component of mass $p_v$ the pair bound at extra
length $l\ge0$ is
\[
                    C\,p_v^2 J_Q(v)^{-1}e^{D-d_0 l}.
\]
These are exactly the two bounds used beyond the terminal
time in Sections~\ref{bar:sec:long} and~\ref{bar:sec:upper}.

More explicitly, for the unscaled maximal estimate at
$R\le n<2R$ the time of a terminal word is unique.
Use $D=Y_n/2$ and sum \eqref{bar:eq:terminal} at $R\le n<2R$
for both the discarded mass and the after-terminal energy.
Prior to the terminal time the continuation bound has
denominator $\sqrt{1+n-|v|}$ and the same logarithmic sum.
In the low frequency comparison \eqref{bar:eq:prefix} use
$\delta=0$. This proves \eqref{bar:eq:long} in the new setting
for any starting plane. In the block argument replace the
residual time in \eqref{bar:eq:short} by $n-K_a$. Each first
visit again allows at most $C r_a$ short times, and the
above geometric estimate with $D=a/2$ gives the last term
of \eqref{bar:eq:highshort}. For long times reset only the
plane, with the same cancellation of the Jacobian in $L^1$.
The projected first failure cylinders suffice in place of
their enlargements. Thus \eqref{bar:eq:weakblock} and the
convergent half of the test follow for each vertex.

For the divergence assertion, repeat the first visits of
Section~\ref{bar:sec:lower} with $p=\lfloor6N/5\rfloor$,
$q=\lfloor9N/5\rfloor$ and no clock restriction. At a visit
$v$ use the $a_1$ tail restricted by \eqref{bar:eq:strictcut}
with a fixed large $D$ and normalized to a probability.
Project without any smoothing. The weak limit on addresses
is the one in Lemma~\ref{bar:lem:hits} with the factor
$\sqrt\chi$ omitted. The mixed estimates are unchanged up
to the visit, and afterwards the ratio used in the last
paragraph of Lemma~\ref{bar:lem:mixed} is at most
$C_L X_j e^{-d_0 l}$ at extra length $l$.

For this component keep only the points satisfying
\[
       p_{i,Q_v}(L_{Q,v}^{-1}y)\ge d_j^{-1/2}
                                \quad\text{for every }i .
\]
The discarded mass of the normalized tail, averaged over
$b$, tends to zero uniformly in $Q_v$. Indeed it is at
most twice the $a_1$ probability of a failure. For the
$i$th test the $a_i$ probability of failure is at most
$C d_j^{-1/2}$ by bounded support. Apply \eqref{bar:eq:comp}
and sum over $i$. The weights $\sqrt N\, w_v$ have
bounded sum, so the joint $L^1$ loss is $o(1)$. Wherever
the retained component is positive we have simultaneously
for all $t$
\[
 B_{|v|}(t,y)\ge\sqrt N\, w_v J_Q(v)^{-1} d_j^{-1/2}
                                   \ge e^L x_j\sqrt{d_j}.
\]
The weak $L^2$ test of Section~\ref{bar:sec:lower} applies.
It provides infinitely many such blocks on the positive
set of $G_Q$, with one time working for all the exponents.
\end{proof}

The distinction between the two experiments can now be seen
in their constants. Word probabilities measure time by a
number of symbols and retain the stationary affinity $H_b(t)$.
Actual ball densities use $\sqrt{\chi}$ in its place. The same
spatial factor $G_Q$ governs both, and its large values recover
the singular law in Theorem~\ref{bar:th:recover}.

\division{sources}{Varying the source}{Above the threshold with a variable source}
We change the order of the choices. In the next five
chapters a typical translation list must serve many sources
at once. On the positive side of the threshold the whole
density can be studied as a function of the source.

\section{Results}\label{rsp:sec:results}

Take $M\ge2$ invertible real $d$ by $d$ matrices
$A_i$ with
\[
             \lambda=\max_i\|A_i\|<1/2 .
\]
We allow $d=1$ and repetitions among the matrices.
For $\bd=(b_i)_{i=1}^M\in(\R^d)^M$ let $K_{\bd}$
be the attractor of the affine contractions
$x\mapsto A_i x+b_i$. Write $G_v$ for the matrix
product in reading order on a finite word $v$,
$G_{\varnothing}=I$. On the one-sided shift over the
$M$ letters put
\[
    X_{\bd}(\omega)=\sum_{n\ge1}G_{\omega|n-1}b_{\omega_n},
    \qquad \mu_{\bd,\wt}=(X_{\bd})_*\Pa_\wt,\qquad
    p_v(\wt)=\Pa_\wt[v] .
\]
Here $\omega|k$ denotes the first $k$ letters and
$[v]$ is a cylinder. The simplest choice of $\Pa_\wt$
is the Bernoulli law of a positive probability vector
$\wt=(w_i)$, so $p_v=\prod_{j=1}^{|v|}w_{v_j}$.

\subsection{The order of choices}

We use a more general class with finite hidden states.
Choose a block length $L\ge1$ and a surjection from a
finite state space onto the $M^L$ words of length $L$.
A Markov chain with strictly positive initial row and
strictly positive stochastic transition matrix emits
the block labelling each successive state. Concatenating
the emitted blocks gives $\Pa_\wt$, where $\wt$ consists
of the initial row and the transition rows, with the
last coordinate of each row suppressed. We call these
the block sources. The transition matrix need not be
invertible. One may work on the stationary subfamily,
since the stationary row is real analytic in the positive
transition entries by the unique linear system defining it.
Bernoulli laws and positive Markov chains of any fixed
finite memory are included. For the latter group the
symbols into successive blocks of the memory length.
Nonstationary initial distributions on these blocks
are allowed if strictly positive.

By \emph{typically} we mean on a Lebesgue full set of
translation vectors. We always fix the matrices first.
Typically the conclusions below
hold simultaneously for all the block
sources, including all their real parameters. In the statements
for fixed observations the full set may depend on
that observation. In all cases the source may be
chosen after seeing the translations.
There is no separation hypothesis. We use local real
analyticity in a Banach space in the sense of a
holomorphic extension to a complex neighbourhood of
each parameter, using the complexified space.

\subsection{Simultaneous analytic observations}

Let $H=H(\wt)$ be the entropy rate \emph{of the emitted
letters}, measured per letter. This can be strictly
less than the hidden entropy divided by $L$. Define
\[
          \Pi_j(v)=\|\wedge^j G_v\|,\qquad
          C_j=C_j(\wt)=-\lim_{n\to\infty}
                  n^{-1}\log\Pi_j(\omega|n).
\]
The limits hold almost surely. Thus $C_j$ is the sum
of the first $j$ contraction rates, in increasing order.
For the main theorem assume
\begin{equation}\label{rsp:eq:zd}
   \overline{\langle A_1,\ldots,A_M\rangle}^{\,\mathrm{Zar}}
                        =\GL_d(\R).
\end{equation}
Use $W^{s,t}$ for the fractional Sobolev space with
the difference norm in Section~\ref{rsp:sec:smoothing}.

\begin{thm}\label{rsp:th:every}
Assume \eqref{rsp:eq:zd}. Typically the following holds
simultaneously for every block source, every
$1\le r\le d$ with $H>C_r$, and every real analytic
$f$ defined on a neighbourhood of $K_{\bd}$ into
$\R^r$ with rank $r$ almost everywhere on that
neighbourhood for Lebesgue measure. The image
$f_*\mu_{\bd,\wt}$ has a density depending locally
real analytically on $\wt$ in $W^{s,t}(\R^r)$ for
some $s>0$ and $t>1$.

At each such translation and real source the exponents,
the complex neighbourhood of the source and a bound
on the resulting norms can be chosen in common for
polynomials of bounded degree with bounded coefficients
and coefficient norm of $\wedge^r df$ bounded below by
a positive constant. The same conclusion holds for a
family of submersions on a common neighbourhood with
$\sigma_r(df)$ bounded below by a positive constant
and all derivatives through a sufficiently high fixed
order uniformly bounded. For this last assertion the
maps need only have the indicated finite smoothness.

On any bounded translation box and any compact family
of parameters of a given block model in this strict
entropy region, the exceptional translations for the
simultaneous assertion have Hausdorff dimension at
most $Md-\eta$ for some $\eta>0$.
\end{thm}

The neighbourhood, the map and its target may thus
be chosen with knowledge of the entire system.
Analytic dependence means that once the map has
been chosen it is held fixed as the source varies.
The exponents $s,t$ may be local. The rank hypothesis
is equivalent to the analytic field of $r$-minors
having a nonzero germ at each point of the attractor,
after shrinking the neighbourhood.

\begin{cor}\label{rsp:cor:allpins}
Under \eqref{rsp:eq:zd}, typically for every block
source with $H>C_1$ and every $y\in\R^d$, the law
of $|X_{\bd}-y|$ has a density depending locally real
analytically on the source parameters in $W^{s,t}(\R)$.
At each real source the exponents $s>0,t>1$, the
complex neighbourhood and a bound on the norms there
may be chosen independently of $y$. In particular
\[
             \inf_{y\in\R^d}
                 \leb^1\{|x-y|:x\in K_{\bd}\}>0 .
\]
\end{cor}

For the uniform Bernoulli law the elementary inequality
$\log M>|\log\min_i\sigma_d(A_i)|$ suffices for
the strict entropy hypothesis in this corollary.
For $d\ge2$ it is possible to have $H>C_1$ and
$H<C_2$ at once. Take a fixed Zariski dense list
of contractions of norm less than one half and repeat
each label equally often. The uniform entropy then
grows while the exponents stay the same. Multiplying
all linear parts by a common scalar less than one
adds the same positive number to each rate. For
large repetitions choose this addition so that
$C_1<H<C_2$. Zariski density persists, since scalar
multiplication preserves the projective group and
the determinants still take infinitely many values.

\subsection{A moment criterion}

For a fixed surjective linear map $P\colon\R^d\to\R^r$,
$1\le r\le d$, set
\begin{equation}\label{rsp:eq:U}
   V(v)=\sqrt{\det(PG_vG_v^{\mathsf T}P^{\mathsf T})},
   \qquad U_t(n,\wt)=
      \sum_{|v|=n}p_v(\wt)^t V(v)^{1-t}\quad(t>1).
\end{equation}
Thus $V(v)$ measures projected volume, with an irrelevant
fixed choice of unit ball. Write $\nu_{\bd,\wt}=P_*\mu_{\bd,\wt}$.

\begin{thm}\label{rsp:th:moment}
Typically for every $1<t\le2$ and every block source,
if
\begin{equation}\label{rsp:eq:decay}
      \limsup_{n\to\infty} U_t(n,\wt)^{1/n}<1 ,
\end{equation}
then $\nu_{\bd,\wt}$ has a density. On a neighbourhood
of $\wt$ this density depends real analytically on
the source parameters with values in $W^{s,t}(\R^r)$
for some $s>0$. Conversely, for any translations
and any $t>1$, an $L^t$ density implies
$\sup_n U_t(n,\wt)<\infty$.
\end{thm}

For example in full dimension write $d_i=|\det A_i|$.
For Bernoulli weights the criterion and its boundary
take a simple form.

\begin{cor}\label{rsp:cor:full}
For $P=I$ and $1<t\le2$ put
\[
               B_t=\sum_i w_i^t d_i^{1-t}.
\]
If $B_t<1$, the positive conclusion of
Theorem~\ref{rsp:th:moment} holds typically. If $B_t>1$
no translations give an $L^t$ density. At equality
there is an $L^t$ density precisely if $w_i=d_i$
for all $i$ and $K_{\bd}$ has positive volume.
The density is then normalized Lebesgue measure on
$K_{\bd}$. The last two assertions hold for all $t>1$.
\end{cor}

The volume issue at equality is geometric. We give
an obstruction in Section~\ref{rsp:sec:boundary} that in
particular excludes positive volume for typical
translations in the similarity case.

\subsection{A fixed observation of lower regularity}

Except in full dimension, the following theorem assumes
\eqref{rsp:eq:zd}. No such assumption is imposed in Theorem~\ref{rsp:th:moment}.

\begin{thm}\label{rsp:th:nonlinear}
Let $1\le r\le d$, assume \eqref{rsp:eq:zd} when $r<d$,
and fix a $C^1$ map $f\colon U\to\R^r$ of rank $r$
Lebesgue almost everywhere on an open set $U\subset\R^d$.
Typically the following hold throughout
\begin{equation}\label{rsp:eq:entropy}
                           H(\wt)>C_r(\wt).
\end{equation}
\begin{enumerate}[label=(\roman*)]
\item The measure $f_*(\mu_{\bd,\wt}|_U)$ has a density
depending continuously on $\wt$ in $L^1$.
\item Suppose $df$ is locally $\theta$-H\"older for
some $\theta>0$. Also assume on every compact $K\subset U$
that for some $\kappa>0$
\begin{equation}\label{rsp:eq:small}
  \leb^d\{x\in K\colon\sigma_r(df_x)\le h\}\le C_K h^\kappa
                                \qquad (0<h<1).
\end{equation}
For each of a countable family of fixed $C^1$ cutoffs
$\chi$ of compact support in $U$, the density of
$f_*(\chi\mu_{\bd,\wt})$ depends locally real analytically
on $\wt$ in $W^{s,t}(\R^r)$ for some $s>0$, $t>1$.
The exponents may be local. The same conclusion holds
without a cutoff when $K_{\bd}\subset U$.
\end{enumerate}
\end{thm}

Here $\sigma_j$ is the $j$th largest singular value.
Condition \eqref{rsp:eq:small} is automatic for a submersion,
and holds also for real analytic maps with the
indicated almost everywhere rank. See Section~\ref{rsp:sec:distance} for the sublevel bound.
For maps chosen later, Proposition~\ref{rsp:prop:dini}
gives an absolute continuity assertion on the transverse
part under a mild integral condition on the derivative
modulus.

\subsection{One observable, without an entropy threshold}

\begin{thm}\label{rsp:th:scalar}
For a fixed Borel function $g\in L^p_{\rm loc}(\R^d)$
with $p>1$, typically
the integrals
\[
               \int g\dd\mu_{\bd,\wt}
\]
are absolutely convergent for every block source and
are real analytic in its parameters. In particular,
typically all the measures give mass zero to any one
prescribed Lebesgue null Borel set. No condition
\eqref{rsp:eq:entropy} or \eqref{rsp:eq:zd} is needed.
\end{thm}

In fact the dependence on the tails of $g$ can
be quantified sharply. Under local integrability of
$|g|\exp(c\log^\eta(2+|g|))$, $0<\eta\le1$, we obtain
Gevrey order $(1+\eta)/(2\eta)$ in the probabilities.
For two maps on the line a single fixed observable
can attain this order at \emph{every} probability,
for almost every translation pair in a box. With only
$L^1$ integrability, even finiteness can fail on a
residual set of block probabilities. See
Sections~\ref{rsp:sec:rough}--\ref{rsp:sec:divergence}.

Taking $g$ to be the indicator of a fixed Borel set,
using bounded boxes if necessary, already gives an
order of quantifiers worth noting. One cannot choose
the full set of translations independently of every
Borel test. For example on the line take two identical
linear parts $1/4$. Outside coincident translations the
system is separated, and different Bernoulli weights
give mutually singular measures by letter frequencies.
For a given parameter the set of positions with a
specified frequency can have mass one at one weight
and zero at all others.

\subsection{Context and method}

The parameter estimates for self-affine sets originate
with Falconer and Solomyak \cite{Falconer,So}.
The singular value kernel and its uses for dimension
are developed in particular in \cite{FLM,FX}.
For the $L^t$ spectrum see Falconer and Barral--Feng
\cite{FalconerL,BF}. Full $L^t$ dimension alone need
not give an $L^t$ density. Our strict moment bound
will give convergence of successive densities in a
stronger norm. For exceptional sets and regularity
in families of self-similar measures see also
Shmerkin and Solomyak \cite{SS}.

B\'ar\'any, Simon, Solomyak and \'Spiewak \cite{BSSS,BSSS2}
treat typical absolute continuity for families in
which the symbolic measure can vary with the geometric
parameter. B\'ar\'any, Simon and \'Spiewak \cite{BSS}
prove universal dimension theorems, in particular
simultaneous assertions for all ergodic measures in
conformal systems. Our sources have a prescribed
finite-state structure. We seek simultaneous absolute
continuity, together with regularity in the symbolic
probabilities themselves, in an anisotropic setting.

We work with polynomials in the probabilities obtained
by smoothing only the tail after a finite word. In the
second moment of a difference of two adjacent levels,
a pair of prefixes that separated long ago contributes
exponentially little. The cancellation is in the
\emph{parameter density} of two ambient coordinates.
This permits rough tests and use of the true projected
volumes. In the nonlinear problem, exceptional
directions and heavy cylinders are handled separately.
The maximal estimate behind Theorem~\ref{rsp:th:scalar}
also allows the derivative to have an arbitrarily
slow modulus of continuity in part (i).

For simultaneous absolute continuity, Algom, Rodriguez
Hertz and Wang \cite[Theorem~1.3]{ARW} obtain all line
projections of a given planar self-affine measure under
an energy and Furstenberg measure hypothesis. Jin and
Sahlsten \cite{JS} obtain simultaneous projections for
self-similar measures under a rotation hypothesis.
Our use of variation under changes of coordinates is
related to the $L^1$ scale arguments in these works.
For dimension of line projections of self-affine
systems see B\'ar\'any, K\"aenm\"aki and Kolossv\'ary
\cite{BKK}. Our main theorem concerns typical
translations, works in arbitrary output dimension
and allows nonlinear maps chosen afterwards.
Sections~\ref{rsp:sec:pref}--\ref{rsp:sec:everyproof} prove it.
The fixed-observation theorem is not a prerequisite
for that argument.

\section{A cancellation in the translation variables}\label{rsp:sec:pair}

Use a nonnegative smooth parameter density $\rho$,
compactly supported and bounded below by a positive
constant on the parameter box in question. We take
it to have integral one. Countably many such boxes
suffice. All spatial supports before observation are
bounded in terms of this larger box.

Fix an infinite continuation $\omega^*$ and a smooth
probability density supported on the unit ball in
$\R^d$. Denote the law, only in the auxiliary variable
$Z$ of this density, of
\begin{equation}\label{rsp:eq:tau}
             X_{\bd}(v\omega^*)+G_v Z
\end{equation}
by $\tau_v^{\bd}$, or simply $\tau_v$ inside formulas
with $\bd$. Different samples use independent $Z$'s.
Notice that the support is within $C\lambda^{|v|}$
of every continuation of $v$ in the original coding.

\begin{lem}\label{rsp:lem:cancel}
Let $v,w$ be words of length $n$, with longest common
prefix $a$ of length $k<n$. Choose $v'$ to be $v$
or an extension by one letter, and likewise $w'$.
With independent auxiliary noise and common random
parameter $\bd$ of density $\rho$, sample $x$ from
$\tau_{v'}$ and $y$ from $\tau_{w'}$. Then
\[
                     (x,z),\qquad z=G_a^{-1}(x-y),
\]
has a uniformly bounded density on a fixed compact
set. Changing either or both of the choices of
extensions changes this density in supremum norm by
at most $C\lambda^{n-k}$. For the one-point law of
$x$ the density bound holds with no conditions on
the words.
\end{lem}
\begin{proof}
First freeze the noises. The coordinates are affine
functions of the parameter, with uniformly bounded
coefficients and constant terms. The linear part has
a right inverse of uniformly bounded norm. Indeed
changing all $b_j$ by $(I-A_j)u$ adds $u$ to $x,y$
and keeps $z$ fixed. Changing the two translations
at the first difference by $+t$ and $-t$ moves $z$
by $2(I+Q)t$ with $\|Q\|\le\lambda/(1-\lambda)<1$.
The corresponding change in $x$ is bounded by
$|t|/(1-\lambda)$. These operations prove the assertion,
including the one-point version.

Changing the extensions and noises changes the
coefficients and constant terms of $x$ by
$O(\lambda^n)$. In $z$ it changes them by
$O(\lambda^{n-k})$, since the common product has
already been removed. In particular there is no cost
from the condition number of $G_a$.

For an affine map with these uniform bounds the image
of $\rho$ has a bounded density depending Lipschitz
continuously in supremum norm on the affine data.
Indeed choose a square minor with determinant bounded
below in modulus, possible uniformly by compactness
and the right inverse. Integrate out the corresponding
coordinates by linear substitution. The remaining
coordinates range over a fixed box, the substitution
and absolute Jacobian depend smoothly with bounded
derivatives on the data near this minor, and $\rho$
has bounded first derivatives. Finitely many such
neighbourhoods suffice. For pairs too far apart to
use the same neighbourhood the uniform bound suffices.
Average over the noises.
\end{proof}

In particular write $\Delta_{v,i}=\tau_{vi}-\tau_v$.
For any bounded Borel function $F$ of two ambient
positions, or any integrable test for the four terms,
\begin{equation}\label{rsp:eq:bilinear}
 \left|\int \rho(\bd)
    \int F(x,y)\dd\Delta_{v,i}(x)\dd\Delta_{w,j}(y)\dd\bd\right|
 \le C\lambda^{n-k}
       \int_{|x|,|z|\le C}|F(x,x-G_a z)|\dd x\dd z .
\end{equation}
The test can depend on $v,w,i,j$ but it must be the
same for all four terms and must have no additional
dependence on the translations. Indeed subtract the
two joint densities with first sample extended and
unextended, once for each choice in the second sample.
For $k=n$ the right side need not apply. In that case
both noises, expressed in the coordinates after the
common word $v$, have bounded densities on a fixed
ball, even after one more letter. We will use separate
bounds on this diagonal.

\subsection{Polynomials in the symbolic parameters}

The cylinder probabilities are polynomials of degree
at most $n+1$ for $|v|=n$, having been formed as
sums of products of initial and transition probabilities.
They satisfy the polynomial identities
\[
                     p_\varnothing=1,\qquad
                     p_v=\sum_{i=1}^M p_{vi}
\]
also in the complex coordinates. At any real source
$\wt_0$ put $p_v^0=p_v(\wt_0)$. For each $\varepsilon>0$
there is a complex polydisc about $\wt_0$ on which
\begin{equation}\label{rsp:eq:complex}
                       |p_v(\zeta)|\le
                    e^{\varepsilon(|v|+1)}p_v^0
                         \quad\text{for every }v .
\end{equation}
Simply majorize each transition and initial coordinate
in modulus by $e^\varepsilon$ times its positive
reference value. For a fixed prefix $u$ there are
also uniform constants $C<\infty$, $0<\beta<1$,
independent of $u$, such that
\begin{equation}\label{rsp:eq:conditional}
                         p_{uv}^0\le C p_u^0\beta^{|v|}.
\end{equation}
Every full block after the first has conditional
probability bounded above by a common constant less
than one, since all transitions are positive and all
blocks occur. Discarding partial end blocks only
changes the constant.

The smoothed measures
\begin{equation}\label{rsp:eq:smoothed}
              \mu_n(\zeta)=\sum_{|v|=n}p_v(\zeta)\tau_v
\end{equation}
converge weakly for every real parameter and every
translation to $\mu_{\bd,\wt}$. For this assertion
use uniform continuity on the common compact support.
Their increments are exactly
\begin{equation}\label{rsp:eq:increment}
           \mu_{n+1}(\zeta)-\mu_n(\zeta)
                    =\sum_{|v|=n,i}p_{vi}(\zeta)\Delta_{v,i}.
\end{equation}

\begin{lem}\label{rsp:lem:poly}
Suppose $D_n(\bd,\zeta)$ are measurable polynomials
in $\zeta$ with values in a separable complex Banach
space $Y$ and measurable dependence on $\bd$. If on
an open complex polydisc $B$ we have
\[
             \sup_{\zeta\in B}
             \|D_n(\cdot,\zeta)\|_{L^t(\rho;Y)}
                 \le K e^{-a n}
                    \quad(1\le t<\infty,\ a>0),
\]
then on any smaller closed concentric polydisc $B'$
in $B$,
\[
             \left\|\sup_{\zeta\in B'}
                       \|D_n(\cdot,\zeta)\|_Y\right\|_{L^t(\rho)}
               \le C_{B,B',t} K e^{-a n}.
\]
For almost every translation $\sum_n D_n$ converges
normally on compact subsets of $B$ and is holomorphic.
\end{lem}
\begin{proof}
For a point of $B'$ average the polynomial on a polydisc
of fixed small radius about it contained in $B$.
The result is its central value. Jensen gives an upper
bound for the $t$th power of the norm by a constant
times the integral of that power over $B$, independent
of the centre. Integrate in $\bd$, use Fubini, and
sum over $n$. Take a countable exhaustion. Holomorphy
follows, for example, by passing to the limit in the
Cauchy integral formula on smaller polydiscs.
\end{proof}

When the polydisc is chosen locally at each real
parameter we use a countable subcover of the relevant
real parameter set by the interiors of smaller discs.
There are only countably many choices of block length,
number of states and emission labels. We will use
this convention throughout the proofs.

\section{A maximal estimate for Borel tests}\label{rsp:sec:scalar}

For a prefix $u$ write
\[
     F_{u,g}(\bd,\wt)=\int_{[u]} g(X_{\bd}(\omega))
                                          \dd\Pa_\wt(\omega).
\]
This integral uses the original cylinder mass.
Uniformity in $u$ will matter for transversality to
a measurable field.

\begin{prop}\label{rsp:prop:maximal}
Fix $\wt_0$ and $\delta>0$. On some complex polydisc
$B$ about it there is an almost sure holomorphic
extension of $F_{u,g}$ with
\begin{equation}\label{rsp:eq:maximal}
  \left\|\sup_{\zeta\in B}|F_{u,g}(\cdot,\zeta)|
                       \right\|_{L^2(\rho)}
      \le C e^{\delta|u|}p_u^0\|g\|_{L^2(\R^d)} .
\end{equation}
The disc and constant are independent of $u$ and $g$.
For each fixed Borel representative of $g$, outside
a parameter null set the extension agrees with the
given integral at \emph{all} real weights in $B$.
All those integrals converge absolutely.
\end{prop}
\begin{proof}
First let $g$ be continuous with compact support.
Start with $p_u(\zeta)\tau_u g$ where the measure
acting on $g$ denotes integration. At step $n$ add
\[
             D_n=\sum_{|v|=n,i}p_{uvi}(\zeta)\Delta_{uv,i}g .
\]
The initial term has $L^2(\rho)$ norm bounded by
$C e^{\varepsilon(|u|+1)}p_u^0\|g\|_2$ by Jensen
and the one-position estimate. For two distinct words
$v,w$ of length $n$ with common prefix $a$ of length $k$,
\eqref{rsp:eq:bilinear} gives
\[
 \left|\int \Delta_{uv,i}g\ \overline{\Delta_{uw,j}g}
                                      \,\rho(\bd)\dd\bd\right|
                 \le C\lambda^{n-k}\|g\|_2^2.
\]
Indeed for each fixed $z$ the integral in $x$ of
$|g(x)g(x-G_{ua}z)|$ is at most $\|g\|_2^2$.
The same estimate for $k=n$ follows by Cauchy--Schwarz
and the one-position bound. By \eqref{rsp:eq:conditional},
the sum of the products of reference probabilities
over pairs with a common prefix of length at least $k$
after $u$ is $\sum_{|a|=k}(p_{ua}^0)^2\le
C(p_u^0)^2\beta^k$. Consequently
\begin{equation}\label{rsp:eq:scalarinc}
       \|D_n\|_{L^2(\rho)}^2
        \le C e^{2\varepsilon(|u|+n+2)}(p_u^0)^2\|g\|_2^2
                    \sum_{k=0}^n\lambda^{n-k}\beta^k.
\end{equation}
Take $\varepsilon<\delta$ small enough that
$e^{2\varepsilon}\max(\lambda,\beta)<1$. Apply
Lemma~\ref{rsp:lem:poly} on a smaller disc and sum.
Weak convergence on the real slice identifies the
function at every real parameter simultaneously.

The estimate for the supremum over the real slice
of the actual integrals extends to nonnegative lower
semicontinuous functions by increasing approximation
from below by continuous functions of compact support.
The supremum and the increasing limit commute. In
particular the resulting supremum is measurable.
Every nonnegative Borel $h$ in $L^2$ admits a lower
semicontinuous majorant of norm at most $2\|h\|_2+\epsilon$
for any $\epsilon>0$. To see this enlarge each set
$\{h>2^j\}$, $j\in\Z$, to an open set, keeping the
sum of $2^j$ times the square roots of the excess
volumes below $\epsilon$. Sum $2^j$ times the open
indicators. Before enlargement the sum is between
$h$ and $2h$.

Now approximate $g$ in $L^2$ by compactly supported
continuous $g_m$ with errors at most $2^{-m}$. Apply
the real estimate to lower semicontinuous majorants
of $|g-g_m|$ of summably small norm, and to a majorant
of $|g|$. Off a single null set we have integrability
and uniform convergence on the real slice. On the complex
disc the extensions for $g_m$ are uniformly Cauchy
almost surely, by \eqref{rsp:eq:maximal} for their
successive differences. The limit has the claimed
estimate by Fatou and agrees on the real slice.
This proves the proposition.
\end{proof}

The empty prefix and countable subcovers prove
Theorem~\ref{rsp:th:scalar} for locally square-integrable
tests, by restricting them to a bounded box at a time.
Section~\ref{rsp:sec:rough} gives the remaining exponents. In particular the conclusion
applies to any specified null set. The quantitative
bound for nonempty prefixes lets us test a different
function for every word. We record a useful version.

\begin{cor}\label{rsp:cor:fieldtest}
Let $g_v\ge0$ be Borel tests, bounded by one and
supported on a common compact set. If at $\wt_0$
\[
                 \sum_{|v|=n} p_v^0\|g_v\|_2^2
                              \le C e^{-a n},\qquad a>0,
\]
then typically on a neighbourhood of $\wt_0$,
\[
     \sum_{|v|=n}\int_{[v]} g_v(X_{\bd})\dd\Pa_\wt
                                   \le C_{\bd} e^{-a n/4}
                      \qquad(n\ge1).
\]
\end{cor}
\begin{proof}
Use \eqref{rsp:eq:maximal} with $\delta<a/8$ and sum
the bounds. Cauchy--Schwarz bounds the sum of
$p_v^0\|g_v\|_2$ by $C^{1/2}e^{-an/2}$.
The resulting $L^2(\rho)$ norms are summable even
after multiplication by $e^{a n/4}$. Use the
countable collection of words in the proposition.
\end{proof}

\section{From increments to regular densities}\label{rsp:sec:smoothing}

For $1\le t<\infty$ and $0<s<1$ we use
\[
      \|h\|_{W^{s,t}}^t
       =\|h\|_t^t+
         \int_{\R^r}\frac{\|h(\cdot+z)-h\|_t^t}
                                  {|z|^{r+st}}\dd z .
\]
This is a separable Banach space, for instance by the
closed embedding given by $h$ and the weighted
difference into a product of two $L^t$ spaces.
The norm in the lemma below is taken in the output
coordinate, with the parameter integrated afterwards.

\begin{lem}\label{rsp:lem:upgrade}
Let $h_n(\bd,\zeta)$ be output functions polynomial
in $\zeta$ and supported in a common compact set.
Suppose, uniformly in a complex polydisc, that
\[
   \|h_n\|_{L^t(\rho\dd\bd\,\dd y)}\le C e^{-a n},
   \qquad
   \sup_{\bd\in\supp\rho}\|h_n(\bd,\zeta)\|_{C^\theta}
                       \le C e^{B n}
\]
for $a>0$ and $0<\theta\le1$. Then for some $s>0$
we have exponential decay in $L^t(\rho;W^{s,t})$.
If $t=1$ we may first increase it slightly.
\end{lem}
\begin{proof}
When $t=1$, multiply the integral of the absolute
value by the $\eta$th power of the supremum bound to
obtain decay of the $(1+\eta)$-moment for small
$\eta>0$. With $t$ now fixed, the joint $L^t$ norm
of the spatial difference for $|z|\le1$ is at most
\[
                 C'\min\{e^{-an},e^{Bn}|z|^\theta\}
             \le C'e^{(-a(1-\alpha)+B\alpha)n}|z|^{\alpha\theta}.
\]
Reduce $a$ if needed after changing $t$. Take small
$\alpha>0$, then $0<s<\alpha\theta$. This bound
integrates at zero and the first estimate alone
suffices at infinity. The assertions follow.
\end{proof}

We record the elementary regularity bound we will use
with cutoffs at small singular values of the derivative.

\begin{lem}\label{rsp:lem:charts}
Fix $0<\theta\le1$ and a $C^{1,\theta}$ map $f$
on a neighbourhood of a compact set in $\R^d$, with
values in $\R^r$. If a $C^\theta$ density $g$ is
supported in this compact set where
$\sigma_r(df)\ge h$, $0<h<1$, then
$f_*(g\dd x)$ has a $C^\theta$ density with norm
at most $C h^{-B}\|g\|_{C^\theta}$ for fixed $C,B$.
Also the volume, on the same compact set with that
singular value bound, mapping into any output ball
of radius $t$ is at most $C h^{-B}t^r$.
\end{lem}
\begin{proof}
Cover by $O(\ell^{-d})$ cubes of side
$\ell=c h^{1/\theta}$ meeting the indicated part,
on a regular grid. At a point of that part in each cube
adjoin to $f$ the $d-r$ orthonormal kernel coordinates
of the derivative there. The resulting map has
minimum stretch at least $h$ at the point. On the
fivefold enlarged cube its derivative changes by at
most $h/2$ for small $c$. It is thus bi-Lipschitz
there with inverse Lipschitz constant at most $2/h$
by comparison along segments with the central linear
map. The volume bound follows by substitution.

Use smooth grid cutoffs supported on the doubled cubes,
with first derivatives $O(1/\ell)$, partitioning
unity on the support. This can be done on the whole
grid before retaining the contributing cubes.
The inverse Jacobian on each chart has $C^\theta$
norm bounded by a fixed power of $1/h$, using the
determinant formula and the inverse Lipschitz bound.
The same polynomial control holds after multiplying
by the transformed cutoff and density, with the
factor $\|g\|_{C^\theta}$. Extension by zero outside
the chart preserves this estimate, since the cutoff
support has image at distance at least $c' h\ell$
from the boundary. Integrate out the extra coordinates
over a bounded set and sum the pieces.
\end{proof}

The densities of $\tau_v$ themselves have $C^1$ norms
at most $C e^{C|v|}$ by substitution in \eqref{rsp:eq:tau},
using $\lambda_-=\min_i\sigma_d(A_i)>0$. Their supports
are uniformly bounded on our parameter box. Thus
\eqref{rsp:eq:complex} and Lemma~\ref{rsp:lem:charts} allow
cutoffs with $C^\theta$ norms at most exponential and
minimum stretch at least exponentially small. To use
Lemma~\ref{rsp:lem:upgrade} the important estimate is the
decay in the weaker norm.

\division{volumecrit}{Moment conditions and volume}{Moment conditions and the boundary of volume}
A projected moment condition gives a quantitative
criterion for densities. Equality can force singularity.
For the more flexible results we prepare uniform estimates
on blocks and their long axes.

\section{The projected moment condition}\label{rsp:sec:momentproof}

This section proves Theorem~\ref{rsp:th:moment}. We work
on one parameter box and omit $\bd$ from the notation.
Write $d_{v,i}$ for the density of $P_*\Delta_{v,i}$.
Each such real function has $L^1$ norm at most two
for every translation. The following pair estimate
will also explain the role of $V$ in \eqref{rsp:eq:U}.

\begin{lem}\label{rsp:lem:linear}
For $|v|=|w|=n$ with longest common prefix $a$ of
length $k\le n$,
\begin{equation}\label{rsp:eq:linpair}
 \left|\int \rho(\bd)\int_{\R^r}
       d_{v,i}(y)d_{w,j}(y)\dd y\dd\bd\right|
                \le C\frac{\lambda^{n-k}}{V(a)}.
\end{equation}
\end{lem}
\begin{proof}
For $k<n$ use \eqref{rsp:eq:bilinear} with the normalized
indicator of $|P(x-y)|<h$, divided by the volume of
the $r$-ball of radius $h$. For each $x$ the allowed
$z$-volume in a fixed ball is $O(h^r/V(a))$
by the singular coordinates of $P G_a$. As $h$ decreases
to zero we get the displayed inner product. Indeed the
densities at each fixed finite level are continuous,
uniformly bounded on the parameter box and supported
in a common compact set. Alternatively use convergence
of the ball averages in $L^2$.
For $k=n$ the two measures making up $d_{v,i}$ have
output densities at most $C/V(v)$ by the same volume
estimate on the auxiliary noises in the coordinates
after $v$. Use this and the $L^1$ bound.
\end{proof}

\subsection{Grouping by the worst prefix}

Take $\wt_0$ satisfying \eqref{rsp:eq:decay}. We show that
the output density of \eqref{rsp:eq:increment} decays
exponentially in joint $L^t$ on a small complex disc.
First allow any coefficients $z_{vi}$ with
$|z_{vi}|\le p_{vi}^0$. For each word $v$ at level $n$
define
\begin{equation}\label{rsp:eq:bottleneck}
                 R_v=\max_{0\le k\le n}
                \lambda^{n-k}\frac{p_{v|k}^0}{V(v|k)}.
\end{equation}
Since $V(v|k)\ge V(\varnothing)\lambda_-^{rk}$
and the term at $k=0$ is included, the logarithms
of $R_v$ are $O(n+1)$ in absolute value.
For any group $E$ of level-$n$ words put
\[
           D_E=\sum_{v\in E,i} z_{vi} d_{v,i},\qquad
           P_E=\sum_{v\in E}p_v^0 .
\]
We have
\begin{equation}\label{rsp:eq:groupenergy}
       \|D_E\|_1\le2P_E,\qquad
       \|D_E\|_2^2\le C(n+1)\sum_{v\in E}p_v^0 R_v .
\end{equation}
All norms here use $\rho(\bd)\dd\bd\dd y$.
For the second inequality expand the square, conjugating
the second coefficient. For fixed $v$ and first difference
after $k$ letters, sum the absolute coefficients of
the second word and its children. They total at most
$p_{v|k}^0$. Multiply by \eqref{rsp:eq:linpair}, use
\eqref{rsp:eq:bottleneck} and sum over $k$, including
the diagonal. In particular the absolute values were
taken \emph{after} the parameter integration of each
pair.

Use groups $E$ with $R\le R_v<2R$ for dyadic $R$.
The pointwise inequality
\[
       x^t\le R^{t-1}x+R^{t-2}x^2 \qquad(x\ge0)
\]
follows by splitting at $R$. Thus
$\|D_E\|_t^t\le C'(n+1)\sum_{v\in E}p_v^0 R_v^{t-1}$.
There are only $O(n+1)$ nonempty groups. By convexity,
with constants independent of the coefficients,
\begin{align}
  \left\|\sum_{v,i}z_{vi}d_{v,i}\right\|_t^t
   &\le C''(n+1)^t\sum_{|v|=n}p_v^0 R_v^{t-1}\notag\\
   &\le C''(n+1)^t\sum_{k=0}^n
                \lambda^{(n-k)(t-1)}U_t(k,\wt_0).
                                                      \label{rsp:eq:momentinc}
\end{align}
For the last inequality majorize a maximum by the sum
and group all words with the same prefix. The right
side decays exponentially by \eqref{rsp:eq:decay}.

By \eqref{rsp:eq:complex} we can now take the actual
coefficients $p_{vi}(\zeta)$, paying $e^{t\varepsilon(n+2)}$
in \eqref{rsp:eq:momentinc}. Choose $\varepsilon$ small
enough to retain exponential decay. The finite-level
$C^1$ bounds from Section~\ref{rsp:sec:smoothing} allow
Lemma~\ref{rsp:lem:upgrade}, then Lemma~\ref{rsp:lem:poly}.
Summing increments from the initial smooth density
gives a holomorphic family in $W^{s,t}$ for almost
every translation. On the real slice the limit is
the required density by weak convergence and compact
support.

It suffices to make the assertion simultaneous for
rational $t$ including $2$. Indeed the moment at
$t'>t$ is at most the moment at $t$ times
$(C\lambda_-^{-rn})^{t'-t}$, so for $t<2$ we may
slightly increase the exponent in the hypothesis.
On the common bounded supports $W^{s,t'}$ embeds in
$W^{s',t}$ for $0<s'<s$ by H\"older's inequality in
the difference integral, splitting at $|z|=1$.
This proves the asserted simultaneous conclusion.

\subsection{The converse}

At level $n$ a projected cylinder of mass $p_v$ lies
in a translate of the image under $P G_v$ of a fixed
ball. This image has volume $C V(v)$. If the full
density is $g\in L^t$, write $g_v$ for the density
of this submeasure. Then
\[
              \int g^t\ge\sum_{|v|=n}\int g_v^t
                  \ge C^{1-t}\sum_{|v|=n}p_v^t V(v)^{1-t}
\]
by nonnegativity and H\"older's inequality. This
finishes Theorem~\ref{rsp:th:moment}.

\begin{proof}[Proof of Corollary~\ref{rsp:cor:full}]
In the stated case $U_t(n)=B_t^n$, giving both strict
cases. Suppose $B_t=1$ and there is an $L^t$ density
$g$. The self-affine identity represents it as a sum
of the nonnegative functions
\[
                 g_i(x)=(w_i/d_i)\,g(A_i^{-1}(x-b_i)).
\]
Since $\sum_i\|g_i\|_t^t=B_t\|g\|_t^t=\|g\|_t^t$,
strict convexity makes their positive sets pairwise
disjoint up to null sets. The volume of $\{g>0\}$
is positive and finite. Taking volumes gives
$\sum_i d_i=1$. Equality in Jensen's inequality
for the weights $d_i$ and values $w_i/d_i$ yields
$w_i=d_i$ for every $i$. Also $K_{\bd}$ has positive
volume. Conversely at these weights positive volume
of $K_{\bd}$ forces the first-level pieces to be
disjoint in measure by their volumes. Normalized
Lebesgue measure on $K_{\bd}$ therefore satisfies
the self-affine identity and equals $\mu_{\bd,\wt}$
by uniqueness.
\end{proof}

\section{Contacts at the volume boundary}\label{rsp:sec:boundary}

Suppose $\sum_i d_i=1$. We give a geometric condition
excluding typical positive volume. Here the group
assumption \eqref{rsp:eq:zd} plays no role.

Write $K_v(\bd)=b_v+G_v K_{\bd}$ for the cylinder
set, where $b_v$ denotes the translation part of the
word, linear in $\bd$. Say that a translation vector
admits a bounded eccentricity contact if there are
a constant $D\ge1$, numbers $h_n\downarrow0$ and words
$v_n,w_n$ starting with different letters, such that
for $u=v_n,w_n$,
\begin{equation}\label{rsp:eq:ecc}
     h_n/D\le\sigma_d(G_u)\le\|G_u\|\le D h_n,\qquad
     \dist(K_{v_n}(\bd),K_{w_n}(\bd))\le D h_n .
\end{equation}
The two words may have different lengths and need
not have a common point.

\begin{prop}\label{rsp:prop:contact}
Typically positive volume and \eqref{rsp:eq:ecc} cannot
hold together. In particular, if all the matrices are
similarities, then typically $\leb^d(K_{\bd})=0$ at
$\sum_i d_i=1$.
\end{prop}
\begin{proof}
The map $\bd\mapsto\ind_{K_{\bd}}$ is measurable
in $L^1$, since the compact sets vary continuously
in the Hausdorff metric. On a bounded parameter
box take countably many compact subsets of the
positive-volume parameters covering them up to a
null set, on each of which this map is continuous,
by Lusin's theorem. Let $\bd_0$ be a density point
of one such compact set $E$, with $\bd_0\in E$.
Suppose \eqref{rsp:eq:ecc} at $\bd_0$ and take a Lebesgue
density point $y$ in $K_{\bd_0}$.

Abbreviate $v_n,w_n$ by $v,w$. The centres
$z_u(\bd)=b_u+G_u y$ are $O(h_n)$ apart at $\bd_0$.
The linear part of $z_v-z_w$ has a uniformly bounded
right inverse, by the opposite variations at the
first letters in Lemma~\ref{rsp:lem:cancel}, now with
finite sums. Thus there is a parameter $\bd_n$ at
distance $O(h_n)$ from $\bd_0$ at which these centres
coincide. For any fixed small $\varepsilon>0$ there
is an entire parameter ball about $\bd_n$ of radius
$c\varepsilon h_n$ where they are within
$\varepsilon h_n/2$. Here $c$ can be fixed since
the translation maps have uniformly bounded norms.
By density the ball meets $E$ for all large $n$.

At any such parameter $\bd\in E$, the two spatial
balls of radius $\varepsilon h_n$ about the centres
intersect in volume at least $c_d(\varepsilon h_n)^d$.
The volume in either ball missing from its corresponding
cylinder is bounded by
\[
        D^d h_n^d\left(
         \leb^d(B(y,D\varepsilon)\setminus K_{\bd_0})
             +\|\ind_{K_{\bd}}-\ind_{K_{\bd_0}}\|_1\right).
\]
Indeed apply the inverse of the word map and
\eqref{rsp:eq:ecc}. Choose $\varepsilon$ first by density
at $y$, and then $n$ large by continuity on $E$.
The sum of the two missing volumes is smaller than
the intersection volume. This contradicts disjointness
in measure of the first-level pieces.

At the volume boundary some two first-level pieces
must meet. Otherwise a sufficiently small bounded
open neighbourhood of radius $\delta$ about the
attractor has disjoint images inside the neighbourhood
of radius $\lambda\delta$. Their total volume equals
the original volume, which is impossible since the
outer shell has positive volume. At a contact follow
both addresses until each product first has norm
at most $h_n$. For similarities their least singular
values are at least $\lambda_-h_n$, proving
\eqref{rsp:eq:ecc}.
\end{proof}

The same argument applies to systems with uniformly
bounded condition numbers of all words. We make no
general assertion that \eqref{rsp:eq:ecc} holds for
anisotropic products. If the two contacting pieces
are very thin, the parameter balls used above might
be too small to use density at $\bd_0$.

\section{Symbolic and matrix estimates for block sources}\label{rsp:sec:blocks}

We supply the probabilistic estimates for
Theorem~\ref{rsp:th:nonlinear}. All constants in this
section may depend on one real source. The extension
to its neighbourhood in the analytic estimates uses
only \eqref{rsp:eq:complex}.

\subsection{Entropy of the output}

\begin{lem}\label{rsp:lem:info}
For every block source there is an entropy rate $H$
such that, for each $\varepsilon>0$,
\[
    \Pa_\wt\left\{\left|-\log p_{\omega|n}(\wt)-nH\right|
                     >\varepsilon n\right\}
                                  \le C_\varepsilon e^{-c_\varepsilon n}.
\]
\end{lem}
\begin{proof}
First work in whole blocks. The probability of every
finite output word of blocks is comparable for all
initial laws whose entries are bounded below by a
fixed positive number, by summing over the initial
state. For stationary initial law the mean information
per block has a limit by entropy subadditivity.
The information $-\log p$ changes by at most a constant
if one block is changed. Indeed given all the hidden
states except the state at that block, each possible
state there has probability bounded away from zero.
This follows from the one or two neighbouring transition
factors and, when needed, the positive initial law.
Averaging gives the same lower bound for any specified
block conditional on the other outputs.

To see concentration, reveal the hidden path one state
at a time. Two continuations from different current
states can be coupled so that the expected number
of differing positions from now on is bounded by
a constant. At each step use a fixed common minorizing
part of all transition rows, and keep the chains
together after meeting. The bounded change per block
thus bounds all the differences of the Doob martingale
of the output information. The bounded martingale
difference inequality gives exponential concentration
at linear deviations. The same coupling, and the
initial-law comparison, change the mean by $O(1)$
on changing the positive initial law. The last partial
block changes the information by a bounded amount.
Divide the block rate by $L$.
\end{proof}

\subsection{Regeneration of the linear products}

For each word $v$ choose a measurable first $r$
left singular subspace $E_r(v)$ of $G_v$. When $r=d$
use the whole space. We write $|[E,F]|$ for the absolute
determinant of orthogonal projection from one $r$-plane
to another, equivalently the absolute pairing of unit
exterior representatives.

\begin{lem}\label{rsp:lem:exponential}
Under \eqref{rsp:eq:zd}, for each block source the following
hold.
\begin{enumerate}[label=(\roman*)]
\item The limits $C_j$ exist, the differences
$c_j=C_j-C_{j-1}$, $C_0=0$, are strictly increasing,
and for each $\varepsilon>0$,
\[
 \Pa_\wt\{|\log\Pi_j(\omega|n)+nC_j|>\varepsilon n\}
                                \le C_\varepsilon e^{-c_\varepsilon n}.
\]
\item For $1\le r<d$ the spaces $E_r(\omega|n)$
converge almost surely to $F_r$. There are $b,c>0$
such that
\[
      \Pa_\wt\{\dist(E_r(\omega|n),F_r)>e^{-bn}\}
                                                  \le Ce^{-cn}.
\]
Distance is the operator norm distance of projections.
For every unit exterior vector $u$ we have
$\Pa_\wt\{|\ip{u}{F_r}|\le h\}\le C h^\eta$ for
some $\eta>0$, writing $F_r$ also for a unit exterior
representative and using $0<h<1$.
\end{enumerate}
If only $j=d$ in (i) is needed, existence and exponential
concentration there require no group hypothesis.
\end{lem}

\begin{proof}
The last assertion follows from additivity of log
absolute determinants and the finite-state argument
of Lemma~\ref{rsp:lem:info}. For the rest split each
transition row as $\delta\nu+(1-\delta)Q_i$ with
$\delta\in(0,1)$ and $\nu$ a common strictly positive
probability row. Generate a fresh state of law $\nu$
at each success of independent coins of parameter
$\delta$, using $Q_i$ otherwise. Start with law $\nu$.
Between fresh starts, including the state at the first
start and excluding the next one, the products are
iid matrices $B_j$ and their block lengths $N_j$
have geometric tails. Products and lengths are paired,
and need not be independent within a pair. Every
single state can form a complete part on its own.
Hence the support includes the products of all words
of length $L$. These generate a Zariski dense semigroup,
since the full semigroup lies in finitely many translates
of the semigroup of block words and $\GL_d$ is an
irreducible algebraic variety. The matrices $B_j$
and their inverses have a positive power moment.

We recall the random product inputs. For iid steps
of this kind the exterior top lines give a limiting
flag with the power estimate in (ii), and the
spectrum is simple. See \cite[\S1.1]{LL} and
\cite[Proposition~2.56]{Li}. We detail the reduction
for a general determinant. Block again at returns to
positive determinant if necessary. These block lengths
also have exponential tails and the products and
inverses still have a positive power moment, by
Cauchy--Schwarz applied to each possible length with
a sufficiently small moment exponent. The positive
determinant words are Zariski dense by the finite
translate argument, and each splits into return words.
Normalizing them to determinant one gives a Zariski
dense semigroup in $\SL_d$, by taking commutators
in the group closure. Here a matrix semigroup has
group closure in the Zariski topology
\cite[Remark~4.12]{BQ}. Scalar normalization preserves
flags and gaps. Taking the limiting flag along return
times gives the original law, with equivariance at
ordinary step times by shifting the product. One can
also see this directly by the multiplicative ergodic
theorem for the original steps. Its exponents multiplied
by the mean return time give the exponents of the
unnormalized returns, so simplicity passes back to
the original product. The same applies to transposes.

For clarity we give the exponential estimate at the
regeneration times. In the $j$th exterior power take
a stationary row line from an independent past, updated
by multiplication on the right. For a unit row $z$,
let $b(z)$ be the mean of $\log|\ip{z}{v}|$ against
the stationary unit column line $v$. It is bounded
by the power estimate. With $B$ denoting an exterior
step, the corrected stretch
\[
            \log |zB|+b(zB/|zB|)-b(z)
\]
has constant conditional mean, by computing $zBv$
in two ways and using stationarity of the column.
This is the centring argument of
\cite[Proposition~4.9]{BQ}. The centred increments
have a uniform conditional exponential moment in
absolute value since their moduli are at most
$C(1+N_j)$ at step $j$ of the regenerated process.
Here the step index in $N_j$ is independent of the
exterior degree. Thus their conditional moment
generating functions are at most $\exp(C t^2)$
for sufficiently small $|t|$, by Taylor's formula.
The sum has exponentially small linear deviations by
iteration and the exponential Markov inequality.
The difference between row stretch and log exterior
norm is bounded in absolute value by minus the log
pairing of the initial row with a top left exterior
line. Its tails are uniformly exponential by independence
and the transposed power estimate. For the determinant
no correction is necessary. This gives the stated
deviation bound at deterministic numbers of complete
parts, about the corresponding mean rate.

For $m$ original blocks compare with the product of
$\lfloor m/\E N_1\rfloor$ independent parts. Their total
length differs from $m$ by at most $\alpha m$ except
with exponentially small probability, by the geometric
tails and independence. On this event the log exterior
norms differ by $O(\alpha m)$ since adding or deleting
one original block has bounded cost. Taking $\alpha$
small proves (i), after division by the mean length
and by $L$. The initial law change uses bounded
likelihood ratios, and partial blocks cost $O(1)$.

Finally the probability of any adjacent singular
ratio exceeding $e^{-2bn}$ is exponentially small
for sufficiently small $b>0$ by (i). Changing a
word by appending one letter moves its first $r$
left space by at most a constant times this ratio
when the gap is large. Indeed the projection of the
new image perpendicular to the old space has norm
at most $\lambda\sigma_{r+1}$, while the new first
$r$ directions have minimum stretch at least
$\lambda_-\sigma_r$ on their right space. Sum this
bound over later steps, outside the exponentially
small union of the exceptions. It proves the
exponential approximation in (ii). The limit along
regenerations is the iid flag already considered.
The power estimate is preserved by comparison of
initial laws.
\end{proof}

\begin{cor}\label{rsp:cor:good}
Fix $\wt_0$ satisfying \eqref{rsp:eq:entropy} and the
group assumption when needed. There are $a,b,c>0$
such that the following prefix conditions fail with
reference probability at most $Ce^{-cn}$ at length $n$:
\begin{equation}\label{rsp:eq:good}
      \frac{p_v^0}{\Pi_r(v)}\le e^{-a n},\qquad
      \frac{\sigma_{r+1}(G_v)}{\sigma_r(G_v)}
                                      \le e^{-b n}.
\end{equation}
Omit the second when $r=d$. On a small real neighbourhood
of $\wt_0$ the same conditions, still defined using
$p_v^0$, have exponentially small failure probabilities.
In particular the strict entropy region is open.
\end{cor}
\begin{proof}
Use Lemmas~\ref{rsp:lem:info} and~\ref{rsp:lem:exponential}
and the strict gap of the rates. Transfer the exceptions
by \eqref{rsp:eq:complex} with $\varepsilon<c/2$. The
actual $p_v$ may replace $p_v^0$ with a slightly
smaller $a$ on shrinking the neighbourhood. Taking
almost sure rates proves openness.
\end{proof}

\begin{prop}\label{rsp:prop:transverse}
Assume \eqref{rsp:eq:zd} when $r<d$.
Fix a Borel field $B(x)$ of rank $r$ almost everywhere
on $U$, with $r$ rows. Typically for every block source
the restriction of $B(X_{\bd})$ to $F_r$ is invertible
almost surely on $X_{\bd}\in U$. This conclusion
does not require \eqref{rsp:eq:entropy}.
\end{prop}
\begin{proof}
Discard the prescribed rank exceptional set by
Theorem~\ref{rsp:th:scalar}. For $r=d$ this suffices.
For $r<d$ let $D(x)$ be the row space where defined
and work on bounded parts of $U$. For fixed real
source $\wt_0$, Lemma~\ref{rsp:lem:exponential} gives
uniformly in each fixed $r$-plane $D$,
\begin{equation}\label{rsp:eq:angle}
    \sum_{|v|=n}p_v^0
          \ind_{\{|[E_r(v),D]|\le 2e^{-b'n}\}}
                  \le Ce^{-c'n}
\end{equation}
for small $b'>0$ and some $c'>0$. Indeed the pairing
is Lipschitz in the planes in absolute value. Apply
Corollary~\ref{rsp:cor:fieldtest} to the indicators with
$D=D(x)$, cut down to the bounded part. Thus typically
for every source in a neighbourhood the angle bound
in the indicator holds only finitely often along
almost every address. Shrink the neighbourhood so
that the second condition of \eqref{rsp:eq:good}, which
uses only the simple spectrum, has exponentially small
failure throughout. Choose $b'$ at the outset smaller
than that gap bound in the exponent. The one-step
comparison in Lemma~\ref{rsp:lem:exponential} then gives
$\dist(E_r(\omega|n),F_r)=o(e^{-b'n})$ almost surely
for each such source. A zero limiting pairing is
impossible on a positive-probability set. Take countable
subcovers and exhaust $U$.
\end{proof}

\division{fixed}{A prescribed observation}{A prescribed observation}
For one map fixed before the translations we can relate
the regularity of the map to the regularity of the law as the
source varies. We include the effect of critical points and an estimate
for exceptional translations.

\section{Analytic dependence for smooth observations}\label{rsp:sec:smooth}

We prove Theorem~\ref{rsp:th:nonlinear}(ii). Work about a
real $\wt_0$ in the strict region. Fix one compactly
supported cutoff $\chi$ in $U$ and a slightly larger
compact neighbourhood of its support still in $U$.
Use $0<\theta\le1$ as a H\"older exponent for $df$
on this neighbourhood. Constants independent of $n$
may depend on the observation and these compact sets.
In estimates in this section $\gamma>0$ is small
and the complex radius in \eqref{rsp:eq:complex} is
chosen last.

\subsection{Finite densities and bad terms}

Take $h_n=e^{-\gamma n}$, and let
\[
       \chi_n(x)=\chi(x)\,\vartheta_*(\sigma_r(df_x)/h_n)
\]
where $\vartheta_*$ is smooth, zero on $[0,1]$ and
one on $[2,\infty)$, with values in $[0,1]$. The
cutoffs extended by zero have $C^\theta$ norms bounded
by $C e^{C n}$ since singular values are Lipschitz
in the matrix. Use the densities of
$f_*(\chi_n\mu_n(\zeta))$. By Lemma~\ref{rsp:lem:charts}
these and their increments have the required
$C^\theta$ exponential upper bound. The difference of
two consecutive measures is
\begin{equation}\label{rsp:eq:twoparts}
   f_*((\chi_{n+1}-\chi_n)\mu_{n+1})
          +\sum_{|v|=n,i}p_{vi}(\zeta) f_*(\chi_n\Delta_{v,i}).
\end{equation}
The joint $L^1$ norm of the density of the first term
is $O(e^{\varepsilon(n+2)}h_n^\kappa)$ by
\eqref{rsp:eq:small}, the one-point bound of
Lemma~\ref{rsp:lem:cancel} and \eqref{rsp:eq:complex}.

Choose $0<\alpha<1$ so small that
\begin{equation}\label{rsp:eq:early}
             \lambda^{1-\alpha}\lambda_-^{-d\alpha}<1.
\end{equation}
For the terms in the sum keep a pair $(v,x)$ only
if, for $\alpha n\le k\le n$, $a=v|k$ satisfies
\begin{equation}\label{rsp:eq:keep}
      p_a^0\le e^{-a_0 k}\Pi_r(a),\qquad
      |[E_r(a),\operatorname{row}(df_x)]|\ge h_n ,
\end{equation}
where $a_0>0$ is from \eqref{rsp:eq:good}. Only points
with $\chi_n(x)\ne0$ are relevant and the last condition
is automatic for $r=d$. Denote the indicator of these
conditions by $J_v(x)$, set to zero at deficient rank.
The terms with $1-J_v(x)$ also have exponentially small
joint $L^1$ norm, on taking $\varepsilon$ sufficiently
small. In fact for each fixed regular $x$, Corollary
\ref{rsp:cor:good} controls the first failure in reference
probability, and the power and approximation bounds
of Lemma~\ref{rsp:lem:exponential} control the angle failure
by $C(e^{-\eta\gamma n}+e^{-c\alpha n})$ at each $k$
if $\gamma$ is small enough. In the latter bound take
$\gamma<b\alpha$ in that lemma. Sum over $k$, then
integrate over $x$, using the one-point bound for
$\tau_{vi}$ and $\tau_v$ separately. Finally pay
$e^{\varepsilon(n+2)}$ for the complex weights.
No assertion of regularity is made for the separate
densities using $J_v$. Their sum with the discarded
parts is the original smooth approximation increment.

\subsection{The retained terms}

Write $D_{v,i}$ for the real density of
$f_*(J_v\chi_n\Delta_{v,i})$. Real cutoffs suffice
by linearity. For any fixed $n$ these densities are
bounded and compactly supported uniformly in the
translation box by domination using
Lemma~\ref{rsp:lem:charts}. Suppose $v,w$ have longest
common prefix $a$ of length $k<n$. To bound the
joint inner product of $D_{v,i}$ and $D_{w,j}$,
use \eqref{rsp:eq:bilinear} with
\[
 F(x,y)=
    (J_v\chi_n)(x)(J_w\chi_n)(y)
       \frac{\ind_{\{|f(x)-f(y)|<t\}}}{\leb^r(B(0,t))},
\]
set to zero outside the domains, and pass to $t\downarrow0$
as in Lemma~\ref{rsp:lem:linear}. A bounded density
of compact support has ball averages converging in
$L^2$, so continuity of $J_v$ is unnecessary.

When $k<\alpha n$, for fixed $x$ change variables
from $z$ to $y=x-G_a z$. The volume bound of
Lemma~\ref{rsp:lem:charts} at $y$ applies with $h_n$.
The inner product in modulus is at most
\begin{equation}\label{rsp:eq:earlycost}
                   C\lambda^{n-k}\lambda_-^{-dk}e^{B\gamma n}.
\end{equation}
For $k\ge\alpha n$ and retained $x$, the minimum
stretch of $df_x$ on $E_r(a)$ is at least $h_n^2$.
Indeed its restriction to its row space has minimum
stretch at least $h_n$, and the minimum stretch of
the orthogonal projection from $E_r(a)$ to that row
space is at least the absolute determinant in
\eqref{rsp:eq:keep}. Throughout the ball about $x$
of radius $C\lambda^k$ the change of the derivative
is at most $C'\lambda^{\theta k}<h_n^2/2$, provided
$2\gamma<\alpha\theta|\log\lambda|$ and $n$ is large.

Fix all but the first $r$ right singular coordinates
of $z$. Between two permitted points on this slice
the displacement of $y$ lies in $E_r(a)$, so its norm
is at most $4t/h_n^2$ by comparison along the segment
with $df_x$. The allowed $r$-volume on the slice
is at most $C t^r h_n^{-2r}/\Pi_r(a)$. Thus the
inner product in modulus is at most
\begin{equation}\label{rsp:eq:latecost}
                     C\lambda^{n-k} e^{2r\gamma n}/\Pi_r(a).
\end{equation}
For $k=n$ use the same bound. Indeed for either noise
in the coordinates after $v$ take the preimage of any
output ball. If nonempty, centre the derivative
estimate at one contributing retained point $x$.
All other points are within $C\lambda^n$ of $x$.
The same slice estimate and the bounded noise density
show that the output $L^\infty$ norm is at most
$C e^{2r\gamma n}/\Pi_r(v)$. The other factor has
bounded $L^1$ norm.

For the joint $L^2$ norm squared of the retained sum,
first allow coefficients bounded by $p_{vi}^0$ in
modulus. For early pairs \eqref{rsp:eq:earlycost} is
exponentially small by \eqref{rsp:eq:early} upon reducing
$\gamma$, and the total coefficient cost is at most
one. For later pairs with prefix $a$ the product
weight costs at most $(p_a^0)^2$. If the term occurs
then $p_a^0/\Pi_r(a)\le e^{-a_0 k}$. Summing
\eqref{rsp:eq:latecost} over these prefixes and $k$ costs
at most
\[
                 C e^{2r\gamma n}\sum_{\alpha n\le k\le n}
                           \lambda^{n-k}e^{-a_0 k}.
\]
This decays exponentially on taking $2r\gamma<a_0\alpha$.
All the requirements on small $\gamma$ are strict
upper bounds fixed before choosing $\varepsilon$.
Now use the actual coefficients, paying only
$e^{2\varepsilon(n+2)}$. The joint $L^2$ estimate
gives joint $L^1$ decay by bounded support.

\subsection{Identification of the analytic limit}

Combining the estimates in \eqref{rsp:eq:twoparts},
apply Lemmas~\ref{rsp:lem:upgrade} and~\ref{rsp:lem:poly}
to the original increments. We obtain normal
convergence into $W^{s,t}$ for some $s>0$, $t>1$
for almost every translation. The limits agree with
the specified measures for all real source parameters
in the neighbourhood. Indeed the uncut smoothed
measures converge weakly, and the loss from $\chi_n$
in place of $\chi$ tends to zero by the closed-set
upper bound for weak convergence applied first at
any fixed larger threshold. The derivative rank
exceptional set on the cutoff support has zero
$\mu_{\bd,\wt}$-mass simultaneously by
Theorem~\ref{rsp:th:scalar}. The compact support then
identifies the density limits. A countable exhaustion
of $U$ by compact pieces with smooth cutoffs equal
to one on them suffices for all translations with
$K_{\bd}\subset U$. This proves part (ii).

\section{Continuous derivatives and total variation}\label{rsp:sec:derivative}

We now prove Theorem~\ref{rsp:th:nonlinear}(i).
At this regularity we do not use a prescribed speed
of convergence of the derivative. Instead we fix an
angle threshold first and use one cylinder and one
spatial ball at a time. The neighbourhood of real
source parameters on which these pieces work can be
kept independent of the chosen cylinder and ball.

\subsection{Pieces with a fixed transverse chart}

Use \eqref{rsp:eq:good} at a real reference point in
\eqref{rsp:eq:entropy}. Say a word of length $n\ge m$
survives from $m$ if all its prefixes of length
$k\in[m,n]$ satisfy \eqref{rsp:eq:good}. For a surviving
initial word $u$ of length $m$ write
\[
   E_u=\{\omega\in[u]:\omega|n\text{ survives from }m
                              \text{ for every } n\ge m\}.
\]
This set uses reference probabilities and is fixed
while the source parameters vary.

Use open balls $O$ of rational data with closures in
the regular set of $f$, and continuous cutoffs
$0\le\chi\le1$ supported compactly in $O$. Take a
countable collection including cutoffs equal to
one throughout the corresponding half balls. Select
triples $(u,O,\chi)$ with the following property.
There exist a fixed linear map $D$ and a number $c>0$
such that
\begin{equation}\label{rsp:eq:piece}
       \sup_{x\in O}\|df_x-D\|<c,\qquad
       \min_{\substack{z\in E_r(v)\\ |z|=1}}|Dz|\ge 2c
\end{equation}
for all surviving extensions $v$ of $u$, including
$u$. This is a property of the specified objects,
independent of the translations.

For typical translations and every real parameter
sufficiently close to $\wt_0$, at almost every address
with $X_{\bd}\in U$ some selected triple satisfies
$\omega\in E_u$, $\chi(X_{\bd})=1$. Indeed use
Proposition~\ref{rsp:prop:transverse} with $B=df$, and
fix $D=df_{X_{\bd}}$ and sufficiently small $c$.
Take a small ball with the required variation by
continuity. The initial subspaces converge to $F_r$,
and along this address \eqref{rsp:eq:good} holds eventually
by Corollary~\ref{rsp:cor:good}. For any surviving extension
of a sufficiently long prefix, the subspace changes
from that at the prefix by at most $C e^{-b m}$, by
summing the one-letter bound in
Lemma~\ref{rsp:lem:exponential}. This gives \eqref{rsp:eq:piece}.
When $r=d$ the subspace does not change at all.

\subsection{Convergence on a piece}

For each selected triple the output submeasure
\begin{equation}\label{rsp:eq:partial}
           f_*\big(\chi\,(X_{\bd})_*(\Pa_\wt|_{E_u})\big)
\end{equation}
has a density analytic in $L^1$ near $\wt_0$ for
almost every translation. To prove this, at level
$n\ge m$ keep only surviving extensions $v$ in the
sum \eqref{rsp:eq:smoothed}. Apply the cutoff and $f$.
The increment is a sum of
\begin{align*}
   &p_{vi}(\zeta) f_*(\chi\Delta_{v,i})
       &&\text{for surviving children }vi,\\
  -{}&p_{vi}(\zeta) f_*(\chi\tau_v)
       &&\text{for newly discarded children }vi .
\end{align*}
All have densities by submersivity on the ball.
The second group has exponentially small $L^1$ norm
even at fixed translation, by Corollary~\ref{rsp:cor:good}
and \eqref{rsp:eq:complex}. For the first group, two
parents have a common prefix $a$ of length $k\ge m$.
Exactly as in \eqref{rsp:eq:latecost}, the integrated
inner product without the coefficients is bounded
in modulus by
\[
                        C_{O,c}\lambda^{n-k}/\Pi_r(a).
\]
In fact two contributing points on an $E_r(a)$ slice
both lie in $O$. The entire segment stays there and
\eqref{rsp:eq:piece} gives the lower stretch $c$.
This also gives the bound on a diagonal term with
$k=n$ using the noises in coordinates after $v$.
The densities at each finite level are bounded by
the finite chart argument using only a positive
minimum stretch on the compact cutoff support, or by
the same slice estimate.

The first group therefore has joint $L^2$ norm squared
at most
\[
             C_{O,c} e^{2\varepsilon(n+2)}
                 \sum_{k=m}^n \lambda^{n-k}e^{-a k}
\]
using \eqref{rsp:eq:good}. Bounded output support yields
joint $L^1$ decay. All exponential rates here can be
chosen independently of $u,O,c$, so a single
sufficiently small polydisc suffices. Lemma~\ref{rsp:lem:poly}
applies in $L^1$. For real parameters the weak limit
is \eqref{rsp:eq:partial} by continuity of the cutoff
tests, approximation of the positions and the
decreasing surviving events.

\subsection{Reassembling the law}

The countable cover by these pieces proves absolute
continuity. For continuity, avoid counting the same
mass more than once. Enumerate the selected triples
and let $\Phi_j$ be the product of the $j$th event
indicator and the cutoff at $X_{\bd}$. The weight
$1-\prod_{j\le N}(1-\Phi_j)$ defines an increasing
sequence of output submeasures tending to the full
output on $U$. Each finite one has a density
continuous in $L^1$ on the same real neighbourhood.
Indeed expand the product. Intersections of finitely
many events $E_u$ are empty or equal to the event of
the longest prefix. Compatibility up to that prefix
is decided by the prefix itself. Thereafter the same
tests \eqref{rsp:eq:good} apply. Products of the cutoffs
are supported in the corresponding ball and there
are still only countably many choices.

The total mass $\mu_{\bd,\wt}(U)$ is continuous there
by Theorem~\ref{rsp:th:scalar} with the indicator of $U$
restricted to a sufficiently large box. The $L^1$
error of a finite approximation equals the difference
of the two masses, hence is continuous and tends to
zero. At each real parameter take a sufficiently
accurate finite approximation, then use continuity
of its error in a neighbourhood. This proves continuity
in total variation, and countable subcovers give
Theorem~\ref{rsp:th:nonlinear}(i).

The local argument gives analyticity on individual
pieces. The constants in their complex estimates may
depend on the piece. The last step uses positivity
at real parameters and gives continuity of the whole
density.

\section{Critical points and exceptional translations}\label{rsp:sec:distance}

\subsection{Allowing critical points}

We first verify \eqref{rsp:eq:small} for a real analytic
$f$ of rank $r$ almost everywhere. On a fixed compact
set it suffices to bound the sublevel volume of the
sum of the squared $r$-minors, since this sum is the
product of the squares of the singular values. At
every point the analytic sum has either nonzero
value or some nonzero directional derivative of
finite order $m\ge1$. Otherwise it would vanish on
a ball. On a small box keep the corresponding
quantity bounded away from zero. On each line of
the chosen direction, the length of the set where
the sum is at most $u$ is then $O(u^{1/m})$ in the
derivative case. Indeed if its length is $b>0$,
select $m+1$ points there separated by at least
$b/(3m+3)$, by successively removing intervals.
Their divided difference of order $m$ is bounded by
$C_m u b^{-m}$, and equals the $m$th derivative at
an intermediate point divided by $m!$. Integrate on
the transverse variables and use a finite subcover.

\subsection{Exceptional translations}

The preceding analytic density results actually hold
outside sets of positive codimension, locally in the
source parameters. We give the details as we will use a similar argument for the
simultaneous theorem later.

\begin{prop}\label{rsp:prop:exception}
Fix a block model (states, labels and block length).
Use either Theorem~\ref{rsp:th:moment} at a fixed $t$ or
Theorem~\ref{rsp:th:nonlinear}(ii) for a fixed cutoff.
On a bounded closed parameter box of translations
and a compact set of source parameters satisfying the
corresponding strict inequality, the exceptional
translations for the analytic density conclusion have
Hausdorff dimension at most $Md-\eta$ for some
$\eta>0$. One may use common exponents $s>0$ and
$t>1$ in the nonlinear conclusion.
\end{prop}
\begin{proof}
It suffices to consider one of the complex polydiscs
used in the proofs, slightly shrunk, and then use
a finite subcover. Take the parameter density
bounded below on a larger box.
For the moment theorem let $A_n(\bd)$ be the supremum
over that closed disc of the output $L^t$ norm of
the density increment. For the nonlinear theorem
use the output $L^1$ norm of the unseparated increment
in \eqref{rsp:eq:twoparts}, and add the supremum of the
ambient $L^1$ norm of
\[
                      (\chi-\chi_n)\mu_n(\zeta).
\]
The last term is included to identify the limit also
on translations outside the scope of an almost sure
rank assertion. It has exponentially small integrated
norm on the original disc by \eqref{rsp:eq:small},
\eqref{rsp:eq:complex} and the one-point estimate.
For both results the estimates already proved and
Lemma~\ref{rsp:lem:poly} give
\[
                    \int A_n(\bd)\rho(\bd)\dd\bd
                                                \le C e^{-a n}.
\]
Moreover $A_n$ is Lipschitz in $\bd$ with constant
$C e^{B n}$. Indeed the smooth ambient densities in
\eqref{rsp:eq:tau} depend on $\bd$ only by translation
with bounded derivative of the centre. Their spatial
first derivatives have at most exponential supremum
bounds. Taking differences gives the stated estimate
in the ambient norms by bounded support. The observed
$L^1$ norm is controlled by total variation before
observation. For the linear projection and $L^t$,
integration along the fibres on a fixed bounded set
gives the same control by the ambient supremum norm.
Taking the supremum over the disc preserves the bound.

Use cubes of side $e^{-D n}$ in dimension $Md$ with
$D>B+a+1$. Every cube meeting
$\{A_n>e^{-an/2}\}$ in the box lies in
$\{A_n>\tfrac12e^{-an/2}\}$ for large $n$.
Thus $O(e^{(Md D-a/2)n})$ such cubes suffice.
Their limsup has dimension at most $Md-a/(2D)$.
Outside it there is exponential decay on the smaller
disc for each fixed translation. The difference
estimate of Lemma~\ref{rsp:lem:upgrade}, now at this
translation, gives summable bounds on a positive
Sobolev order. In the nonlinear case the extra ambient
term tends to zero, so the unmodified cutoff and the
weak convergence of \eqref{rsp:eq:smoothed} identify the
limit at every real parameter in the disc. Uniform
convergence gives holomorphy as before. Across a
finite subcover reduce the exponents if necessary
using the bounded-support embedding in
Section~\ref{rsp:sec:momentproof}.
\end{proof}

\division{choices}{Analytic maps chosen later}{Analytic maps chosen after the translations}
To allow the observation to be chosen later we use
directions selected by the prefix itself. We keep the curvature
of the long axes when the observation is nonlinear.

\section{Directions chosen by a prefix}\label{rsp:sec:pref}
 
We turn to Theorem~\ref{rsp:th:every}. The observation is
now free to depend on the translation parameter.
The proof uses a fixed collection of linear projections
which only see the matrices. We first explain what
is controlled simultaneously. Continue to assume
\eqref{rsp:eq:zd}, allowing all $1\le r\le d$.

\subsection{Uniform constants for a single projection}

For each real $\wt_0$ with $H>C_r$,
\begin{equation}\label{rsp:eq:uniformt}
     \sup_{P P^{\mathsf T}=I_r} U_t(n,\wt_0;P)
                              \le C e^{-a n}
\end{equation}
for some $1<t\le2$ and $a>0$. In fact use the first
condition in \eqref{rsp:eq:good}, with exponent $a_0>0$,
and $|[E_r(v),\operatorname{row}(P)]|\ge e^{-\gamma n}$
for small $\gamma<a_0$. By \eqref{rsp:eq:angle} and
Corollary~\ref{rsp:cor:good}, these hold except for
reference probability $O(e^{-c n})$ uniformly in $P$.
For $r=d$ no angle condition is needed.
On the good part $p_v^0/V(v)\le e^{-(a_0-\gamma)n}$
by evaluating volume on the first $r$ right axes.
On the remaining words it is at most $\lambda_-^{-rn}$.
Take $t-1>0$ small. This proves \eqref{rsp:eq:uniformt}.

For later use, cut the hidden chain after a whole
block ending at state $i$. Denote by $\mu^{(i)}_m(\zeta)$
the approximation \eqref{rsp:eq:smoothed} for the future,
with initial distribution the transition row from $i$.
These are polynomials in the original parameters.
The estimates above apply uniformly to this finite
list, since at the real reference point their cylinder
probabilities are comparable to the original ones.
For complex parameters the extra initial factor is
also bounded as in \eqref{rsp:eq:complex}. Write
$\Delta^{(i)}_m=\mu^{(i)}_{m+1}-\mu^{(i)}_m$, retaining
the dependence on $\bd,\zeta$. We use
$\|\cdot\|_{\rm TV}$ for total mass of the variation
measure, equal to the $L^1$ norm of a density.

There is a complex neighbourhood $B$ of $\wt_0$ such
that, for some $a'>0$,
\begin{equation}\label{rsp:eq:uniformone}
 \sup_{i,P}\int\rho(\bd)
       \sup_{\zeta\in B}\|P_*\Delta_m^{(i)}(\zeta)\|_{\rm TV}
                          \dd\bd\le C e^{-a'm},
                 \qquad P P^{\mathsf T}=I_r.
\end{equation}
Use \eqref{rsp:eq:momentinc}, \eqref{rsp:eq:uniformt}, a small
complex weight loss and Lemma~\ref{rsp:lem:poly}, then
bounded support. The constants in Lemma~\ref{rsp:lem:linear}
are uniform over these $P$. Notice the placement of
the supremum over $P$ \emph{outside} the integral.

\subsection{The only parameter selection for the later maps}

Fix measurable singular frames for every word. For
a word $a$ let $P_a$ be the matrix of the first $r$
right axes as rows. For fixed $0<\xi<1$ and $n$ large
let
\[
       k=L\lfloor (1-\xi)n/L\rfloor,\qquad m=n-k .
\]
Denote the joint probability of $a$ at this length
and last hidden state $i$ by $p_{a,i}(\zeta)$.
Let $S_a(x)=b_a+G_a x$. For $k\ge L$ the exact
increment identity is
\begin{equation}\label{rsp:eq:cut}
       \mu_{n+1}-\mu_n=
            \sum_{|a|=k,i}p_{a,i}(\zeta)(S_a)_*\Delta_m^{(i)} .
\end{equation}
Indeed the cutoff at $k$ is at a block boundary, the
continuation after the final finite word in
\eqref{rsp:eq:tau} is the same on both sides and the
identity holds polynomially. No independence between
the translations occurring in $S_a$ and in the
future measures is available or needed.

\begin{lem}\label{rsp:lem:avg}
For each fixed $\xi$, typically at every real source
in \eqref{rsp:eq:entropy} there is a complex neighbourhood
$B'$ on which
\begin{equation}\label{rsp:eq:avg}
 \sup_{\zeta\in B'}\sum_{|a|=k,i}|p_{a,i}(\zeta)|
           \sum_{j=m}^{2m}\|(P_a)_*\Delta^{(i)}_j(\zeta)\|_{\rm TV}
                        \le C_{\bd}e^{-c n}
\end{equation}
for some $c>0$. On compact families of real parameters
and bounded translation boxes the exceptions have
positive codimension.
\end{lem}
\begin{proof}
First use $p_{a,i}(\wt_0)$ outside the norm and take
the supremum on $B$ inside every summand. The integral
in $\bd$ of the sum is bounded by $C e^{-a'm}$ by
\eqref{rsp:eq:uniformone} since each $P_a$ is fixed before
the translations and the reference coefficients sum
to one. Summation from $m$ to $2m$ only introduces
a bounded geometric factor. On shrinking the complex disc we pay at most
$e^{\varepsilon(k+1)}$ to use the actual coefficients.
Choose $\varepsilon<a'\xi/4$. The resulting majorant
has exponentially small integral. It is Lipschitz
in $\bd$ with at most exponential constant by the
ambient $L^1$ estimate from
Proposition~\ref{rsp:prop:exception}, uniformly for all
the row frames since pushforward contracts variation.
The cube argument there gives the conclusion on the
shrunk disc. Use the countable or finite subcover
as appropriate.
\end{proof}

For all rational $\xi$ at once this lemma removes
only a null set of translations. We will need only
one sufficiently small $\xi$ locally for analytic
observations. In particular we have avoided a covering
of a space of maps, or even a covering of the
Grassmannian at an exponentially small scale.

\section{Keeping the curvature of the long axes}\label{rsp:sec:change}

The following comparison keeps the entire restriction
of the observation to the first $r$ axes. A linear
approximation on all axes at once could have an error
larger than the shortest of these $r$ axes.

Work with $f$ of class $C^1$ on a neighbourhood of
the attractor, with derivative bounded by $M_0\ge1$
and derivative modulus $\omega_0$ there. We only
require the bounds on a compact neighbourhood. Take
a long prefix $a$ of length $k$, write
$G_a=U\Sigma V^{\mathsf T}$, split the singular
frames after $r$, and put
\[
  G_a x=U_1 D_1 u+U_2 D_2 v,\qquad
  (u,v)=V^{\mathsf T}x,\qquad u=P_a x.
\]
Set $s=\sigma_r(G_a)$, $s'=\sigma_{r+1}(G_a)$ with
$s'=0$ for $r=d$, and
\[
                  H_a(u)= f(b_a+U_1D_1u).
\]
All arguments below are confined to a fixed large
ball containing the supports of the tail measures
in its interior, with the ball enlarged by a fixed
factor when needed. For large $k$ their images under
$S_a$, and also with bottom coordinates dropped, lie
in the chosen neighbourhood since $b_a$ is within
$C\lambda^k$ of the attractor.

\begin{lem}\label{rsp:lem:straight}
Suppose $0<h\le1$ and
\begin{equation}\label{rsp:eq:anglelocal}
    \sigma_r(df_{b_a}U_1)\ge h,\qquad
    \omega_0(C\lambda^k)\le h/4 .
\end{equation}
There are constants, with $C$ sufficiently large in
\eqref{rsp:eq:anglelocal}, such that if
\[
           \frac{s'}{s h}\quad\text{and}\quad
           \frac{\omega_0(C s'/h)}{h}
\]
are sufficiently small, then for any word $w$ of
length $j$,
\begin{equation}\label{rsp:eq:straight}
 \big\|(f\circ S_a)_*\tau_w-
           (H_a\circ P_a)_*\tau_w\big\|_{\rm TV}
     \le C'\left(e^{B j}\frac{s'}{s h}
                       +\frac{\omega_0(C s'/h)}h\right).
\end{equation}
The exponent $B$ here may be fixed using the matrices
and dimension alone.
\end{lem}
\begin{proof}
For $r=d$ there is nothing to prove. In physical
coordinates $z=D_1u$ let
\[
            \Phi_v(z)=f(b_a+U_1z+U_2D_2v).
\]
On a ball of radius a large constant times $\lambda^k$
the map $\Phi_0$ is injective with inverse Lipschitz
constant $2/h$, by \eqref{rsp:eq:anglelocal} and integration
along segments. For $u,v$ in the fixed tail ball the
point $\Phi_v(D_1u)$ lies in this inverse chart.
Indeed it differs from $\Phi_0(D_1u)$ by at most
$C_1 s'$, whereas the image boundary is at distance
at least $c h\lambda^k$. Use the lower stretch bound
up to the boundary and $s'\ll h s\le h\lambda^k$.

Write $Z_v(z)=\Phi_0^{-1}\Phi_v(z)$. We have
\[
        |Z_v(z)-z|\le C_2s'/h,\qquad
        \|D Z_v(z)-I\|\le C_2\omega_0(C s'/h)/h .
\]
For the derivative compare $D\Phi_v(z)$ with
$D\Phi_0(Z_v(z))$ and multiply their difference on
the left by the latter inverse. Use the change of
tail coordinates
\begin{equation}\label{rsp:eq:triangular}
                  T(u,v)=(D_1^{-1} Z_v(D_1u),v).
\end{equation}
It is one-to-one there by the same segment comparison
for each fixed $v$. Its displacement is
$O(s'/(s h))$. Its Jacobian determinant differs
from one by at most $C_3\omega_0(C s'/h)/h$.
Indeed the top diagonal block is conjugate to
$D Z_v(D_1u)$ and the other diagonal block is the
identity. This determinant estimate incurs no factor
$\|D_1\|\|D_1^{-1}\|$.

The density $g$ of $\tau_w$ in these orthogonal
coordinates has integral one and Lipschitz constant
at most $C e^{Bj}$. The variation distance to its
image by $T$ is bounded by twice the integral over
the fixed ball of
\[
                   \big|g(u,v)-g(T(u,v))\,|\det DT(u,v)|\big| .
\]
Indeed change variables
on the image of the ball. The mass of the original
density outside this image is at most the same
integral by equality of the total masses. The
displacement estimate and bounded ball volume control
the change in $g$, and the determinant error multiplies
only its integral, giving the right side of
\eqref{rsp:eq:straight}. Applying $H_a$ to the first
coordinates of $T$ gives the original observed
position. Pushforward contracts variation.
\end{proof}

\subsection{A conclusion without a power bound for bad angles}

The next statement is for a measure on positions,
or equivalently a restriction on its address space.
The latter formulation avoids any uniqueness of
coding requirement.

\begin{prop}\label{rsp:prop:dini}
Under \eqref{rsp:eq:zd}, typically for every block source
with $H>C_r$ the following holds. For any $C^1$ map
$f$ to $\R^r$ defined near $K_{\bd}$, with derivative
modulus $\omega_0$ satisfying
\begin{equation}\label{rsp:eq:mod}
               \int_0^{1/2}\omega_0(t)
                          \frac{\dd t}{t\log(1/t)}<\infty ,
\end{equation}
the image of the address law restricted to
\[
          \{\omega:\rank(df_{X_{\bd}(\omega)}|_{F_r(\omega)})=r\}
\]
under $f\circ X_{\bd}$ is absolutely continuous.
The map and the modulus may depend on the translations
and the source. The conclusion is local on open
subdomains as well.
\end{prop}
\begin{proof}
Fix the translations from Lemma~\ref{rsp:lem:avg} for all
rational $\xi$. Use real probabilities. Take $b>0$
so the gap in \eqref{rsp:eq:good} holds eventually almost
surely. Choose a rational $\xi$ small enough that
$e^{B(2m+1)}e^{-bk}$ decays exponentially in $n$,
with $k,m$ as in that lemma. Take
$n_j=\lfloor(1+\xi/2)^j\rfloor$ and let
$k_j,m_j$ be the corresponding lengths. For large
$j$ we have $m_j\le n_{j+1}-k_j\le 2m_j$.

Fix a positive threshold $h\le1$ and a large starting
index $j_0$. Retain addresses whose prefixes of lengths
$k_i$, $j_0\le i\le j$, all have $s'/s\le e^{-b k_i}$
and satisfy the first part of \eqref{rsp:eq:anglelocal}.
Call the event $E_j$. By taking $j_0$ large, the
rest of the hypotheses in Lemma~\ref{rsp:lem:straight}
are satisfied. Every sample with full rank on $F_r$
outside a null set belongs to $\bigcap_{j\ge j_0}E_j$
for some reciprocal integer $h$ and $j_0$, by
convergence of the left axes and of $b_a$.

Observe the smoothed law at level $n_j$ retaining
$E_j$. This gives a measure with a density. Indeed
the derivative has full rank on the contributing
supports by \eqref{rsp:eq:anglelocal}, so one can use
submersion charts. Compare consecutive levels,
first using $E_j$ at both. Replacing $E_j$ at the
new level by $E_{j+1}$ costs at most
$\Pa_\wt(E_j\setminus E_{j+1})$, summable by nesting.
For the comparison with common event, cut at $k_j$
as in \eqref{rsp:eq:cut}. For each retained prefix
apply \eqref{rsp:eq:straight} to both short-tail laws.
The error in variation after summation is at most
\[
                C_h\big(e^{-c n_j}
                       +\omega_0(C_h\lambda^{k_j})\big).
\]
This is summable, since \eqref{rsp:eq:mod} is equivalent
by integral comparison to summability at arguments
$\exp(-c' a^j)$ for any $c'>0$, $a>1$.
The remaining distance is bounded by the weighted
sum of the variations of the linear projection
increments from $m_j$ through $n_{j+1}-k_j-1$.
Indeed the same $H_a$ occurs at both levels.
Lemma~\ref{rsp:lem:avg} makes this summable too.

We have convergence in variation of absolutely
continuous measures. The weak limit is the image
of the restriction to the intersection by approximation
and monotone convergence of the events. This proves
the result by the countable cover, using domination
for the restriction to the rank event. For the local
assertion exhaust the domain by compact parts in
its interior. One can start inside any sufficiently
small initial cylinder with a compact neighbourhood
in the domain, making all the above comparisons for
its extensions. There are countably many such cylinders.
\end{proof}

\section{Angles for analytic maps chosen later}\label{rsp:sec:angle}

A point and its limiting plane are usually dependent.
We need a small-value estimate for functions of the
\emph{pair} at a fixed system. We assume \eqref{rsp:eq:zd}
and that the affine maps have no common fixed point.
The latter exception in translation space is a proper
linear subspace, since the fixed points are
$(I-A_i)^{-1} b_i$.

\subsection{Affine density and a finite lift}

\begin{lem}\label{rsp:lem:affine}
The affine semigroup is Zariski dense in the full
affine group. The same holds for products in words
of any fixed length and their concatenations.
\end{lem}
\begin{proof}
We include an elementary argument. Write $(G,z)$
for an affine word. If a nonzero polynomial relation
holds among these data, choose the least possible
degree $m$ in the translation variables $z$. It is
positive by \eqref{rsp:eq:zd}. We may use coefficients
rational in $G$, clearing denominators. Identities on
a nonempty principal open condition on $G$ suffice,
since one may multiply by its defining polynomial
to obtain an identity on all words.

Over the field $\R(G)$ take the subspace $W(G)$
of possible homogeneous degree $m$ parts of relations
of degree at most $m$. It defines a rational map
to a Grassmannian, by choosing a basis over this
field. Substitution of a right product with a word
$(A,b)$ sends $(G,z)$ to $(GA,z+Gb)$, so
$W(GA)\subset W(G)$ generically. The dimensions agree.
Clearing denominators in the equality of subspaces,
for example using their minors, extends this identity
to generic $G,A$ by \eqref{rsp:eq:zd}. Thus $W(G)$ is
constant, since $G,GA$ can be chosen independently.
Substituting left products shows that this fixed
nonzero space is invariant under $z\mapsto Az$ for
all invertible $A$. It contains every homogeneous
form of degree $m$. Indeed diagonal substitutions
isolate a monomial, elementary shears and extraction
of coefficients give a pure power, and powers of
linear forms span by polarization.

In particular choose a relation with leading form
$z_i^m$ for each $i$. Its lower terms are unique over
$\R(G)$ by minimality. Write $-m b_i^*(G)$ for the
coefficient of $z_i^{m-1}$. The above right substitution
and uniqueness imply
\[
                    b^*(GA)=b^*(G)+G b
\]
as a rational identity in $G$ for every word $(A,b)$.
Fixing a regular value $G_0$ for evaluation of $b^*$
gives a rational expression
$T(A)=G_0^{-1}(b^*(G_0 A)-b^*(G_0))$ for $b$ whenever
$G_0 A$ is in its domain. For any two choices of
$G_0$ these expressions agree by density of words
where both are defined. They therefore glue on
$\GL_d(\R)$, since for any given $A$ one can choose
$G_0$ with both arguments in the domain. We obtain
$T(AC)=T(A)+A T(C)$ for all invertible matrices,
by density on pairs. Comparing the two products
with $2I$ gives $T(A)=(A-I)T(2I)$. This would give
a common fixed point $-T(2I)$. The assertion for
words of a fixed length follows by the same finite
translate argument as in Section~\ref{rsp:sec:blocks}.
\end{proof}

For a covector $P(x)$ on $\wedge^r\R^d$ with polynomial
entries of degree at most $J$ let $\|P\|_{\rm coeff}$
be the Euclidean norm of all coefficients. Use
$U_r$ for a unit exterior representative of $F_r$.

\begin{lem}\label{rsp:lem:lift}
For each fixed block source and each $J$ there are
$C,\eta>0$ such that for all nonzero $P$ as above,
\begin{equation}\label{rsp:eq:polyangle}
     \Pa_\wt\{|P(X_{\bd})U_r|\le h\,\|P\|_{\rm coeff}\}
                                  \le C h^\eta,\qquad 0<h<1 .
\end{equation}
\end{lem}
\begin{proof}
Increase $J$ to at least one. Use regeneration as in
Lemma~\ref{rsp:lem:exponential}, with fresh initial law.
The resulting iid affine products have an exponential
moment in the sense of a positive power moment of
the norms and inverse norms, also in the representation
\[
  \mathcal V=
      \operatorname{Sym}^J(\R^{d+1})\otimes\wedge^r\R^d,\qquad
  (G,z)\longmapsto
      \operatorname{Sym}^J
           \begin{pmatrix}1&0\\z&G\end{pmatrix}
                          \otimes\wedge^r G .
\]
Indeed one regeneration has geometric length tails
and the one-block norms are bounded.

The top exponent of this representation is simple.
In the homogeneous affine factor the products have
bounded norm at least one and second singular value
exponentially small, by dropping the contracting
linear block to get rank one. This remains true
after taking the symmetric power, by the same
rank-one approximation. The exterior factor has
simple top exponent by Lemma~\ref{rsp:lem:exponential},
also when it is one dimensional. Singular values
of a tensor product are pairwise products.

The stationary line to use is represented by
\begin{equation}\label{rsp:eq:lifted}
                      (1,X_{\bd})^{\otimes J}\otimes U_r .
\end{equation}
It is stationary by the common affine and flag recursion,
cut at a regeneration. To identify it with the
top stationary measure of Aoun and Guivarc'h
\cite[Theorem~2.4]{AG}, project the first factor to
its constant coordinate. The resulting quotient is
$\wedge^r\R^d$, irreducible by Zariski density and
having the top exponent of $\mathcal V$. Any invariant
subspace of strictly smaller exponent must project
to zero, since otherwise it would surject onto this
quotient. Hence \eqref{rsp:eq:lifted}, with nonzero
constant-coordinate projection, avoids their exceptional
slow subspace.

The support of the stationary law spans $\mathcal V$.
In fact a linear form vanishing on it vanishes on
the orbit of one support point under all the generated
products. Since the support of a step includes each
one-block word, Lemma~\ref{rsp:lem:affine} extends this
vanishing to the full affine group by polynomiality.
One can then prescribe the position and the plane
independently. The homogeneous vectors $(1,x)^{\otimes J}$
span the first factor and the decomposable exterior
vectors span the second. The form is zero.

We can therefore apply the uniform hyperplane estimate
of Aoun and Guivarc'h \cite[Theorem~2.12]{AG} on
the whole space. The norm of \eqref{rsp:eq:lifted} is
between one and a fixed constant. Pairing with its
dual is exactly evaluation of a polynomial covector
of degree at most $J$, with equivalent coefficient
norms. This proves \eqref{rsp:eq:polyangle} by Markov's
inequality for the negative moment of projective
distance to a hyperplane. Changing the initial law
costs a bounded factor.
\end{proof}

\subsection{From polynomials to analytic fields}

\begin{prop}\label{rsp:prop:analyticangle}
Let $P$ be a real analytic field of covectors on
$\wedge^r\R^d$ in a neighbourhood of $K_{\bd}$,
with nonzero germ at every point of $K_{\bd}$.
Then for some $C,\eta>0$,
\begin{equation}\label{rsp:eq:analyticangle}
                   \Pa_\wt\{|P(X_{\bd})U_r|\le h\}
                                   \le C h^\eta .
\end{equation}
These constants may depend on the fixed system,
source and field. They are uniform over polynomials
of bounded degree with coefficient norms bounded
below by a positive constant.
\end{prop}
\begin{proof}
The polynomial case follows immediately from
Lemma~\ref{rsp:lem:lift}. In general, by compactness
there are $j_0$ and $c>0$ such that at every point
in a small compact neighbourhood at least one
derivative of $P$ of order at most $j_0$, including
the value, has norm at least $c$. Choose $J\ge j_0$
so large that
\[
                     \lambda^{J+1}<\lambda_-^{r+j_0}.
\]
Cut at a prefix $a$ of length $k$ divisible by $L$.
The analytic field on the tail variables to approximate is
\[
                 P(b_a+G_a x)\,\wedge^r G_a .
\]
Its Taylor polynomial at zero through degree $J$
has coefficient norm at least $c'\lambda_-^{(r+j_0)k}$
for all sufficiently long words. Indeed $b_a$ lies
in the chosen neighbourhood. Take the derivative
with the stated lower bound there and apply the
inverse norm bounds for each of its input slots
and for the exterior factor. Higher terms do not
affect that homogeneous coefficient. On the bounded
tail support the remainder is at most
$C\lambda^{(J+1)k}$ by Taylor's formula.

Write $U'_r$ for the tail exterior unit vector.
The vector at the initial position is, up to sign,
$\wedge^r G_a U'_r$ divided by its norm, which is
at most one before normalization. Therefore the
event in \eqref{rsp:eq:analyticangle} implies that the
tail polynomial paired with $U'_r$ has modulus at
most $h+C\lambda^{(J+1)k}$. Take $k$ to be a small
positive multiple of $\log(1/h)$ rounded down to
whole blocks. The last bound divided by the coefficient
lower bound is at most a positive power of $h$ up
to a constant. Apply Lemma~\ref{rsp:lem:lift} to the
tail conditionally on the prefix and the last state.
There are only finitely many initial rows for this
application. Sum to obtain \eqref{rsp:eq:analyticangle}.
\end{proof}

Only finite-order nonflatness and sufficiently many
additional bounded derivatives were used in this
proof. Analyticity conveniently ensures them on a
compact set.

\section{All analytic images above the threshold}\label{rsp:sec:everyproof}

\begin{proof}[Proof of Theorem~\ref{rsp:th:every}]
Choose the translations given by Lemma~\ref{rsp:lem:avg}
for rational $\xi$, outside also the common fixed
point exception. We emphasize that we need no null
set from the fixed-observation theorem. Fix a real
block source $\wt_*$ with $H>C_r$. Take an analytic
map $f$ as in the statement. Work in a neighbourhood
of $K_{\bd}$ with the first two derivatives bounded.
The map, the neighbourhood and all these bounds
can depend on the translations and the source.

\smallskip\noindent\hl{Prefixes carrying the estimate.}
There are $b,c>0$ such that the following holds for
every sufficiently small fixed $\gamma>0$.
For words $a$ of length $k$ the conditions
\begin{equation}\label{rsp:eq:analyticgood}
           s'/s\le e^{-bk},\qquad
           \sigma_r(df_{b_a}U_1)\ge e^{-\gamma k}
\end{equation}
of Section~\ref{rsp:sec:change} hold except for word
probability at most $C e^{-c' k}$ at $\wt_*$, with
$c'>0$ allowed to depend on $\gamma$ and $f$.
The first bound follows from Lemma~\ref{rsp:lem:exponential}.
For the second take the analytic covector
$P(x)=\wedge^r df_x$ with the standard volume coordinate
on the target. The rank hypothesis gives nonzero germs
on $K_{\bd}$. Its evaluation at $(X_{\bd},F_r)$ in
absolute value differs from $|\det(df_{b_a}U_1)|$
by $O(e^{-c k})$ off exponentially small probability.
Use the exponential left-axis estimate in
Lemma~\ref{rsp:lem:exponential} and
$|X_{\bd}-b_a|\le C\lambda^k$. For $r=d$ the axes need
no approximation. All singular values of the derivative
are bounded above. Failure of the minimum stretch bound
therefore forces a value $O(e^{-\gamma k})$ in
\eqref{rsp:eq:analyticangle} if $\gamma<c$.
This gives the assertion. The upper bounds on the
allowable choices of $b,c,\gamma$ here depend only
on the matrices and the real source, since the
derivative is locally Lipschitz.

\smallskip\noindent\hl{One fixed translation and a complex neighbourhood.}
For retained words take $h=e^{-\gamma k}$ in
Lemma~\ref{rsp:lem:straight}. On choosing
$\gamma<\min(b/2,|\log\lambda|/3,c)$, the right
side of \eqref{rsp:eq:straight} is bounded by
$C_f e^{-a_1 k+B j}$ for some $a_1>0$, using
$\omega_0(t)\le C_f t$. Choose a small rational
$\xi>0$ in Section~\ref{rsp:sec:pref} so this bound is
exponentially small in $n$ for $j=m,m+1$. The
choice does not use any bound on $C_f$. Use a complex
neighbourhood of $\wt_*$ on which \eqref{rsp:eq:avg}
holds, then reduce it so that \eqref{rsp:eq:complex} at
$\wt_*$ holds with a sufficiently small $\varepsilon$.

Apply \eqref{rsp:eq:cut} and take the pushforward by $f$.
Terms with discarded prefixes have exponentially
small total variation. Their total reference
probability is $O(e^{-c' k})$, the two tail laws
cost at most two in real variation, and the loss to
complex weights in the entire expression is at most
$e^{\varepsilon(n+4)}$. For retained prefixes replace
the observation after the prefix, in both approximations,
by $H_a\circ P_a$. The error is exponentially small
by \eqref{rsp:eq:straight} applied separately to the
individual smoothed words, allowing the same complex
loss. What remains is bounded in variation by
\eqref{rsp:eq:avg}, by dropping the common pushforward
by $H_a$. In particular, for some $a_2>0$,
\begin{equation}\label{rsp:eq:whole}
       \sup_\zeta
       \|f_*(\mu_{n+1}(\zeta)-\mu_n(\zeta))\|_{\rm TV}
                                     \le C_f e^{-a_2 n}.
\end{equation}
All measures here are taken at sufficiently large
levels, where their supports lie in the domain.

\smallskip\noindent\hl{Regularity of the density.}
To apply the smooth estimates even at critical points,
take the cutoffs of Section~\ref{rsp:sec:smooth}, with
$\chi=1$ on a compact neighbourhood of the attractor
and $h_n=e^{-2\gamma k}$. On the support of each
$\tau_v$ at length $n$ extending a retained prefix $a$,
the minimum stretch of $df$ onto its target is at
least $e^{-\gamma k}/2$, by \eqref{rsp:eq:analyticgood}
and derivative variation. The cutoff is one there
for large $n$. Thus inserting it in each finite
approximation costs exponentially little in variation,
by the discarded prefix probability and the same
complex estimate. The cutoff approximations have
densities with Lipschitz norms at most exponential by
Lemma~\ref{rsp:lem:charts} with $\theta=1$.  By \eqref{rsp:eq:whole} their increments
are exponentially small in $L^1$. Apply
Lemma~\ref{rsp:lem:upgrade} at the fixed translation.
The polynomials converge normally in some $W^{s,t}$
with $s>0$, $t>1$. For real sources the negligible
cutoff error and weak convergence give the desired
identification. This proves the analytic dependence.

\smallskip\noindent\hl{Uniformities.}
For a bounded family of polynomial observations of
bounded degree, if the coefficient norm of
$\wedge^r df$ has a positive lower bound, the
small-value estimate is uniform by Lemma~\ref{rsp:lem:lift}.
All the preceding bounds on a bounded spatial
neighbourhood are then uniform. In particular at
each fixed real source we have common Sobolev exponents,
a common complex neighbourhood and a uniform norm
bound there.

For the stated family of submersions, take $j_0=0$
and any integer $J\ge1$ with
$\lambda^{J+1}<\lambda_-^r$ in the proof of
Proposition~\ref{rsp:prop:analyticangle}. A lower bound
on $\sigma_r(df)$ gives a common positive lower bound
on $\|\wedge^r df\|$ throughout the common neighbourhood.
The Taylor remainder and all coefficient estimates
are uniform with bounded derivatives through $J+2$
of $f$. This gives \eqref{rsp:eq:analyticangle} with
uniform constants. The remaining estimates use only
a fixed compact neighbourhood, the first two derivative
bounds and that small-value estimate. For the support volume in
Lemma~\ref{rsp:lem:upgrade}, cover a compact neighbourhood
of the attractor by finitely many balls with closures
in the common domain. On each ball the image diameter
is bounded by the first derivative estimate. Thus the
support volumes are controlled even if the values of
$f$ on different components are arbitrarily far apart. This proves the second uniformity without
any analyticity requirement on the observation.

To check the assertion about exceptional translations
on compact source families, first work in a small
real neighbourhood of one source. The gap bound with
exponent $b$ transfers throughout the neighbourhood
by \eqref{rsp:eq:complex}, keeping the exceptional word
probabilities exponentially small. The cumulative
one-letter estimate then gives the left-axis
approximation with a common exponential rate.
Consequently $\gamma$ and the one rational choice
of $\xi$ can be fixed throughout this neighbourhood,
also for all the analytic observations. The subsequent
$c'$ and final complex disc may depend on the actual
source, translation and field. No further translation
selection uses them. Take finitely many such choices
on the compact family and use the codimension assertion
in Lemma~\ref{rsp:lem:avg} and the proper subspace exception.
This proves the theorem.
\end{proof}

\subsection{Every distance centre}

\begin{proof}[Proof of Corollary~\ref{rsp:cor:allpins}]
For $y\in\R^d$ put $R=|y|$, $A=\sqrt{1+R^2}$.
Use the polynomial observation
\[
                 f_y(x)=\frac{|x|^2-2\ip{x}{y}}{A}
                          =\frac{|x-y|^2-R^2}{A}.
\]
These are a bounded family of quadratic polynomials.
The coefficient norms of their gradients have a uniform
positive lower bound since $(1+|y|^2)/A^2=1$.
Their images on the approximating supports lie in
a common bounded interval, independently of $y$.
Theorem~\ref{rsp:th:every} and its proof give the uniform
analytic estimates and, in particular, finite-level
approximations whose increments have exponentially
small $L^1$ norm and at most exponential Lipschitz
norm on a common complex disc at each real source.

To pass to $|x-y|-R$, act on these densities by
\[
          (J_y g)(u)=
            \frac{2(u+R)}{A}\,
              g\left(\frac{u^2+2Ru}{A}\right)
                                  \ind_{\{u>-R\}} .
\]
This operator contracts $L^1$ by substitution and
takes the common bounded supports to a common bounded
interval. Indeed $|u||u+2R|\le C A$ for a contributing
$u>-R$, so $|u|\le C A/R$ for $R\ge1$, and the bound
for $R\le1$ is immediate. On the bounded interval the
derivative of the inside argument and the prefactor
are uniformly bounded. The prefactor vanishes at
$-R$, giving Lipschitz control across that endpoint.
We thus retain the two incremental estimates. Apply
Lemma~\ref{rsp:lem:upgrade} again. Translate the densities
by $R$ for the uncentred distance. The change of
variables identifies the limits also on the real
slice, where the input polynomial laws have densities
and hence no atom at the endpoint.

Finally a probability density of $L^t$ norm at most
$C$ on a set of length $l$ satisfies $1\le C l^{1-1/t}$.
The uniform bound just proved gives a strictly
positive lower bound for the lengths of the compact
distance sets, uniform over all centres.
\end{proof}

The translations have been chosen once. In particular
no assumption that a centre is sampled independently
of the self-affine point is used. Strictly more
entropy than $C_1$ suffices even when the Lyapunov
dimension is at most $d/2$. Neither a claim for all
translation parameters nor an interval assertion
for the distance set is implied.

\division{rough}{Rough observations}{Sharpness for rough observations}
The loss in regularity of the density as a function of
probabilities can be sharp throughout the parameter interval.
We also return to the endpoint of the moment condition.

\section{The cost of a rough observable}\label{rsp:sec:rough}

The one-observable problem is independent of the rank
and the Lyapunov spectrum. We return to the hypotheses
of Theorem~\ref{rsp:th:scalar}. Fix a block model and write
\[
            F_g(\wt)=\int g\dd\mu_{\bd,\wt},
   \qquad b=\text{number of free transition entries}.
\]
For independent blocks with arbitrary positive
probabilities we can take $b$ equal to the number of
block probabilities minus one. We work on compact
subsets of the open parameter domain. An initial row
may also vary. It enters linearly and need not be
counted in $b$.

\begin{thm}\label{rsp:th:rough}
Let $g$ be a fixed Borel function. Typically the
following hold, with absolute integrability at every
source in the stated model.
\begin{enumerate}[label=(\roman*)]
\item For an integer $k\ge0$, if
\[
       \int_K |g|\,\log^{(b+k)/2}(2+|g|)\dd x<\infty
\]
on each compact set $K$, then $F_g$ is $C^k$.
\item Suppose that for some $c>0$ and $0<\eta\le1$,
\begin{equation}\label{rsp:eq:tailclass}
        \int_K |g|\exp\big(c\log^\eta(2+|g|)\big)\dd x
                 <\infty
                \qquad\text{on each compact set }K .
\end{equation}
Then $F_g$ is locally of Gevrey order
\[
                       \sigma=\frac{1+\eta}{2\eta}.
\]
Explicitly on every compact subset of the source
domain, for some $A,B<\infty$,
\begin{equation}\label{rsp:eq:gevrey}
        \sup_\wt|\partial^\alpha F_g(\wt)|
                          \le A B^{|\alpha|}(|\alpha|!)^\sigma .
\end{equation}
In particular every fixed $g\in L^p_{\rm loc}$ with
$p>1$ gives a real analytic function at all positive
block sources, simultaneously.
\end{enumerate}
\end{thm}

For (ii) the exponent is sharp at every point, even
in one source variable. This will be proved in
Section~\ref{rsp:sec:sharp}. Section~\ref{rsp:sec:divergence}
will show why part (i) cannot be replaced by bare
local integrability in general.

\subsection{Two bounds for a finite approximation}

In a fixed translation box we may cut $g$ down to a
bounded set in the spatial variable, including every
support used in \eqref{rsp:eq:smoothed}. Put
\[
                  T_n g(\zeta)=\sum_{|v|=n}p_v(\zeta)\tau_v g .
\]
For $g\in L^2$ the proof of Proposition~\ref{rsp:prop:maximal}
gives, on a fixed complex neighbourhood $U$ of a
compact source box $J$,
\begin{equation}\label{rsp:eq:deep}
     \int \sup_{\zeta\in U}|F_g(\zeta)-T_n g(\zeta)|
                            \rho(\bd)\dd\bd
                         \le C e^{-a n}\|g\|_2
\end{equation}
for some $a>0$. Indeed sum \eqref{rsp:eq:scalarinc}
from $n$ onwards on a finite cover by smaller
polydiscs, with $u$ empty. The estimate for the
increments holds directly for Borel $L^2$ tests, or by
approximation using the one-point estimate and then
Proposition~\ref{rsp:prop:maximal}. Use discs centred
at real points, on which the extensions agree on
overlaps by real uniqueness. For estimates on derivatives
we keep a margin inside $U$.

For $g\in L^1$ we use a different bound, valid up to
level $n$. In a complex neighbourhood of width $t$
about $J$, $0<t\le t_0$, one has
\begin{equation}\label{rsp:eq:shallow}
   \int \sup_{\dist(\zeta,J)\le t}|T_n g(\zeta)|
                                 \rho(\bd)\dd\bd
                     \le C t^{-b} e^{C n t^2}\|g\|_1 .
\end{equation}
To see the quadratic power of $t$, first use just
one complex polydisc of radius $4t$ about a real
source. The real parts of each row sum to one and
stay bounded below by a positive constant, while the
imaginary parts sum to zero. Thus the sum of the
moduli in each row is at most $1+C t^2$. Summation
over the hidden paths gives
$\sum_{|v|=n}|p_v(\zeta)|\le C e^{C n t^2}$.
By Lemma~\ref{rsp:lem:cancel}, $\int|\tau_v g|\rho\dd\bd
\le C\|g\|_1$, uniformly in $v$. Apply the submean
argument of Lemma~\ref{rsp:lem:poly} on concentric discs
of radii $2t,4t$, whose volume ratio is fixed, and
cover the real transition box by $O(t^{-b})$ such
discs. If the initial distribution is free, first
use the finitely many deterministic starting states
and then take bounded linear combinations. This gives
\eqref{rsp:eq:shallow}, including variation in that row.
For independent blocks the same argument uses the
single repeated probability row. Distance in this
argument is for the coordinate maximum norm.

\subsection{Summing the levels of the test}

\begin{proof}[Proof of Theorem~\ref{rsp:th:rough}]
Separate the bounded part $|g|<e$ and put
$g_j=g\ind_{\{e^j\le|g|<e^{j+1}\}}$ for $j\ge1$.
Values on a Lebesgue null set may be ignored at
all the sources by Theorem~\ref{rsp:th:scalar} applied
to the indicator of that set. Use
$n_j=\lceil C_0 j\rceil$ with $C_0$ sufficiently
large. Since $\|g_j\|_2\le C e^j$, the tails
$F_{g_j}-T_{n_j}g_j$ in \eqref{rsp:eq:deep} form a
normally convergent holomorphic series almost surely.
The same applies with $g_j$ replaced by $|g_j|$.

Take $t=t_0/\sqrt j$ in \eqref{rsp:eq:shallow} and use
the Cauchy inequalities at the real sources. For any
fixed $k$ the integral in translations of the
supremum of every derivative through order $k$ of
$T_{n_j}g_j$ is at most $C_k j^{(b+k)/2}\|g_j\|_1$.
Part (i) follows by summation. The estimates at order
zero on the absolute values identify the sum with
the actual integral, simultaneously at all real
sources in $J$.

For part (ii) use $t_j=\epsilon j^{-(1-\eta)/2}$.
With $\epsilon>0$ sufficiently small,
\eqref{rsp:eq:shallow} and \eqref{rsp:eq:tailclass} give
for some $a'>0$ almost surely
\[
        \sum_j e^{a' j^\eta}
           \sup_{\dist(\zeta,J)\le t_j}|T_{n_j}g_j(\zeta)|<\infty .
\]
At $\eta=1$ this is normal convergence on a fixed
neighbourhood. Otherwise, for $m=|\alpha|$ use the
Cauchy bound $m!t_j^{-m}$ and
\[
 \sup_{x\ge1}x^{(1-\eta)m/2}e^{-a'x^\eta}
                 \le C^m (m!)^{(1-\eta)/(2\eta)} ,
\]
by maximizing in $x^\eta$. This proves
\eqref{rsp:eq:gevrey}. As before include absolute values
and exhaust by countably many boxes.
\end{proof}

\section{Sharpness at every probability}\label{rsp:sec:sharp}

Consider the two maps on the line
\[
           x\mapsto r x+b_0,\qquad x\mapsto r x+b_1,
 \qquad r=1/32,\quad (b_0,b_1)\in [0,1]\times[2,3].
\]
Let $p$ be the probability of the second map and
write $F_g(p)$ for the integral in Section~\ref{rsp:sec:rough}.

\begin{thm}\label{rsp:th:sharp}
For each $0<\eta\le1$ there is a nonnegative
compactly supported Borel function $g$ satisfying
\eqref{rsp:eq:tailclass} such that for almost every
translation pair in the box, simultaneously at every
$p\in(0,1)$,
\begin{equation}\label{rsp:eq:exactorder}
      0<\limsup_{m\to\infty}
         \left(\frac{|F_g^{(m)}(p)|}{(m!)^\sigma}\right)^{1/m}
          <\infty,\qquad
                     \sigma=\frac{1+\eta}{2\eta}.
\end{equation}
Both bounds are locally uniform as bounds on the
limsup. For $\eta<1$ the resulting function is smooth
and nowhere real analytic, with Taylor series of
radius zero at every point. At $\eta=1$ one can
take $g$ bounded and the radii are positive and finite.
\end{thm}

The upper bound follows from Theorem~\ref{rsp:th:rough}.
For the lower bound a single random coefficient suffices
at a fixed probability. We use several consecutive
types to control all probabilities at once, including
probabilities chosen after the test and the translations.

\subsection{Independent choices on a fixed grid}

Every length-$n$ cylinder has diameter less than
$4r^n$ and is at distance greater than $29r^n$
from all other cylinders of that length. The first
bound follows from $(b_1-b_0)/(1-r)<4$.
For the second use the first gap
$(b_1-b_0)(1-2r)/(1-r)$ and scale at the last
possible difference. At the grid points of mesh
$r^n$ in $[-1,5]$ take open intervals $I$ of radius
$4r^n$. For each cylinder choose the interval centred
nearest to its midpoint, resolving ties to the left.
It covers the entire cylinder and meets no other.
Different cylinders have different chosen intervals.
The grid and all the random choices below are made
independently of the translations.

Put $H(q)=-q\log q-(1-q)\log(1-q)$, $q_k=k/n$,
$1\le k<n$. For each triple $(n,k,I)$ activate the
interval with probability
\[
    \delta_{nk}=\min(1,n^3e^{-nH(q_k)}).
\]
On activation put on that interval the constant
\[
          U_{nkI} A_{nk},\qquad
          A_{nk}=\exp(nH(q_k)-2n^\eta),
\]
where $U_{nkI}$ is uniform on $[1,2]$. All activations
and amplitudes are independent. Sum these contributions
over the triples to form $g$. There are only a bounded
number of intervals covering each point per $(n,k)$.
The sum $g_n$ at level $n$ is at most $C n 2^n$ and
\[
                 \mathbb E\|g_n\|_1\le C n^4 e^{-2n^\eta}
\]
since the sum of grid interval lengths is bounded.
It follows that \eqref{rsp:eq:tailclass} holds almost surely
for small enough $c$. Indeed at each point
$g\le C\sup_n n^2 g_n$ and the function
$t\mapsto t\exp(c\log^\eta(2+t))$ is increasing.
Bound its value at the supremum by the sum of its
values at $C n^2 g_n$. The added exponential factor
is at most $C e^{n^\eta}$ for small $c$. At $\eta=1$
the bound on the actual amplitudes also gives boundedness.
We may set infinite values to zero on the null set
where the series fails to be finite, by
Theorem~\ref{rsp:th:scalar}. Below we use the nonnegative
series itself for the probability argument.

Fix for now the translations in the box. There are
at least $e^{nH(q_k)}/(n+1)$ cylinders with $k$
occurrences of the second letter, by taking the
modal count at $q_k$. Hence except for a probability
summable in $n$, every $1\le k<n$ has an activated
interval at level $(n,k)$ chosen by such a cylinder.
In fact the failure probability for a given $k$ is
zero if $\delta_{nk}=1$, and otherwise at most
$\exp(-n^3/(n+1))$. On success select one for each
$k$ by a fixed ordering, without consulting the
amplitudes. Varying its amplitude changes $F_g$
by the same variation of $U_{nkI}$ times the
polynomial
\begin{equation}\label{rsp:eq:typepoly}
                    P_k(z)=A_{nk}z^k(1-z)^{n-k}.
\end{equation}
This is exact for every real source probability.

\subsection{A matrix of Taylor polynomials}

Fix a closed subinterval $J$ of $(0,1)$.
Put
\[
          m_n=\lceil(\log n)^2\rceil,\qquad
          t_n=C_0 n^{-(1-\eta)/2},\qquad
          K_n=\lceil C_1 n^\eta\rceil .
\]
Choose $C_0$ large and then $C_1$ sufficiently large
depending on $C_0,J$. For a real $p\in J$ take
$k_0=\lfloor np\rfloor$ and the $m_n$ consecutive
indices $k_0,\ldots,k_0+m_n-1$. All are admissible
for large $n$. Take points
$z_j=p+\mathrm i t_n(1+j/m_n)$, $1\le j\le m_n$.
Let $\mathcal T_p$ denote Taylor truncation through
degree $K_n$ at $p$.

\begin{lem}\label{rsp:lem:typeinvert}
Uniformly for $p\in J$ and large $n$, the complex
matrix $(\mathcal T_p P_k(z_j))_{j,k}$ has smallest
singular value at least $\exp(n^\eta)$.
\end{lem}
\begin{proof}
First use the untruncated polynomials. The logarithm
of $P_k(p)$ is $-2n^\eta+O_J(m_n^2/n)$ by the vanishing
first derivative of
$H(q)+q\log p+(1-q)\log(1-p)$ at $q=p$.
Passing to $z_j$ increases the logarithm of the modulus
by at least $\tfrac n2\log(1+t_n^2)$, which is at
least $\tfrac12 n^\eta\log(1+C_0^2)$ by concavity.
Take $C_0$ so large that $|P_k(z_j)|\ge e^{4n^\eta}$.

Divide each row by $P_{k_0}(z_j)$. The resulting
matrix is a Vandermonde matrix at
$u_j=z_j/(1-z_j)$ with columns multiplied by
$A_{nk}/A_{nk_0}$. The column factors and their
inverses are at most $\exp(C_J m_n)$ by boundedness
of $H'$ near $J$. The $u_j$ are bounded and
\[
        |u_j-u_i|=
         \frac{|z_j-z_i|}{|1-z_j||1-z_i|}
                          \ge c_J t_n/m_n \qquad(i\ne j).
\]
Thus the absolute determinant after row division
is at least $\exp(-C_J m_n^2\log n)$ by the product
formula. The operator norm is at most $\exp(C_J m_n)$,
so the smallest singular value is at least
$\exp(-C'_J m_n^2\log n)$. This loss is
$\exp(o(n^\eta))$.

On the circle $|z-p|=4t_n$ the modulus of $P_k$
is at most $\exp(C'_J n^\eta)$, allowing constants
to depend on $C_0$. In fact
$e^{nH(q_k)}|z|^k|1-z|^{n-k}\le(|z|+|1-z|)^n$,
and the sum in parentheses is $1+O_J(t_n^2)$
for small $t_n$ by cancellation of the real linear
terms. At $\eta=1$ a fixed bound suffices.
Cauchy's inequality now bounds each discarded tail
at $z_j$ by $2^{-K_n}\exp(C'_J n^\eta)$.
Choose $C_1$ large. The resulting perturbation in
operator norm is exponentially small, proving the claim.
\end{proof}

\subsection{From finitely many inputs to every real probability}

\begin{proof}[Proof of Theorem~\ref{rsp:th:sharp}]
Take $\kappa>0$ small enough that
\[
                2t_n\kappa K_n^{\sigma-1}\le 1/2
\]
for all large $n$, possible by the value of $\sigma$.
If at any $p\in J$ the limsup in \eqref{rsp:eq:exactorder}
is less than $\kappa$, then for some integer $D$,
\[
        |F_g^{(l)}(p)|\le D\kappa^l(l!)^\sigma
                                           \qquad(l\ge0).
\]
Consequently $|\mathcal T_p F_g(z_j)|\le2D$ for
every $j$ and all large $n$. This uses only evaluation
of a finite polynomial formed from real derivatives.

To make the exceptional event measurable and uniform
take a deterministic net of $J$ of spacing at most
\[
                \exp(-C_2 n^\eta\log n)
\]
and cardinality at most $C\exp(C_2 n^\eta\log n)$.
For almost every pair of the random test and
translations, \eqref{rsp:eq:gevrey} holds on $J$ by
Theorem~\ref{rsp:th:rough} and Fubini. On this event the
polynomial evaluations as functions of the real base
point have derivative bounded by
\[
      \sum_{l=0}^{K_n}
       A B^{l+1}((l+1)!)^\sigma (2t_n)^l/l!
                 \le \exp(C_3 n^\eta\log n)
\]
for all sufficiently large $n$. The displacements
$z_j-p$ are held fixed. The constant $C_3$ can be
chosen deterministically in terms of $\sigma,C_1,C_0$,
since fixed $A,B$ only change the starting index.
Take $C_2>C_3$. If there is such a $p$, then at some
net point $p'$ all $m_n$ evaluations based at $p'$
have modulus at most $2D+1$.

For one net point, condition on the translations,
the activations, and all amplitudes except the
$m_n$ selected ones. On the success event above,
differences between evaluation vectors are exactly
the matrix of Lemma~\ref{rsp:lem:typeinvert} applied to
differences between these real amplitudes.
The subset of the unit cube of amplitude choices on
which all evaluations are bounded by $2D+1$ therefore
has Euclidean diameter at most
$2(2D+1)\sqrt{m_n}\exp(-n^\eta)$. Its probability
is at most
\[
             \big(C_D\sqrt{m_n}\exp(-n^\eta)\big)^{m_n}.
\]
The bound is uniform in the conditioning variables.
With the stated net size the resulting series in $n$
is summable, since $m_n/\log n\to\infty$.

Here the derivatives at net points can be defined by
limits of measurable finite differences, restricting
to choices for which the values used are finite and
the differences converge. The exact polynomial
difference then holds on that set. For Fubini in the upper bound one can apply
the proof of Theorem~\ref{rsp:th:rough} directly to the
nonnegative summands $g_n$ in place of the size layers.
Indeed $\|g_n\|_2\le Cn2^n$ and almost surely
$\sum_n e^{n^\eta}\|g_n\|_1<\infty$. Each $g_n$
is a finite linear combination of indicators from a
fixed countable collection of intervals. For these
indicators the agreements at all real probabilities
hold on one full set of translations independent of
the random choices by Proposition~\ref{rsp:prop:maximal}.
The polynomial approximations for $g_n$ and their
suprema on the closed discs are jointly measurable,
using countable dense subsets. Normal convergence of
the tails and summability of the derivative bounds
therefore hold on a measurable full set. The sum is
the integral of the original nonnegative series at
every real parameter by monotone convergence.

Borel--Cantelli, including the activation failures,
now rules out the indicated failure at any point of
$J$ for every integer $D$. Take a countable compact
exhaustion and use Fubini in the other order to fix
one test. This proves the simultaneous lower bound.
The upper bound and the conclusions on Taylor radii
follow from \eqref{rsp:eq:gevrey}, \eqref{rsp:eq:exactorder}
and the root test.
\end{proof}

\section{The endpoint of simultaneous integrability}\label{rsp:sec:divergence}

The distinction between a prescribed source and
all sources remains even at the level of finiteness
of an integral. Keep the two contractions and the box
of Section~\ref{rsp:sec:sharp}. Take independent blocks
of $L\ge2$ binary letters with probability row $p$ on
the $m=2^L$ words, and write $b=m-1$.

\begin{prop}\label{rsp:prop:divergence}
If $0\le a<b/2-1$, there exists a fixed nonnegative
compactly supported Borel function $g$ with
\[
                    \int g\log^a(2+g)\dd x<\infty
\]
such that for almost every translation pair in the
box its integral is infinite on a residual set of
positive block rows. For each fixed row, its integral
is finite for almost every translation pair.
\end{prop}

Thus no fixed finite logarithmic power suffices for
simultaneous integrability over all the block models.
For this independent binary block source at fixed $L$
the sufficient exponent
$b/2$ in Theorem~\ref{rsp:th:rough}(i) and this example
leave a gap of one logarithmic power.

\begin{proof}
Let $U$ be any nonempty open ball in the positive
simplex, in its relative topology. Choose a nonuniform
interior point of $U$ with entropy $h$.
For every sufficiently large integer $n$ there are
at least
\begin{equation}\label{rsp:eq:manywords}
                      c_U e^{nh}n^{b/2-1}
\end{equation}
block words of length $n$ whose type $p$ belongs
to $U$ and satisfies $|H(p)-h|\le C_U/n$.
Indeed the entropy level is a smooth graph in some
$b-1$ coordinates near that point. Choose these
coordinates in the $1/n$ lattice on a small fixed
box, round the remaining free coordinate and take
the final probability by subtraction. The types
stay in a compact subset of $U$. Each of these
$\gg_U n^{b-1}$ types gives $\gg_U e^{nh}n^{-b/2}$
words by Stirling's bounds.

List a countable basis of such balls, repeating each
infinitely often, and use $U_j$ at stage $j\ge1$.
Choose $n=n_j$ as large as necessary, using the
constants and entropy just obtained for $U_j$.
On the grid of Section~\ref{rsp:sec:sharp} for $Ln$
binary letters activate each interval independently
with probability
\[
                \delta_j=\frac{j^2}{c_{U_j}e^{nh}n^{b/2-1}} .
\]
Give the activated intervals height $j e^{nh+C_{U_j}}$
and sum their indicators times this height to obtain
$g_j$. For any fixed translation pair, by
\eqref{rsp:eq:manywords} and the distinct chosen intervals,
the probability of missing all the target cylinders
is at most $e^{-j^2}$. On success, for the type of a
hit word the integral of $g_j$ is at least $j$, since
that word has probability $e^{-nH(p)}$ there.
It exceeds $j/2$ on a nonempty open subset of $U_j$
by continuity of the word probability.

On the other hand, for $n$ large at fixed $j$,
\[
 \mathbb E\int j^2g_j\log^a(2+j^2g_j)\dd x
                \le C(j,U_j)n^{a+1-b/2}.
\]
This uses the bounded grid overlap and the activation
probability. Choose $n_j$ so the right side is at
most $2^{-j}$ and $\delta_j\le1$. As in the preceding
section, $g=\sum_j g_j\le C\sup_j j^2g_j$, proving
the required integrability almost surely. Fubini
and Borel--Cantelli give a fixed choice with all
but finitely many stages successful for almost
every translation pair. At each such pair the union
of the open subsets of success after any fixed stage
is dense. Their countable intersection over starting
stages is residual, and the integral of $g$ is infinite
there. Again redefine infinite values on the spatial
null set using Theorem~\ref{rsp:th:scalar} for its indicator.
For one fixed row the one-point bound of
Lemma~\ref{rsp:lem:cancel}, or the same change of variables
on infinite addresses, gives integrability by Fubini.
\end{proof}

\division{records}{At an integer dimension}{At an integer dimension}
Take independent letters again. Here the critical
dimension can lie strictly below the ambient dimension. We
compare the mass before and after observation and ask when
a smooth field can predict the limiting planes.

\section{Ball masses at an integer dimension}\label{rec:sec:setting}

\subsection{The system}

Let $A_1,\ldots,A_M$ be invertible real $d$ by $d$
matrices, $d\ge2$, with
\[
       \lambda=\max_j\|A_j\|<1/2,\qquad
       \overline{\langle A_1,\ldots,A_M\rangle}^{\,\mathrm{Zar}}
            =\GL_d(\R).
\]
Take a probability vector $(w_1,\ldots,w_M)$ with positive
entries on the letters. On their one-sided sequence space
$\Sigma$ use the product probability $\Pa$. Write
$\omega|n$ for an initial word and $P_u$ for the
probability of the cylinder $[u]$. For
$\mathbf b=(b_j)_{j=1}^M\in(\R^d)^M$ let
\[
     G_n=A_{\omega_1}\cdots A_{\omega_n},\quad
     X=X_{\mathbf b}(\omega)=\sum_{n\ge1}G_{n-1} b_{\omega_n},
     \quad \mu=(X_{\mathbf b})_*\Pa,\qquad G_0=I.
\]
Thus $\mu$ is the stationary probability for the
contractions $x\mapsto A_jx+b_j$. The linear parts can
repeat. Throughout, \emph{typical} means Lebesgue almost
every translation vector $\mathbf b$, with the linear
parts fixed. We first keep the probabilities fixed
as well. Section~\ref{rec:sec:simul} makes the parameter
choice simultaneous in them. No separation is imposed.

Order the singular values of $G_n$ decreasingly and write
\[
     L_j(n)=-\log \sigma_j(G_n),\qquad
     \Pi_j(n)=\prod_{a\le j}\sigma_a(G_n),\qquad
     \lim_{n\to\infty} L_j(n)/n=c_j .
\]
The limits hold almost surely, $0<c_1<\cdots<c_d$,
and all logarithms are natural. The limiting left singular
planes are denoted by $F_j=F_j(\omega)$, with $F_0=0$,
$F_d=\R^d$. Put $C_j=\sum_{a\le j}c_a$, $C_0=0$ and
$\Pi_0=1$. Assume
\begin{equation}\label{rec:eq:threshold}
   C_q\le H=-\sum_j w_j\log w_j<C_{q+1},\quad
   0\le q<d,\qquad p=q+1,\quad
   D=q+\frac{H-C_q}{c_p}.
\end{equation}
The case $H=C_q$ will be called critical. Then $D=q\ge1$.
In the other case $q<D<p$. For typical translations
$\mu$ is exact dimensional of dimension $D$.
This dimension assertion is known. Our proof below also
recovers it. We use exact dimension in the pointwise
sense, with ordinary Euclidean balls.

\subsection{A moving maximum}

At criticality the first $q$ directions are just filled.
The imbalance between a cylinder probability and the
volume in those directions is measured by
\begin{equation}\label{rec:eq:walk}
         S_n=\log P_{\omega|n}-\log\Pi_q(n),\qquad
         \sigma^2=\lim_{n\to\infty}\frac1n\Var S_n>0 .
\end{equation}
The same notation is used off criticality, where $S_n$
has negative drift. In the special case $q=0$ the variance
can vanish. The positive variance assertion in
\eqref{rec:eq:walk} is for $q\ge1$.

For a finite measure $\nu$ and a point $y$ of its support
write
\[
       Q_\nu(y,T)=\log\nu(B(y,e^{-T}))+qT .
\]
When $D=q$ the value at a sampled point is $o(T)$.
The following result gives the next order. In statements
about open domains, zero restrictions may be discarded.

\begin{thm}\label{rec:th:mass}
Suppose $H=C_q$. Fix a $C^1$ submersion
$f:U\to\R^r$ on an open set in $\R^d$ before the
translations are chosen. Put $\nu=f_*(\mu|_U)$.
For typical translations, on an extension of the
address probability space carrying a standard Brownian
motion $W$, almost surely on $\{X\in U\}$ we have
\begin{equation}\label{rec:eq:window}
  Q_\nu(f(X),T)=
     \sigma\max_{t\in I_r(T)} W(t)+O(T^{0.48}),\quad
     I_r(T)=
     \begin{cases}
        [T/c_p,T/c_q]&r>q,\\
        [0,T/c_q]&r=q .
     \end{cases}
\end{equation}
This holds for all large real $T$. If $r<q$, then $\nu$
is absolutely continuous. The conclusions persist under
restriction of the input to any Borel subset.
\end{thm}

The transition is more apparent on comparing with a
noninteger dimension. In this case put $\delta=D-q$,
$S^\delta_n=S_n+\delta L_p(n)$ and
$\sigma_\delta^2=\lim_n\Var(S^\delta_n)/n$.

\begin{thm}\label{rec:th:noncritical}
Suppose $C_q<H<C_p$. With the same convention on
fixed submersions and typical translations, for $r<D$
the image is absolutely continuous. For $r>D$ we have
$\sigma_\delta^2>0$ and on an extension, almost surely
on $X\in U$,
\[
         \log\nu(B(f(X),e^{-T}))+DT
             =\sigma_\delta W_\delta(T/c_p)+O(T^{0.48}),
\]
with a standard Brownian motion $W_\delta$. In particular
only one time is sampled.
\end{thm}

In Theorem~\ref{rec:th:mass}, taking $f$ to be the identity gives the first line
for $\mu$ itself. We can use the same $W$ for any
countable collection of fixed maps, and it is coupled
only to the address. For any one fixed family, at a
sample in a positive-mass restriction the maximum in
\eqref{rec:eq:window} divided by $\sqrt T$ has the same
limiting law as without restriction. In fact, for $r>q$
the limiting law of $Q_\nu/\sqrt T$ is that of
\begin{equation}\label{rec:eq:sum}
  \sigma\left(\frac{Z_1}{\sqrt{c_p}}+
        \sqrt{1/c_q-1/c_p}\,|Z_2|\right)
\end{equation}
for independent standard normals $Z_1,Z_2$.
For $r=q$ it is $\sigma|Z_2|/\sqrt{c_q}$.
We justify the assertion about restriction in
Section~\ref{rec:sec:ball}.

To see the two clocks, consider the ellipsoid of a prefix.
Covering its longest $q$ axes at resolution $e^{-T}$
costs their volume divided by $e^{-qT}$ while all these
axes are longer than the resolution. A longer $(q+1)$st
axis costs extra. A shorter $q$th axis also costs extra
relative to the same volume estimate. Up to fluctuations
in the axis lengths, these penalties are both absent
on $[T/c_p,T/c_q]$. In a $q$-dimensional output the
first penalty disappears.

\begin{center}
\begin{tikzpicture}[x=10mm,y=8mm,inner sep=2pt]
 \fill[link!10] (4,-1.5) rectangle (10,2.15);
 \draw[->,black!65] (-.1,0)--(12.4,0) node[right] {$t$};
 \draw[densely dotted,ink] (4,-1.5)--(4,2.15);
 \draw[densely dotted,ink] (10,-1.5)--(10,2.15);
 \draw[ink,line width=.9pt] plot coordinates {
  (0,0)(.45,.35)(.7,.12)(1.55,1.84)(1.7,1.12)(2,1.45)
  (2.6,.13)(2.9,.25)(3.35,-.82)(4,-.4)(4.32,-.66)
  (4.52,-.36)(5.28,-1.1)(5.42,-.78)(5.9,-1.26)(6.28,-.72)
  (6.6,-.92)(7.08,-.18)(7.42,-.67)(7.61,-.49)(8.18,-1.03)
  (8.73,-.6)(9.09,-.88)(9.43,-.35)(10,-.82)(10.34,-.47)
  (10.6,-.75)(11.07,.1)(11.33,-.2)(11.94,.51)};
 \draw[link,thick,dashed] (0,1.84)--(10,1.84);
 \draw[link,thick,dashed] (4,-.18)--(10,-.18);
 \fill[link] (1.55,1.84) circle (2pt);
 \fill[link] (7.08,-.18) circle (2pt);
 \node[below] at (4,-1.5) {$T/c_p$};
 \node[below] at (10,-1.5) {$T/c_q$};
 \node[above,link] at (7,1.84) {\small maximum for $r=q$};
 \node[above,link] at (7,.27) {\small maximum for $r>q$};
\end{tikzpicture}

\small A schematic path. The maximum on the shaded
interval can be negative.
\end{center}

\subsection{Two tests for fine measures}

A profile is zero or an eventually positive nondecreasing
$C^1$ function $\psi$ such that
$\psi(t)=O(\log t)$ and $t\psi'(t)=O(\psi(t))$.
For $s>0$ put
\begin{align}
 \cI_s(\psi)&=\int^\infty (1+\psi(t))
                    e^{-\psi(t)^2/(2s^2)}\,\frac{\dd t}{t},
                                      \label{rec:eq:I}\\
 \cJ_s(\psi)&=\int^\infty
                    e^{-\psi(t)^2/(2s^2)}\,\frac{\dd t}{t}.
                                      \label{rec:eq:J}
\end{align}
Only the tails of integrals and functions matter.
Use $\HH^g,\PPk^g$ for Hausdorff and packing measure with
gauge $g$, the latter defined by the countable covering
regularization of the packing premeasure. Write
$T=\log(1/h)$ and
\[
           g_\pm(h)=h^q\exp(\pm\sqrt T\,\psi(T)).
\]
These gauges are increasing near zero and doubling.
A full carrier means a Borel set of full measure for $\nu$.

\begin{thm}\label{rec:th:gauges}
In Theorem~\ref{rec:th:mass}, for $r\ge q$ and typical
translations, the following hold.
\begin{enumerate}[label=(\roman*)]
\item If $\cI_{\sigma/\sqrt{c_q}}(\psi)$ diverges then
some full carrier has $\HH^{g_+}$ measure zero.
If it converges every Borel set of positive $\nu$-measure
has infinite $\HH^{g_+}$ measure.
\item For $r>q$, if $\cJ_{\sigma/\sqrt{c_p}}(\psi)$
diverges every Borel set of positive $\nu$-measure
has infinite $\PPk^{g_-}$ measure. If it converges
some full carrier has $\PPk^{g_-}$ measure zero.
\item For $r=q$ use instead the gauge
$g(h)=h^q\exp(\sqrt T/\phi(T))$, with $\phi\ge1$
nondecreasing, $C^1$, $\phi(t)=O((\log t)^2)$ and
$t\phi'(t)=O(\phi(t))$. If $\int^\infty\dd t/(t\phi(t))$
diverges every positive-measure Borel set has infinite
$\PPk^g$ measure. If it converges some full carrier
has $\PPk^g$ measure zero.
\end{enumerate}
\end{thm}

For example, for
\begin{equation}\label{rec:eq:correction}
    \psi(t)=s\sqrt{2\log\log t+v\log\log\log t}
\end{equation}
the divergence ranges in \eqref{rec:eq:I} and \eqref{rec:eq:J}
are $v\le3$ and $v\le2$, respectively.
At $\psi=0$, the original $\mu$ gives full mass to a set
of zero $\HH^q$ measure, yet it gives zero mass to every
Lipschitz image of $\R^q$. This last conclusion concerns
the probability itself and follows from (ii).
For example the image of a bounded cube by a Lipschitz
map has finite $q$-packing premeasure, by pulling back
the centres of disjoint balls.

In Theorem~\ref{rec:th:noncritical} with $r>D$ both (i)
and (ii) hold with $h^D$ replacing $h^q$ and the
\emph{same} integral $\cI_{\sigma_\delta/\sqrt{c_p}}$
in both tests.

All assertions for fixed maps include the identity and
are simultaneous in the gauges at the level of the
translation parameter. Null sets of addresses may depend
on the gauge.

\section{Recovering planes and choosing observations}\label{rec:sec:statements}

We now choose the translations first. All the results of
this section hold on a common full-measure set of translation
parameters. Matrix fields, open domains, moduli and submanifolds
can be chosen afterwards. As before, almost sure statements
on the address space are for each choice separately.

For $u>0$ write $u=m+\theta$, $m$ a nonnegative integer
and $0<\theta\le1$. Put
\[
       \Omega_{u,\psi}(h)=h^u\exp(\sqrt T\,\psi(T)),
                      \qquad T=\log(1/h).
\]
By $\cC(u,\psi)$ on an open set we mean $m$ continuous
derivatives with local modulus of continuity at most
a constant times $\Omega_{\theta,\psi}$ for the derivatives
of order $m$. The zeroth derivative is the function itself.
The ordinary order $u$ uses $\psi=0$, in particular
a Lipschitz last derivative at integer orders. We apply
the same convention in smooth charts for submanifolds
and plane fields. The modulus $\Omega_{\theta,\psi}(h)$
is increasing for small $h$, and its ratio to $h$
is nonincreasing. These properties follow by differentiation.
They ensure invariance under locally bi-Lipschitz smooth
coordinate changes and the usual composition and inversion
rules for orders above one.

\subsection{The critical order for a single plane}

For $1\le i<d$ define
\begin{align}
 a_i&=c_{i+1}-c_i,\quad \alpha_i=a_i/c_p,\quad
 R_i(n)=\sigma_{i+1}(G_n)/\sigma_i(G_n),\notag\\
 Z_i(n)&=\log R_i(n)+\alpha_i L_p(n),\qquad
 s_i^2=\lim_n\frac{\Var Z_i(n)}{n c_p}>0,
                                               \label{rec:eq:contrast}\\
 \mathcal T_i(\psi)&=
     \begin{cases}
      \cI_{s_i}(\psi)&H>C_q,\\
      \cJ_{s_i}(\psi)&H=C_q.
     \end{cases}                                \label{rec:eq:test}
\end{align}
For a matrix field $B$ with $d$ columns on an open set
containing $X$ put $r_j=\rank(B(X)|_{F_j})$.
Position $j$ is a pivot when $r_j=r_{j-1}+1$.
The number of rows is arbitrary.

\begin{thm}\label{rec:th:field}
For typical translations the following hold for each $i$.
\begin{enumerate}[label=(\roman*)]
\item If $\mathcal T_i(\psi)=\infty$, every
$B\in\cC(\alpha_i,\psi)$ satisfies
\begin{equation}\label{rec:eq:pivot}
       \Pa\{X\in\operatorname{dom} B,\ r_{i-1}=r_i,\
                        r_{i+1}=r_i+1\}=0 .
\end{equation}
In particular no plane field of this class agrees with
$F_i$ at $X$ with positive probability.
\item If $\mathcal T_i(\psi)<\infty$, for each
$\eps>0$ a field of $i$-planes of this class agrees
with $F_i$ at $X$ with probability greater than $1-\eps$.
It can be defined on all of $\R^d$. Its positive-order
derivatives through the specified order can all be taken
zero on the compact part of agreement.
\item Even if the test converges, for every $B\in\cC(\alpha_i,\psi)$ the event in
\eqref{rec:eq:pivot} cannot contain a nonempty relatively
open part of the joint support of the position and flag.
Here the event is read as a condition on such pairs,
with the given field defined near their positions.
\end{enumerate}
\end{thm}

The implication in (i) for plane fields follows by taking
the orthogonal projections onto their complements.
A strictly larger regularity order always suffices in (i).
Every smaller order allows recovery as in (ii), by
taking at the endpoint, for example, $\psi(t)=\log t$.
In (iii) no single null set on the address space
needs to be chosen, since the conclusion is topological.

As an illustration take $d=2$, and choose the weights
and matrices so that $H=c_1$. The threshold for recovering
the line is $1-c_1/c_2$. At the modulus given by
\eqref{rec:eq:correction} with $s=s_1$ and $2<v\le3$ one can
recover the line on arbitrarily large parts even though
the ordinary upper-class integral \eqref{rec:eq:I} diverges.
At the same time no rectifiable curve has positive mass.
There is no implication from recovery of a plane field
to integrability of that field on a set of positive mass.

\subsection{When can a smooth surface carry mass?}

Write $K=\supp\mu$. In contrast to the role of $q$ in
the ball volume, here the first possible dimension is
always $p=q+1$, including at criticality.

\begin{thm}\label{rec:th:surface}
For typical translations, every $C^1$ embedded submanifold
$M$ satisfies
\[
                  F_p\subset T_X M
                        \qquad\text{almost surely on }X\in M .
\]
No such manifold of dimension less than $p$ has positive
mass. For $p\le m<d$, $u>0$ and a profile $\psi$, the
following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item Some embedded $m$-manifold of class $\cC(1+u,\psi)$
has positive mass.
\item For some $p\le i\le m$ we have
$u<\alpha_i$ or both $u=\alpha_i$ and
$\mathcal T_i(\psi)<\infty$.
\item For each $\eps>0$ there is a graph over the
first $m$ coordinates of this class with mass
greater than $1-\eps$.
\end{enumerate}
When the index in (ii) is $i$, a graph over the first
$i$ coordinates can first be made tangent to $F_i$
on the retained part.
\end{thm}

\subsection{A dimension bound and the distribution at the threshold}

Use $\underline d_\nu,\overline d_\nu$ for the lower
and upper limits of $\log\nu(B(y,h))/\log h$ as $h$
tends to zero. Write
$\mathcal D(\nu)=(\underline d_\nu,\overline d_\nu)_*\nu$
for their joint law when $\nu$ is a probability.

\begin{cor}\label{rec:cor:image}
For typical translations fix $1\le r<d$, and let $k$
be the closest integer to $r$ in $[\lfloor D\rfloor,
\lceil D\rceil]$. For $k<d$ put
\[
   I=\{i:1+(k-r)_+\le i\le d-1-(r-k)_+\},
               \qquad \alpha_*=\max_{i\in I}\alpha_i .
\]
For any $f\in\cC(1+\alpha_*,\psi)$ submersive to
$\R^r$ on its open domain, the image of every
positive restriction there is exact dimensional of
dimension $\min(r,D)$ if $\mathcal T_i(\psi)$ diverges
for every $i\in I$ with $\alpha_i=\alpha_*$.
For $k=d$ the assertion holds for $C^1$ submersions.
\end{cor}

This bound arises from the maximal possible rank on $F_k$.
For general matrix fields the rank criterion is sharp at
each pair $(k,r)$, as explained in Section~\ref{rec:sec:images}.
For derivatives, the following classification gives a
sharp statement when one gap dominates.

\begin{thm}\label{rec:th:law}
Suppose $p<d$ and $a_p>a_i$ for $i\ne p$.
For typical translations set $\gamma=1+\alpha_p=c_{p+1}/c_p$.
For each $1\le r<d$ consider all $\cC(\gamma,\psi)$
submersions $f$ to $\R^r$ defined near $K$. Put
\[
  t=\min(r,D),\quad b_0=(r+p-d)_+,\quad b_1=\min(r,p)-1,\quad
  U_b=\min\{r,b+(D-b)/\gamma\}.
\]
If $\mathcal T_p(\psi)=\infty$ then
$\mathcal D(f_*\mu)=\delta_{(t,t)}$.
If $\mathcal T_p(\psi)<\infty$ then the possible
laws are precisely the probabilities supported on
\begin{equation}\label{rec:eq:tri}
 \{(t,t)\}\ \cup\
 \bigcup_{b=b_0}^{b_1}\{(l,u):b\le l\le u\le U_b\},
\end{equation}
with positive mass at $(t,t)$. The union uses integer
$b$. Every such probability is realized by a global
submersion.
\end{thm}

For instance take $d=3$, $H=c_1$ and $a_2>a_1$.
For scalar outputs the set in \eqref{rec:eq:tri} is a single
triangle $0\le l\le u\le c_2/c_3$ and the isolated
point $(1,1)$. The original measure gives zero mass
to every Lipschitz curve. Yet on the convergent side
a global submersion can send arbitrarily nearly all
of it to one point.

The hypotheses are attainable in all the indicated
dimensions. For example start with a positive diagonal
matrix with decreasing entries and its products on
the left by each elementary shear $I+\eta E_{ij}$,
$i\ne j$, for one small $\eta>0$. The shear parameters
in the algebraic closure range over $\R$ by powers.
This gives $\mathrm{SL}_d$, and a common small scalar
gives infinitely many determinant values, hence
$\GL_d$. By using a uniquely largest logarithmic gap
after the desired position, one gets the same ordering
of this gap for the exponents at small $\eta$. Indeed
for each exterior product the leading coordinate cone
is then invariant and the expansion in it differs
per step by a factor $1+O(\eta)$ from the leading
diagonal product. Duplicate each label the same number
of times and use uniform weights. This increases $H$
arbitrarily without changing the linear distribution.
A common scalar can now be chosen to give $C_q=H$
for any specified $1\le q<d$, since it adds the
same number to all $c_i$. The scalar tends to zero
as the duplication increases. The same argument
gives $C_q<H<C_p$ with any specified fractional part
$(H-C_q)/c_p\in(0,1)$. The examples include the planar
case of perfect correlation between $S_n$ and $Z_1(n)$
when the determinant is constant.

\subsection{Background and proof plan}

The translation estimates for self-affine sets go back
to Falconer and Solomyak \cite{Falconer,So}.
Our starting point for ball masses is the estimate by
cylinder probabilities and singular values in
Feng, Lo and Ma \cite[Lemmas~3.4, 3.7]{FLM}. See also
Feng and Xie \cite{FX} for orthogonal projections.
We keep a logarithmic error in the mass comparison,
study its fluctuations, and include fixed nonlinear
observations. For the general problem of H\"older
regularity of Oseledets spaces on sets of large measure
see Ara\'ujo, Bufetov and Filip \cite{ABF} and
Dragi\v{c}evi\'c and Froyland \cite{DF}.
Here the metric is that of the observed affine point.
The coding need have no uniform inverse estimate.

The use of a single pivot, prediction from a derivative
and the coding of pairs in \eqref{rec:eq:tri} come from the
companion manuscript \cite{Smooth}. That work treats
arbitrary overlaps with a general sufficient regularity
bound and gives systems designed to realize the triangles
at noninteger dimensions. Here the sharp field and carrier
tests apply to typical translations for arbitrary fixed
linear parts as above. We also obtain the compulsory
mass at $(t,t)$ without imposing a special letter.

The probabilistic argument in Sections~\ref{rec:sec:matrix}
and~\ref{rec:sec:bm} will allow ties between the exponential
rates of distinct Taylor monomials. The geometric steps
are a deletion using a future prefix, a comparison of
one entry of a plane with a Taylor polynomial, and a
lower bound on the mass of a projected cell from a
specified prefix. To rule out loss of rank throughout
an open patch we use the same comparison behind repetitions
of a suitable regular word.

The last four sections address the order of the
quantifiers. Section~\ref{rec:sec:simul} allows the weights
to be chosen last. Section~\ref{rec:sec:moving} gives the
transition at distance $O(T^{-1/2})$ in drift from the
integer level and includes slower approaches. In
Sections~\ref{rec:sec:fibres} and~\ref{rec:sec:slices} we use
density estimates of \cite{Transfer} to prove this
transition on a common set of fibres. Both the limiting
vector and its approximants can then be chosen after
the value of the observation is known.

\division{windows}{One time or a window}{One time or a window of record times}
We construct a common approximation of the matrix
fluctuations. The dimension and the number of observed
coordinates decide which part of this path enters a ball
mass.

\section{Linear estimates and a common approximation}\label{rec:sec:matrix}

We give details about joint fluctuations, in particular
possible degeneracy and products with a prescribed starting
word. Extend the letters to a two-sided iid sequence, with
shift $\tau$. For a word $u$ use $G_u$ and $\sigma_j(u)$
for its product and singular values.

\subsection{Flags and martingale differences}

We use simplicity of the spectrum, stationarity and
uniqueness of the flag law, and the hyperplane estimate
in each proper exterior power. In our product convention
\[
                 F_j(\omega)=G_n F_j(\tau^n\omega).
\]
If $v$ is a unit exterior representative of $F_j$,
then for constants $K,\eta>0$
\begin{equation}\label{rec:eq:power}
 \sup_{|u|=1}\Pa\{|\ip{u}{v}|\le h\}\le K h^\eta
                \quad(0<h<1).
\end{equation}
The same holds for the independent stationary row flag
$\xi_0$ from the past, updated by $\xi_n=\xi_0 G_n$.
See \cite[\S1.1]{LL} and \cite[Proposition~2.56]{Li}.
For the reduction to determinant one, the positive
determinant words are Zariski dense, since otherwise
two translates of a proper closed subset would cover
$\GL_d$. Their determinant-one normalizations generate
a Zariski dense semigroup in $\mathrm{SL}_d$ by taking
commutators in the closure. A matrix semigroup has
group closure in the Zariski topology \cite[Remark~4.12]{BQ}.
Block at returns to positive determinant. The independent
blocks have exponentially decaying length tails, hence
the normalized products and their inverses have a
positive power moment. Every positive word splits into
these blocks. Stationarity of the original flag law
for the blocked walk follows by following determinant
signs, or by taking the limiting flags along return times.
More explicitly, the forward flag at a return time
uses the fresh future, and equivariance holds at every
finite time. The same reasoning applies to transposed
steps. The proximality and irreducibility assumptions
hold in the exterior powers by Zariski density.

On an interval of $n$ letters form the vector
\[
  Y(n)=\left(\log\sigma_j(G_n)+nc_j\right)_{j=1}^d
                \oplus\left(\log P_{\omega|n}+nH\right)
\]
using just that interval. There is a bounded stationary
vector martingale difference sequence whose sum on
every interval differs from this vector by a random
vector with uniformly exponential tails. To see this,
use the past row flag at the start. The difference
between the logarithm of the $j$th exterior norm and
the log stretch of its row line is nonnegative and
at most minus the log of the absolute pairing of the
row line with the top left exterior line of the product.
This has a uniform exponential tail by independence
and \eqref{rec:eq:power}. For $j=d$ the difference is zero.
In each exterior power the additive log stretch admits
the bounded correction of Benoist and Quint
\cite[Proposition~4.9]{BQ}. Indeed for a unit row $z$
put $b(z)=\int\log|\ip{z}{v}|\,d\nu_j(v)$ with $\nu_j$
the stationary column law. This is bounded and continuous
by \eqref{rec:eq:power}. For a step $A$ in this power,
$\log|zA|+b(zA/|zA|)-b(z)$ has constant conditional
mean, by evaluating $zAv$ in two ways and using
stationarity. That mean is the sum of the first $j$
Lyapunov exponents by the preceding comparison and
the singular value limit. Subtract the mean, take
consecutive exterior differences, and append the centred
log letter probability. This proves the assertion.

In particular, for a fixed covariance matrix $\Gamma$
which may be singular,
\begin{equation}\label{rec:eq:mom}
    \Cov(Y(n))=n\Gamma+O(\sqrt n),\qquad
    \|Y(n)\|_{L^a}=O_a(\sqrt n)\quad(1\le a<\infty).
\end{equation}
We also have, almost surely for every fixed $B>0$,
uniformly in $0\le k\le k+l\le BN$ as $N\to\infty$,
\begin{equation}\label{rec:eq:osc}
 |Y(k+l)-Y(k)|=O_B(\sqrt{l\log N}+\log N).
\end{equation}
Indeed the martingale differences are bounded, so the
exponential inequality for bounded martingale differences
and the preceding tail estimate suffice after a union
bound over the intervals. One can take $N$ dyadic.

We record two geometric consequences. Write
$G_k=U_k\Sigma_k V_k^{\mathsf T}$ in orthogonal singular
frames with measurable choices of signs. For almost every
address and all large $k$ the plane $F_j(\tau^k\omega)$
in the right frame is a graph with matrix $T_j(k)$ of
norm at most $k^B$, for one fixed $B$. Indeed the pairing
in \eqref{rec:eq:power} bounds the least singular value
of the projection from below, and the tail is independent.
The graph of $F_j(\omega)$ in the left frame has entries
\begin{equation}\label{rec:eq:tiny}
       \frac{\sigma_b(G_k)}{\sigma_a(G_k)}(T_j(k))_{ba},
                           \qquad a\le j<b .
\end{equation}
In particular it is exponentially small. Let $u_j=u_j(\omega)$
be an orthonormal frame adapted to the limiting flag.
The columns of $U_k$ approach these up to signs at an
exponential rate. Moreover, increasing $B$ if necessary,
\begin{equation}\label{rec:eq:individual}
                   |G_k^{\mathsf T}u_j|\le k^B\sigma_j(G_k).
\end{equation}
For $j>1$ use orthogonality to the graph of $F_{j-1}$.
The coordinate along each left axis $a<j$ is bounded
by $O(k^B\sigma_j/\sigma_a)$ by \eqref{rec:eq:tiny}.
The remaining axes already have stretch at most $\sigma_j$.

\subsection{Positive variance with an extra letter cost}

\begin{lem}\label{rec:lem:positive}
If $v=(v_1,\ldots,v_d)$ is nonconstant, then the limiting
variance per letter of
$\sum v_j\log\sigma_j(G_n)+b\log P_{\omega|n}$
is positive for every real $b$.
\end{lem}
\begin{proof}
We recall the minor argument from \cite[\S11.2]{Smooth},
allowing the extra letter cost. If the variance vanishes,
the corrected increment vanishes on the row support for
every letter by continuity and \eqref{rec:eq:mom}.
For every regular word $G$, meaning a product with strictly
decreasing eigenvalue moduli $|\lambda_1|,\ldots,|\lambda_d|$,
its attracting row flag is in the support by iteration
and \eqref{rec:eq:power}. Summing on this periodic orbit gives
\[
             \sum v_j\log|\lambda_j(G)|=c(G)
\]
where $c$ is additive on words, including the correction
$-b\log P_G$. A regular word exists. Take long words with
all singular gaps exponential and converging frames along
a subsequence. Append a fixed word making the limiting
leading pairings nonzero in every exterior power,
possible by Zariski density. The normalized exterior
products then converge to rank-one matrices with nonzero
trace, giving regularity.

Use the eigenbasis of a regular $G$ and write $\Delta_j(A)$
for the leading $j$-minor in this basis. For any word $A$
with all these minors nonzero, $G^{2n}A$ is eventually
regular by the same rank-one argument. Subtracting the
identity for $G^{2n}$ and passing to the limit gives
\[
              \sum_j (v_j-v_{j+1})\log|\Delta_j(A)|=c(A),
                          \quad v_{d+1}=0 .
\]
Apply this to $AG^{2n}B$ and subtract the three separate
identities. The determinant term cancels. For $j<d$
put $J=\{1,\ldots,j\}$ and $J'=J\setminus\{j\}\cup\{j+1\}$.
By Cauchy--Binet the remaining $j$th log is
\[
    |\lambda_{j+1}/\lambda_j|^{2n}
        \left(\frac{\det A_{J,J'}\det B_{J',J}}
                    {\Delta_j(A)\Delta_j(B)}+o(1)\right).
\]
Indeed $J'$ is the unique second largest exterior weight.
The leading terms also justify all the nonzero-minor
conditions for large $n$. Divide by the largest exponential
with nonzero coefficient among $j<d$. The resulting
rational identity in $A,B$ holds on the whole minor-open
set by Zariski density. For any surviving index $j$
use $A=I+E_{j,j+1}$, $B=I+E_{j+1,j}$. This isolates
its coefficient and gives a contradiction.
\end{proof}

This proves positivity in \eqref{rec:eq:walk} for $q\ge1$
and in \eqref{rec:eq:contrast} for all $i$. In the latter
case the coefficient vector is nonconstant also for
$i+1=p$, since then $\alpha_i<1$.
More generally a nonzero linear combination of log
singular values with zero drift has positive variance.
Constant coefficients with zero drift would all vanish.

\subsection{Joint Brownian approximation}

\begin{lem}\label{rec:lem:asip}
On an extension of the address space one can couple
$Y(n)$ with a Brownian vector $B(t)$ of covariance
$\Gamma$ per unit time so that
\begin{equation}\label{rec:eq:asip}
             Y(n)-B(n)=O(n^{0.48})\quad\text{almost surely}.
\end{equation}
\end{lem}
\begin{proof}
We spell out the vector version of the block argument
of \cite[\S11.3]{Smooth}. The distance in mean Euclidean
norm under optimal coupling to $N(0,n\Gamma)$ is
$O(n^{3/7})$. Divide the letters into
$m=\lceil n^{3/7}\rceil$ blocks of comparable lengths.
Replacing $Y(n)$ by the sum of the block vectors and
centring each at its own mean costs $O(m)$, by using
the common martingale sums. The new summands are
independent. Divide by $\sqrt n$ and replace them
one at a time by independent centred normals of the
same covariances. The sum of third absolute moments
on both sides is $O(m^{-1/2})$ by \eqref{rec:eq:mom}.
For a $1$-Lipschitz test mollified at width $\varepsilon$,
the uniform error is $O(\varepsilon)$ and third derivatives
are $O(\varepsilon^{-2})$. Taylor's formula through
order two gives total error $O(m^{-1/6})$ on taking
$\varepsilon=m^{-1/6}$. The Lipschitz test bound gives
the coupling bound by Kantorovich--Rubinstein duality.
Recall that finite-support duality follows by linear
programming, replacing the dual potentials by a single
$1$-Lipschitz potential using the distance cost. Approximation
in mean by finite quantizations gives the general case.

For clarity about degeneracy, project all vectors first
onto the range of $\Gamma$. In its kernel the martingale
part is zero and the original vector costs $O(1)$ in mean.
On the range the normalized covariance differs from
$\Gamma$ by $O(\sqrt{m/n})$ by \eqref{rec:eq:mom}.
There the square root is locally Lipschitz by positive
definiteness, so matching the Gaussians upon restoring
scale costs $O(\sqrt m)$. This proves the claimed bound.

On each dyadic range $(N,2N]$ divide into
$\lceil N^{1/16}\rceil$ blocks of comparable lengths.
Couple the block vectors independently to the corresponding
normal increments, filling in with independent bridges.
The sum of the mean costs is
$O(N^{1/16+(15/16)(3/7)})=O(N^{13/28})$.
The error in substituting the martingale sums on complete
blocks has total mean $O(N^{1/16})$. Both totals are
$O(N^{0.48})$ almost surely by Markov and Borel--Cantelli.
Within the unfinished block, the partial martingale sums
and normal increments at integer times have $256$th
moments $O(N^{256\cdot15/32})$, sufficient for the union
over $N$ times. The martingale approximation errors are
also uniformly controlled there by exponential tails.
Summing over the preceding dyadic ranges gives
\eqref{rec:eq:asip}.
\end{proof}

\section{Estimating a ball before and after observation}\label{rec:sec:ball}

\subsection{Two translation variables}

Work on a bounded parameter box with normalized Lebesgue
measure. Constants can depend on the box. For distinct
addresses $\omega,\tau'$ with common prefix of length
exactly $k$ write $x=X_{\mathbf b}(\omega)$,
$y=X_{\mathbf b}(\tau')$ and $z=G_k^{-1}(x-y)$.
Throughout the proof $z$ is bounded by a fixed constant.

\begin{lem}\label{rec:lem:trans}
The joint distribution in the parameter of $(x,z)$
has a bounded density with a bound uniform in the two
addresses.
\end{lem}
\begin{proof}
Both coordinates are linear functions of $\mathbf b$.
Vary the translations of the two letters at the first
difference by $+v$ and $-v$. The change in $z$ is
$2(I+Q)v$ with $\|Q\|\le\lambda/(1-\lambda)<1$.
The change in $x$ is bounded by $|v|/(1-\lambda)$.
Changing all translations by $(I-A_j)u$ simultaneously
adds $u$ to both points without changing $z$.
These two operations give a linear right inverse with
bounded norm. The density bound follows by integrating
in the orthogonal complement of the kernel and using
bounded support.
\end{proof}

In particular for a linear $l$-row map $P$ the probability
that $|P(x-y)|\le h$ is at most
$C h^l$ divided by the $l$-volume of $P G_k$ when
the latter has full rank. Here the volume of an $l$-row
matrix is the product of its $l$ largest singular values.
We use the stronger joint assertion for nonlinear maps.

\subsection{Upper bound on mass}

For a fixed submersion $f:U\to\R^r$, put $e=\min(r,p)$.
For typical parameters at almost every address with
$x\in U$, the derivative $df_x$ is injective on $F_e$.
Indeed the joint law of $(\omega,x)$ under sampling of
both the parameter and address is absolutely continuous
with respect to $\Pa$ times Lebesgue measure, by the global
translation operation in the lemma. For fixed $x$ use
\eqref{rec:eq:power} on an $e$-row minor. Consequently the
minimum stretch on the first $e$ left axes of $G_k$ is
eventually bounded away from zero.

Exhaust these pairs using two integers $D_0,m$. Require
stretch at least $1/D_0$ at every $k\ge m$, a ball
about $x$ of radius $C_0\lambda^m$ inside $U$, and
derivative variation from $df_x$ on it at most
$1/(2D_0)$. Here $C_0$ is a fixed bound on $|z|$ enlarged
by one. Choose $D_0$ first, then take $m$ sufficiently
large by continuity. For fixed $\omega$ these conditions
involve only $x$. Let $M_m(\omega,h)$ be the input probability of
other addresses with the same first $m$ letters, point
in $U$ and output within distance $h$ of $f(x)$.

On the indicated set, keeping $x$ fixed, use the right
singular coordinates of $z$ for each first difference
$k+1$ with $k\ge m$. Fix all but the first $j\le e$
of these coordinates. For two admissible $z$'s on this
slice, the difference of the two corresponding points
$y=x-G_kz$ is in the first $j$ left axes. The derivative
bound along the segment implies that their distance is
at most $4D_0h$. The allowed volume in the first $j$
coordinates is thus at most $C_{D_0} h^j/\Pi_j(k)$.
Lemma~\ref{rec:lem:trans} and Fubini show that the parameter
integral of $M_m(\omega,h)$, restricted to the indicated
set, is bounded by
\begin{equation}\label{rec:eq:potential}
       C_{D_0}\sum_{k\ge m}P_{\omega|k}
                    \min_{0\le j\le e} h^j/\Pi_j(k).
\end{equation}
For the identity map the bound with $m=0$ and $e=d$
holds without any restriction on the parameter in the box.
This is the ellipsoid kernel used in \cite[Lemma~3.7]{FLM}.

At integer $T$, $h=e^{-T}$, the right side multiplied
by $T^2$ is an almost sure eventual upper bound by
Markov and Borel--Cantelli. We can pass from $M_m$ to
the unrestricted image mass at a cost bounded along
each typical sample. Indeed for any fixed prefix of
length $m$ the corresponding image measure is a
submeasure of $\nu$ and has positive Radon--Nikodym
derivative with respect to $\nu$ at almost every point
of the submeasure. Use differentiation on balls and
then the countable choice of prefixes. This argument
also applies to any further fixed positive restriction.

For $r<D$, take $j=r$ in \eqref{rec:eq:potential}.
After division by $h^r$ the series converges almost
surely since $C_r<H$. Fatou's lemma gives a finite
lower $r$-density at almost every sample, sufficient
for absolute continuity by differentiation relative
to the sum of the measure and Lebesgue measure.
This proves the absolute continuity assertions.

\subsection{A lower bound from individual prefixes}

We will use a counting argument, as in
\cite[Lemma~3.4]{FLM}, with polynomial losses.
On a compact part of $U$ the map is Lipschitz.
The input cylinder of length $k$ lies in a translate
of an ellipsoid with axes $O(\sigma_j(G_k))$. If
the image of the part of this cylinder meets at most
$A$ cells of a fixed grid of diameter less than $h$,
the probability within that part of sampling a cell
of $\nu$-mass below $P_{\omega|k}/(A T^4)$ is at most
$P_{\omega|k}/T^4$, in unnormalized address probability.
Summing over prefixes and $0\le k\le B T$ is summable
in integer $T$ for every fixed $B$.

At criticality put
\[
   l(T)=\min\{k:L_p(k)\ge T\},\qquad
   u(T)=\max\{k:L_q(k)\le T\}.
\]
The log lengths $L_j(k)$ increase with deterministic
positive lower and upper step bounds by the extremal
singular values of the letters. Eventually
$l(T)\le u(T)$ almost surely. For $l(T)\le k\le u(T)$
the cylinder meets at most $C\Pi_q(k)h^{-q}$ cells
after observation, by covering before projection with
balls of radius $h$ and using Lipschitz continuity.
When $r=q$ this same bound holds for all $0\le k\le u(T)$.
First cover the ellipsoid at radius $\sigma_q$,
at cost $O(\Pi_q/\sigma_q^q)$. Then cover the image
of each part in $\R^q$ at cost $O((\sigma_q/h)^q)$.
All constants in this argument may depend on the compact
part, the parameter and $f$.

\subsection{The window}

Let $a(T)=l(T)$ for $r>q$ and $a(T)=0$ for $r=q$.
At criticality we have proved the lower bound in
\begin{equation}\label{rec:eq:discrete}
   Q_\nu(f(X),T)=\max_{a(T)\le k\le u(T)}S_k+O(\log T).
\end{equation}
For the upper bound truncate \eqref{rec:eq:potential} at
$k=B T$ with $B$ so large that the remaining terms are
$O(e^{-(q+1)T})$, using $\max_j w_j<1$. For $r>q$
the log of the $k$th summand after multiplication
by $e^{qT}$ is bounded above by
\[
          S_k-(T-L_p(k))_+-(L_q(k)-T)_+ .
\]
Use $j=q+1,q,q-1$ respectively on the three ranges.
For $r=q$ omit the first penalty. Outside the window
the penalty grows at least linearly in the distance
to the nearest endpoint up to a constant. By
\eqref{rec:eq:osc}, $S_k$ can increase from the endpoint
by at most $O(\sqrt{j\log T}+\log T)$ at distance $j$.
Thus the extra gain is at most $O(\log T)$. The number
of terms is $O(T)$, and the in-window maximum is
$o(T)$ in absolute value. This proves \eqref{rec:eq:discrete}.
Pass to real $T$ by monotonicity of ball mass and bounded
changes of the endpoints and of one-step costs.

\begin{proof}[Proof of Theorem~\ref{rec:th:noncritical}]
For $r>D$ put $l=l(T)=\min\{k:L_p(k)\ge T\}$,
also if $q=0$. In place of the in-window maximum we
have
\[
         \log\nu(B(f(X),e^{-T}))+DT=S^\delta_l+O(\log T).
\]
Indeed for $k<l$ take $j=p$ in \eqref{rec:eq:potential}
and for $k\ge l$ take $j=q$. After multiplying by $e^{DT}$
the log costs are
\[
  S^\delta_k-(1-\delta)(T-L_p(k)),\qquad
  S^\delta_k-\delta(L_p(k)-T)
\]
respectively. The penalties grow linearly away from
$l$ up to bounded errors on both sides. As above
\eqref{rec:eq:osc} shows that the gain over the value
at $l$ is $O(\log T)$. For the opposite bound cover
the prefix at $l$ by $O(\Pi_q(l)h^{-q})$ balls before
observation. Indeed its $p$th axis is at most $h$,
and its $q$th if present eventually exceeds $h$.
Use the preceding count. Now replace $l$ by $T/c_p$
as in the next paragraph and use \eqref{rec:eq:asip}.
The coefficients on log singular values are nonconstant
since $d\ge2$ and $0<\delta<1$, so
Lemma~\ref{rec:lem:positive} applies. In particular the
identity map gives exact dimension $D$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{rec:th:mass}]
By \eqref{rec:eq:osc} the endpoints in \eqref{rec:eq:discrete}
are within $O(\sqrt{T\log T})$ of the endpoints in
\eqref{rec:eq:window}. A second use of \eqref{rec:eq:osc}
bounds the change of the maximum by $O(T^{1/4}(\log T)^{3/4}
+\log T)$, allowing rounding. Use \eqref{rec:eq:asip}
for $S_k$. The oscillation of Brownian motion within
unit intervals up to $BT$ is $O(\sqrt{\log T})$ almost
surely by reflection and a union bound. This proves
\eqref{rec:eq:window}.

Without restriction the Brownian maximum divided by
$\sqrt T$ has the stated distribution by scaling,
independent increments and reflection. To justify
conditioning on a fixed positive-probability address
event, first condition on a word of fixed length $m$.
Replacing $S_k$ for $k\ge m$ by the analogous imbalance
on letters $m+1,\ldots,k$ changes it by $O_m(1)$,
by the extremal singular values of the omitted prefix.
Use the deterministic window endpoints as above.
The suffix has its original distribution and the change
of endpoints by $m$ costs $O_m(1)$. Terms with $k<m$
when the left endpoint is zero cost at most $O_m(1)$
as well. This proves the assertion for cylinders.
Approximate any fixed event in probability by finite
unions of cylinders and test against bounded continuous
functions. For a restriction of $\mu$ take its preimage,
using differentiation to compare the ball masses.
\end{proof}

\section{High values near a future maximum}\label{rec:sec:bm}

The factor distinguishing \eqref{rec:eq:I} from \eqref{rec:eq:J}
can already be seen for Brownian motion. Take a finite
Brownian vector $(U,V,D_1,\ldots,D_h)$ with each component
standard. Arbitrary constant correlations are allowed,
including perfect correlation. The auxiliary components
will separate terms of the same average size.
For a profile $z$ put $f_z(t)=\sqrt t\,z(t)$.

\begin{lem}\label{rec:lem:bm}
Fix $A>3$, $b>1$, $M>0$, $K>0$ and $\varepsilon>0$.
The following assertions hold almost surely.
\begin{enumerate}[label=(\roman*)]
\item If $\cI_1(z)<\infty$, eventually
$U(t)<f_z(t)-t^{0.495}$.
\item If $\cJ_1(z)<\infty$, eventually every $t$ with
$U(t)\ge f_z(t)-t^{0.495}$ satisfies
\begin{equation}\label{rec:eq:notrecord}
 \sup_{t\le y\le bt}(V(y)-V(t))>
              M\big((U(t)-f_z(t))_++t^{0.495}\big).
\end{equation}
\item If $\cJ_1(z)=\infty$, there is a fixed
$\rho>0$ such that for infinitely many $N=e^n$,
$n\in\N$, there is an integer $m\in[N,2N]$ with
$l=\lfloor\rho N/(1+z(3N))^2\rfloor$ satisfying
\begin{align}
 U(t)&\ge f_z(t)+K\sqrt l,\qquad
       |D_j(t)|\ge K\sqrt l &&(m\le t\le m+l,\ 1\le j\le h),
                                                    \label{rec:eq:high}\\
 V(t)-V(m)&\le \varepsilon\sqrt l
                               &&(m\le t\le m+l),   \label{rec:eq:rise}\\
 V(t)-V(m)&\le-\sqrt l          &&(m+l\le t\le AN).
                                                    \label{rec:eq:fall}
\end{align}
In \eqref{rec:eq:high} the requirement on $U$ always applies,
even if $h=0$.
\item If $\cI_1(z)=\infty$, the same conclusion holds
with only \eqref{rec:eq:high} required.
\end{enumerate}
\end{lem}

The usual upper-function test concerns (i) and the
exceedance in (iv). Compare the classical
Erd\H{o}s--Feller--Kolmogorov--Petrowsky criterion,
for instance \cite{SMT}. The extra condition in (ii)
looks ahead for a time proportional to the current time.
Even the permitted overshoot there is important when
testing a negative maximum.

\begin{proof}
Write $\bar\Phi$ for the upper tail of a standard
normal. We use
\[
       \bar\Phi(z)\asymp e^{-z^2/2}/(1+z),\quad z\ge0 .
\]
By integral comparison the tests are equivalent to
summability of the corresponding integrands without
$\dd t/t$ sampled at $t=c e^n$ for any fixed $c>0$.
Indeed the relevant functions are eventually monotone
when $z$ tends to infinity, and bounded profiles give
divergence.

\smallskip\noindent\hl{An upper estimate.}
On $[N,eN]$ put $z_0=z(N)$, $Q=1+z_0$,
$w=\sqrt N/Q$ and $p_0=\bar\Phi(z_0)$.
Divide this interval into $O_b(Q^2)$ subintervals
of length at most $c_b w^2$ with $c_b>0$ so small
that for $t$ in any one of them, the part from its
right endpoint to $bt$ has length at least $c_bN$.
On a subinterval $[a,a']$ put
\[
   G=U(a)/\sqrt a,\qquad
   R=w^{-1}\sup_{a\le s\le a'}
            (|U(s)-U(a)|+|V(s)-V(a)|).
\]
Then $G$ is standard normal and independent of $R$,
which has a uniform Gaussian tail by reflection.
An exceedance in (i) on this interval requires
\[
                     G\ge z_0-(1+R)/Q ,
\]
since $t^{0.495}=o(w)$. If \eqref{rec:eq:notrecord}
also fails there, the increase of $V$ above $V(a')$
over the next $c_bN$ time units is at most
\[
            C_M w\big(1+R+Q(G-z_0)_+\big)
\]
at every time in that interval. This follows by
subtracting $V(a')$ and using $f_z(t)\ge\sqrt a\,z_0$.
Conditional on the path through $a'$, the probability
of the last requirement is at most
$C_{M,b}(1+R+Q(G-z_0)_+)/Q$ by reflection.

The two elementary estimates
\[
 \Pa\{G\ge z_0-y/Q\}\le C e^{2y}p_0\quad(y\ge0),
 \qquad Q\E(G-z_0)_+\le C p_0
\]
follow from the normal tail bound, splitting at
$y=Qz_0/2$ in the first. Here probabilities refer
to the Brownian coupling space. Integrating first
in $G$ shows that a subinterval costs $O(p_0)$ for
(i) and $O(p_0/Q)$ for (ii). Summation over intervals
then over $n$ proves both assertions.

\smallskip\noindent\hl{Events of the required size.}
For the lower bounds now put $z_0=z(3N)$ and again
$Q=1+z_0$, $p_0=\bar\Phi(z_0)$.
Choose $\rho>0$ small, to be fixed independently of $n$.
Use starting times $\lceil N\rceil+2jl$ in $[N,2N]$
with $j\ge0$. Their number is comparable to $Q^2$.
At a start $m$ require
\[
     z_0+1/Q\le U(m)/\sqrt m\le z_0+2/Q,\qquad
     |D_j(m)|\ge c\sqrt m\quad(1\le j\le h).
\]
The probability is at least $c'p_0$ for sufficiently
small fixed $c>0$. The first interval alone has this
probability order. Given the first value, every auxiliary
coordinate divided by $\sqrt m$ with positive conditional
variance has bounded density. One with zero conditional
variance has modulus at least one. Use a union bound
with $c$ small.

Over the next $l$ time units require the increments
in all coordinates to be bounded by $4\sqrt l$ in
absolute value, and $V(m+sl)-V(m)$ to lie within
$\min(1/2,\varepsilon)\sqrt l$ of $-3s\sqrt l$
for $0\le s\le1$. After rescaling this event has
fixed positive probability. For example represent
the vector as a linear image of independent Brownian
motions, each row a unit vector. Follow the linear
path in the direction of the negative row for $V$
with speed three, in a sufficiently narrow tube.
The tube has positive probability by the Gaussian
increments and independent bridges on a fine partition.
For (iv) the same short event can be used.
As
\[
  (\sqrt{m+l}-\sqrt m)z_0\le l z_0/\sqrt N
                              \le\sqrt\rho\,\sqrt l ,
\]
choosing $\rho$ sufficiently small gives \eqref{rec:eq:high}
and \eqref{rec:eq:rise}. In (iii) additionally require
$V$ to rise by at most $\sqrt l$ from its value at
$m+l$ until $AN$. This independent future condition
gives \eqref{rec:eq:fall} and costs a factor comparable to
$1/Q$ by reflection.

\smallskip\noindent\hl{Two starting times and recurrence.}
For two starts $j$ slots apart the correlation $u$ of
the two standardized $U$ values satisfies
$1-u\ge c_\rho j/Q^2$. For both values to exceed
$z_0$, their normalized sum must exceed
$z_0\sqrt{2/(1+u)}$. Thus their joint exceedance
probability is at most $C_\rho p_0 e^{-c'_\rho j}$.
Here $z_0^2/Q^2$ is bounded below for $z_0\ge1$,
and otherwise the number of slots is bounded.
In (iii) retain just the additional survival requirement
starting at the \emph{end of the later short interval}.
It is independent of both starting values, giving
the further factor $O(1/Q)$. This proves that the
second moment of the number of successful starts is
at most a constant times its mean. By Cauchy--Schwarz,
the chance of at least one success is bounded below by
\[
        c'' Q p_0\quad\text{in (iii)},\qquad
        c'' Q^2 p_0\quad\text{in (iv)}.
\]

For completeness, these probabilities can be summed
despite dependence. Write the independent Brownian
coordinates underlying the vector as $W$ and use
$e^{-t/2}W(e^t)$ in logarithmic time. The event for
block $n$ depends only on this stationary Gaussian
Markov process over $[n,n+\log A]$. For two blocks
separated by a gap $g\ge1$ the covariance of their
indicators is bounded by $C e^{-g/2}$ times the product
of the square roots of their probabilities.
Indeed condition past and future on the two gap
endpoints. In dimension $a$ their joint density
relative to the product of their laws, minus one,
has squared $L^2$ norm $(1-e^{-g})^{-a}-1$ by Gaussian
integration. Use Cauchy--Schwarz. For the bounded
number of neighbouring blocks apply Cauchy--Schwarz
directly. Hence the variance of the sum of block
indicators is bounded by a constant times the sum of
their probabilities. In the divergent cases the latter
sum tends to infinity. Chebyshev's inequality on a
subsequence with means at least $j^2$ proves infinite
recurrence.
\end{proof}

\section{From the window to gauges}\label{rec:sec:gaugeproof}

We prove Theorem~\ref{rec:th:gauges} and its noncritical
counterpart. If $a>0$ and $\chi(t)=\psi(at)/s$, then
$\cI_1(\chi)=\infty$ is equivalent to
$\cI_s(\psi)=\infty$ by a change of variable.
The same holds for $\cJ$.

\subsection{The upper and lower densities}

For the upper envelope of \eqref{rec:eq:window}, use
$u=T/c_q$, $s=\sigma/\sqrt{c_q}$,
$z(u)=\psi(c_qu)/s$. The threshold is
$\sqrt T\,\psi(T)=\sigma f_z(u)$.
In the divergent case of \eqref{rec:eq:I},
Lemma~\ref{rec:lem:bm}(iv) gives an overshoot at the right
endpoint infinitely often by more than $u^{0.49}$.
In the convergent case (i) bounds the whole window
strictly below threshold by a constant times $u^{0.495}$
for all large $u$. Indeed for $t\ge u/2$ use
$f_z(t)\le f_z(u)$, and the portion $t\le u/2$ has
$f_z(t)\le f_z(u)/\sqrt2$, with bounded initial values
treated separately. The profile tends to infinity here.
It follows that $\limsup_{h\downarrow0}\nu(B(y,h))/g_+(h)$
is infinite or zero, respectively, almost everywhere.

For the lower envelope when $r>q$, take instead
$t=T/c_p$, $b=c_p/c_q$, $s=\sigma/\sqrt{c_p}$
and $z(t)=\psi(c_pt)/s$. Write $V=W$, $U=-W$.
If the maximum over $[t,bt]$ is at most
$-f_z(t)+t^{0.495}$, then
\[
  U(t)\ge f_z(t)-t^{0.495},\qquad
  \sup_{[t,bt]}(V-V(t))\le (U(t)-f_z(t))_++t^{0.495}.
\]
In the convergent case of \eqref{rec:eq:J} this is
eventually excluded by Lemma~\ref{rec:lem:bm}(ii).
In the divergent case use (iii) with $A>2b+3$ and
$K=2$, $\varepsilon=1/2$. At $t=m$ in that lemma the whole interval
$[t,bt]$ is below $-f_z(t)-\sqrt l$. Here
$\sqrt l\gtrsim\sqrt t/(1+\log t)$, which dominates
the approximation error. Thus the lower density with
gauge $g_-$ is infinite in the convergent case and zero
in the divergent case. In the noncritical case there
is just one Brownian time. Use (i) and (iv) for that
time, once with each sign and with $s=\sigma_\delta/\sqrt{c_p}$.

\subsection{The case of a fixed left endpoint}

For $r=q$ the lower envelope is that of the one-sided
maximum $M(t)=\sup_{0\le y\le t} W(y)$. We recall
the argument for Hirsch's test \cite{Hirsch}.
For the functions in Theorem~\ref{rec:th:gauges}(iii),
the lower limit of $M(t)\phi(t)/\sqrt t$ is zero if
$\int^\infty \dd t/(t\phi(t))=\infty$ and infinite
otherwise. For convergence use reflection at the
dyadic times $t_j=2^j$ and monotonicity between them.
For divergence put
$E_j=\{M(t_j)\le c\sqrt{t_j}/\phi(t_j)\}$ with $c>0$.
Then $p_j=\PP(E_j)\asymp_c 1/\phi(t_j)$ and
\[
       \E[|W(t_j)|\ind_{E_j}]\le C_c\sqrt{t_j}\,p_j .
\]
Indeed for $a=c/\phi(t_j)$ the density of the normalized
endpoint on this event is
$\varphi(x)-\varphi(2a-x)$ for $x<a$, zero otherwise,
where $\varphi$ is the standard Gaussian density.
Integrating against $|x|$ gives $O_c(a)$ by differencing.
By independent increments and reflection the probability
of $E_i\cap E_j$, $j>i$, is at most
$C_c(p_i p_j+2^{-(j-i)/2}p_i)$. The second moment
inequality now gives positive probability of infinitely
many $E_j$. A lower limit at most $c$ is a tail event,
since altering an initial piece of the increments
adds only a bounded error to $M(t)$ and
$\sqrt t/\phi(t)\to\infty$. Apply the zero-one law
and let $c$ decrease to zero. Replacing $\phi(t)$ by
$\phi(c_qt)$ does not change the test. This proves
the corresponding lower density statements, since
the error in \eqref{rec:eq:window} is negligible on this scale.

\subsection{Passage to measures}

We include the density implications to distinguish
statements about a full carrier from ones about every
positive-mass subset. All gauges here satisfy
$g(2h)\le Cg(h)$ for small $h$, by the derivative
bounds. An infinite upper density on a full set
gives a full set of zero Hausdorff measure. For each
large $M$ use arbitrarily small balls with
$\nu(B)>Mg(\operatorname{rad}B)$, extract disjoint
balls with fivefold dilates covering, and use doubling.
An upper density zero gives infinite Hausdorff measure
on every positive-mass set, by restricting to a positive
part with a uniform bound $\nu(B)\le\eps g(\operatorname{rad}B)$
at all sufficiently small radii and letting $\eps$ decrease
to zero. One may retain at least half the initial mass
at each step.

For a zero lower density use arbitrarily small balls
with $\nu(B)<\eps g(\operatorname{rad}B)$ at centres
in a positive-mass set. Disjoint such balls capture a
fixed positive fraction of the mass by the Besicovitch
covering theorem. One can first pass to a bounded part
and slightly reduce radii to have null boundary, with
at most a constant change of the inequality. This gives
infinite packing premeasure. For the regularization, the
same argument works with positive outer mass on the
full set of good centres, so no countable cover of a
positive-mass set can have finite summed premeasure.

Finally suppose the lower density is infinite.
For fixed $M$ cover a full set by increasing Borel
sets of centres with $\nu(B)\ge Mg(\operatorname{rad}B)$
at all radii below $1/n$, taking their union over $n$.
The packing premeasures of these sets are bounded by
$C\nu(\R^r)/M$ using disjoint balls. Packing measure
is a Borel measure, so the same bound holds for their
union. Intersect these full sets over $M\to\infty$.
This gives a full carrier of zero packing measure and
finishes the proof.

\division{geometry}{Secants and tangent planes}{Secants and approximate tangent planes}
To construct smooth pieces we delete pairs that do not
fit the prospective tangent field. For the reverse bound we
count close projected pairs with an independent geometric
condition.

\section{Deleting close pairs}\label{rec:sec:deletion}

From now on the observations in the plane problem
may depend on the translations. Let $\pi_j$ retain
the first $j$ fixed Euclidean coordinates.
Put
\[
    S^j_k=\log P_{\omega|k}-\log\Pi_j(k),\qquad S^q_k=S_k .
\]
The superscript $j$ here is an integer, not the fractional
dimension in Theorem~\ref{rec:th:noncritical}.
We first show how to obtain separation on a large
compact part without a separation assumption on the
iterated function system.

\begin{lem}\label{rec:lem:remove}
For typical translations, on a compact subset of $\Sigma$
of probability arbitrarily close to one, $\pi_p X$
is injective. For two different retained addresses
with first difference at $k+1$, write $x,y$ for their
positions. Uniformly on this compact part for large $k$,
\begin{equation}\label{rec:eq:separate}
       |\pi_p(x-y)|\ge
                 \sigma_p(G_k)\exp(-C k^{1/4}).
\end{equation}
In the critical case fix $1<b<c_p/c_q$. One can
also require that for large $k$ and all integers
$k<n\le bk$,
\begin{equation}\label{rec:eq:delete}
 S_n-S_k> k^{0.49}
       \quad\Longrightarrow\quad
                 |\pi_q(x-y)|>\sigma_q(G_n).
\end{equation}
The right sides and the test in \eqref{rec:eq:delete}
can use either address, consistently.
\end{lem}

\begin{proof}
Use $j=p$ or $j=q\ge1$. Write $V_j(k)$ for the volume
of $\pi_jG_k$. Almost surely $\inf_k V_j(k)/\Pi_j(k)>0$.
Indeed the pairing of the first $j$ left axes with
the coordinate plane tends in modulus to a nonzero
number by \eqref{rec:eq:power}, and all early volumes
are positive. For $j=d$ the ratio is one.

Fix $0\le k<n$ and a word $u$ of length $n$,
and set $v=u|k$. Suppose $V_j(k)\ge\Pi_j(k)/D_0$
on $[u]$. Consider an address outside $[u]$ first
differing from $u$ at $k+1$. The parameter probability
that its $\pi_j$-image is within $\sigma_j(G_u)$
of \emph{any} $\pi_j$-image of $[u]$ is at most
\[
                      C D_0\Pi_j(u)/\Pi_j(v).
\]
Indeed use a fixed continuation of $u$ as centre.
The difference from this centre of any continuation
lies in $G_u$ times a fixed ball. The projected
ellipsoid enlarged by $\sigma_j(G_u)$ has $j$-volume
$O(\Pi_j(u))$ since each projected axis is at most
the corresponding original axis. The set in which
the projected difference must lie is now independent
of the translations. Lemma~\ref{rec:lem:trans} gives the
claimed bound. Terms such as $\Pi_j(u)$ refer to
the product along the word.

Delete the \emph{other} address when this occurs.
Integrating over those addresses multiplies the bound
by at most $P_v$. Thus, summed over any list of such
words of length $n$, the expected deletion cost is at most
\begin{equation}\label{rec:eq:deletion}
       C D_0\sum_{u\text{ on list}}
             P_u\exp\{S^j_k(u)-S^j_n(u)\}.
\end{equation}
All sets can be taken measurable. The continuation
space is compact and the minimum distance is continuous
for fixed finite prefixes.

First take $j=p$ and $n=k+\lfloor k^{1/4}\rfloor$.
Since $C_p-H>0$, almost every first address eventually
has $S^p_n-S^p_k\ge c k^{1/4}$ for a fixed $c>0$
by \eqref{rec:eq:osc}. For words meeting this bound,
\eqref{rec:eq:deletion} is summable over $k$. For $j=q$
at criticality take all $k<n\le bk$ and the test in
\eqref{rec:eq:delete}. The sum is again finite. Fubini
and Borel--Cantelli, for all positive integer $D_0$,
give the assertions for retained pairs at sufficiently
late first differences, since
$\sigma_p(G_n)\ge\sigma_p(G_k)\lambda_-^{n-k}$
with $\lambda_-=\min_j\sigma_d(A_j)>0$.

For injectivity also fix each $k$ and let $n$ tend
to infinity with $j=p$. Use the list
$S^p_n-S^p_k\ge c(n-k)$ for a smaller $c>0$.
This holds eventually on typical first addresses.
The other address could not have the same projection
without being deleted infinitely often. For a typical
parameter retain a common full-probability set on which
these eventual statements hold, then bound the starting
indices in the first two arguments and $D_0$ uniformly,
losing arbitrarily little probability. Take a compact
subset by regularity. This proves the lemma.
\end{proof}

\begin{lem}\label{rec:lem:secants}
On compact sets of addresses of arbitrarily large
probability the secants of their positions at $x$
approach $F_p(\omega)$, uniformly as the secant length
tends to zero. Furthermore for all $i<d$ and retained
pairs as above,
\begin{align}
    \dist(y-x,F_i(\omega))&\le k^B\sigma_{i+1}(G_k),
                                                     \label{rec:eq:normal}\\
    \dist(F_i(\omega),F_i(\tau'))&\le k^B R_i(k)
                                                     \label{rec:eq:angles}
\end{align}
for all sufficiently large $k$, with $\tau'$ the address
of $y$. Use the operator norm distance of orthogonal
projections for planes.
\end{lem}
\begin{proof}
In the left singular frame the tail difference has
the form $\Sigma_k z'$ with bounded $z'$. Compare the
bottom coordinates with the graph \eqref{rec:eq:tiny}
applied to the top coordinates. Each row $b>i$ of
the difference costs at most a polynomial times
$\sigma_b(G_k)$. This proves \eqref{rec:eq:normal}.
The graph estimate on both addresses gives
\eqref{rec:eq:angles}. Use \eqref{rec:eq:normal} for $i=p$
and \eqref{rec:eq:separate}, since $R_p(k)$ decays
exponentially. For $p=d$ the secant assertion is
automatic. All eventual bounds can be uniform on
the retained set by taking a further compact part.
By injectivity and compactness, small enough distances
force arbitrarily late first differences.
\end{proof}

\subsection{A future maximum and a modulus}

\begin{prop}\label{rec:prop:good}
If $\mathcal T_i(\psi)<\infty$, then on a compact
part of probability greater than $1-\eps$ we have,
uniformly as $h=|x-y|\downarrow0$,
\begin{equation}\label{rec:eq:whitney}
 \begin{split}
 \dist(F_i(\omega),F_i(\tau'))&=o(\Omega_{\alpha_i,\psi}(h)),\\
 \dist(y-x,F_i(\omega))&=o(h\,\Omega_{\alpha_i,\psi}(h))
                                             \quad(i\ge p).
 \end{split}
\end{equation}
\end{prop}
\begin{proof}
Use the approximation \eqref{rec:eq:asip} and set
$z(t)=\psi(c_pt)/s_i$. The Brownian coordinate for
$Z_i(k)$ is $s_i\sqrt{c_p}\,U(k)$. In the noncritical
case Lemma~\ref{rec:lem:bm}(i) gives eventually
\begin{equation}\label{rec:eq:slack}
      \log R_i(k)\le
         \log\Omega_{\alpha_i,\psi}(\sigma_p(G_k))-k^{0.49}.
\end{equation}
Here and in the critical case the logarithm of the
modulus uses $L_p(k)$ instead of $c_pk$. This costs
$O((\log k)^{3/2})$ in the term $\sqrt t\,\psi(t)$
by \eqref{rec:eq:osc} and the profile derivative bound.
At criticality use also the Brownian coordinate
$\sigma V(k)$ for $S_k$. Apply Lemma~\ref{rec:lem:bm}(ii)
with $1<b'<b<c_p/c_q$ and $M=1$. Eventually at every
integer $k$ either \eqref{rec:eq:slack} holds or there is
an $n$ as in \eqref{rec:eq:delete}. Indeed the Brownian
increase on $[k,b'k]$ in the second case exceeds
$k^{0.495}$, absorbing rounding and the approximation
errors.

In the first alternative, \eqref{rec:eq:separate} permits
replacing $\sigma_p(G_k)$ in the modulus by $h$
at cost at most $\exp(O(k^{1/4}))$. The same is true
of the extra factor $\sigma_i(G_k)$ for $i\ge p$,
since it is at most $\sigma_p(G_k)$. Use
$\sigma_{i+1}=R_i\sigma_i$ in \eqref{rec:eq:normal}.
The slack absorbs all these costs. In the second
alternative $h\ge\exp(-b c_q k+o(k))$ by
\eqref{rec:eq:delete}, whereas $R_i(k)=\exp(-\alpha_i c_p k+o(k))$.
This leaves an exponential margin since $bc_q<c_p$.
The same argument applies to the extra factor.
Uniformize the bounds on a compact part, including
the rates of convergence of the exponents, to obtain
\eqref{rec:eq:whitney}.
\end{proof}

\section{From secants to smooth graphs}\label{rec:sec:graph}

We give the extension argument to include integer
orders and the slowly varying correction to the
H\"older modulus.

\begin{lem}\label{rec:lem:ext}
Let $A$ be compact in a Euclidean space. At $x\in A$
specify a polynomial $P_x$ of degree at most $m$,
with bounded coefficients. Suppose for all $x,y\in A$
at small positive distance $h$ and $0\le j\le m$,
\begin{equation}\label{rec:eq:jets}
       |D^j(P_x-P_y)(y)|\le C h^{m-j}\omega(h),
           \qquad \omega(h)=\Omega_{\theta,\psi}(h),
                         \quad 0<\theta\le1 .
\end{equation}
There is a global $\cC(m+\theta,\psi)$ function
with these jets on $A$.
\end{lem}
\begin{proof}
Use the Whitney construction. Off $A$ take maximal
dyadic cubes $Q$ with $4\diam Q\le\dist(Q,A)$.
Small fixed dilations cover the complement with
bounded overlap, since their diameters are comparable
to distance to $A$ by maximality and intersecting
dilates have comparable sides. Use rescaled smooth
cutoffs, one on each cube and supported in its dilate,
normalized by their sum to obtain a smooth partition
$\chi_Q$. Derivatives of order $j$ have bounds
$C_j(\diam Q)^{-j}$. Choose $x_Q\in A$ nearest to $Q$.
Set $g=\sum_Q\chi_Q P_{x_Q}$ off $A$, with
$g(x)=P_x(x)$ on $A$.

At distance $h$ from $A$ take any nearest point $a$.
Each contributing $x_Q$ is at distance $O(h)$ from
$a$. Expanding the polynomial differences from $x_Q$
using \eqref{rec:eq:jets}, and differentiating the partition,
gives
\[
               |D^j(g-P_a)|\le C' h^{m-j}\omega(h)
                              \qquad(0\le j\le m+1)
\]
at that point. The derivative of order $m+1$ on
the polynomial factors vanishes. For $j\le m$ the
estimate with any $a\in A$ and $h$ the distance to
that $a$ follows by comparison with a nearest point.
This implies inductively differentiability on $A$
through order $m$ with the prescribed jets. For two
points at distance $t$ with at least one within $2t$
of $A$, compare both to the same jet for the last
derivative, which is constant on the polynomial.
Otherwise integrate the derivative of order $m+1$
along the segment and use that $\omega(h)/h$
is nonincreasing. These give the desired modulus.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rec:th:field}(ii)]
Use Proposition~\ref{rec:prop:good}. By \eqref{rec:eq:power}
restrict further at arbitrarily small cost so that
the planes $F_i$ are graphs in the first $i$ coordinates
with uniformly bounded matrices $J(x)$. They are
well defined on the compact set of retained positions
by Lemma~\ref{rec:lem:remove}. The first estimate of
\eqref{rec:eq:whitney} gives \eqref{rec:eq:jets} for the
constant jets $P_x=J(x)$, with
$m+\theta=\alpha_i$. Pass back from the extended
matrix to its graph plane everywhere.
\end{proof}

\begin{prop}\label{rec:prop:tangentgraph}
If $p\le i<d$ and $\mathcal T_i(\psi)<\infty$,
a graph of class $\cC(1+\alpha_i,\psi)$ over the first
$i$ coordinates contains a compact set of mass
greater than $1-\eps$ and has tangent $F_i$ there
at the retained samples.
\end{prop}
\begin{proof}
In the preceding argument write $x=(u,v)$ with
$u=\pi_i x$. This projection is injective by
Lemma~\ref{rec:lem:remove}. It is bi-Lipschitz on the
compact set. For small distances use the second
estimate of \eqref{rec:eq:whitney} and the bounded
graph matrices, and for the rest use compactness.
Take the affine jets
\[
                     P_u(w)=v+J(x)(w-u).
\]
Their values and slopes satisfy \eqref{rec:eq:jets} by
\eqref{rec:eq:whitney}, with differentiability order
increased by one. All the higher jets are zero.
Apply Lemma~\ref{rec:lem:ext}.
\end{proof}

\begin{prop}\label{rec:prop:tangent}
For typical translations $\mu$ gives zero mass to
every Lipschitz image of $\R^q$. At almost every
sample lying on a fixed $C^1$ manifold $M$,
$F_p(\omega)\subset T_X M$.
\end{prop}
\begin{proof}
The first assertion follows from exact dimension when
$D>q$ and from Theorem~\ref{rec:th:gauges}(ii) for the
identity when $D=q$. Use the compact parts of
Lemma~\ref{rec:lem:secants} with probabilities tending
to one. On their intersection with $M$ each limiting
unit secant at $x$ belongs to $F_p(\omega)\cap T_xM$.
If this space has dimension at most $q$, for all
sufficiently short secants their projections onto
some fixed $q$-plane from a countable dense family
have norm at least half the secant length. This
includes isolated points by vacuity. Stratify by
the plane and a reciprocal integer lower bound on
the admissible radius. Split each part into countably
many sets of smaller diameter. On each, the inverse
of the projection is Lipschitz and extends componentwise
to the whole plane. The resulting countable union
has zero mass. When $q=0$ the argument simply gives
a countable set of isolated points. This proves the
second assertion, including $p=d$.
\end{proof}

Thus even at integral dimension a positive-mass
manifold needs at least $p$ dimensions. The regularity
restriction comes next.

\section{A comparison at one pair}\label{rec:sec:pair}

Fix $i<d$, put $\alpha_i=a+\theta$ with $0<\theta\le1$,
and let $P$ be a coordinate projection onto $q$ axes.
If $q=0$, use the empty projection and determinant one.
Write $u_j$ for the actual orthonormal flag columns
at a first address $\omega$, with $x=X(\omega)$.
Assume $P|_{F_q}$ is invertible with bounded inverse
and write
\[
          v_j=u_j-(P|_{F_q})^{-1}P u_j,\qquad j>q .
\]
In particular these vectors are fixed for this address,
regardless of the length of the prefix. Suppose a field
$B\in\cC(\alpha_i,\psi)$ has a nonpivot at $i$ and
a pivot at $i+1$ at the sample. Use as $J_0$ the pivots
before $i$ and put
\[
                 J=J_0\cup\{i\},\qquad
                 J'=J_0\cup\{i+1\},\qquad h_0=|J|.
\]
Choose $h_0$ rows on which the minor at $J'$ is nonzero.
Use just these rows in the function
\[
       g_x(z)=\det\big[B(z)u_j\big]_{j\in J}.
\]
Thus $g_x(x)=0$. Keep the adapted columns fixed,
also when taking derivatives of $g_x$.

The following comparison is uniform on parts where
the inverse and local regularity bounds, including
the neighbourhood radius, are uniform, the selected
$J'$ minor is bounded away from zero in modulus, and
each nonzero coefficient in the Taylor polynomial
of degree $a$ at zero of
\begin{equation}\label{rec:eq:taylor}
                 (t_j)_{j>q}\mapsto g_x\Big(x+\sum_{j>q}t_jv_j\Big)
\end{equation}
is bounded away from zero in modulus. For a fixed
field, countably many measurable parts suffice.
All coefficient bounds are at the first address only.
Define the list of scales
\begin{equation}\label{rec:eq:list}
       R_i(k),\qquad M_\beta(k)=\prod_{j>q}\sigma_j(G_k)^{\beta_j}
                   \quad (1\le|\beta|\le a),
\end{equation}
for nonnegative integer multiindices. If $a=0$ the
list has just the first member.

\begin{lem}\label{rec:lem:pair}
Let $N\le k\le3N$ and $h=e^{-C N}$, with
$C>6(1+|\log\lambda_-|)$. Suppose $\omega$ and $\tau'$
first differ at $k+1$. Assume the following.
\begin{enumerate}[label=(\roman*)]
\item All singular gaps of the prefix satisfy
$R_j(k)\le e^{-cN}$ for some fixed $c>0$.
The tail graphs $T_j(k)$ at the first address, and
$T'_i(k)$ at the second, have norm at most $N^B$
for a fixed $B$.
\item There is an integer $L\ge(\log N)^2$, $L=o(N)$,
such that all distinct entries of the indexed list
\eqref{rec:eq:list} have logarithms separated by at least
$4(a+2)L$. Also
\begin{equation}\label{rec:eq:wins}
        \log R_i(k)-\log\Omega_{\alpha_i,\psi}(\sigma_p(G_k))
                                                   \ge4(a+2)L .
\end{equation}
\item At $y=X(\tau')$, the rank of the original field
on the corresponding $i$-plane is less than $h_0$,
and $|P(x-y)|\le h$.
\end{enumerate}
Then for large $N$ at least one of the following
inequalities holds.
\begin{align}
    |\ip{u_j}{y-x}|&\le e^{-L}\sigma_j(G_k)
                                     &&\text{for some }j>q,
                                                        \label{rec:eq:thin1}\\
    |(T_i(k)-T'_i(k))_{i+1,i}|&\le e^{-L}.                \label{rec:eq:thin2}
\end{align}
\end{lem}
\begin{proof}
Suppose neither inequality holds. Write $R=R_i(k)$.
Throughout this argument a polynomial loss means a
fixed power of $N$ with constants uniform on the parts
specified above. The left graphs of the two $i$-planes
differ by
\[
       R\Delta E_{i+1,i}+O(R e^{-cN/2}),\qquad
       \Delta=(T'_i(k)-T_i(k))_{i+1,i} ,
\]
where the matrix unit uses the indicated ambient
row and column. This follows from \eqref{rec:eq:tiny},
since every other ratio has at least one additional
exponential gap. We have $e^{-L}<|\Delta|\le2N^B$.

For each column $u_j$, $j\in J$, keep its first $i$
coordinates in the left singular frame and replace
the bottom coordinates by the graph of the second
plane applied to the retained coordinates. The changed
vectors belong to that plane. The adapted columns
differ from the signed left singular columns by
$O(e^{-cN/2})$ by (i) and \eqref{rec:eq:tiny} for
all the first-address planes. Thus the change in
$u_i$ is $\pm R\Delta$ times the $(i+1)$st left
axis, up to $O(R e^{-cN/3})$. In all other selected
columns the change is $O(R e^{-cN/3})$.

On the other hand, by \eqref{rec:eq:individual}, whose
proof uses just (i) here, we have
\[
   t_j=\ip{u_j}{y-x},\quad
   e^{-L}\sigma_j(G_k)<|t_j|\le N^{B'}\sigma_j(G_k)
                     \quad(j>q),\qquad
   y-x=\sum_{j>q}t_j v_j+O(h).
\]
The last identity uses the bound on $P(x-y)$. In
particular $|x-y|\le N^{B''}\sigma_p(G_k)$. The
exchanged minor at $y$ using the $(i+1)$st left
axis consequently stays bounded away from zero.
The determinant after the column changes vanishes
by (iii). Multilinearity gives
\begin{equation}\label{rec:eq:sandwich}
               c_* R e^{-L}\le |g_x(y)|\le C_* R N^B
\end{equation}
with fixed positive constants.

Taylor expansion in \eqref{rec:eq:taylor} gives the sum
of its nonzero terms at $(t_j)$ with error
$o(R e^{-2L})$. Indeed enlarging $\sigma_p$ by
a polynomial costs only a polynomial in the modulus,
absorbed by \eqref{rec:eq:wins}. If $a\ge1$ the omitted
displacement $O(h)$ costs $O(h)$, negligible by the
choice of $C$. For $a=0$ use the modulus on the
whole displacement. Every nonzero Taylor term is
within $aL+O(\log N)$ in log modulus of its scale
$M_\beta$. The separation in (ii) implies that if
any such terms occur, the one with largest scale
dominates the sum of the others in modulus by a factor
tending to infinity. If this largest scale exceeds
$R$, the sum violates the upper bound in
\eqref{rec:eq:sandwich}. Otherwise the sum violates its
lower bound, also when it is empty. This is the
required contradiction.
\end{proof}

The comparison uses the fixed coordinates in
\eqref{rec:eq:taylor} to prevent the coefficients from
drifting with $k$. The second thin condition uses
only one entry even when the ranks before $i$ have
many gaps. Neither thin condition involves the
unknown field or the translations except for the
point difference in \eqref{rec:eq:thin1}.

\section{Counting close projections uniformly}\label{rec:sec:count}

We give the upper estimates \emph{before} any exceptional
set or field has been selected. The lower estimate is
elementary and can be applied to the selected set.

Use $N$ from the positive integers or from $e^{\N}$,
$h=e^{-CN}$ with $C$ as in Lemma~\ref{rec:lem:pair}, and
a fixed $A>3$ so large that
\begin{equation}\label{rec:eq:last}
    (\max_j w_j)^{\lfloor AN\rfloor}
            \le e^{-N} h^q (\min_j w_j)^{2N}
\end{equation}
for large $N$. We may and do fix $C,A$ now.
All projections $P$ onto $q$ coordinate axes are
allowed. For one first address $\omega$ and $N\le k\le AN$
count second addresses whose first difference is
at $k+1$ and whose points satisfy $|P(x-y)|\le h$.
Denote their $\Pa$-mass by $M_k$ and the mass with
the additional union of \eqref{rec:eq:thin1} and
\eqref{rec:eq:thin2} by $M_{k,L}$, treating an undefined
graph as not satisfying \eqref{rec:eq:thin2}.

\begin{lem}\label{rec:lem:count}
Fix an integer $D_0\ge1$. At times where
\begin{align}
 \vol(P G_k)&\ge \Pi_q(k)/D_0,\notag\\
 \vol\left(\begin{bmatrix}P\\u_j^{\mathsf T}\end{bmatrix}
               G_k\right)&\ge \Pi_q(k)\sigma_j(G_k)/D_0
                                  \qquad(j>q),         \label{rec:eq:vol}
\end{align}
we have, for a fixed $\eta>0$ and $1\le L\le N$
integer,
\begin{equation}\label{rec:eq:cost}
    M_k\le N^7 h^q e^{S_k},\qquad
    M_{k,L}\le N^7 h^q e^{S_k-\eta L}.
\end{equation}
More precisely, for typical parameters these inequalities
hold in both of the following senses.
\begin{enumerate}[label=(\roman*)]
\item For almost every $\omega$, for all sufficiently
large $N$ and all the indicated indices satisfying
\eqref{rec:eq:vol}.
\item For any previously specified sequence of prefixes
$u_N$, for all sufficiently large $N$ outside a set of
conditional probability $o(1)$ within $[u_N]$, for all
the indicated indices satisfying \eqref{rec:eq:vol}.
Any fixed countable collection of sequences is allowed.
\end{enumerate}
\end{lem}
\begin{proof}
Hold $\omega$ fixed. By Lemma~\ref{rec:lem:trans} the mean
cost of the projection condition for a second address
is at most $C' D_0 h^q/\Pi_q(k)$. The extra scalar
restriction in \eqref{rec:eq:thin1} brings a factor
$O(e^{-L})$ by \eqref{rec:eq:vol}, since the additional
width is $2 e^{-L}\sigma_j(G_k)$. All the rows are
fixed before the translations.

For \eqref{rec:eq:thin2}, integrate the tail of the second
address, majorizing the first-difference condition by
free continuation after the first $k$ common letters.
This enlargement is made \emph{after} applying the
parameter bound to each first-differing address.
In the right singular frame a graph entry in
\eqref{rec:eq:thin2} is a ratio of two distinct exterior
coordinates up to sign. For a specified value $b'$
of the first entry, closeness by $e^{-L}$ forces
the absolute value of a unit linear functional on the
unit exterior representative to be at most $e^{-L}$.
Indeed subtract $b'$ times the denominator from the
numerator, and divide by $\sqrt{1+(b')^2}$.
By \eqref{rec:eq:power} the cost is $O(e^{-\eta L})$
for some $0<\eta\le1$. The common letters cost
$P_{\omega|k}$. This proves the mean bounds in
\eqref{rec:eq:cost} with $N^7$ replaced by a constant.

By Markov's inequality and a union bound the parameter
probability of failure for each $\omega$ is $O(N^{-5})$.
Integrate either in the original law or in the specified
conditional laws, which are independent of the parameters.
In the second case apply Markov again with threshold
$N^{-1}$ on the conditional probability. The exceptional
probabilities are summable. Take the countable intersection
over $D_0$ and the choices indicated in the statement.
\end{proof}

For almost every address \eqref{rec:eq:vol} holds for
all large $k$ with some $D_0$. For the second line,
evaluate the determinant on the first $q$ right
singular axes together with axis $j$. After division
by the displayed singular value product the determinant
tends in modulus to the absolute determinant of
$P|_{F_q}$, which is positive. This reasoning also
applies quantitatively when the first-address tail
bounds and the gaps give exponentially accurate left
axes and $P|_{F_q}$ has uniformly bounded inverse.

\subsection{The lower bound on a chosen part}

Let $E$ be any measurable set of addresses, possibly
chosen after the translations. For $m\in[N,2N]$
and $\omega\in E$ let $M^E_m$ be the mass of addresses
in $E$ with the same first $m$ letters as $\omega$
and $|P(x-y)|\le h$. Then
\begin{equation}\label{rec:eq:low}
              M^E_m\ge N^{-4}h^q e^{S_m}
\end{equation}
for $\Pa$-almost every $\omega\in E$, for all large
$N$ and all such $m$. For a single prescribed prefix
of length $m$ this bound fails on at most $O(N^{-4})$
conditional probability within that prefix, counting
only failures on $E$. The latter estimate is valid
even if $E$ varies with $N$. Indeed for every prefix
the projection is covered by $O(\Pi_q(m)h^{-q})$
cells of diameter at most $h$, since $h<\sigma_q(G_m)$
when $q>0$. Use the $E$-mass of each cell inside
the prefix, discarding those with mass below the
displayed bound. Sum the costs over prefixes and
then $m,N$ for the almost sure assertion. For $q=0$
use one cell.

\subsection{A criterion for contradiction}

Here is the comparison we will use twice. Suppose
for some $\omega\in E$ and some $N\le m\le2N$
the estimates \eqref{rec:eq:cost} and \eqref{rec:eq:low}
hold with \eqref{rec:eq:vol} for $m\le k\le \lfloor AN\rfloor$.
Suppose there is a short interval $m\le k\le m+l\le3N$
on which Lemma~\ref{rec:lem:pair} applies to every second
address counted in $M^E_m$ first differing at $k+1$.
Take $L\ge(\log N)^2$, $L=o(N)$, common to this
interval. If
\begin{align}
    S_k-S_m&\le \eta L/2 &&(m\le k\le m+l),\notag\\
    S_k-S_m&\le -\eta L/2 &&(m+l<k\le AN),             \label{rec:eq:record}
\end{align}
then \eqref{rec:eq:low} is impossible for large $N$.
Indeed sum the second bound in \eqref{rec:eq:cost} on
the short interval and the first afterwards. By
\eqref{rec:eq:last} the unsplit final cylinder costs
at most $e^{-N}h^q e^{S_m}$. In all this gives
\[
         M^E_m\le h^q e^{S_m}
             \left(C' N^8 e^{-\eta L/2}+e^{-N}\right),
\]
a contradiction. In particular the cost of selecting
the first $m$ letters cancels exactly.

\division{manifolds}{Obstructions and smooth pieces}{Obstructions and smooth pieces}
The pair estimates are now used at record times. We
apply the resulting obstruction to manifolds and to the
possible images at a dominant gap.

\section{The obstruction and the open part of full rank}\label{rec:sec:obstruct}

\subsection{At almost every starting address}

\begin{proof}[Proof of Theorem~\ref{rec:th:field}(i)]
Fix a parameter satisfying Lemma~\ref{rec:lem:count}(i).
Suppose the event in \eqref{rec:eq:pivot} has positive
probability. Choose a positive-probability part $E$
with a fixed pivot pattern, fixed determinant rows,
and uniform bounds as in Section~\ref{rec:sec:pair}.
Take $P=\pi_q$. Bound the inverse of $P|_{F_q}$
and require all tail graph norms at every $k$
beyond some fixed index to be at most $k^{B_0}$.
This loses arbitrarily little mass with suitable
choices, by \eqref{rec:eq:power}. We may use a slightly
larger exponent $B$ in Lemma~\ref{rec:lem:pair}.
Take an almost sure first address on this part,
including the conclusions of \eqref{rec:eq:low} and
the following probability-one events.

In the indexed list \eqref{rec:eq:list} consider every pair
of scales with the same mean logarithmic rate. The log
of their ratio has nonzero coefficient vector, since
the monomials have different multiindices and $R_i$
has a negative power of $\sigma_i$. Its drift is zero,
so it has positive variance per letter by
Lemma~\ref{rec:lem:positive}. Use the corresponding
standardized Brownian components from \eqref{rec:eq:asip}
as the $D_j$ of Lemma~\ref{rec:lem:bm}. For unequal rates
the log separation is already linear in $k$.

For $U$ take the component for $Z_i$ divided by
$s_i\sqrt{c_p}$ and put $z(t)=\psi(c_pt)/s_i$.
At criticality take $V$ from $S$ divided by $\sigma$.
Apply Lemma~\ref{rec:lem:bm}(iii) at criticality and
(iv) otherwise. Choose $K$ large enough that, with
$L=\lfloor\delta\sqrt l\rfloor$ and any sufficiently
small fixed $\delta>0$, condition (ii) of
Lemma~\ref{rec:lem:pair} holds throughout $[m,m+l]$.
Indeed the coefficients restoring the individual
Brownian scales are positive constants. The slack
of order $\sqrt l\gtrsim\sqrt N/\log N$ absorbs
\eqref{rec:eq:asip} and the change of clock in the proof
of Proposition~\ref{rec:prop:good}. Taking $\delta$ small
and then $\varepsilon$ small in \eqref{rec:eq:rise}
also gives \eqref{rec:eq:record} when $H=C_q$, by
\eqref{rec:eq:fall}. The resulting $\rho$ in the Brownian
lemma is a fixed positive number.

If $H>C_q$, \eqref{rec:eq:record} follows directly. For
$m\le k\le AN$, \eqref{rec:eq:osc} gives
\[
   S_k-S_m\le -(H-C_q)(k-m)
           +O(\sqrt{(k-m)\log N}+\log N)
     \le -\tfrac12(H-C_q)(k-m)+O(\log N).
\]
In both cases condition (i) of Lemma~\ref{rec:lem:pair}
holds by the simple exponents at the first address
and our restriction of the two addresses. Condition
(iii) holds for each counted second address.
Thus \eqref{rec:eq:record} gives the contradiction in
Section~\ref{rec:sec:count} infinitely often. This proves
\eqref{rec:eq:pivot}.
\end{proof}

\subsection{Producing a suitable periodic word}

If the integral is finite the preceding excursions
might be absent at typical addresses. But open sets
in the joint support can be tested using chosen words.

\begin{lem}\label{rec:lem:period}
There is a regular word $g$ with eigenvalue moduli
$\rho_1>\cdots>\rho_d$ such that
\[
          \log(\rho_{i+1}/\rho_i)-\alpha_i\log\rho_p>0
\]
and the entries of \eqref{rec:eq:list}, evaluated on
$(\rho_j)$ in place of the singular values, are
pairwise different.
\end{lem}
\begin{proof}
For arbitrarily long products of length $n$, require
$Z_i(n)>c\sqrt n$ and every same-rate log difference
in that list to have modulus greater than $c\sqrt n$.
For small fixed $c>0$ the probability stays bounded
below by the joint central limit theorem from
\eqref{rec:eq:asip}. In the limiting vector the first
coordinate is positive with probability one half
and each tested difference gives zero mass to zero.
We can also require all other log separations and all
singular gaps to be linear in $n$ on the log scale.

There is a finite collection of connecting words such
that for any two orthogonal frames at least one word
has all its leading exterior pairings between the two
frames bounded away from zero in modulus by a uniform
constant. Use Zariski density for each pair, then
compactness. Append such a word to the product, using
its left and right frames so the pairings are the
leading coefficients of the exterior traces.
In each proper degree division by the corresponding
exterior norm gives a rank-one term with trace bounded
away from zero, plus an exponentially small remainder.
Hence the new product is regular and the log eigenvalue
moduli differ from the original log singular values by
$O(1)$, using the determinant for the last one.
This proves the lemma.
\end{proof}

For such a word let $z_g$ denote the pair consisting
of its affine fixed point and its attracting flag.
This pair belongs to the joint support. Iterate the
word on a support point with flag transverse to its
repelling subspaces, available by \eqref{rec:eq:power}.
The forward orbit of $z_g$ is dense in the joint
support. To verify this, apply the random prefix to
the fixed pair. The position differs from the sampled
position by $O(\lambda^n)$. For each degree the right
singular space of the prefix converges in distribution
to the stationary row space, by reversing the iid
sequence and transposing. Its pairing with the fixed
plane of the attracting flag is therefore bounded
away from zero outside an arbitrarily small probability,
with a suitably small bound. The singular gap now
implies that the image plane and the first left axes
are close in probability. Thus the random images converge
in distribution to the joint law, as claimed.

\subsection{A prescribed, possibly rare, prefix}

\begin{proof}[Proof of Theorem~\ref{rec:th:field}(iii)]
Use Lemma~\ref{rec:lem:count}(ii) for all sequences of
prefixes $v g^n$, $v,g$ finite words, using the actual
prefix length as $N$. Terms at unused lengths can be
filled arbitrarily. Suppose a relatively open part of
the support is contained in \eqref{rec:eq:pivot}. Successively
maximizing each rank on smaller open parts makes the
entire pattern fixed, since a rank lower bound is open.
Choose local continuous adapted frames, choose the
determinant rows and a coordinate projection $P$ with
$P|_{F_q}$ invertible, and shrink further so the
uniform requirements of Section~\ref{rec:sec:pair} hold.
For the Taylor coefficients this is possible by
treating the finitely many continuous functions in
turn, keeping a smaller open set where the coefficient
is bounded away from zero if it is not identically
zero. Call the resulting patch $O$. Choices of column
signs do not affect these absolute value conditions.

Choose $g$ as in Lemma~\ref{rec:lem:period} and $v$ with
$v z_g\in O$ by density. Allow the empty word.
Set $m=N=|v g^n|$ and condition on this prefix.
The probability of $O$ tends to one, since the
independent tail flag avoids the repelling subspaces
almost surely. For each $j$,
$\log\sigma_j(v g^n)=n\log\rho_j+O(1)$ by
diagonalization and exterior powers. Consequently
there is $\rho>0$ so small that throughout
$[m,m+l]$ with $l=\lfloor\rho N\rfloor$ all log
separations in the list, all negative log singular
ratios and the left side of \eqref{rec:eq:wins} are
at least $c N$ for some $c>0$. Indeed the change
per appended letter of each log singular value
is bounded and the profile correction is $o(N)$.
These estimates are deterministic.

We detail why a positive fraction of this cylinder
can be used, including at criticality. Conditional
on the prefix the right-tail graph bounds of (i)
in Lemma~\ref{rec:lem:pair} hold for all indices
$m\le k\le AN$ with probability tending to one,
by \eqref{rec:eq:power} and a union bound. Also, for
every exterior degree $j$, uniformly over those $k$,
\begin{equation}\label{rec:eq:suffix}
   \log\Pi_j(k)=\log\Pi_j(m)+\log\Pi_j^{\,\rm tail}(k-m)
                   +O(\log N)
\end{equation}
with probability tending to one. The middle product
in this factorization is the fresh word from $m+1$
through $k$. The upper bound is submultiplicativity.
For the lower bound test the full product on the
unit exterior representative of $F_j(\tau^k\omega)$.
Its stretch through the fresh word is comparable
up to polynomial factors to the exterior norm of that
word. The resulting plane is $F_j(\tau^m\omega)$,
whose stretch through the prescribed prefix has the
same comparison. Both claims use \eqref{rec:eq:power}
and independence, with a union bound, and degree $d$
is exact. In particular the gaps remain exponential
all the way through $AN$ with probability tending to
one, since the singular ratios on the fresh word are
at most one. Thus \eqref{rec:eq:vol} holds on the selected
patch with some fixed $D_0$ outside conditional
probability $o(1)$.

Take $L=\lfloor N^{2/3}\rfloor$. By \eqref{rec:eq:suffix},
$S_k-S_m$ differs from the fresh imbalance by
$O(\log N)$ uniformly with high conditional probability.
If $H>C_q$ the negative drift gives the first
bound of \eqref{rec:eq:record} and a negative linear
bound after the short interval, with probability
tending to one. At $H=C_q$ there is a positive
probability bounded below independently of $n$ that
\[
 \sup_{m\le k\le m+l}(S_k-S_m)\le \eta L/2,\qquad
       S_k-S_m\le -c'\sqrt N\quad (m+l<k\le AN)
\]
for some $c'>0$. Indeed apply \eqref{rec:eq:asip}
to the fresh letters and Brownian scaling. A Brownian
path stays strictly below $-2c'/\sigma$ on
$[\rho/2,A]$ with positive probability, and its
supremum on $[0,A]$ is tight. In the critical case
use the first inequality of \eqref{rec:eq:record} with
this $L$ and the second with the displayed
$-c'\sqrt N$ in place of $-\eta L/2$. The latter
still absorbs every polynomial loss in the argument
after \eqref{rec:eq:record}.

Inside the cylinder let $E$ consist of addresses
in $O$ satisfying the uniform tail graph bounds from
$m$ to $\lfloor AN\rfloor$. Its conditional probability
tends to one. The additional first-address requirements
just proved still leave probability bounded below.
The conditional exceptions in Lemma~\ref{rec:lem:count}(ii)
and \eqref{rec:eq:low} together have probability $o(1)$.
We can therefore select a first address with all the
requirements at once, obtaining the same contradiction
as before. This completes Theorem~\ref{rec:th:field}.
\end{proof}

\section{Consequences for manifolds and images}\label{rec:sec:images}

\begin{proof}[Proof of Theorem~\ref{rec:th:surface}]
The tangent assertion is Proposition~\ref{rec:prop:tangent}.
For necessity work in countably many charts with
a defining submersion $f$ of the stated class and take
$B=df$. At almost every sample on the manifold,
positions $1,\ldots,p$ are all nonpivots. The first
pivot occurs by position $m+1$ since the kernel has
dimension $m$. On a positive-probability part this gives
a fixed nonpivot $i\in[p,m]$ followed by a pivot.
Theorem~\ref{rec:th:field}(i) rules this out if $u>\alpha_i$
or if $u=\alpha_i$ and $\mathcal T_i(\psi)$ diverges.

Conversely take $i$ as in (ii). For strict inequality
use the construction at order $1+\alpha_i$ with
profile $\log t$, which has every strictly smaller
ordinary order. For equality use the given profile.
Apply Proposition~\ref{rec:prop:tangentgraph}. From a graph
over the first $i$ coordinates obtain one over the first
$m$ by keeping just the equations for the coordinates
after $m$. The resulting graph contains the original
one. This proves the equivalence.
\end{proof}

\subsection{The rank interval}

Fix $1\le k,r<d$. If a rank $r$ map has rank less than
$\min(k,r)$ on $F_k$, at least $1+(k-r)_+$ of the
first $k$ positions are nonpivots and some pivot comes
after $k$. Take the last nonpivot up through $k$,
then the first pivot after it. Its predecessor $i$
satisfies
\begin{equation}\label{rec:eq:rankrange}
        1+(k-r)_+\le i\le d-1-(r-k)_+ .
\end{equation}
Indeed when $k<r$ at least $1+r-k$ pivots are still
needed. Thus the divergent tests of
Corollary~\ref{rec:cor:image} ensure maximal rank on $F_k$,
using the zero profile at smaller gaps.

At the threshold for this interval, if one maximizing
index $i$ has convergent test, take the plane field of
Theorem~\ref{rec:th:field}(ii) in the form of a graph over
the first $i$ axes. Take $\min(r,d-i)$ of its normal
equations, with the remaining $(r+i-d)_+$ rows distinct
horizontal coordinate functionals. These are matrix
rows depending on position, of total rank $r$. On the
part of agreement the kernel inside $F_k$ has dimension
at least
\[
          \min(i,k)-(r+i-d)_+>(k-r)_+
\]
by \eqref{rec:eq:rankrange}. This proves sharpness for
matrix fields. It does not require the rows to be exact
differentials.

\subsection{A prediction argument for observations chosen later}

The results for fixed maps are insufficient when the
observer has access to the parameter. We recall the
prediction argument of \cite[\S11.5]{Smooth} with the
inputs needed here.

\begin{lem}\label{rec:lem:predict}
For typical translations, let $f$ be any $C^1$ map
on an open set $U$ into a Euclidean space and write
$\nu=f_*(\mu|_U)$. Almost surely on $X\in U$,
\begin{enumerate}[label=(\roman*)]
\item $\underline d_\nu(f(X))\ge \rank(df_X|_{F_j})$
for all $1\le j\le q$.
\item If $df_X|_{F_p}$ is injective then both pointwise
dimensions at $f(X)$ equal $D$.
\end{enumerate}
\end{lem}
\begin{proof}
For (ii), use the compact parts in Lemma~\ref{rec:lem:secants}.
At each such sample the derivative is bounded below
along sufficiently short secants, hence so is the
ratio of output to input distances. Fix a reciprocal
integer lower bound and radius, then partition into
sets of smaller diameter. These give countably many
bi-Lipschitz parts covering the event up to a null
set. Exact dimension and differentiation on the input
and output give the assertion.

For (i), first assume $df_X$ is injective on $F_k$
for some $1\le k\le q$ on the event under study.
Let $\xi_0$ be the independent stationary row flag
and use its first $j$ orthonormal row coordinates $B_j$
of $X$, $j\le k$. For almost every $\xi_0$ their law
for fixed $\xi_0$ has dimension $j$, for a common
full-measure set of parameters. This follows by
Fubini from the fixed linear case of Theorems~\ref{rec:th:mass}
and~\ref{rec:th:noncritical}, using measurable adapted frames.
This is the only parameter choice needed in this proof
in addition to the preceding geometric conclusions.

Let $\iota_j=I(\omega_1;B_j\mid\xi_0)$ denote conditional
mutual information in nats. Invertibility on the row
coordinates after updating the row flag implies
$I(\omega|n;B_j\mid\xi_0)=n\iota_j$ by the chain
rule. In fact, given the prefix, the first $j$
rows applied after that prefix span the same row space
as the first $j$ rows of the updated flag $\xi_n$,
and the tail is independent. We have $\iota_j\ge C_j$.
Indeed the entropy of the $e^{-nc_j}$ grid of $B_j$
given $\xi_0$ is at least $njc_j-o(n)$ by exact
dimension and Fatou. Given the prefix as well it is
at most $n\sum_{a<j}(c_j-c_a)+o(n)$ by an ellipsoid
cover before projection. The latter estimate holds
in mean since all log counts are $O(n)$. Subtract
and use data processing.

Here are details passing from information to a single
sample. For any $\varepsilon>0$ choose positive tests
$M_j(\xi,z,s)$ for letters $s$, normalized by
$\sum_s w_s M_j(\xi,z,s)=1$, with bounded logarithms
uniformly Lipschitz in the Euclidean variable $z$
and with
\[
      \E\log M_j(\xi_0,B_j,\omega_1)\ge C_j-\varepsilon .
\]
For instance mix the conditional probabilities of
the letter given the flag and observation with a small
multiple of the prior, divide by the prior and approximate
the bounded logs in $L^1$ of the observation law by bounded
Lipschitz functions on the product of flag and coordinate
spaces. Exponentiate and normalize again. The finite
number of letters and bounded logs before approximation
make the final error arbitrarily small. Use $M_0=1$.

At integer depth $t$ and times $\varepsilon t\le n\le Bt$,
$B>1/c_1$, put $j=\#\{a\le k:nc_a<(1-\varepsilon)t\}$.
From the prefix, initial row flag and each proposed
$e^{-t}$-grid cell $Q$ of $f(X)$ predict the corresponding
tail variable $B_j\circ\tau^n$. Choose a point in a
countable dense subset of the compact attractor whose
prefix image is in $U$ and has output within twice
the cell diameter of its centre, with a default choice
if none exists. Use its first $j$ coordinates in $\xi_n$.
For the sampled cell a choice exists and the error
tends to zero uniformly over these times on almost
every path of the injectivity event.

Indeed write $G_n v$ for the difference of the two
prefix images. The tail difference $v$ is bounded.
The part of $G_n v$ perpendicular to the first $j$
left axes has norm $O(\sigma_{j+1})$ and the part
along them has norm $O(e^{-t}+\sigma_{j+1})$, by
differentiability at $X$ and the lower derivative
bound on the first $j$ axes. Absorb the small multiple
of the latter part in the differentiability error.
For $j>0$ the first $j$ right components of $v$ thus
have norm $O((e^{-t}+\sigma_{j+1})/\sigma_j)=o(1)$.
The first $j$ rows of $\xi_n$ approach the right space.
The initial rows project invertibly on $F_j$ almost
surely by independence and \eqref{rec:eq:power}, so the
updated row graph is $O(\sigma_{j+1}/\sigma_j)$.

For each proposed $Q$ multiply the tests at the predicted
variables and letters $\omega_{n+1}$ over the indicated
times. The product $M(Q)$ has mean one by successive
conditioning. Label points outside $U$ separately
with product one. For the actual label $Q_t$ of
probabilities $p(Q)$ we have
\[
         \E[p(Q_t)M(Q_t)]\le\sum_Q p(Q)\E M(Q)=1.
\]
Thus $-\log p(Q_t)\ge\log M(Q_t)-o(t)$ almost surely.
Replace the predictions by the true tail variables.
The ergodic theorem on the finitely many consecutive
time ranges of constant $j$, followed by
$\varepsilon\downarrow0$, gives
\[
       \liminf_{t\to\infty}\frac{-\log p(Q_t)}t
           \ge \sum_{j=1}^k(C_j-C_{j-1})/c_j=k .
\]
A neighbouring cell with mass above $e^{\eta t}$ times
the sampled mass has probability $O(e^{-\eta t})$
for any $\eta>0$ by bounded grid adjacency, giving
the same conclusion on balls.

For rank $b$ on $F_k$ append $k-b$ linear coordinates.
By Fubini almost every choice gives injectivity there
at almost every sample of this event. Forgetting these
extra coordinates decreases sampled grid information
by at most $(k-b)t+o(t)$ almost surely, since each
output cell has at most $O(e^{(k-b)t})$ extensions in
the bounded additional coordinates. The probability
of an extension with conditional mass below
$e^{-(k-b+\eta)t}$ is summable. The same neighbour
comparison proves (i).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{rec:cor:image}]
Use maximal rank on $F_k$ as above. If $k\le q$
the rank is $\min(r,D)$ and Lemma~\ref{rec:lem:predict}(i)
applies. Otherwise $k=p$, $r\ge p$ and part (ii)
applies, also for $k=d$. The upper bounds $D$ and $r$
follow from local Lipschitz continuity and the elementary
almost sure upper dimension bound in Euclidean space.
For the latter, count cells of very small mass in each
bounded box and use Borel--Cantelli. Pass to positive
restrictions by differentiation.
\end{proof}

\section{The laws at a dominant gap}\label{rec:sec:laws}

We prove Theorem~\ref{rec:th:law}. We include the realization
argument so that the effect of the integer endpoint can
be checked directly.

\subsection{Necessary conditions}

If $\mathcal T_p(\psi)=\infty$, every position immediately
preceding a pivot is a pivot almost surely by
Theorem~\ref{rec:th:field}(i), since the other orders are
strictly smaller. This gives the full pair by
Lemma~\ref{rec:lem:predict}. Now assume convergence.
Put $b=\rank(df_X|_{F_p})$. The possible range is
$b_0\le b\le\min(r,p)$. By the same argument up
through position $p-1$, the pivots in the first $p$
positions are almost surely $1,\ldots,b$. If $b=p$
the pair is $(t,t)$ by injectivity on $F_p$.
For $b<p$ the lower dimension is at least $b$,
using Lemma~\ref{rec:lem:predict}(i) when $b>0$.
This gives the full pair for $b=r$ and also
when $b=D$.

The full rank $\min(r,p)$ on $F_p$ occurs on a set of
positive probability. Indeed if the rank were smaller
throughout the support, there would be a nonempty
relatively open patch of constant pivot pattern by
successively taking maximal ranks. A nonpivot would
be followed by a pivot somewhere, contradicting
Theorem~\ref{rec:th:field}(iii) at equality of orders,
or (i) at a smaller order. Any attained full rank
persists on a relatively open part and thus has
positive probability.

It remains to bound the upper dimension on a deficient
part. By Proposition~\ref{rec:prop:tangentgraph} a countable
family of graphs tangent to $F_p$ covers almost all
the mass. Work on one of these parts using horizontal
coordinates. The resulting input law has dimension
$D$ and gives zero mass to Lipschitz images of $\R^q$
by Proposition~\ref{rec:prop:tangent}, since the inverse
coordinates are locally Lipschitz. This last property
is needed also when $D=q=p-1$.

Fix noninteger $1<\beta<\gamma$ and write
$j=\lfloor\beta\rfloor$. The restriction of $f$ to
the graph has ordinary order $\beta$. In local
coordinates near a sample of rank $b<p$ use $b$
independent outputs as inputs, putting the map in
the form
\[
                     (z,w)\mapsto (z,h(z,w)).
\]
Use no coordinate change for $b=0$. At rank $b$
all first derivatives of $h$ in $w$ vanish.
Almost surely there, every derivative through order
$j$ involving $w$ vanishes. Indeed the zero set of
a $C^1$ scalar function where its gradient is nonzero
has zero input mass by the implicit function theorem
and the preceding Lipschitz image property. Apply
this successively to the derivatives, using countable
charts.

On compact subcharts Taylor's formula therefore maps
a ball of radius $a$ at such a point into the
$O(a^\beta)$-neighbourhood of a Lipschitz graph
over a $b$-ball of radius $O(a)$, with uniform constants.
On sets exhausting the event up to null sets, balls
of radius $a/3$ have input mass at least $a^{D+\eps}$
for all sufficiently small dyadic $a$, by exact dimension.
An $a$-separated net thus needs at most $C a^{-D-\eps}$
centres. The images meet at most
$C'a^{-D-\eps-b(\beta-1)}$ output cells of side $a^\beta$.
The mass in these cells with individual mass less than
$a^{D+2\eps+b(\beta-1)}$ is summable in the dyadic
index. Comparing to balls and letting $\eps\downarrow0$,
$\beta\uparrow\gamma$, proves
\[
            \overline d_{f_*\mu}(f(X))\le b+(D-b)/\gamma
\]
almost surely on the event. Restriction to each graph
part is legitimate by differentiation, even when the
image parts overlap. The ambient bound $r$ gives the
remaining restriction in \eqref{rec:eq:tri}.

\subsection{Realizing both endpoints}

Here is the coding lemma from \cite[Lemma~13.2]{Smooth}
in the form needed below. For this argument use base-two
logarithms. In a translated dyadic grid in $\R^p$,
let $Q_n(x)$ be the cube of side $2^{-n}$ containing
$x$. Given a compactly supported finite measure one
can retain a compact set $A$ losing arbitrarily little
mass on which
\begin{equation}\label{rec:eq:trim}
       \dist(x,\partial Q_n(x))\ge\delta n^{-2}2^{-n},
                            \qquad n\ge1 .
\end{equation}
Use a common uniform translation of the grid modulo
the unit cube. The expected loss as a fraction of
total mass is at most $2p\delta\sum n^{-2}$.

\begin{lem}\label{rec:lem:flatcode}
Let $\eta$ be an exact dimensional probability of
dimension $D$ on a compact set $A$ as in \eqref{rec:eq:trim}.
For integer $0\le b<\min(D,r)$ prescribe measurable
functions $b\le l(x)\le u(x)\le\min(r,b+(D-b)/\gamma)$.
Then for an orthogonal $b$-coordinate projection $P$
in some frame and a map $W\colon\R^p\to\R^{r-b}$ of
ordinary order $\gamma$, the map $(P,W)$ realizes
these lower and upper pointwise dimensions at the
images of $\eta$-almost all $x$. Positive derivatives
of $W$ through the specified order vanish on $A$,
and its $C^1$ norm can be made arbitrarily small.
\end{lem}
\begin{proof}
Let $a=r-b$, $n_0=0$, $n_{j+1}=(n_j+2)^3$.
Choose increasing costs $w_n(x)$ constant on each
level-$n$ cube, $w_0=0$. For $n_j<n\le n_{j+1}$
take the average on that cube of $(l-b)/(D-b)$
for even $j$ and $(u-b)/(D-b)$ for odd $j$.
Use zero on null cubes. Raise the average to at least
$1/(\gamma+n-1)$ and take its reciprocal for the
increment $w_n-w_{n-1}$. The increments are between
$\gamma$ and $\gamma+n-1$. The two sequences of averages
tend almost surely to the respective functions by
martingale convergence. Hence the lower and upper
limits of $n/w_n$ are precisely these two functions.
Indeed it is the average of the reciprocal increments
weighted by the increments. At block ends the weight
of all earlier blocks is at most $n_j(\gamma+n_j)$,
negligible compared with $n_{j+1}$. This argument
includes zero values. Also
$a(w_n-w_{n-1})\ge D-b-o(1)$ almost surely.

For each occupied cube $Q$ use a smooth cutoff $\chi_Q$
supported in its interior equal to one near $A\cap Q$,
with derivatives of order $i$ bounded by $C_i(n^2 2^n)^i$.
Write $w(Q)$ for its cost. Choose independent vectors
$U_Q$ uniformly in the unit ball of $\R^a$ and put
\[
       W=\sum_{n\ge1}\sum_{Q\text{ of level }n}
               n^{-J}2^{-w(Q)}U_Q\chi_Q,\qquad J>2\gamma+3.
\]
Only occupied cubes occur. Interpolating the supremum
and derivative bounds for the highest prescribed
derivative, each level costs $O(n^{-J+2\gamma})$
in the ordinary order-$\gamma$ norm. At most two terms
contribute at the endpoints of a difference. The
positive derivatives vanish on $A$ term by term.
Scale the final map by a small positive constant
in the $W$ coordinates if necessary.

Independently use a uniform orthonormal frame for $P$.
Put $n=\min\{k:w_k(x)\ge m\}$, and
$\nu_0=(P,W)_*\eta$. We verify
\begin{equation}\label{rec:eq:code}
       -\log_2\nu_0(B((Px,W(x)),2^{-m}))
                    =bm+(D-b)n+o(m)
\end{equation}
almost surely in the map and the sampled point.
On a first-crossing cube at level $n\le m$, $W$
oscillates by $O(2^{-m})$ on $A$. Its image together
with the projection meets at most $C2^{b(m-n)}$
grid cells of diameter less than $2^{-m}$.
By conditional counting the chance of sampling a cell
with conditional mass below $2^{-b(m-n)-\eps m}$
is $O(2^{-\eps m})$. The input cube mass is at least
$2^{-Dn-o(n)}$ at typical points by \eqref{rec:eq:trim}.
This proves the upper information bound.

For the opposite bound fix such an $x$ and
$0<\eps<D-b$, so $\eta(B(x,h))\le C_x h^{D-\eps}$.
The points first differing at level $1\le k\le m$
have mass $O_x(2^{-k(D-\eps)})$ and are at distance
at least $\delta k^{-2}2^{-k}$. The probability of
a collision within $2^{-m}$ in the output is at most
\[
         C k^{2b+Ja} 2^{-b(m-k)} 2^{-a(m-w_k(x))_+}.
\]
Use the spherical probability for $P$, then condition
on all vectors except $U_{Q_k(x)}$, which affects only
the first point. Summing the increment bound up to
$n-1$ and using $w_{n-1}<m$ gives
\[
       a(m-w_k)_+\ge(D-b-\eps)(n-k)-C'_x
\]
for all $k$, trivially if $k\ge n$. Multiply the last
two bounds with the shell mass and sum. The remaining
$Q_m(x)$ has mass $O_x(2^{-m(D-\eps)})$. Thus the
expected ball mass is at most a polynomial in $m$
times $C''_x2^{-bm-(D-b-\eps)n}$.
Markov with factor $2^{\eps m}$, Borel--Cantelli,
then $\eps\downarrow0$ and Fubini give \eqref{rec:eq:code}.
Finally the extremal limits of $n/m$ equal those of
$k/w_k$ by $w_{n-1}<m\le w_n$ and sampling at
$m=\lfloor w_k\rfloor$, whose first crossing is $k$.
Monotonicity fills the radii between dyadic scales.
\end{proof}

\subsection{Putting the pieces together}

Let the proposed law give mass $1-\lambda>0$ to
$(t,t)$. For $\lambda=0$ a generic linear projection
works by Fubini on the ranks in Lemma~\ref{rec:lem:predict}.
Otherwise assign the remaining mass to the first
triangle containing each pair. Write $\lambda_b$
for the resulting masses and ignore zero terms,
including the degenerate case $b=D$. For every
active $b$, $b<\min(D,r)$ and $r-b\le d-p$.

Flatten a graph from Proposition~\ref{rec:prop:tangentgraph}
by $(u,v)\mapsto(u,v-H_*(u))$, where $v=H_*(u)$
is its equation, retaining mass strictly greater than
$\lambda$ in the horizontal plane. Trim by \eqref{rec:eq:trim},
keeping this strict inequality. In these coordinates
choose finitely many disjoint balls centred in the plane,
each with a smaller concentric open core. They may
be assigned to the indices $b$ so that their cores
for $b$ contain retained mass greater than $\lambda_b$.
Indeed use Vitali for the nonatomic retained measure
with arbitrarily small balls of zero boundary mass,
each of mass smaller than the total spare mass divided
by twice the number of active indices. Take a finite
disjoint collection losing less than half the spare
mass, allocate successively until each target is strictly
exceeded, then shrink to cores. Within the cores for
each $b$ take compact subsets with total retained mass
exactly $\lambda_b$. One may first take a larger compact
part, then cut it by a generic linear functional,
whose distribution is nonatomic by Fubini on pairs.
The original measure on these compact subsets is the
retained restriction, since the retained set consists
of positions on the graph and all restrictions can
be taken on position sets. Indeed by the proof of
Lemma~\ref{rec:lem:remove} typical addresses have distinct
positions on a full-probability Borel set.

Distribute the assigned pairs measurably on each such
union of mass $\lambda_b$ with the required conditional
law. This is possible on a nonatomic standard probability
space, for instance using a continuous distribution
function to make a uniform variable and then nested
partitions of the triangle. Apply Lemma~\ref{rec:lem:flatcode}
on the horizontal coordinates in each core of positive
assigned mass with the normalized restriction, exact
dimensional by differentiation and the bi-Lipschitz
coordinate change on the compact part.

Begin with projection onto $r$ coordinates. In each
ball precompose with a smooth diffeomorphism rotating
the core around its centre and equal to the identity
near the boundary. The first $b$ output rows of this
rotation implement the chosen horizontal $P$, the
next $r-b$ select normal coordinates. The unused rows
allow determinant one. A smooth path of rotations
depending on the radius gives the interpolation and
preserves that radius. Thus on the core the selected
points have outputs $(Pu,0)$ up to additive constants.
Add the respective $W(u)$ to the last outputs with
smooth cutoffs supported in the cores, equal to one
near the compact pieces. These perturbations can be
arbitrarily small in $C^1$, preserving submersivity.

Finally in the flattened space let $\phi$ be smooth,
compactly supported, flat on the selected compact union
and positive on the rest of the transformed attractor.
Sum nonnegative smooth bumps in the complement, making
successive terms summably small in each fixed derivative
order. Add $\phi(y)(My+b')$ to the output with small
parameters. At each point with $\phi>0$ the derivative
variation surjects onto all matrices. Vary $M$ freely
and cancel the value of the varying affine function
at that point with $b'$. This remains true after
composition with the flattening. By Fubini almost every
small choice gives maximal ranks on all $F_j$ almost
surely off the chosen union. The map remains globally
submersive. Lemma~\ref{rec:lem:predict} gives the full
pair on this remaining mass. At points from the other
parts the prescribed pairs persist by differentiation
of the respective image submeasures in the total image,
even if images overlap. This proves Theorem~\ref{rec:th:law}.

When $r\le d-p$, an actual atom of any prescribed
mass less than one is possible on the convergent side.
Just use $r$ normal coordinates after flattening on
a compact part of that mass and the last perturbation
elsewhere. The rest has positive exact dimension.

\division{simultaneous}{A moving probability window}{A moving probability window}
The same translation list can serve all the positive
probability vectors under consideration. Keeping the cylinder
weights through the argument also allows a different vector
at every scale.

\section{Choosing the weights after the translations}\label{rec:sec:simul}

\begin{thm}\label{rec:th:simul}
There is a common set of typical translations for all
positive probability vectors satisfying \eqref{rec:eq:threshold}
in Section~\ref{rec:sec:statements}. Given any countable
collection of fixed submersions, one can require on
the same set all the conclusions in Section~\ref{rec:sec:setting}
for those maps and every such vector. Statements for
almost every address are for each weight separately.
\end{thm}

We will also need the probability estimates in the
proof for weights that depend on the scale. It is
important to retain the right power of a cylinder
probability, even for very unlikely cylinders.

\subsection{An averaging rule}

Work in a bounded translation box. Take
$N\in\N$ or $N\in e^{\N}$ and $R=\lceil N^2\rceil$.
The type of a finite word is its vector of letter
counts. Conditional on the type of a string of fresh
letters of length at most $R$, its law is uniform
for every positive vector. Any fixed number of
strings gives only polynomially many type lists.

Suppose that for a first finite word $v$, a nonnegative
cost averaged over a second fresh string of a specified
type $\tau$ has parameter integral at most $U(v,\tau)$.
The cost and $U$ here are independent of the letter
probabilities. Allow also polynomially many indices,
and any fixed countable collection of such schemes.
Typically, for each scheme and all large $N$, except
for a fraction $O(N^{-4})$ of the first words
\emph{in each first type}, all these costs are
bounded by
\begin{equation}\label{rec:eq:types}
                         N^b U(v,\tau)
\end{equation}
for a fixed sufficiently large $b$. Indeed divide
each cost by its $U$, omitting null terms, then sum
these ratios over the second types and all indices
before averaging over a first type. The parameter
integral is polynomially bounded. Apply Markov to
this average with threshold $N^{b-4}$, choosing $b$
large enough for summation over first types and $N$.
Apply Markov to the same sum in the first word once
more. This works
with a prescribed initial string, counting types of
only the free letters. It also works with a tuple
of first words, taking their types separately.
Mixing the second types with any probabilities and
then the first types (for the bound on exceptions)
costs nothing. A second version used below is to
bound the \emph{sum} of costs over a specified group
by $N^b$ times a bound for its integral, without
discarding any member of the group. Again only
polynomially many groups may be used at a time.

\subsection{Fixed observations and independent rows}

For the fixed $C^1$ submersions we need two of the previous results.
Proposition~\ref{rsp:prop:transverse} gives
transversality simultaneously in the probabilities
for a prescribed Borel field of rows of full rank.
Use all $e$-row choices from $df$ on the respective
open sets of full row rank. Theorem~\ref{rsp:th:nonlinear}(i)
gives absolute continuity in the strict range $H>C_r$,
including the restriction to $U$. For the identity
map at ranks under consideration no such input is
needed.

For the remaining assertions of Section~\ref{rec:sec:setting}
take $T=N\in\N$ in Section~\ref{rec:sec:ball}. Truncate
the prefix sum at $k\le B N$ for any fixed integer
$B$. Treat later first differences by the mass
of the last cylinder. Replace addresses by their
first $R$ letters with a fixed continuation. In a
pair use the first $R$ letters of the first address
and a fresh string for letters $k+1$ through $R$
of the second, requiring a first difference at $k+1$.
The common letters of the second address are charged
only after type averaging.

For precision, localize the first point in a compact
subset of $U$, increasing it slightly within $U$,
and bound the derivative on a larger compact
neighbourhood. Use the exhaustion in
Section~\ref{rec:sec:ball} with room to spare, for
example stretch at least $2/D_0$, variation at
most $1/(4D_0)$ and an extra margin in the radius.
The true conditions for a given $k$ then imply the
original bounds at the finite representative for
large $N$, by uniform continuity. The error in the
points is $O(\lambda^R)$, so one may double the ball
radius. Take as the cost the indicator with these
relaxed conditions, separately at each $k$. For
the fixed representatives the parameter bound is
\[
               C_{D_0}\min_{0\le j\le e}h^j/\Pi_j(k)
\]
by Lemma~\ref{rec:lem:trans} and the slice argument in
Section~\ref{rec:sec:ball}. After \eqref{rec:eq:types} mix
the second types, multiply by $P_{\omega|k}$, and
sum. We recover the truncated bound
\eqref{rec:eq:potential} with a polynomial factor,
outside probability $O(N^{-4})$ in the first
address for \emph{every} weight. All compact
exhaustions and numerical bounds are countable.
The lower cell count is deterministic in the
translations. This proves the claimed simultaneity
for ball masses and gauges by the preceding proofs.

For the row flag in Lemma~\ref{rec:lem:predict} one can
also use finite words, avoiding any exceptional set
depending on the moving stationary law. Append to
the first data an independent past string of length
$R$, using its left singular planes for the reversed
transposed product. For each weight separately those
planes differ from the corresponding past planes
by at most $e^{-N^{3/2}}$ eventually almost surely,
by Section~\ref{rec:sec:matrix}. The true past projection
is transverse almost surely by independence. As
before, relax the stretch condition and double the
radius. One may work with the ambient orthogonal
projections, so arbitrary frame choices cause no
error. This gives the same ball upper estimate for
each $j\le q$ with $e=j$. For $H>C_j$ a polynomial
loss times the convergent series gives lower dimension
at least $j$, which suffices here. For $H=C_j$ use
\eqref{rec:eq:discrete}. The upper dimension bound follows
by the ambient cell count. Thus for each weight the
required assertion holds for almost every past.

\subsection{Deletion and the two thin events}

In Lemma~\ref{rec:lem:remove} put $N=n$. Use the full
ellipsoid about the fixed representative of a word
$u$ as in the proof, enlarging the additional radius
to $2\sigma_j(G_u)$ for the finite representative of
the other address. Indeed $\sigma_j(G_u)\ge\lambda_-^n$.
For fixed $k,j,D_0$ group the eligible words by
their types at lengths $k$ and $n$ and by
\[
            \left\lfloor\log\big(\Pi_j(u)/\Pi_j(u|k)\big)
                 \right\rfloor .
\]
There are $O(n)$ choices for the last index.
For each type of the fresh second string sum the
averaged indicators over a group. The integral is
at most $C D_0$ times the sum of the volume ratios.
Use the sum version of the averaging rule. Now
$P_{u|k}$ is constant on each group. After mixing
and multiplying by this factor we obtain
\eqref{rec:eq:deletion} with a polynomial loss for
unions of groups. Every list used there with
$S^j_n-S^j_k\ge t$ lies in such a union with the
threshold relaxed to $t-1$, since the two word
probabilities are constant on a group. All the
required sums still converge. In this step discarding
a small fraction of first words would not suffice.

For Lemma~\ref{rec:lem:count} take integer $C,A$ and
the finite representatives as before. For the
conditional assertion we need only $k\ge |u_N|$
and $|u_N|\le2N$ as in Section~\ref{rec:sec:obstruct}.
All prescribed sequences used there are from a
countable list of starting and repeating words.
Use the left planes at length $R$ in place of the
first flag, and the left planes on letters $k+1$
through $R$ in place of the tail flags. The following
details justify this replacement for each weight.

The probability of an error larger than $e^{-N^{3/2}}$
in the planes of a fresh string of length at least
$R-AN$ is at most $C'e^{-c'R}$, by \eqref{rec:eq:power},
the martingale estimates and \eqref{rec:eq:tiny}. The
first flag with a prescribed prefix has the same
estimate with changed constants, since the condition
number of $O(N)$ letters grows at most exponentially
in $N$. Equivalently one may divide the original
exceptional probability by $P_{u_N}$. Columns are
recovered up to signs with a constant loss by
subtracting successive plane projections. By
\eqref{rec:eq:power} the denominator for the first
tail graph has absolute value at least
$e^{-N^{5/4}}$ except with probability
$O(e^{-cN^{5/4}})$, also under the indicated
conditioning. Thus the first graph entry changes
by $o(e^{-2N})$. All these first-address exceptions
are summable, including the union over $k$.

Use twice the radii for the projection test and
\eqref{rec:eq:thin1}, and twice $D_0$ for \eqref{rec:eq:vol}.
The changes are harmless even relative to the smallest
singular values at $k\le AN$. For \eqref{rec:eq:thin2}
use directly the unit exterior functional described
after \eqref{rec:eq:cost}, formed with the finite first
graph entry, and test it on the finite second tail
with threshold $3e^{-L}$. The normalized functional
depends Lipschitz continuously on the entry. A true
hit implies this relaxed hit unless the second
plane approximation fails. The latter costs at most
$C'e^{-c'R}P_{\omega|k}$ in mass by the fresh tail
bound, negligible even compared with the second
right side of \eqref{rec:eq:cost}.

For the projection and first thin test the bounds
$U$ in \eqref{rec:eq:types} are respectively
$C'D_0 h^q/\Pi_q(k)$ and this expression times
$O(e^{-L})$. For the second thin test multiply
the projection bound by the \emph{fraction} of
fresh strings of the specified type meeting the
finite functional test. This fraction is retained
until after applying \eqref{rec:eq:types}. When mixed
with the actual type probabilities it is at most
$O(e^{-\eta L})$, by comparison with the true second
tail, \eqref{rec:eq:power} and the same exponentially
small error. In all cases restore $P_{\omega|k}$
once. This proves the required forms of
\eqref{rec:eq:cost}, replacing 7 by some fixed power.
The corresponding change of 8 after
\eqref{rec:eq:record} is absorbed by $L\ge(\log N)^2$.

The lower estimate \eqref{rec:eq:low} is deterministic.
The other arguments of Sections~\ref{rec:sec:graph}--\ref{rec:sec:laws}
use only these parameter conclusions and facts on
the address space for each individual weight. This
proves Theorem~\ref{rec:th:simul}.

\section{The critical window for changing weights}\label{rec:sec:moving}

We allow the probability vector itself to move as the
radius decreases. The two ordinary central limit laws
on the sides of a critical level and the maximum law
on the level fit into a single family. We include the
ambient endpoint in this section. Write $D(w)$ as in
\eqref{rec:eq:threshold} below $H=C_d$ and $D(w)=d$ at
and above this value. For rank $r$ put
$D_r(w)=\min(D(w),r)$.

Fix $1\le q\le d$ and an interior probability vector
$w^0$ with $H(w^0)=C_q(w^0)$. In this section $q$
is fixed even when the vector moves below the level.
Let
\[
      \Delta(w)=C_q(w)-H(w),\qquad
      S_k(w)=\log P_{\omega|k}(w)-\log\Pi_q(k).
\]
Use $c_j=c_j(w^0)$ and the variance $\sigma^2$
of \eqref{rec:eq:walk} at $w^0$. When $q=d$ this is the
variance of $\log(w^0_i/|\det A_i|)$ sampled with
probabilities $w^0_i$. For $q\le r\le d$ set
\[
       I_r(s)=[a_r s,b s],\qquad b=1/c_q,\qquad
       a_r=\begin{cases}1/c_{q+1}&r>q,\\0&r=q.\end{cases}
\]

\begin{thm}\label{rec:th:transition}
Fix a $C^1$ submersion $f:U\to\R^r$.
Typically, provided $K\subset U$, the following holds
for every $w^0$ as above and every sequence of positive
vectors $w_T\to w^0$ such that
\[
                 z_T=\sqrt T\,\Delta(w_T)\to z
                             \quad\text{in }[-\infty,+\infty].
\]
Sample with $w_T$ and put $\nu_T=f_*\mu_{w_T}$. The
continuous path with values
\begin{equation}\label{rec:eq:moving}
   \frac{\log\nu_T B(f(X),e^{-j})+jD_r(w_T)}{\sqrt T}
              \qquad\text{at }s=j/T,\quad j=0,1,\ldots
\end{equation}
and linear interpolation converges in law, uniformly
on compact time intervals, to
\begin{equation}\label{rec:eq:tilted}
   \max_{t\in I_r(s)}\{\sigma W(t)+zt\}
                         -\max_{t\in I_r(s)}zt .
\end{equation}
Here $W$ is standard Brownian motion. At $z=+\infty$
use $\sigma W(bs)$ and at $z=-\infty$ use
$\sigma W(a_rs)$. For countably many given observations
one can take the same typical parameters, with joint
convergence and a common $W$ for each finite list.
\end{thm}

In particular when $r=q$ the upper-dimensional side
has zero limit at $z=-\infty$. There is no nonvanishing
gradient hypothesis on $\Delta$. If $w_T=w^0+v/\sqrt
T+o(T^{-1/2})$, then $z=\dd\Delta_{w^0}(v)$. Higher
orders may be used on tangencies.

\subsection{Local uniformity in the source}

We justify the estimates needed for the triangular
array. Work near one $w^0$, without changing the linear
parts. At length $n$, probabilities under nearby laws
are bounded by $e^{\eps n}$ times those under $w^0$,
with $\eps$ arbitrarily small on shrinking the neighbourhood.
At $w^0$ each proper exterior singular gap ratio
is at most $e^{-\alpha n}$ except with exponentially
small probability, by the martingale argument of
Section~\ref{rec:sec:matrix}. Thus the same is true locally
uniformly with fixed positive exponents. Appending a
letter moves the leading left line of a product on
an exterior power by at most a constant times its
gap ratio. Indeed the transverse component of its
image is at most the second singular value times the
letter norm, whereas its new norm is bounded below
by the top singular value times the minimum letter
stretch. Summing over later steps gives exponential
accuracy of the finite planes, apart from events of
exponentially small probability. This also works
for the reversed transpose, and gives weak continuity
of the limiting flag laws.

For clarity, \eqref{rec:eq:power} is locally uniform as well.
For a given small $h$ use a product of length
$\lceil A\log(1/h)\rceil$, taking $A$ large enough
first that the plane error is at most $h$ except
with probability $O(h^{a})$ for some $a>0$. Apply
the likelihood comparison only to the finite pairing
event with threshold $2h$. At $w^0$ bound this by
the limiting event with threshold $3h$ and the error.
Choose $\eps$ small relative to $a/A$ and the exponent
in \eqref{rec:eq:power} divided by $A$. Consequently the
martingale corrections are locally uniformly bounded,
the comparison tails uniform exponential, and
\eqref{rec:eq:mom} holds uniformly. The drift and covariance
are continuous by uniform finite approximations.

In fact $C_j(w)$ is real analytic. Write the increment
of the log exterior norm on adding a letter on the
right, using the preceding $n$ letters, and compare
with the increment using $n+1$ preceding letters.
Rank-one approximation replaces each increment by the
log stretch of the leading right line with error
at most a constant times the gap ratio. The two right
lines differ by at most a constant times the shorter
gap ratio by the same one-step argument. The mean
absolute difference is exponentially small at $w^0$.
The determinant case is exact. Thus the expectations
of these increments, polynomials on the simplex,
converge normally in a small complex neighbourhood
by the absolute likelihood bound. The limit is $-C_j$
on real vectors by averaging the expectations.
This also proves the differentiability used above.

For samples under $w_T$ the interpolated process of
$Y(k)/\sqrt T$ with \emph{current} centring converges
to the Brownian vector of covariance $\Gamma(w^0)$.
Indeed for each fixed interval of positive rescaled
length use the independent blocks and smooth test
argument of Lemma~\ref{rec:lem:asip}. The normalized
covariance of the replacement sum tends to $\Gamma(w^0)$
by \eqref{rec:eq:mom}. Only continuity of Gaussian laws
is required here, even if ranks change. On a fixed
partition the separate word products are independent,
and replacing increments by these products costs
$O(1)$ in mean per endpoint by the common martingale.
Tightness follows by the fourth moment estimate
$C l^2$ on increments over $l\ge1$ letters, again
by this martingale and the exponential comparison.
Linear interpolation gives the corresponding
fourth moment bound $C|s-s'|^2$ after normalization.
We will also use \eqref{rec:eq:osc} with $N=T$ and a
fixed sufficiently large implied constant on a set
of probability tending to one.

\subsection{The discrete maximum in the array}

Fix a bounded time range $[0,B_0]$. Write $a(j),u(j)$
as in Section~\ref{rec:sec:ball}, taking $a(j)=0$ when
$r=q$, including $q=d$. We claim, uniformly for $T^{1/4}\le j\le B_0 T$,
\begin{equation}\label{rec:eq:uniformmaximum}
   \log\nu_T B(f(X),e^{-j})+qj
       =\max_{a(j)\le k\le u(j)} S_k(w_T)+O_{\Pa}(\log T).
\end{equation}
For the probability assertion one may first fix an
arbitrarily small loss of probability and let the
constant depend on that loss.

Here are details for the localization. With $e=\min(r,q+1)$
use transversality for the limiting $w^0$ in
Section~\ref{rec:sec:simul}. The law of $(X,F_e)$ depends
weakly continuously on the vector, by the uniform
finite approximations and continuity of the coding.
Choose an open strict lower bound on the minimum
stretch at the limit plane with probability as close
to one as desired. Take $m$ large and fixed. With
arbitrarily small loss, all left planes after $m$
are within the necessary tolerance uniformly in
the nearby laws. The support is compact in $U$, so
the derivative variation and radius conditions can
be met by increasing $m$. Thus the estimates for
$M_m$ from Section~\ref{rec:sec:simul} apply outside
this loss and the summable $O(j^{-4})$ probabilities.
The lower cell count of Section~\ref{rec:sec:ball} likewise
has summable exceptions. In this argument we always
use the same $e$, including on the lower side of
the level.

To remove the restriction to the first $m$ letters
use cells of diameter less than $e^{-j}$. For each
prefix, the probability, in its unnormalized image
submeasure, of sampling a cell whose submeasure is
less than $j^{-3}$ times the full mass of all cells
meeting the ball about the sampled point is
$O(j^{-3})$. Indeed enlarge to a bounded list of
neighbours of the cell, sum their full masses and
use bounded adjacency. Sum over the fixed number of
prefixes. Thus passing to the full mass costs only
$O_m(\log j)$ simultaneously at the indicated times
with high probability. Lower estimates need no such
comparison.

Truncate at $B j$ with a common sufficiently large
integer $B$, since the probabilities stay in a compact
interior box. For $r>q$ the two endpoints are ordered
with high probability simultaneously in this range
by \eqref{rec:eq:osc} and the strict gap at $w^0$.
At each endpoint $S_k(w_T)=o(j)$ uniformly in the
range in probability, since $\Delta(w_T)\to0$.
The proof of \eqref{rec:eq:discrete} now works with
one additional cost at distance $l$ from the window,
namely $|\Delta(w_T)|l$. This is absorbed by half
the deterministic linear penalty. The proof for
$q=d$ has only the right penalty, using $j$ as the
scale and exterior degrees $d,d-1$. This proves
\eqref{rec:eq:uniformmaximum}. For $j<T^{1/4}$ the
normalized mass expression is uniformly $o(1)$
by using a prefix of length $O(j+1)$ whose whole
image fits in the ball and the uniform positive
minimum letter probability.

\subsection{Subtracting the deterministic maximum}

Use $I_r(s;w_T)$ for the interval with the current
rates. The random endpoints divided by $T$ differ
from the endpoints of $I_r(j/T;w_T)$ by
$O_{\Pa}(T^{-1/2})$ uniformly over the time range.
Indeed the centred log lengths divided by $\sqrt T$
are tight in supremum norm and all clocks have a
positive lower speed. This estimate without a logarithmic
loss matters when $\Delta(w_T)$ tends to zero slowly.
For the centred walk the change of interval costs
$o_{\Pa}(1)$ after normalization by tightness and
continuity of the limiting paths. For its linear part
the cost is $O_{\Pa}(|\Delta(w_T)|)$. The deterministic
centring satisfies exactly, for all nearby $w_T$,
\[
       (q-D_r(w_T))\,s\sqrt T
                  =\max_{t\in I_r(s;w_T)} z_T t .
\]
For positive drift the denominator in the dimension
deficit is $c_q(w_T)$, and for negative drift that
in the excess is $c_{q+1}(w_T)$ if $r>q$. When $r=q$
the excess is zero.

Apply the continuous maximum operation to the centred
path plus the tilt and subtract the last display.
For bounded $z_T$ this gives \eqref{rec:eq:tilted}
immediately. For $|z_T|\to\infty$, a maximizer is
within twice the supremum norm of the centred path
divided by $|z_T|$ of the maximizing endpoint of the
linear part. The difference after subtraction from
the path value at that endpoint is bounded by the
modulus of continuity at this distance. This tends
to zero in probability, uniformly also for intervals
shrinking to the origin. These operations justify
the interpolation in \eqref{rec:eq:moving} as well.
They use the same walk for each map, proving the
joint assertion and Theorem~\ref{rec:th:transition}.

\begin{cor}\label{rec:cor:ambient}
At $H=C_d$ with $\sigma>0$, the conclusions of
Theorems~\ref{rec:th:mass} and~\ref{rec:th:gauges} for
$r=q$ hold with $q=d$, as does absolute continuity
for fixed submersions of smaller rank. At $H=C_d$
with $\sigma=0$ one has $w_i=|\det A_i|$ for all $i$.
In this case for each fixed submersion to $\R^d$
the error $\log\nu B(f(X),e^{-T})+dT$ is almost
surely $O(\log T)$ on its domain, for typical
translations.
\end{cor}
\begin{proof}
For fixed weights the proof of \eqref{rec:eq:discrete}
uses only the right penalty and works almost surely
with the same exhaustion, for all the weights on
the common typical set. Use the scalar walk of
determinant costs in Sections~\ref{rec:sec:matrix}
and~\ref{rec:sec:gaugeproof}. At variance zero every
increment is zero since its mean is zero. For smaller
ranks use the strict range in Section~\ref{rec:sec:simul}.
\end{proof}

\division{slices}{The transition on fibres}{Following the transition on fibres}
Finally we condition on an observed value. A comparison
of conditional and ordinary ball masses lets one transfer a
pathwise estimate to a common set of fibres. This is the step
where we use the companion projection results.

\section{Conditional laws on a common set of fibres}\label{rec:sec:fibres}

Return to the original space of dimension $d$. Let
$1\le r<d$ and let $f:U\to\R^r$ be analytic on a neighbourhood
$U$ of $K$ with $\wedge^r df$ of nonzero germ at every
point of $K$. Choose the translations first on the common typical
set for the identity in Theorem~\ref{rec:th:simul},
Corollary~\ref{rec:cor:ambient} and
Corollary~\ref{rsp:cor:full}.
We can then choose $f$. Write $Y=f(X)$ and use
\[
  g_w(y)\dd y=\operatorname{law}_w(Y),\quad
  \Pa_{w,y}=\operatorname{law}_w(\omega\mid Y=y),\quad
  \mu_{w,y}=X_*\Pa_{w,y}
\]
for $H(w)>C_r(w)$. We use the absolute continuity
and conditional estimates of \cite{Transfer}.
Their dimension hypothesis holds here since
$\dim\mu_w=D(w)>r$. For $H>C_d$ this follows from
Corollary~\ref{rsp:cor:full} near $t=1$ (the derivative
of its determinant sum at one is $C_d-H$), on a common
typical set. At $H=C_d$ it follows from
Corollary~\ref{rec:cor:ambient}.

\begin{thm}\label{rec:th:commonfibre}
There are versions of these laws such that for
Lebesgue almost every $y$ the following hold.
\begin{enumerate}[label=(\roman*)]
\item The density $g_w(y)$ and the unnormalized
probabilities $g_w(y)\Pa_{w,y}[v]$ of all finite
prefixes are real analytic in $w$ on $H>C_r$,
with the latter read as zero where $g_w(y)=0$.
Where $g_w(y)>0$ the conditional law is supported
on the indicated fibre.
\item Let $w_T\to w^0$ in this open region with
$g_{w^0}(y)>0$. Under $\Pa_{w_T,y}$ the path
$T^{-1/2}Y(j)$ at $j/T$ from Section~\ref{rec:sec:matrix},
centred at $w_T$ and interpolated, converges in law
to the same Brownian vector as in
Section~\ref{rec:sec:moving}. Here $Y(j)$ is the vector
of centred product statistics, distinct from the
observation $Y$.
\end{enumerate}
The exceptional set of $y$ is independent of the
vectors and sequences. No choice of conditional law
is asserted at a zero of the density.
\end{thm}

\subsection{Positive finite approximations}

We give details of the uniformity, since separate
statements for each $w$ would allow an exceptional
fibre to follow the weights. Use a small closed box
$J$ of independent probability coordinates about an
interior reference $p^*$ with $H>C_r$. All complex
vectors have coordinate sum one. Write $g_n(\zeta)$
for the approximations of \cite[Proposition~5.6]{Transfer}.
They are the law smoothed at scale $e^{-n}$, using
the specified letter rows $\zeta_i$ for the first
$B n$ positions and $p^*$ afterwards. We use the
following estimate from that proposition:
\begin{equation}\label{rec:eq:analyticinc}
 \|g_{n+1}(\zeta)-g_n(\zeta)\|_1\le
 C e^{-cn}\prod_{i\le B(n+1)}
                       \max_j |\zeta_i(j)|/p^*_j .
\end{equation}
The kernels are nonnegative. Complexify a slightly
larger box about $J$ so the factors for an ordinary
row $w$ are at most $e^\eps$, with $B\eps<c/4$.
For a prefix $v$ of length $L$, prescribe its letters
by point masses, use $w$ elsewhere and multiply
the resulting approximations by $P_v(w)$, obtaining
$H_n(w,y;v)$. For $Bn\ge L$ these are precisely the
unnormalized, smoothed prefix laws.

By \eqref{rec:eq:analyticinc} and a fixed margin in the
complex box,
\begin{equation}\label{rec:eq:approxroot}
 \int\sum_{|v|=L}\sup_{w\in J'}
       |H_{n+1}(w,y;v)-H_n(w,y;v)|\dd y
                    \le C\exp(C_0 L-c_0 n)
\end{equation}
for some complex neighbourhood $J'$ of $J$ and
$c_0>0$. Indeed there are $M^L$ prefixes, the
prescribed rows and prefix polynomial cost at most
exponential in $L$, and the supremum on a smaller
box is bounded by the integral on the larger one
times a fixed constant by submean. Include $L=0$.
For almost every $y$ this gives normal convergence
for every prefix to analytic $H(w,y;v)$, including
$g_w(y)$ for the empty word. For real $w$, positivity
and consistency on cylinders hold pointwise by the
finite approximations. Weak convergence and convergence
in $L^1$ identify the densities for each $w$. Where
$g_w(y)>0$, divide by it to obtain the probability
on the address space. A prefix whose compact output
misses $y$ eventually contributes zero by the kernel
support. This proves the fibre assertion. Take a
countable cover and agree on overlaps by uniqueness
on countable dense subsets and continuity.

The same argument gives a useful comparison at every
large finite depth. For any fixed $A>0$ choose
$n=\lceil C_A L\rceil$ so large in \eqref{rec:eq:approxroot}
that, almost everywhere in $y$, eventually
\[
       \sum_{|v|=L}\sup_{w\in J}|H(w,y;v)-H_n(w,y;v)|
                         \le e^{-A L}.
\]
For $w,w'\in J$ within $1/L$ of each other, the
likelihoods on $Bn$ letters have ratio bounded above
and below by positive constants depending on $A,J$.
This comparison passes to the nonnegative approximations.
Writing $H(w,y;E)$ for the unnormalized mass of any
event on the first $L$ letters gives simultaneously
\begin{equation}\label{rec:eq:adjacent}
       H(w,y;E)\le C_A'\big(H(w',y;E)+e^{-AL}\big),
                 \qquad |w-w'|\le 1/L .
\end{equation}
One may interchange the weights. In particular no
continuity of a sharp spatial cutoff is needed.
For any sequence of nonnegative functions $F_L$ on
these letters, independent of the weights and bounded
by a fixed polynomial in $L$, if
$\sup_{w\in J}\E_w F_L=O(L^{-h})$ with
$h>M+2$, then almost everywhere
\begin{equation}\label{rec:eq:uniformrare}
         \sup_{w\in J}\int F_L\dd H(w,y;\cdot)=o(1).
\end{equation}
Use a $1/L$ net of $O(L^M)$ points, integrate the
sum there and apply \eqref{rec:eq:adjacent} by linearity.
Arbitrary fixed polynomial rates in \eqref{rec:eq:uniformrare}
can be obtained by increasing $h$.

\subsection{Short blocks and the conditional limit}

For some $\kappa,\beta>0$, for almost every $y$
and every compact part of $J$ on which $g_w(y)$
is bounded below by $\delta>0$,
\begin{equation}\label{rec:eq:uniformsparse}
 \left|\frac{\Pa_{w,y}\{\omega_S=u\}}
                    {\prod_{i\in S}w_{u_i}}-1\right|
           \le C_{y,J,\delta} e^{-\beta m}
\end{equation}
for every finite $S\subset[m,\infty)\cap\N$ with
$|S\cap[1,N]|\le\kappa N$ for all $N$ and every
assignment $u$. This is the uniform version of
\cite[Theorem~1.4]{Transfer}. To verify it, use the
prescribed point masses in \eqref{rec:eq:analyticinc}
at the specified positions without a prefix factor.
On $N=B(n+1)$ positions there are at most
\[
   (N+1)\exp\{N[-\kappa\log\kappa
         -(1-\kappa)\log(1-\kappa)+\kappa\log M]\}
\]
choices for $\kappa<1/2$. They cost an additional
$(\min_i p^*_i)^{-\kappa N}$ in \eqref{rec:eq:analyticinc}.
Thus for small $\kappa$ the sum of the integrals
of the absolute increments, with a supremum over
$J$ by submean, is exponentially small in $n$.
Pointwise almost everywhere their remaining series
is exponentially small uniformly. Before $Bn\ge m$
the smoothing is unchanged. The limiting density
with these prescriptions is the unnormalized
conditional mass divided by the ordinary specification
probability, by the finite identity for all
sufficiently large $n$. Subtraction and division
by $g_w(y)$ prove \eqref{rec:eq:uniformsparse}.

We spell out the moment comparison for a changing
law. Take a fixed integer time horizon $B_0$ and
an even order $a\ge4$. For each log exterior norm
increment through time $B_0 T$, omit the first
$m_0=\lceil C_2\log T\rceil$ indices and replace
each later increment by the one computed on the
last $l=\lceil C_1\log T\rceil$ letters, including
the current letter. Use $C_2>2C_1$. The letter
increment is exact. The sum of absolute replacement
errors for the exterior increments depends only on
the word, is bounded by $O(T)$ and has expectation
$O(T e^{-cl})$ uniformly, by summing the one-letter
extension comparison in Section~\ref{rec:sec:moving}.
Taking $C_1$ sufficiently large and applying
\eqref{rec:eq:uniformrare} at length $\lceil B_0 T\rceil$
gives conditional expectation of this sum
$o(T^{-2a})$ uniformly on the indicated compact
parts. One can use integer horizons and all integer
lengths, with the window sizes rounded, also for
nonintegral $T$.

Products of at most $a$ retained bounded increments
use at most $al$ letters after $m_0-l$. Choose
$C_2$ so large that $al\le\kappa(m_0-l)$ and
$T^a e^{-\beta(m_0-l)}\to0$. Their conditional and
ordinary expectations then differ by
$O_{y,J,\delta}(e^{-\beta(m_0-l)})$ by \eqref{rec:eq:uniformsparse},
also with current centring. Expanding products of
sums and using the error bound shows that even
unnormalized joint moments through order $a$ on
any retained intervals differ by $o(1)$.
Unconditionally, the normalized moments converge to
the Brownian moments by Section~\ref{rec:sec:moving}
and the uniform higher moments in \eqref{rec:eq:mom}.
The omitted initial part costs $O(m_0/\sqrt T)$
deterministically in normalized paths. It follows
that conditional finite-dimensional distributions
converge by moment determinacy, taking all even
orders. For tightness the fourth moments on intervals
of $k\ge1$ retained letters are at most $C_{y,J,\delta} k^2$
by the same comparison. Use interpolation as before.
The estimates can be intersected over all integer
orders, horizons and a countable cover of boxes.
Near any $w^0$ with $g_{w^0}(y)>0$ the required lower
bound holds by continuity. This proves
Theorem~\ref{rec:th:commonfibre}.

\section{The transition on slices}\label{rec:sec:slices}

With the notation of Section~\ref{rec:sec:fibres}, suppose
$r<q\le d$ and $H(w^0)=C_q(w^0)$. Conditioning cuts
$r$ from the dimension. The two clocks for the
remaining mass are those of the original, unprojected
point.

\begin{thm}\label{rec:th:fibrelimit}
For Lebesgue almost every $y$, for every such $w^0$
with $g_{w^0}(y)>0$ and every $w_T$ as in
Theorem~\ref{rec:th:transition}, the interpolated values
\[
 \frac{\log\mu_{w_T,y} B(X,e^{-j})+j(D(w_T)-r)}{\sqrt T},
                 \qquad s=j/T,
\]
under $\Pa_{w_T,y}$ converge in law uniformly on compact
time intervals to \eqref{rec:eq:tilted} with $I_d$.
In particular the lower endpoint is $s/c_{q+1}$
if $q<d$, even for a slice of dimension one.
\end{thm}

We give the proof since arbitrary moving weights on
a \emph{fixed} fibre require more than disintegration
of convergence in probability. We will use the
following estimate from \cite[Theorem~8.3]{Transfer}:
for $j\ge1$, under sampling with $w$,
\begin{equation}\label{rec:eq:subtract}
 \Pa_w\left\{
  |\log\mu_{w,Y} B(X,e^{-j})-\log\mu_w B(X,e^{-j})-rj|
               >u\right\}\le C e^{-cu}.
\end{equation}
The constants can be taken locally uniform here.
Indeed the proof there uses the common density bound
for $f$ and for a bounded family of smooth submersions
obtained by normalizing the long axes of a prefix.
These bounds hold on a neighbourhood of a reference
vector by \cite[Theorem~1.3]{Transfer}. For the good
prefix conditions, the singular gap bounds are locally
uniform by Section~\ref{rec:sec:moving}. The small-angle
bound for $df_X$ on $F_r$ is also locally uniform.
At the reference law it has a power estimate by
\cite[Proposition~3.4]{Transfer}. Approximate $X$ and $F_r$ to
accuracy $O(h)$ by $O(\log(1/h))$ letters and transfer
the finite event, just as for \eqref{rec:eq:power}.
The derivative is Lipschitz near $K$. This gives
a power estimate with possibly smaller exponent.
The remaining volume, cell and posterior estimates
in \cite[\S8.3]{Transfer} are uniform since the
probabilities remain bounded away from zero.

\subsection{From a net to every weight}

Use a box $J$ as in Section~\ref{rec:sec:fibres}, reduced
so that $|\Delta(w)|$ throughout is small compared
with the lower step bound for all $L_j$, and so
the gap at $q<d$ remains bounded below. We work
at a single large integer scale $j$ and write
\[
 \mathfrak M_j(w,\omega)=\max_{a(j)\le k\le u(j)} S_k(w)
\]
using the endpoints for the identity, with $a(j)=0$
if $q=d$. Endpoints are independent of
$w$ on the same address. For every prescribed $h_0$
there is a constant $C$ such that for each $w\in J$
\begin{equation}\label{rec:eq:highprob}
  |\log\mu_{w,Y} B(X,e^{-j})+(q-r)j-\mathfrak M_j(w,\omega)|
                  \le C\log j
\end{equation}
except with joint probability at most $C j^{-h_0}$.
Empty windows count as exceptions.

To check this, \eqref{rec:eq:subtract} permits reducing
to the identity estimate with $qj$ added. In
\eqref{rec:eq:types} take the exceptional fraction
$N^{-h_0-2}$ instead of $N^{-4}$, increasing $b$
and using countably many integer choices. For the
identity there is no angle exhaustion or prefix
restriction. Increase the power in the lower grid
count and the constant in the bounded martingale
deviation bounds to make their failure probabilities
$O(j^{-h_0})$. The two endpoints are ordered except
with exponentially small probability. Choose the
truncation constant for the prefix sum uniformly.
Indeed the lower bound on $S_k$ at a window endpoint
is deterministically $-O(j)$, independent of this
truncation constant. The linear penalty outside the
window absorbs $|\Delta(w)|$ times the extra number
of steps. Thus the proof of \eqref{rec:eq:uniformmaximum}
gives exactly the stated error and probability,
including \emph{fixed} small nonzero drift in $J$.
The typical set for these estimates is taken once
for the identity, before choosing $f$.

Take $L=\lceil C_1j\rceil$ large enough that each
endpoint through scale $j+3$ is at most $L$ and
a cylinder of length $L$ has diameter at most
$e^{-j-4}$. Replace each address by the position
of a fixed extension of its first $L$ letters,
and define $B_i^L(\omega)$ by the distance test
$< e^{-i}$ between the replaced positions of the
sample and a second address. For $|i-j|\le1$ its
conditional probability lies between the true ball
probabilities at $i+1$ and $i-1$. The true ball at
$j$ is likewise between the two surrogate tests
at $j+1$ and $j-1$. Consecutive nonempty windows
have endpoints differing by bounded amounts, so
their maxima differ by $O(1)$ by the letter bounds.

Take a $1/L$ net of $J$ of size $O(j^M)$. At a net
point $w'$ use \eqref{rec:eq:highprob} at $j-2$ through
$j+2$. It follows that the two surrogate probabilities
at $j\pm1$ have logarithms equal to
\[
                   -(q-r)j+\mathfrak M_j(w',\omega)+O(\log j)
\]
outside an event of the same probability order.
Failure of these last two bounds, including any
empty window in the range, is now an event on the
first $L$ letters at each $y$. For $h_0>M+6$ the
sum over the net of its unnormalized conditional
masses is at most $j^{-3}$ eventually for almost
every $y$, by integrating, Markov and Borel--Cantelli.

Fix such a $y$ and work where $g_w(y)$ is bounded
below by $\delta>0$. Nearby net points
still have half this lower bound by continuity.
Apply \eqref{rec:eq:adjacent} first to the failure event
itself, transferring the exceptional probability
to $w$. For each remaining first word apply the
two comparison inequalities to its two surrogate
balls as events in the second word. Their probabilities
at $w'$ are at least $e^{-C_2j}$ by the deterministic
bound on $S_k$, so the additive errors are harmless
on taking $A$ large. Also
$|\mathfrak M_j(w,\omega)-\mathfrak M_j(w',\omega)|=O(1)$ since only
$O(j)$ log probabilities have changed by $O(1/L)$.
The two sandwich bounds give \eqref{rec:eq:highprob}
with a new constant, now with exceptional probability
$O_{y,J,\delta}(j^{-3})$ under $\Pa_{w,y}$ uniformly in these
$w$. The same proof gives any fixed polynomial
decay by increasing the powers. The choices of
boxes and lower bounds can be countable.

\subsection{Passing to the moving maximum}

For $T^{1/4}\le j\le B_0T$ use the last conditional
estimate and sum the exceptions. At smaller $j$
monotonicity and the estimate at $\lceil T^{1/4}\rceil$
give a uniform $O(T^{1/4}+\log T)$ bound on the
absolute log masses outside a vanishing probability.
Theorem~\ref{rec:th:commonfibre} gives the joint conditional
limit of the product statistics. In particular the
scaled endpoint estimates and the modulus of continuity
argument of Section~\ref{rec:sec:moving} hold conditionally.
Subtract the same linear maximum, since
$(q-r)-(D(w_T)-r)=q-D(w_T)$. This proves
Theorem~\ref{rec:th:fibrelimit}.

\begin{cor}\label{rec:cor:fibregauge}
For a fixed $w$ with $r<D(w)<d$, at almost every
$y$ in the image law the tests for the original
measure apply to $\mu_{w,y}$ with the exponent of
$h$ reduced by $r$. In particular, at $D=q<d$
the two integrals are still
$\cI_{\sigma/\sqrt{c_q}}$ and
$\cJ_{\sigma/\sqrt{c_{q+1}}}$. This assertion is
for each prescribed gauge. At $H=C_d$ with positive
variance use the one-sided tests of
Theorem~\ref{rec:th:gauges}(i),(iii) with power $d-r$.
\end{cor}
\begin{proof}
By \eqref{rec:eq:subtract} the difference in that formula
is almost surely $O(\log j)$ along integer scales.
The density conclusions in Section~\ref{rec:sec:gaugeproof}
have slack larger than this error, also in the
one-sided case since $\sqrt j/\phi(j)\gg\log j$.
Integer radii in logarithmic time suffice by doubling
and monotonicity, or by rounding the thresholds
there. Disintegrate the resulting almost sure
density assertions, then use the same passage from
densities to measures on each fibre. This argument
transfers a probability-one event. It does not
condition a Brownian motion and assume that it is
still Brownian.
\end{proof}

For example take $d\ge3$, $H=C_2$, and observe a
single squared distance from any chosen centre.
On almost every observed sphere the conditional
measure is one-dimensional, carried by a set of
zero length and giving zero mass to every Lipschitz
curve. Its packing transition occurs at the third
logarithmic coefficient $2$ in \eqref{rec:eq:correction},
and its Hausdorff transition at $3$. Radius and squared
radius determine the same conditioning.

\clearpage
\renewcommand{\runningtitle}{References}
\phantomsection
\end{document}